\documentclass[a4paper,12pt,twoside,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{microtype}
\usepackage{geometry}
\usepackage{enumitem}
\usepackage{etoolbox}
\usepackage{booktabs,array,placeins,tabularx}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Symmetric Differentials on Surfaces of Nonpositive Kodaira Dimension},pdfauthor={Frank Gounelas, Christian Liedtke, Wan-Yuan Xu}}
\setlist{nosep}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{mainthm}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem*{mainrem}{Remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\CC}{\mathbb C}
\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathbb P}
\newcommand{\Sym}{\operatorname{Sym}}

\newcommand{\length}{\operatorname{length}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\Pic}{\operatorname{Pic}}

\newcommand{\Supp}{\operatorname{Supp}}
\newcommand{\Bl}{\operatorname{Bl}}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Dcot}{D_{\Omega}}
\newcommand{\xic}{\xi_{\Omega}}
\newcommand{\EZ}{E_Z}
\allowdisplaybreaks[1]

\newcommand{\Z}{\mathbb Z}
\newcommand{\Spec}{\operatorname{Spec}}

\newcommand{\doilink}[1]{\href{https://doi.org/#1}{\texttt{doi:\detokenize{#1}}}}
\newcommand{\arxivlink}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:\detokenize{#1}}}}
\numberwithin{equation}{section}

\begin{document}
\title[Symmetric Differentials]{Symmetric Differentials on Surfaces of Nonpositive Kodaira Dimension}

\author{Frank Gounelas}
\email{fgounelas@gmail.com}

\author{Christian Liedtke}
\address{TUM School of Computation, Information and Technology,
Department of Mathematics (M11), Technische Universität München,
Boltzmannstr.\ 3, 85748 Garching bei München, Germany}
\email{christian.liedtke@tum.de}

\author{Wan-Yuan Xu}
\address{Department of Mathematics, Shanghai Normal University, Shanghai, 200234, P.\ R.\ China}
\email{wanyuanxu@shnu.edu.cn}

\subjclass[2020]{14J28, 14J60, 14F10, 14J27}
\keywords{Symmetric differential, finite generation, positive characteristic, Sakai dimension, Enriques surface, quasi-bielliptic surface}
\date{}

\begin{abstract}
Let $X$ be a smooth projective surface of Kodaira dimension $\kappa(X)\leq0$, over an algebraically closed field of arbitrary characteristic.
We prove that the graded algebra of symmetric differentials on $X$ is finitely generated and determine its transcendence degree.
We also show that $\Omega_X^1$ is big precisely when the minimal model of $X$ is an exceptional Enriques surface of hyperbolic type in characteristic two.
Finally we construct surfaces of Kodaira dimension one for which this algebra is not finitely generated, showing that our result is optimal.
\end{abstract}

\maketitle

\begingroup
\makeatletter
\patchcmd{\l@section}{\addvspace{1.0em \@plus\p@}}{\addvspace{.25em \@plus\p@}}{}{}
\makeatother
\setlength{\parskip}{0pt}
\small
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:introduction}

Let $X$ be a smooth projective variety over an algebraically closed field $k$, and let $\Omega_X^1$ be its sheaf of K\"ahler differentials.
Alongside the classical plurigenera, one can consider the less studied spaces of global symmetric differentials
$H^0(X,\Sym^m\Omega_X^1)$ and the graded algebra
\[
 R(X) \,:=\,\bigoplus_{m\geq0}H^0(X,\Sym^m\Omega_X^1).
\]
Following Sakai \cite{Sakai}, we associate to this algebra the \emph{Sakai dimension}
\[
 \sigma(X) \,:=\, \operatorname{trdeg}_k R(X) \,-\,\dim X.
\]
Here the transcendence degree is that of the fraction field of $R(X)$.
By the projective bundle formula, $R(X)$ is the section ring of the tautological line bundle $\OO(1)$ on $\PP(\Omega_X^1)$ (with the quotient convention).
If $R(X)\ne k$, then
\[
 \sigma(X)=\kappa(\PP(\Omega_X^1),\OO(1))+1-\dim X,
\]
where $\kappa(\PP(\Omega_X^1),\OO(1))$ is the Iitaka dimension of $\OO(1)$.
Thus, for surfaces, $-2\leq\sigma(X)\leq2$, with $\sigma(X)=-2$ if and only if $R(X)=k$
and $\sigma(X)=2$ if and only if $\Omega_X^1$ is big, that is, if $\OO(1)$ is big.

Like the Kodaira dimension, $R(X)$ and $\sigma(X)$ are birational invariants of smooth projective varieties.
The Sakai dimension, however, can distinguish varieties of the same Kodaira dimension:
over $\CC$, abelian and bielliptic surfaces have Sakai dimension zero, whereas K3 and Enriques surfaces have Sakai dimension $-2$.

The study of symmetric differentials has its origins in the classification of algebraic surfaces and in questions of hyperbolicity. 
Bogomolov \cite{Bogomolov} showed that a minimal complex surface of general type with $c_1^2>c_2$ has a big cotangent bundle and used symmetric differentials to control curves of low genus. 
Sakai \cite{Sakai} systematically studied the symmetric plurigenera and their growth as classification invariants. 
By contrast, Kobayashi \cite{Kob80} proved the vanishing of all positive-degree symmetric differentials on compact simply connected K\"ahler manifolds with vanishing first Chern class, 
using Ricci-flat metrics and holonomy. 
An algebraic proof for complex projective K3 surfaces was given by Chen--Gounelas \cite{CG22}. 
The extension to arbitrary characteristic in \cite{GL} shows that vanishing fails precisely for the supersingular K3 surface of Artin invariant one in characteristic two.

The relation between symmetric differentials and topology has also received considerable attention. 
Brunebarbe--Klingler--Totaro \cite{BKT} proved that a smooth complex projective variety has a nonzero symmetric differential whenever its fundamental group 
admits a finite-dimensional linear representation over some field with infinite image. 
In the study of positivity, Miyaoka's generic semipositivity theorem \cite{Miy87} and the subsequent work 
of Campana--Peternell \cite{CampanaPeternell}  and Campana--P\u{a}un \cite{CP} relate the positivity of the cotangent bundle to that of the 
canonical bundle in characteristic zero.
In positive characteristic, Langer \cite{Langer15} investigated the relationship between generic semipositivity, uniruledness and the positivity of the canonical bundle.
H\"oring--Peternell \cite{HP} formulated a nonvanishing conjecture for pseudoeffective cotangent bundles, 
and Campana \cite{Campana24} studied their numerical and Kodaira dimensions, in particular for surfaces.

While much of the existing work concerns the existence and growth of symmetric differentials and the positivity of the cotangent bundle,
it is natural to ask to what extent one can describe the entire graded algebra.
Unlike the canonical ring, this algebra need \emph{not} be finitely generated, as Shepherd-Barron \cite{SB95} showed for surfaces of general type.
We use the Kodaira--Enriques classification to establish finite generation, compute the Sakai dimension,
and describe the graded algebra itself for surfaces of nonpositive Kodaira dimension in arbitrary characteristic.

Our first result establishes finite generation for surfaces of nonpositive Kodaira dimension in arbitrary characteristic.

\begin{mainthm}\label{thm:FGintro}
Let $X$ be a smooth projective surface over an algebraically closed field $k$. 
 If $\kappa(X)\leq0$, then $R(X)$ is a finitely generated $k$-algebra.
\end{mainthm}

The bound on the Kodaira dimension is optimal in every characteristic.

\begin{mainthm}\label{thm:counterexamples}
\begin{enumerate}
\item Over every uncountable algebraically closed field there is a smooth minimal projective surface $X$ with $\kappa(X)=1$ for which $R(X)$ is not finitely generated.
\item Over $\CC$ and over $\overline{\mathbb F}_p$ for infinitely many primes $p$, there is a smooth projective surface $X$ with $K_X$ ample for which $R(X)$ is not finitely generated.
\end{enumerate}
\end{mainthm}

In Kodaira dimension one we construct isotrivial elliptic surfaces as cyclic quotients of products.
We use double covers in characteristic different from two and triple covers in characteristic two.
In both cases a line bundle of infinite order on the base curve obstructs finite generation.
Over $\overline{\mathbb F}_p$ every point of the Jacobian is torsion.
Here we obtain examples of general type by reducing compact quaternionic Shimura surfaces at split primes.
The complex surfaces are examples of the bidisc quotients considered by Shepherd-Barron \cite{SB95}.

We now focus on surfaces of Kodaira dimension $\kappa(X)\leq0$.
By birational invariance (Lemma~\ref{lem:birational}), the case $\kappa(X)=-\infty$ reduces to the canonical ring of a smooth curve. 
For $\kappa(X)=0$ we use the classification of minimal surfaces in arbitrary characteristic \cite{Mu69,BM,BM77}; see \cite{Lie09} for a survey.
The abelian case is immediate, and the K3 case follows from \cite{GL}. 
For bielliptic surfaces we use finite \'etale descent, and for Enriques surfaces in characteristic different from two we use the K3 cover.
The remaining cases are quasi-bielliptic surfaces in characteristics two and three and Enriques surfaces in characteristic two.

Among Enriques surfaces in characteristic two, the main difficulties arise for the \emph{exceptional} surfaces,
which are of \emph{parabolic} type ($T_{3,3,3}$) or \emph{hyperbolic} type ($T_{2,4,5}$ and $T_{2,3,7}$)
in the terminology of Ekedahl--Shepherd-Barron \cite{ESB}.
For a classical or supersingular Enriques surface, write $A$ for the conductrix and $B=2A$ for the bi-conductrix.
For background on Enriques surfaces, see \cite[Chapter~1]{CDL}, and for exceptional Enriques surfaces, see \cite[Chapter~6]{DK}.
The lifting properties of exceptional Enriques surfaces have been studied by Schr\"oer \cite{Schroer21}.

In Kodaira dimension zero, the Sakai dimension can attain its maximal value $\sigma(X)=2$.
The following theorem characterises all surfaces of nonpositive Kodaira dimension for which this happens.

\begin{mainthm}\label{thm:positivity}
Let $X$ be a smooth projective surface over an algebraically closed field with $\kappa(X)\leq0$.
Then $\Omega_X^1$ is big if and only if the minimal model of $X$ is an exceptional Enriques surface of hyperbolic type in characteristic two.
Equivalently, the minimal model is a classical or supersingular Enriques surface in characteristic two whose bi-conductrix is big.
\end{mainthm}

More generally, we compute the Sakai dimension for all surfaces of nonpositive Kodaira dimension.

\begin{mainthm}\label{thm:sakai}
Let $X$ be a smooth projective surface with $\kappa(X)\leq0$ over an algebraically closed field of characteristic $p\geq0$.
Then the Sakai dimension of $X$ is given by Table~\ref{tab:sakai}, where the surface type refers to the unique minimal model when $\kappa(X)=0$
and to the birational ruling when $\kappa(X)=-\infty$.
\end{mainthm}

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}llcc@{}}
\toprule
$\kappa(X)$ & Surface type & $\operatorname{trdeg}_k R(X)$ & $\sigma(X)$\\
\midrule
$-\infty$ & Ruled over $C$ with $g(C)=0$ & 0 & $-2$\\
 & Ruled over $C$ with $g(C)=1$ & 1 & $-1$\\
 & Ruled over $C$ with $g(C)\geq2$ & 2 & 0\\
\midrule
$0$ & Abelian & 2 & 0\\
 & K3: $p=2$ and supersingular with $\sigma_0=1$ & 1 & $-1$\\
 & K3: all others & 0 & $-2$\\
 & Bielliptic & 2 & 0\\
 & Quasi-bielliptic & 3 & 1\\
 & Enriques: $p\ne2$ or $p=2$ and $\mu_2$ & 0 & $-2$\\
 & Enriques: $p=2$, nonordinary, non-exceptional & 1 & $-1$\\
 & Enriques: $p=2$ and exceptional and parabolic & 3 & 1\\
 & Enriques: $p=2$ and exceptional and hyperbolic & 4 & 2\\
\bottomrule
\end{tabular}
\medskip

\caption{The Sakai dimension for surfaces $X$ with $\kappa(X)\leq0$.}\label{tab:sakai}
\end{table}

In the table, $\sigma_0$ denotes the Artin invariant of a supersingular K3 surface.
A $\mu_2$-surface is an ordinary Enriques surface $S$ in characteristic two, with $\Pic^\tau_{S/k}\simeq\mu_2$;
the nonordinary Enriques surfaces in characteristic two are the classical and supersingular ones.

In characteristic zero, the only possible Sakai dimensions for surfaces of nonpositive Kodaira dimension are $-2$, $-1$ and $0$.
By contrast, in characteristic two all five possible values $-2,-1,0,1,2$ already occur among surfaces of Kodaira dimension zero.

\begin{mainrem}
\textup{In fact, we determine the graded algebras $R(X)$ for all surfaces of nonpositive Kodaira dimension.
Section~\ref{sec:ruled-to-bielliptic} gives explicit descriptions for ruled, abelian, K3 and bielliptic surfaces.
For non-exceptional Enriques surfaces, the algebra is either $k$ or a polynomial ring on one generator of degree one
(Propositions~\ref{prop:GL} and~\ref{prop:nonex-exact}).}

\textup{For quasi-bielliptic surfaces (Theorem~\ref{thm:qb-exact}) and exceptional Enriques surfaces
(Theorems~\ref{thm:hyperbolic-exact}, \ref{thm:237-exact-basis} and~\ref{thm:333-exact}),
we give more elaborate descriptions using homogeneous presentations, invariant algebras,
and finite normalisations or Rees algebras of explicitly specified valuation filtrations.
These descriptions determine not only the dimensions of the homogeneous components of $R(X)$, but also the multiplication.}
\end{mainrem}

\medskip
\noindent\textbf{Outline of the proofs.}
Quasi-bielliptic surfaces and parabolic exceptional Enriques surfaces admit a common geometric treatment.
In both cases, after passing to a finite \'etale cover if necessary, there is a genus-one fibration over $\PP^1$ and a global one-form which is nowhere zero on the generic fibre and vanishes along the support of a special fibre.
The restriction of the surface's cotangent bundle to the generic fibre is an extension of the trivial line bundle by itself.
Using Frobenius, we show that the graded algebra of sections of its symmetric powers is a polynomial algebra even in the nonsplit case.
For a surface $X$ with such a fibration, we then realise $R(X)$ as the section ring of an effective rational divisor on an auxiliary rational surface.
The support of this divisor is contained in a tree of rational curves, so Zariski decomposition and Keel's semiampleness criterion yield finite generation (Proposition~\ref{prop:vertical-form}); finite \'etale descent completes the argument.

For classical and supersingular Enriques surfaces in characteristic two, the key is the saturated inclusion $\OO_S(B)\hookrightarrow\Omega_S^1$.
It provides symmetric differentials directly, while the induced filtration on the symmetric powers bounds their growth from above.
In particular, bigness of the cotangent bundle is equivalent to bigness of the bi-conductrix.
The positivity theorem is thus reduced to computing the Zariski decomposition of $B$: in the parabolic exceptional case its positive part has square zero, and in the two hyperbolic cases it has positive square (Propositions~\ref{prop:zariski} and~\ref{prop:big-iff-B}).

Finite generation in the hyperbolic cases requires more than these growth estimates, since sections of the graded pieces of the filtration need not lift to global symmetric differentials.
Using explicit models of the surfaces, we control regularity along the boundary by divisorial valuations.
In several cases this identifies $R(S)$ with the integral closure of a polynomial subalgebra in a finite field extension.
In the remaining cases we control an associated graded algebra by multisection rings on auxiliary surfaces whose divisor cones have two Zariski chambers.
These arguments explain the need for the local calculations in the appendices.

\medskip
\noindent\textbf{Organisation.} Section~\ref{sec:preliminaries} gives the general tools. 
Section~\ref{sec:ruled-to-bielliptic} covers ruled, abelian, K3 and bielliptic surfaces, and Section~\ref{sec:quasi-summary} covers quasi-bielliptic surfaces. 
Section~\ref{sec:enriques} treats Enriques surfaces and completes the proofs of Theorems~\ref{thm:FGintro}, \ref{thm:positivity} and~\ref{thm:sakai}. 
Section~\ref{sec:counterexamples} gives the counterexamples in positive Kodaira dimension. 
Appendix~\ref{app:quasi} describes the quasi-bielliptic algebras.
Appendix~\ref{app:enriques-rings} describes the exceptional Enriques algebras, and 
Appendix~\ref{app:enriques-local} contains the local calculations.
\FloatBarrier

\medskip
\subsection*{Acknowledgements}
W.-Y.~Xu would like to thank Prof.\ Kang Zuo and Sheng-Li Tan for their help and encouragements over the years.
F.~Gounelas was supported by the European Research Council (ERC) under the European Union's Horizon 2020 research and innovation programme (ERC Synergy Grant No.\ 854361, HyperK).
C.~Liedtke was supported by a grant of access to OpenAI models through the ChatGPT for Academic Researchers program.
W.-Y.~Xu was supported by the NSF of China, the Natural Science Foundation of Shanghai (Pioneering Research Program: Grant No.\ 26YL1400400).

\medskip
\subsection*{AI disclosure}
The authors contributed geometric ideas and approaches to the study of symmetric differentials, and ChatGPT carried out extensive local computations 
in the appendices and assisted in developing and checking the arguments. 
An earlier version of the appendix was also prepared with the assistance of the Pharos and Danus systems,
which are automated proof-search and verification systems.
\medskip

\section{Notation and background}\label{sec:preliminaries}

Throughout, $k$ denotes an algebraically closed field of characteristic $p\geq0$.
A variety over $k$ is an integral separated scheme of finite type over $k$.
A curve (respectively a surface) is a variety of dimension one (respectively two).

For a smooth variety $X$, we set $\Omega_X^1:=\Omega^1_{X/k}$, $\omega_X:=\det\Omega_X^1$, 
and let $K_X$ denote a choice of canonical divisor. 

For a line bundle $L$, we write 
$$
 R(X,L) \quad:=\quad \bigoplus_{m\geq0}\,H^0(X,L^{\otimes m})
$$
for the associated graded $k$-algebra.
We use additive notation for divisors and multiplicative notation for line bundles, 
and write $\sim$ and $\equiv$ for linear and numerical equivalence, respectively. 
For a torsion line bundle $L$, $\ord(L)$ denotes its order in $\Pic(X)$.

For a coherent sheaf $E$ on $X$, we use the quotient convention $\PP(E)=\operatorname{Proj}_X(\Sym^\bullet E)$, 
with projection $\pi:\PP(E)\to X$. 
If $E$ is locally free, then $\pi_*\OO_{\PP(E)}(m)=\Sym^m E$ for $m\geq0$.
We call $E$ big (respectively pseudoeffective) if its tautological line bundle is big (respectively pseudoeffective). 
We call $E$ $\mathbb Q$-effective if $H^0(X,\Sym^m E)\ne0$ for some $m>0$. 
For a rank-two bundle on a surface, bigness is equivalent to $\limsup_{m\to\infty}h^0(X,\Sym^m E)/m^3>0$. 
We use the usual estimates for the growth of sections of a line bundle in terms of its Iitaka dimension; see \cite{LazarsfeldI}.

\subsection{Symmetric differentials, Sakai dimension, and vector bundles}
For a smooth projective variety $X$, we set 
\[
\begin{array}{lcl}
 R_m(X) &:=&H^0(X,\Sym^m\Omega_X^1)\\
 h_m(X) &:=&\dim_k\,R_m(X)\\
 R(X) &:=& \bigoplus_{m\geq0}R_m(X)\\
 R_+(X) &:=&\bigoplus_{m>0}R_m(X).
 \end{array}
\]
The associated Hilbert series is
$$
 H_X(t) \,:=\,\sum_{m\ge0}h_m(X)\, t^m.
$$ 
Restriction to the generic point embeds $R(X)$ in the polynomial algebra $\Sym_{k(X)}^\bullet(\Omega^1_{k(X)/k})$. 
Thus, $R(X)$ is a domain and $R_0(X)=k$. 
If $R(X)$ is finitely generated, then its Krull dimension is $\operatorname{trdeg}_k R(X)$; here and below the transcendence degree of a domain 
means that of its fraction field. 
All symmetric algebras in this article are graded by symmetric degree. 

\begin{definition}\label{def:sakai}
Following \cite{Sakai} (see also \cite[Appendix~D]{Brunebarbe18}), the \emph{Sakai dimension} of a smooth projective variety $X$ over $k$ is
\[
 \sigma(X):=\operatorname{trdeg}_k R(X)-\dim X.
\]
\end{definition}

For a smooth projective variety $X$ over $k$, the projective bundle
$\pi:\PP(\Omega_X^1)\to X$ satisfies $\pi_*\OO_{\PP(\Omega_X^1)}(m)=\Sym^m\Omega_X^1$ for $m\geq0$.
This yields an isomorphism of graded $k$-algebras
\[
 R(X) \,=\,R\left(\PP(\Omega_X^1),\OO(1)\right).
\]
Thus, 
\begin{enumerate}
\item If $R(X)\ne k$, then the transcendence degree of its fraction field is one more than the Iitaka dimension 
of the tautological line bundle on $\PP(\Omega_X^1)$, that is,
\begin{equation}\label{eq:sakai-iitaka}
 \sigma(X)\,=\,\kappa(\PP(\Omega_X^1),\OO(1))+1-\dim X.
\end{equation}
\item If $R(X)=k$, then $\sigma(X)=-\dim(X)$.
\end{enumerate}
Thus, if $X$ is a smooth projective surface, then $-2\leq\sigma(X)\leq2$, and the right-hand side of \eqref{eq:sakai-iitaka} simplifies to $\kappa(\PP(\Omega_X^1),\OO(1))-1$ when $R(X)\ne k$.
Moreover, $\sigma(X)=2$ if and only if $\Omega_X^1$ is big in the sense 
that the tautological line bundle on $\PP(\Omega_X^1)$ is big.

\subsection{Zariski--Fujita decomposition and positivity}

We will use the Zariski--Fujita decomposition \cite{Zariski62,Fuj79} $D=P+N$ of a pseudoeffective $\mathbb Q$-divisor on a smooth projective surface, with 
$P$ nef, $N$ effective with negative-definite intersection matrix and $P\cdot C=0$ for each component $C$ of $N$. 
Then $D$ is big if and only if $P^2>0$; see \cite[Theorem~2.1.7 and Corollary~2.1.8]{CDL}.
We will use the following criterion for the bigness of a vector bundle.

\begin{lemma}\label{lem:bigsub}
Let $X$ be a smooth projective variety over $k$, let $E$ be a vector bundle of rank at least two, 
and suppose that a big line bundle $L$ admits an injective morphism
\[
L\longrightarrow E.
\]
Then $E$ is big; equivalently, $\OO_{\PP(E)}(1)$ is big.
\end{lemma}

\begin{proof}
Let $\pi:\PP(E)\to X$ and write $M=\OO_{\PP(E)}(1)\otimes\pi^*L^{-1}$. 
The universal quotient shows that $M$ is effective, and $M$ is relatively ample. 
By Kodaira's lemma (\cite{LazarsfeldI}), write $c_1(L)\equiv A+G$ with $A$ an ample and $G$ an effective $\mathbb Q$-divisor.
For $n\gg0$, $c_1(M)+n\pi^*A$ is ample, and
\[
 c_1(\OO_{\PP(E)}(1))\equiv
 \tfrac1n(c_1(M)+n\pi^*A)+\pi^*G+(1-\tfrac1n)c_1(M).
\]
The right-hand side is the sum of an ample rational class and effective classes, hence is big.
\end{proof}

\subsection{Birational invariance and descent}
\begin{lemma}\label{lem:birational}
If $X$ and $X'$ are smooth projective varieties over $k$ that are birationally equivalent, then 
there exists an isomorphism of graded $k$-algebras 
$R(X)\simeq R(X')$.
\end{lemma}
\begin{proof}
A rational map from a smooth variety to a proper variety is defined at every codimension-one point by the valuative criterion. 
Pullback of differentials along the birational map therefore gives a section of each symmetric power on an open subset whose complement has codimension at least two. 
Since the symmetric power of the cotangent bundle is locally free, the section extends uniquely across codimension two (\cite[Tag~0AVB]{Stacks}). 
Applying the same argument to the inverse map gives the result, compatibly with multiplication.
\end{proof}

In particular, the Sakai dimension and bigness of the cotangent bundle are birational invariants of smooth projective varieties. 
The Kodaira--Enriques classification in arbitrary characteristic \cite{Mu69,BM,BM77}, see also \cite{Lie09} for a survey, 
shows that a surface of Kodaira dimension $-\infty$ is birationally ruled over a smooth projective curve. 
A surface of Kodaira dimension zero has a unique minimal model, which is abelian, K3, Enriques, bielliptic or quasi-bielliptic. 
We may therefore work with these minimal models.

For the product-quotient surfaces we use descent along finite \'etale covers.

\begin{lemma}\label{qb:lem:etale-descent}
If $\pi:Y\to X$ is a finite \'etale torsor over $k$ under a constant finite group $\Gamma$,
with $X$ and $Y$ smooth projective varieties and with $p$ allowed to divide the order of $\Gamma$ when $p>0$, then
\begin{enumerate}
\item  $\Omega_Y^1\simeq\pi^*\Omega_X^1$.
\item There exists an isomorphism of graded $k$-algebras
$R(X)\simeq R(Y)^\Gamma$.
\end{enumerate}
\end{lemma}
\begin{proof}
The cotangent isomorphism follows from \'etaleness. 
Faithfully flat descent identifies sections of each symmetric power with the invariant sections on the cover, compatibly with multiplication.
\end{proof}

If a finite group $\Gamma$ acts by graded automorphisms on a finitely generated $k$-algebra $A$, 
then $A^\Gamma$ is finitely generated and $A$ is finite over $A^\Gamma$, even if $p$ divides $|\Gamma|$. 
Indeed, the coefficients of the orbit polynomials of a finite set of algebra generators generate a finitely generated subalgebra $B\subset A^\Gamma$ 
over which $A$ is integral and finite. 
By Noetherianity, $A^\Gamma$ is finite over $B$. 
When $A$ is a domain, taking invariants therefore preserves transcendence degree.

\subsection{Regularity and finite generation}

For a discrete valuation $v$ we write $\operatorname{in}_v(f)$, for $f\ne0$, for the initial form in the associated graded ring. 
For $v(f)\ge0$ we write $\overline f=\operatorname{res}_v(f)$ for its image in the residue field. 
We omit the subscript when the valuation is fixed.
We first recall the description of a section ring in terms of divisorial valuations.

\begin{lemma}\label{lem:divisorial}
Let $X$ be a normal projective variety over $k$ and let $L$ be a line bundle with a nonzero global section $e$. 
Write $H=\operatorname{div}(e)$. Then
\[
 R(X,L)\,=\,\bigoplus_{n\geq0}e^n\,\{f\in k(X):\operatorname{div}(f)+nH\geq0\},
\]
and this ring is integrally closed in $k(X)(e)$, where $e$ is regarded as an independent homogeneous variable of degree one. 
More generally, a rational section of a locally free sheaf on $X$ is global if and only if it is regular at every point of codimension one.
\end{lemma}
\begin{proof}
The last assertion is the codimension-one criterion for reflexive sheaves on a normal variety (\cite[Tag~0AVB]{Stacks}). 
For the first assertion, use the rational trivialisation of $L$ given by $e$. 
For each prime divisor $D$ of $X$, extend its valuation to $k(X)(e)$ by the Gauss rule, assigning $e$ the value $\ord_D(H)$.
The displayed ring is the intersection of $k(X)[e]$ with these valuation rings. 
Each of these rings is integrally closed.
\end{proof}

For section rings of low Iitaka dimension we use Fujita's theorem.

\begin{lemma}\label{lem:low-iitaka}
Let $X$ be a normal projective variety over $k$ and let $L$ be a line bundle admitting a nonzero section $e$. 
If $\kappa(X,L)\leq1$, then $R(X,L)$ is finitely generated.
\end{lemma}
\begin{proof}
For Iitaka dimension zero, all ratios of sections to powers of a fixed nonzero degree-one section are constant. 
For Iitaka dimension one, this is Fujita's theorem \cite[Appendix]{Fuj81}; see \cite[Corollary~4.12 and Remark~4.13]{CI20} 
for the formulation for effective Cartier divisors on normal projective schemes over a field.
\end{proof}

We shall use finiteness of integral closure in the following form: if $A$ is a finitely generated $k$-domain contained in a finitely generated field $F/k$, 
then its integral closure in $F$ is finite over $A$. 
Indeed, the relative algebraic closure of $\operatorname{Frac}(A)$ in $F$ is a finite extension of $\operatorname{Frac}(A)$, and $A$ is Nagata (\cite[Tag~03GH]{Stacks}).
Every element of $F$ integral over $A$ lies in this finite extension. 
Consequently every $A$-submodule of this integral closure is finite over $A$.

We will deduce finite generation from inclusions of associated graded algebras in finite modules.

\begin{lemma}\label{lem:uppermodule}
Let $R$ be a nonnegatively graded $k$-algebra with a multiplicative filtration by graded $k$-subspaces which, in each homogeneous degree, is exhaustive, separated and has only finitely many nonzero successive quotients. 
Suppose that its associated graded algebra is contained, compatibly with multiplication by a finitely generated graded subalgebra $P\subset\gr R$, 
in a finite graded $P$-module $M$. 
Then $R$ is finitely generated. 

More generally, if $P$ is generated by symbols of homogeneous elements of a graded subalgebra $P_0\subset R$, then $R$ is a finite $P_0$-module. 
The same lifting argument applies to filtered modules and to successive filtrations of their symbol spaces.
\end{lemma}
\begin{proof}
By Noetherianity, $\gr R\subseteq M$ is finite over $P$. Lift homogeneous module generators and generators of $P$; 
subtraction of matching symbols and induction in each finite filtration give the assertions.
\end{proof}

The following observation relates integrality to valuations in a finite field extension.

\begin{lemma}\label{lem:finite-boundary}
Let $F/K$ be a finite extension of finitely generated fields over $k$, let $B_0\subset K$ be a normal affine domain with fraction field $K$, 
and let $V_1,\ldots,V_r$ be divisorial discrete valuation rings of $K$. 
Suppose that
\[
 A=B_0\cap V_1\cap\cdots\cap V_r
\]
is a finitely generated $k$-algebra with fraction field $K$. 
Suppose each valuation has a unique extension $\widetilde V_i$ to $F$. 
Then every $x\in F$ integral over $B_0$ and belonging to all $\widetilde V_i$ is integral over $A$. 
In particular, any $A$-submodule of such elements is contained in a finite normalisation module over $A$. 
Any submodule of the normalisation stable under a Noetherian subalgebra $A_0\subset A$ over which $A$ is module-finite is a finite $A_0$-module.
\end{lemma}
\begin{proof}
A divisorial DVR of a finitely generated field over $k$ is excellent (it is a codimension-one local ring on a normal finite-type model). 
Its integral closure in $F$ is finite and semilocal, with localisations at the maximal ideals precisely the extension DVRs. 
Thus, uniqueness implies that its integral closure is $\widetilde V_i$. 
If $x$ is integral over an integrally closed domain in $K$, the coefficients of its monic minimal polynomial over $K$ lie in that domain: 
they are integral symmetric functions of the roots, counted with multiplicity, and lie in $K$. 
Apply this to $B_0$ and each $V_i$.
 All coefficients belong to $A$, so $x$ is integral over $A$. 
 Finiteness of integral closure and Noetherianity give the module assertions.
\end{proof}

In the applications below, the $V_i$ are monomial valuations of rational function fields with integral weights of greatest common divisor one. 
They are divisorial: a unimodular change of Laurent monomials gives one parameter of value one and independent residue variables of value zero. 
To verify uniqueness in a finite extension it suffices to exhibit an extension whose total residue degree times its ramification index equals the field degree, 
by the fundamental inequality. 
Extending a scalar valuation to independent variables of prescribed integral weights by the Gauss rule preserves the residue-field 
degree and ramification index when the original value groups are both $\mathbb Z$: 
choose a parameter of value one in the smaller field and rescale the independent variables by its powers. 
The new residue variables are independent on both sides.

In positive characteristic, powers of sections on a divisor can be extended under the following positivity hypothesis.

\begin{lemma}\label{lem:frob-lifting}
Let $\pi:X\to Y$ be a projective morphism of projective schemes over $k$ in characteristic $p>0$, let $D$ be an effective relatively ample Cartier divisor, 
and let $H$ be ample on $Y$. 
Put 
$$
M \,:=\,jD+\pi^*H \mbox{ \quad for \quad } j\ge2.
$$ 
If $(M-D)|_D$ is ample, then for every $s\in H^0(D,M|_D)$ and all sufficiently large $q=p^r$ 
there is a section of $qM$ restricting to $s^q$ on $D$.
The same statement holds for the tame quotient stacks used below, with projective coarse spaces and ampleness 
understood for a positive power descending to the coarse space (relative ampleness in the same sense).
\end{lemma}
\begin{proof}
Choose a positive integer $c$ sufficiently large that $A_0=D+c\pi^*H$ is ample. For sufficiently small rational $\epsilon>0$, the restriction of $M-D-\epsilon A_0$ to $D$ is ample. On any curve not contained in $D$, its intersection is nonnegative because $D$ is effective and
\[
 M-D-\epsilon A_0=(j-1-\epsilon)D+(1-c\epsilon)\pi^*H.
\]
It is therefore nef. Adding $\epsilon A_0$ back shows that $M-D$ is ample. For stacks, these numerical arguments are carried out on the projective coarse space after passing to powers of the line bundles that descend. A curve in the coarse image of $D$ is a curve in that coarse divisor, and the effectiveness and pullback inequalities are unchanged.

Local lifts of $s$ to $\OO_X(M)$ differ by sections of $\OO_X(M-D)$.
Since $q$ is a power of the characteristic, their $q$-th powers agree modulo $\OO_X(q(M-D))$, giving a section of $\OO_{qD}(qM)$
(this construction is compatible with changes of local frames and with \'etale descent). The exact sequence with kernel $\OO_X(q(M-D))$ then gives a global lift by Serre vanishing. On a tame stack, let $\gamma$ be its coarse morphism and choose $d>0$ with $\OO_X(d(M-D))=\gamma^*A$ for an ample line bundle $A$. Write $q=da+b$, $0\le b<d$. The coarse pushforward is exact, by \cite[Theorem~3.2]{AOV08}, and the projection formula identifies the required cohomology with
\[
 H^1(X_{\rm coarse},\gamma_*\OO_X(b(M-D))\otimes A^a).
\]
There are only finitely many fixed coherent sheaves in this formula, so Serre vanishing holds for all sufficiently large $q$.
\end{proof}

\section{Ruled, abelian, K3 and bielliptic surfaces}\label{sec:ruled-to-bielliptic}

\subsection{Ruled surfaces}\label{sec:ruled}

\begin{proposition}\label{prop:ruled}
Let $X$ be a smooth projective surface over $k$ with $\kappa(X)=-\infty$.
Then $X$ is birationally ruled over a smooth projective curve $C$, $R(X)$ is a finitely generated $k$-algebra, and
there exists an isomorphism 
$$
R(X)\,\simeq\,R(C)
$$
of graded $k$-algebras. 
In particular, we have
\[
\sigma(X)\,=\,
\left\{
\begin{array}{cl}
-2&\mbox{ if }g(C)=0,\\
-1&\mbox{ if }g(C)=1,\mbox{ and}\\
 0&\mbox{ if }g(C)\geq2.
\end{array}\right.
\]
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:birational} we may assume $X=C\times\PP^1$. 
The cotangent bundle splits into the pullbacks of the cotangent bundles of the factors. 
In its symmetric powers, every summand of positive degree in the cotangent factor from $\PP^1$ has no global sections. 
Hence pullback identifies $R(X)$ with the canonical ring $R(C)$ of $C$. 
For $g(C)=0$ the ring is $k$, and for $g(C)=1$ it is a polynomial ring on one generator of degree one.
For $g(C)\geq2$, $\omega_C$ is ample, so its section ring is finitely generated and has transcendence degree two.
The stated values of $\sigma(X)$ follow.

\end{proof}

\subsection{Abelian surfaces}\label{sec:abelian}

\begin{proposition}\label{prop:abelian}
Let $X$ be an abelian surface over $k$. Then
\begin{enumerate}
\item $\Omega_X^1\simeq\OO_X^{\oplus2}$.
\item  $R(X)$ is finitely generated. In fact, it is isomorphic as a graded $k$-algebra to the polynomial ring in two variables
$$
R(X)\,\simeq\,k[x,y]
$$
with its standard grading, that is, $\deg(x)=\deg(y)=1$.
In particular, we have $\sigma(X)=0$.
\end{enumerate}
\end{proposition}
\begin{proof}
The translation-invariant one-forms trivialise the cotangent bundle, that is, $\Omega_X^1\simeq\OO_X^{\oplus2}$.
Since $H^0(X,\OO_X)=k$, the two invariant one-forms freely generate $R(X)$, that is, $R(X)\simeq k[x,y]$ as
a graded $k$-algebra of transcendence degree two.
\end{proof}

\subsection{K3 surfaces}\label{sec:k3}

\begin{proposition}\label{prop:k3}
Let $X$ be a K3 surface over $k$. Then $R(X)$ is finitely generated and its structure is given by the following table:

\begin{center}
\textup{\begin{tabular}{@{}lcc@{}}
\toprule
K3 surface & $R(X)$ & $\sigma(X)$\\
\midrule
$p=2$, supersingular with $\sigma_0=1$ & $k[u]$ & $-1$\\
All others & $k$ & $-2$\\
\bottomrule
\end{tabular}}
\end{center}

Here, $k[u]$ is graded by $\deg(u)=2$.
\end{proposition}

\begin{proof}
By \cite[Theorem~1.1]{GL}, all positive-degree symmetric differentials vanish except on the supersingular K3 surface
with Artin invariant $\sigma_0=1$ in characteristic $p=2$.
In that case $h_m(X)=1$ for even $m$ and $h_m(X)=0$ for odd $m$. 
If $0\ne u\in R_2(X)$, its powers are nonzero and span every nonzero homogeneous component. The result follows.
\end{proof}

\subsection{Bielliptic surfaces}\label{sec:bielliptic}

By the classification \cite[\S3]{BM77} (see also \cite{Kroon,Boada}), every bielliptic surface over $k$ is of the form $X=(E\times F)/G$, where $E,F$ are elliptic curves and $G\subset E$ is a finite subgroup scheme acting on $E$ by translations and faithfully on $F$, with $F/G\simeq\PP^1$.
We use this notation throughout the subsection.

\begin{proposition}\label{prop:bielliptic-main}
Let $X$ be a bielliptic surface over $k$. 
Then $R(X)$ is finitely generated and $\sigma(X)=0$.
\end{proposition}
\begin{proof}
If $G$ is \'etale, then Lemma~\ref{qb:lem:etale-descent} applies to the abelian surface $E\times F$.

The only remaining case is type $(a3)$ in characteristic $p=2$, with $G=\Z/2\Z\times\mu_2$, see \cite[Remark~4.6 and Section~5.1]{Martin}. 
The subgroup $\mu_2$ acts on both factors by translations. 
Thus, $Y=(E\times F)/\mu_2$ is an abelian surface, and $Y\to X$ is a finite \'etale double cover. 
In both cases $X$ admits a finite \'etale Galois cover by an abelian surface. 
By Proposition~\ref{prop:abelian} and the invariant-ring argument in Section~\ref{sec:preliminaries}, $R(X)$ is finitely generated and has transcendence degree two.
\end{proof}

We can describe $R(X)$ more explicitly:

\begin{proposition}\label{prop:bielliptic-RX}
Let $X$ be a bielliptic surface over $k$ that is not of type $(a3)$ in characteristic two.
Then
\begin{enumerate}
\item $\Omega_X^1\simeq\OO_X\oplus\omega_X$.
\item There exists an isomorphism of graded $k$-algebras
$$
R(X) \,\simeq\, k[u,v],
$$
where $k[u,v]$ is a graded polynomial ring with $\deg(u)=1$ and $\deg(v)=\ord(\omega_X)$, the order of $\omega_X$
in $\Pic(X)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Here $G$ is \'etale.
Choose two invariant differentials $\alpha$, $\beta$ on the factors $E$ and $F$.
Translation on $E$ fixes $\alpha$. 
Every automorphism of $F$ acts on the one-dimensional space of invariant differentials by a scalar, that is, 
$$
g^\ast\alpha\,=\,\alpha,\qquad g^\ast\beta\,=\,\chi(g)\beta
$$
for some character $\chi:G\to k^\times$.
By descent, the two equivariant summands of $\Omega^1_{E\times F}\cong \OO\alpha\oplus\OO\beta$ descend separately.
The first is trivial.
Denote the second summand by $L$. Then $\Omega_X^1\simeq\OO_X\oplus L$ and $L\simeq\det\Omega_X^1=\omega_X$.
The order of $L$ in $\Pic(X)$ equals the order of the character $\chi$: a power $L^n$ is trivial precisely when the corresponding character $\chi^n$ is trivial,
since the only global units on $E\times F$ are constants.
We have
$$
R(X)\,\simeq\, k[\alpha,\beta]^G \,\simeq k[\alpha,\beta^r]
$$
with $r=\ord(\omega_X)$.
\end{proof}

\begin{proposition}\label{prop:bielliptic-RX2}
Let $X$ be a bielliptic surface over $k$ that is of type $(a3)$ in characteristic two.
Then
\begin{enumerate}
\item $\Omega_X^1$ is a nonsplit extension of $\OO_X$ by $\OO_X$.
\item There exists an isomorphism of graded $k$-algebras
$$
R(X) \,\simeq\, k[u,v],
$$
where $k[u,v]$ is a graded polynomial ring with $\deg(u)=1$ and $\deg(v)=2$.
\end{enumerate}
\end{proposition}

\begin{proof}
Here $G=\Z/2\Z\times\mu_2$.
The factor $\mu_2$ acts by translation on both $E$ and $F$, while the generator of $\Z/2\Z$ acts on $E$ by a 
nonzero two-torsion translation and on $F$ by $[-1]$. 
In particular, both elliptic curves are ordinary. 
Let $K\subset E\times F$ be the diagonal translation subgroup $\mu_2$, with its given embeddings in both factors, and form the abelian surface
\[
 B=(E\times F)/K.
\]
The residual action of $\Z/2\Z$ is free, and
\begin{equation}\label{eq:factor}
 E\times F\xrightarrow{q}B\xrightarrow{\pi}X
\end{equation}
is a factorisation in which $q$ is an inseparable isogeny and $\pi$ is an \emph{\'etale} double cover. 
Let $H:=\Z/2\Z$ be the residual action on $B$ with quotient $X$.
For $V:=H^0(B,\Omega_B^1)$, descent gives an isomorphism of graded $k$-algebras
$R(X)\simeq \Sym^\bullet(V)^H$.
We claim that the residual action on $V$ is nontrivial. The generator of $H$ acts on $B$ as a translation followed by the group automorphism $\tau$ induced by $(1,[-1])$ on $E\times F$.
Translations act trivially on $V$, so it suffices to study $\tau$.
Denote by $\mu_{2,F}\subset F$ the image of $K$ under the second projection, and let $\rho:B\to F/\mu_{2,F}$ be induced by the second projection.
Its kernel is the embedded copy of $E$, so $\rho$ is smooth. Let $\iota_F:F\hookrightarrow B$ be the embedding induced by the second factor.
The endomorphism $\tau-1$ factors as
\[
 B\xrightarrow{\rho}F/\mu_{2,F}\xrightarrow{-V_F}F\xrightarrow{\iota_F}B,
\]
where $V_F$ is the isogeny induced by multiplication by two on $F$ after quotienting by $\mu_{2,F}=\ker(\operatorname{Fr}_{F/k})$;
thus $V_F$ is the Verschiebung under the identification $F/\mu_{2,F}\simeq F^{(2)}$.
Since $F$ is ordinary, $V_F$ is \'etale.
Consequently the differential of $\tau-1$ is nonzero (indeed, it has rank one), since $\rho$ is smooth and $\iota_F$ is a closed immersion.
Thus $\tau^*$ is nontrivial on $V$. Since it has order two in characteristic two, it is unipotent with a single Jordan block.

In particular, there is a basis $\alpha,\beta$ of $V$ such that
\[
 \sigma^*\alpha=\alpha,\qquad \sigma^*\beta=\alpha+\beta
\]
for the generator $\sigma\in H$.
Put $w:=\beta^2+\alpha\beta$. The polynomial algebra $k[\alpha,\beta]$ is free over $k[\alpha,w]$ with basis $1,\beta$,
and an element $A(\alpha,w)+\beta B(\alpha,w)$ is invariant precisely when $\alpha B(\alpha,w)=0$, that is, when $B=0$.
This gives
\[
 R(X)\simeq k[\alpha,\beta]^H\simeq k[\alpha,w],
\]
where $\deg(\alpha)=1$ and $\deg(w)=2$.
The invariant line $k\alpha$ and the quotient $V/k\alpha$ both have trivial action, 
so their associated trivial line bundles exhibit $\Omega_X^1$ as an extension
of $\OO_X$ by $\OO_X$.
The invariant subspace of $V$ has dimension one, which implies
$h^0(X,\Omega_X^1)=1$.
A split extension would give $h^0(X,\Omega_X^1)=2$,
which is thus not the case.
\end{proof}

\section{Quasi-bielliptic surfaces}\label{sec:quasi-summary}\label{sec:quasi}

We first establish finite generation and compute the Sakai dimension from the genus-one fibrations. 
For the structure of the graded algebra we refer to Appendix~\ref{app:quasi}.

\subsection{Structure and genus-one fibrations}\label{sec:qb-structure}

By the structure theorem, a quasi-bielliptic surface is of the form $X=(E\times C)/G$, where $E$ is an elliptic curve, 
$C$ is the rational cuspidal cubic, and $G\subset E$ acts by translations on $E$ and faithfully on $C$. The natural fibrations are
\[
 f:X\longrightarrow E/G,\qquad g:X\longrightarrow C/G\simeq\PP^1,
\]
where $f$ is quasi-elliptic and $g$ is elliptic; see \cite{BM} and \cite[Section~1]{Martin}. 
We use the coordinate $t$ on the smooth affine open $\Spec k[t]$ of $C=\Spec k[t]\cup\Spec k[t^{-2},t^{-3}]$. The group actions are those of the corrected classification in \cite[Section~5.2]{Martin}.

\subsection{Finite generation and Sakai dimension}\label{sec:qb-fg}

The following geometric argument also applies to the parabolic exceptional Enriques surfaces.

\begin{lemma}\label{lem:generic-fibre}
Let $K$ be a field of characteristic $p>0$, let $F$ be a proper geometrically integral regular curve of arithmetic genus one over $K$, 
and let $\mathcal E$ be a rank-two vector bundle fitting into an exact sequence
\[
 0\longrightarrow\OO_F\xrightarrow{e}\mathcal E\longrightarrow\OO_F\longrightarrow0.
\]
Then there is an isomorphism of graded $K$-algebras
\[
 \bigoplus_{n\geq0}H^0(F,\Sym^n\mathcal E)\simeq K[e,q],
\]
where $\deg(e)=1$ and $\deg(q)=1$ if the extension splits, and $\deg(q)=p$ otherwise. Moreover, $q$ can be chosen so that its image under $\Sym^{\deg(q)}\mathcal E\to\Sym^{\deg(q)}\OO_F=\OO_F$ is $1$.
\end{lemma}
\begin{proof}
Since $F$ is proper and geometrically integral and has arithmetic genus one, $H^0(F,\OO_F)=K$ and $\dim_K H^1(F,\OO_F)=1$. If the extension splits, the assertion follows from the symmetric-power decomposition of $\OO_F^{\oplus2}$. Otherwise choose an affine cover and local lifts $y_i$ of one in the quotient, with $y_j-y_i=c_{ij}e$. The cocycle $[c]$ is nonzero. The cocycle $(c_{ij}^p)$ represents an element of the same one-dimensional cohomology space, so $[c^p]=\lambda[c]$ for some $\lambda\in K$. Choose functions $b_i$ with $c_{ij}^p-\lambda c_{ij}=b_i-b_j$. The tensors
\[
 q=y_i^p-\lambda e^{p-1}y_i+b_i e^p
\]
glue to a global symmetric tensor, monic of degree $p$ in $y_i$.

Write a nonzero symmetric $n$-tensor locally as a polynomial in $e,y_i$, and let $j$ be its degree in $y_i$, which does not depend on $i$. 
Its leading coefficient is a global function on $F$, hence a nonzero constant $a\in K$.
If $j>0$, comparison of the coefficients of $e^{n-j+1}y_i^{j-1}$ on overlaps, using the transition functions of the local lifts, shows that the cocycle $(ja c_{i\ell})$ must be a coboundary. 
Since $[c]\ne0$, this forces $p\mid j$. For such $j$, subtract $a e^{n-j}q^{j/p}$; the result has smaller degree in $y_i$. 
Induction proves generation. The monomials $e^{n-bp}q^b$ of degree $n$ have pairwise distinct degrees in $y_i$, hence are linearly independent. This proves the asserted polynomial presentation.
\end{proof}

\begin{lemma}\label{lem:tree-ring}
Let $W$ be a smooth projective surface over an algebraically closed field $k$ of characteristic $p>0$, and let $\Delta$ be an effective rational divisor. 
Assume that its support is contained in a simple normal crossing divisor whose components are smooth rational curves and whose dual graph is a forest (a disjoint union of trees).
Then the graded $k$-algebra
\[
 A:=\bigoplus_{n\geq0}H^0(W,\OO_W(\lfloor n\Delta\rfloor))
\]
is finitely generated.
\end{lemma}
\begin{proof}
Write $\Delta=P+N$ for its Zariski decomposition. If $\Delta$ is big, $P$ is big and nef, and both $P$ and $N$ are effective with support contained in $\Supp(\Delta)$. Take a positive integer $d$ making $dP,dN$ integral. The exceptional locus of the big nef bundle $\OO_W(dP)$ consists of the curves $C$ with $P\cdot C=0$. There are only finitely many: write a positive multiple of $P$ as the sum of an ample divisor and an effective divisor, and intersect with any such curve. A null curve not in $\Supp(P)$ is disjoint from $\Supp(P)$, by effectiveness. The null curves in $\Supp(P)$ form a union of rational trees. The restriction of $\OO_W(dP)$ has degree zero on each component of these trees; it is trivial on each tree, since trivialisations on the components can be made compatible successively at the nodes. On all other null curves it is trivial by the canonical section of $dP$. These two parts are disjoint. Keel's base-point-free criterion \cite[Theorem~0.2]{Keel99} now makes $dP$ semiample. The Zariski decomposition identifies the section ring of $d\Delta$ with that of $dP$, by multiplication with the canonical sections of multiples of $dN$. Thus this Veronese is finitely generated. If $\Delta$ is not big, the section ring of an integral multiple of $\Delta$ is finitely generated by the case $\kappa\leq1$ (Lemma~\ref{lem:low-iitaka}).

In either case, for a suitable positive integer $d$, the Veronese subring
\[
 A_0:=\bigoplus_{m\geq0}A_{dm}=\bigoplus_{m\geq0}H^0(W,\OO_W(md\Delta))
\]
of $A$ is finitely generated, with $d\Delta$ integral. The $d$-th power of every homogeneous element of $A$ belongs to $A_0$, so $A$ is integral over $A_0$.
Since $A\subset k(W)[t]$, with $t$ an independent grading variable, finiteness of integral closure in Section~\ref{sec:preliminaries} finishes the proof.
\end{proof}

We apply the generic-fibre calculation to the total space of a genus-one fibration.

\begin{proposition}\label{prop:vertical-form}
Let $X$ be a smooth projective surface over $k$ in characteristic $p>0$.
Let $f:X\to\PP^1$ be a fibration with geometrically integral regular generic fibre of arithmetic genus one. 
Suppose there exists a section $e\in H^0(X,\Omega_X^1)$ that restricts to a nowhere-zero section of $\Omega_X^1|_F$ on the generic fibre $F$
and whose divisor of zeros contains the support of some fibre.
Then $R(X)$ is a finitely generated $k$-algebra and $\sigma(X)=1$.
\end{proposition}
\begin{proof}
Put $K=k(\PP^1)$. By adjunction $\det(\Omega_X^1|_F)\simeq\omega_F\simeq\OO_F$: the generic fibre is regular, Gorenstein and of arithmetic genus one. The nowhere-zero section $e|_F$ therefore exhibits $\Omega_X^1|_F$ as an extension of $\OO_F$ by $\OO_F$. Lemma~\ref{lem:generic-fibre} identifies the section algebra on the generic fibre with $K[e,q]$. Put $d=\deg q$ and $z=q/e^d$, so its degree-zero fraction field is $K(z)$. The element $z$ is transcendental over $K$, and every global tensor of symmetric degree $n$ is of the form $e^n\varphi$ with $\varphi\in K(z)$. We use this description to construct a surface section ring.

Write $V=\PP(\Omega_X^1)$, with projection $\pi$, and let $H=\operatorname{div}_V(e)$. The rational map
\[
\psi_0:V\dashrightarrow W_0=\PP^1\times\PP^1,
\qquad \psi_0=(f\pi,z),
\]
is dominant. On the generic fibre of $f\pi$, the two sections $q,e^d$ have no common zero, since $q$ restricts to the constant $1$ on the zero divisor of $e$. Consequently $\psi_0$ is a morphism over a nonempty open subset $U\subset\PP^1$ (shrink $U$ to omit the image of the zero scheme of $e$). After shrinking, the fibres of $X_U$ are geometrically integral and the restrictions of $q,e^d$ have no common zero. On each projective-line fibre of $\pi$ over $X_U$ this morphism to the second factor is nonconstant of degree $d$; its inverse image of infinity has support precisely the zero divisor of the tautological section $e$ over $U$. In particular, each prime divisor of $V$ over a point of $U$ dominates the corresponding vertical curve of $W_0$.

We describe the restrictions to $K(z)$ of the divisorial valuations of $V$. There are only finitely many prime divisors over $\PP^1\setminus U$. If such a valuation restricts nontrivially, the restriction is discrete and has residue field of transcendence degree one over $k$. To see this, $k(V)/K(z)$ has transcendence degree one, and the residue-field extension has transcendence degree at most one: lifts of residue elements algebraically independent over the smaller residue field are algebraically independent over the smaller valued field, as follows by taking the least valuation in a putative polynomial relation. The residue field of a prime of $V$ has transcendence degree two, giving the lower bound one for the restricted residue field. The reverse inequality follows from the dimension inequality for a nontrivial discrete valuation of a field of transcendence degree two. Thus the restriction is a divisorial valuation of the function field of the surface. We extract these finitely many valuations on a smooth surface $W$ by point blow-ups of $W_0$ over the excluded fibres. For each valuation, choose a rational function of value zero with transcendental residue and resolve its map to $\PP^1$ near the successive centres. The centre on the resolved surface is a curve, since a closed centre would make the residue constant. The nontrivial restrictions not lying over the excluded fibres already have codimension-one centres over $U$:
a vertical prime there dominates a vertical curve, while a horizontal prime either dominates $W_0$ (and has trivial restriction) or dominates a horizontal curve.
The blow-ups leave these codimension-one centres unchanged at their generic points.

Let $Y$ be the normalisation of the graph of $V\dashrightarrow W$. Write $\mu:Y\to V$ and $\psi:Y\to W$ for its projections. For every prime curve $A$ on $W$, put
\[
\delta_A=\min_{\Gamma\,\mapsto\, A}
 \frac{\operatorname{mult}_\Gamma(\mu^*H)}{\operatorname{mult}_\Gamma(\psi^*A)},
\qquad \Delta=\sum_A\delta_A A,
\]
where the minimum ranges over the prime divisors of $Y$ dominating $A$. This set is nonempty by proper surjectivity (take components of the pullback of a local equation at the generic point of $A$). It is finite. Only finitely many $\delta_A$ are positive because $\mu^*H$ has finite support. For a nonzero $\varphi\in K(z)$, regularity of $e^n\varphi$ on $V$ implies regularity of its pullback on $Y$, and hence
\[
\operatorname{ord}_A(\varphi)+n\delta_A\geq0\quad\text{for every }A.
\]
Conversely every prime of $V$ with nontrivial restriction to $K(z)$ has a strict transform on $Y$ dominating one of these curves $A$. The inequality for $A$ implies nonnegative order for $e^n\varphi$ at that prime. A prime with trivial restriction imposes no condition because $H\geq0$. The codimension-one criterion for sections on normal $V$ proves the converse. Every global degree-$n$ ratio belongs to $K(z)$ by the generic-fibre calculation. We have therefore obtained the exact graded-algebra identity
\begin{equation}\label{eq:parabolic-ring}
R(X)=\bigoplus_{n\geq0}e^nH^0(W,\OO_W(\lfloor n\Delta\rfloor)).
\end{equation}

Over $U$ the graph is $V|_U$, and $H$ is supported on the inverse image of the infinity section of the ruled surface. It follows from the minimum defining $\delta_A$ that $\Delta$ is supported on the strict transform of that section and the total transforms of finitely many vertical fibres. On $W_0$ their union is a simple normal crossing tree of smooth rational curves. Point blow-ups at the boundary preserve this property for the reduced total transform (at a node the corresponding edge is subdivided). Thus $\Supp(\Delta)$ is contained in such a tree on $W$. Lemma~\ref{lem:tree-ring} and \eqref{eq:parabolic-ring} prove finite generation.

Choose a coordinate $t$ on $\PP^1$ with pole at a point $o$ whose fibre is supported on the zero divisor of $e$. For sufficiently large $M$, $e^Mt$ is global. The generic tensor $q$ has only finitely many vertical poles; multiply it by a nonzero polynomial $g(t)$ to clear all poles away from $o$, and then by a sufficiently high power $e^N$ to clear the poles over $o$. The three global tensors $e,e^Mt,e^Ng(t)q$ are algebraically independent, since their fraction field contains $e,t,q$. The embedding in $K[e,q]$ gives the reverse bound. Thus $\sigma(X)=1$.
Since one of these three algebraically independent tensors has degree one, the number of their monomials of degree $m$ is bounded below by a positive constant times $m^2$ for all sufficiently large $m$.
\end{proof}

\begin{proposition}\label{qb:cor:sakai}
For every quasi-bielliptic surface $X$, the algebra $R(X)$ is finitely generated and $\sigma(X)=1$.
\end{proposition}
\begin{proof}
With the notation of Subsection~\ref{sec:qb-structure}, the quotient by the connected component $G^0$ is smooth, since $(E\times C)/G^0\to X$ is a finite \'etale torsor under $G/G^0$ (the residual translations on $E/G^0$ act freely). It is again quasi-bielliptic, by the product description after base change along $E\to E/G^0$. Lemma~\ref{qb:lem:etale-descent} reduces the assertion to the case where $G$ is connected. The connected group scheme is nontrivial, since otherwise the quotient after this reduction would be the nonsmooth product $E\times C$.

Put $A=E/G$ and take a nowhere-zero invariant differential $\eta$ on $A$. The one-form $e=f^*\eta$ is nonzero since the generic fibre of $f$ is geometrically integral, hence the function-field extension is separably generated. The action of $G$ on $C$ is generically free: $\operatorname{Lie}(G)$ has dimension one, and its faithful action gives a nonzero derivation on the function field of $C$. The stabiliser at a geometric generic point therefore has zero Lie algebra; being a subgroup scheme of a finite connected group over an algebraically closed field, it is connected, so it is trivial. On a dense invariant open the quotient of $C$ by $G$ is consequently a $G$-torsor. The generic fibre $F$ of $g$ becomes $E$ after the corresponding faithfully flat extension of the base field, and $f|_F$ becomes, up to translation, the isogeny $E\to A$. This connected nontrivial isogeny is inseparable, hence pulls $\eta$ back to zero. By base change for relative differentials, $e$ maps to zero in $\Omega^1_{F/k(\PP^1)}$. The conormal sequence of the smooth generic fibre identifies its kernel in $\Omega_X^1|_F$ with $\OO_F$; as $e$ is nonzero and $H^0(F,\OO_F)=k(\PP^1)$, it is nowhere zero on $F$.

The quotient $C\to C/G$ is a universal homeomorphism. The underlying reduced fibre of $g$ over the image of the cusp is thus exactly the curve of cusps of $f$. Indeed the base change of $f$ along the faithfully flat isogeny $E\to A$ is the product family with fibre $C$. At every closed point of the curve of cusps the morphism $f$ is not smooth. Since both $X$ and $A$ are smooth, the differential of $f$ vanishes there, so $e$ vanishes divisorially along this entire reduced fibre of $g$. Proposition~\ref{prop:vertical-form}, applied to $g$, now proves both assertions.
\end{proof}

\section{Enriques surfaces}\label{sec:enriques}\label{sec:enriques-summary}

We complete the proofs of Theorems~\ref{thm:FGintro}, \ref{thm:positivity} and~\ref{thm:sakai} by treating Enriques surfaces. 
We use the standard definition of an Enriques surface as a smooth projective minimal surface $S$ over an algebraically closed field $k$
of characteristic $p\geq0$ of Kodaira dimension zero with $b_2(S)=10$; see \cite[Definition~1.1.6]{CDL}. 
Thus $\chi(\OO_S)=1$, and $K_S\equiv0$ by \cite[Theorem~1.1.3]{CDL}; Noether's formula gives $c_2(S)=12$. 
In characteristic different from two, $K_S$ is a nontrivial $2$-torsion class and the canonical double cover is an \'{e}tale cover by a K3 surface 
\cite[Theorem~1.1.8, Corollary~1.2.3, and Section~1.3]{CDL}. 
For the general theory and the characteristic-two classification we refer to \cite{BM,CDL,DK}.

\subsection{Enriques surfaces in characteristic two}
Let $S$ be an Enriques surface in characteristic $p=2$.
Throughout this section we write $\pi:\PP(\Omega_S^1)\to S$ for the projection and set $\xic=c_1(\OO_{\PP(\Omega_S^1)}(1))$.
In characteristic two there are three types of Enriques surfaces.
They may be described either by $H^1(S,\OO_S)$ and Frobenius or by the finite group scheme $\Pic^\tau_{S/k}$ \cite[Definitions~1.1.7 and~1.2.6]{CDL}.

\begin{definition}\label{def:types}
Assume $p=2$.
\begin{enumerate}
\item $S$ is \emph{classical} if $h^1(S,\OO_S)=0$. Then $K_S\not\sim0$, $2K_S\sim0$, and $\Pic^\tau_{S/k}\simeq \Z/2\Z$.
\item $S$ is a \emph{$\mu_2$-surface} (also called ordinary) if $h^1(S,\OO_S)=1$ and Frobenius acts bijectively on $H^1(S,\OO_S)$. Then $K_S\sim0$ and $\Pic^\tau_{S/k}\simeq\mu_2$.
\item $S$ is \emph{supersingular} (or an $\alpha_2$-surface) if $h^1(S,\OO_S)=1$ and Frobenius acts as zero on $H^1(S,\OO_S)$. Then $K_S\sim0$ and $\Pic^\tau_{S/k}\simeq\alpha_2$.
\end{enumerate}
\end{definition}

The Cartier dual $G=(\Pic^\tau_{S/k})^D$ determines the canonical cover
\[
\pi_{\mathrm{can}}\,:\,X_{\mathrm{can}}\longrightarrow S.
\]
Thus $G\simeq\mu_2$ for a classical surface, $G\simeq\Z/2\Z$ for a $\mu_2$-surface, and $G\simeq\alpha_2$ for a supersingular surface. 
The cover is \'{e}tale in the $\mu_2$ case and purely inseparable in the classical and supersingular cases; see \cite[Section~1.3]{CDL}.

If $\pi_{\mathrm{can}}$ is not \'etale, the surface $X_{\mathrm{can}}$ is singular and may even be nonnormal.
Let 
$$
\nu\,:\,\widetilde{X}_{\mathrm{can}}\longrightarrow X_{\mathrm{can}}
$$
be the normalisation.
The \emph{conductor ideal} of the normalisation is defined to be
$\mathfrak{c}:=\mathrm{Ann}_{\OO_{X_{\mathrm{can}}}}(\nu_\ast(\OO_{\widetilde{X}_{\mathrm{can}}})/\OO_{X_{\mathrm{can}}})$.
The \emph{conductrix} is the effective divisor $A$ on $S$ defined by
$\OO_S(-A)=\mathrm{Ann}_{\OO_S}((\pi_{\mathrm{can}})_*\nu_*\OO_{\widetilde{X}_{\mathrm{can}}}/(\pi_{\mathrm{can}})_*\OO_{X_{\mathrm{can}}})$.
Set $B:=2A$, the \emph{bi-conductrix}.
Thus $A=0$ if and only if $X_{\mathrm{can}}$ is normal.

For a classical or supersingular surface, let $e$ be a nonzero global one-form; it is unique up to scalars by \cite[Corollary~1.4.9]{CDL}. 
Let $Z$ be the zero-dimensional part of the zero scheme of $e$. 
We have the saturated exact sequence \cite[Proposition~1.3.8]{CDL}
\begin{equation}\label{eq:conductrix}
0\longrightarrow\OO_S(B)\longrightarrow\Omega_S^1\longrightarrow\mathcal J_Z\otimes\omega_S(-B)\longrightarrow0.
\end{equation}
The divisor of zeros of $e$ on $S$ is $B$. 
Write $h_B$ for the canonical section of $\OO_S(B)$, whose image in $\Omega_S^1$ is $e$, and set $R_B=R(S,\OO_S(B))$.

If $A\ne0$, then \cite[Proposition~1.3.8]{CDL} gives
\begin{equation}\label{eq:Adata}
A^2=-2,\qquad B^2=-8,
\end{equation}
and shows that $A$ is numerically connected; its components are $(-2)$-curves \cite[Proposition~2.8(2)--(3)]{ESB}.
It also shows that the normalisation of the canonical cover is a rational
surface with either four $A_1$-singularities or one $D_4^{(0)}$-singularity.

\subsubsection{Exceptional Enriques surfaces}

A \emph{genus-one fibration} on $S$ is a surjective morphism
\[
f:S\longrightarrow\PP^1
\]
whose generic fibre is a geometrically integral regular curve of arithmetic genus one. It is called elliptic if the generic fibre is smooth and quasi-elliptic otherwise. A \emph{half-fibre} is an effective, numerically connected, nef divisor $F$ with $F^2=0$ and $\dim|F|=0$; by \cite[Proposition~2.2.8]{CDL}, $|2F|$ is then a genus-one pencil.

The following notion is due to Ekedahl--Shepherd-Barron \cite[Definition~2.6]{ESB}.

\begin{definition}\label{def:exceptional}
Let $S$ be a classical or supersingular surface in characteristic two with $A\ne0$. We call $S$ \emph{exceptional} if
\[
H^1(B,\OO_B)\ne0.
\]
Equivalently, $B$ contains a half-fibre of a genus-one fibration \cite[Proposition~2.8(5)]{ESB}.
\end{definition}

For a classical Enriques surface, this is equivalent to the existence of a nonzero global vector field \cite[Proposition~2.8(6)]{ESB}, which is the definition used in \cite[Definition~6.2.12]{DK}.

By \cite[Proposition~3.11(1)]{ESB}, for $A\ne0$ the surface $S$ is exceptional if and only if the intersection matrix of $\Gamma:=\Supp(A)$ is not negative definite. In particular, the support of every nonzero conductrix on a non-exceptional surface is negative definite.

To state the conductrix classification we fix the graph notation.

\begin{definition}\label{def:Tpqr}
Let $T_{p,q,r}$ be a star-shaped graph with one central vertex and three branches of lengths $p-1$, $q-1$, and $r-1$. Every vertex represents a $(-2)$-curve, adjacent vertices meet transversely once, and non-adjacent vertices are disjoint. A divisor supported on the graph is written
\[
(a;b_1,\dots,b_{p-1};c_1,\dots,c_{q-1};d_1,\dots,d_{r-1}),
\]
where $a$ is the coefficient of the central curve and the coefficients on each branch are listed starting at the centre.
In the boundary tables we denote the central curve by $c_*$ (or $c$) and the curves on the three branches by $p_i,q_i,r_i$, respectively.
For $T_{2,q,r}$ the first branch consists of the single curve $p_1$ with coefficient $b_1$. We call it the \emph{short branch}.
\end{definition}

In this notation, the exceptional conductrices are precisely the following three types \cite[Theorem~1.1(1)]{ESB}:
\begin{equation}\label{eq:threeA}
\begin{aligned}
T_{3,3,3}:&\quad A=(2;1,1;1,1;1,1),\\
T_{2,4,5}:&\quad A=(3;1;2,2,1;2,2,1,1),\\
T_{2,3,7}:&\quad A=(5;2;3,2;4,4,3,3,2,1).
\end{aligned}
\end{equation}
Figure~\ref{fig:conductrix-graphs} displays the three configurations with their conductrix multiplicities.
\begin{figure}[htbp]
\centering
\begingroup
\setlength{\unitlength}{1mm}
\begin{picture}(145,79)
  \put(15,53){\makebox(0,0){$T_{3,3,3}$}}
  \put(76,56){\line(0,1){4}}
  \put(76,66){\line(0,1){4}}
  \put(69,53){\line(1,0){4}}
  \put(59,53){\line(1,0){4}}
  \put(79,53){\line(1,0){4}}
  \put(89,53){\line(1,0){4}}
  \put(76,53){\circle{6}}\put(76,53){\makebox(0,0){$ 2 $}}
  \put(76,63){\circle{6}}\put(76,63){\makebox(0,0){$ 1 $}}
  \put(76,73){\circle{6}}\put(76,73){\makebox(0,0){$ 1 $}}
  \put(66,53){\circle{6}}\put(66,53){\makebox(0,0){$ 1 $}}
  \put(56,53){\circle{6}}\put(56,53){\makebox(0,0){$ 1 $}}
  \put(86,53){\circle{6}}\put(86,53){\makebox(0,0){$ 1 $}}
  \put(96,53){\circle{6}}\put(96,53){\makebox(0,0){$ 1 $}}
  \put(15,30){\makebox(0,0){$T_{2,4,5}$}}
  \put(76,33){\line(0,1){4}}
  \put(69,30){\line(1,0){4}}
  \put(59,30){\line(1,0){4}}
  \put(49,30){\line(1,0){4}}
  \put(79,30){\line(1,0){4}}
  \put(89,30){\line(1,0){4}}
  \put(99,30){\line(1,0){4}}
  \put(109,30){\line(1,0){4}}
  \put(76,30){\circle{6}}\put(76,30){\makebox(0,0){$ 3 $}}
  \put(76,40){\circle{6}}\put(76,40){\makebox(0,0){$ 1 $}}
  \put(66,30){\circle{6}}\put(66,30){\makebox(0,0){$ 2 $}}
  \put(56,30){\circle{6}}\put(56,30){\makebox(0,0){$ 2 $}}
  \put(46,30){\circle{6}}\put(46,30){\makebox(0,0){$ 1 $}}
  \put(86,30){\circle{6}}\put(86,30){\makebox(0,0){$ 2 $}}
  \put(96,30){\circle{6}}\put(96,30){\makebox(0,0){$ 2 $}}
  \put(106,30){\circle{6}}\put(106,30){\makebox(0,0){$ 1 $}}
  \put(116,30){\circle{6}}\put(116,30){\makebox(0,0){$ 1 $}}
  \put(15,7){\makebox(0,0){$T_{2,3,7}$}}
  \put(76,10){\line(0,1){4}}
  \put(69,7){\line(1,0){4}}
  \put(59,7){\line(1,0){4}}
  \put(79,7){\line(1,0){4}}
  \put(89,7){\line(1,0){4}}
  \put(99,7){\line(1,0){4}}
  \put(109,7){\line(1,0){4}}
  \put(119,7){\line(1,0){4}}
  \put(129,7){\line(1,0){4}}
  \put(76,7){\circle{6}}\put(76,7){\makebox(0,0){$ 5 $}}
  \put(76,17){\circle{6}}\put(76,17){\makebox(0,0){$ 2 $}}
  \put(66,7){\circle{6}}\put(66,7){\makebox(0,0){$ 3 $}}
  \put(56,7){\circle{6}}\put(56,7){\makebox(0,0){$ 2 $}}
  \put(86,7){\circle{6}}\put(86,7){\makebox(0,0){$ 4 $}}
  \put(96,7){\circle{6}}\put(96,7){\makebox(0,0){$ 4 $}}
  \put(106,7){\circle{6}}\put(106,7){\makebox(0,0){$ 3 $}}
  \put(116,7){\circle{6}}\put(116,7){\makebox(0,0){$ 3 $}}
  \put(126,7){\circle{6}}\put(126,7){\makebox(0,0){$ 2 $}}
  \put(136,7){\circle{6}}\put(136,7){\makebox(0,0){$ 1 $}}
\end{picture}
\endgroup
\caption{The exceptional conductrix configurations. Each vertex is a $(-2)$-curve, labelled by its multiplicity in $A$. The upper, left and right branches correspond to $p$, $q$ and $r$, respectively.}
\label{fig:conductrix-graphs}
\end{figure}

As in the introduction, we call $T_{3,3,3}$ the \emph{parabolic} type and $T_{2,4,5}$ and $T_{2,3,7}$ the \emph{hyperbolic} types, referring to the negative-semidefinite and indefinite intersection forms of the respective configurations.
The associated bi-conductrix is $B=2A$. For classical surfaces, the associated root-basis configurations are of types $T_{3,3,4}$, $T_{2,4,5}$, and $T_{2,3,7}$ by \cite[Theorem~1.4.10]{CDL}; the $T_{3,3,4}$ configuration corresponds to conductrix type $T_{3,3,3}$ by \cite[Corollary~4.3]{ESB} (see also \cite[Theorem~6.2.16]{DK}).

\subsection{Vanishing and nonvanishing}
We first record the vanishing results that follow from the K3 theorem and the existence of a nonzero one-form in the remaining cases.

\begin{proposition}\label{prop:GL}
Let $S$ be an Enriques surface over an algebraically closed field.
\begin{enumerate}
\item If $p\ne2$, then $h_m(S)=0$ for every $m\ge1$.
\item If $p=2$ and $S$ is a $\mu_2$-surface, then $h_m(S)=0$ for every $m\ge1$.
\item If $S$ is a classical or supersingular surface in characteristic two, then $h_m(S)\ge1$ for every $m\ge1$.
\end{enumerate}
\end{proposition}
\begin{proof}
This is proved in \cite[Proposition~11.3]{GL}.
\end{proof}

\begin{corollary}\label{cor:pseff-enriques}
Let $S$ be an Enriques surface over an algebraically closed field. Then the following are equivalent:
\begin{enumerate}
\item $\xic$ is pseudoeffective;
\item $\Omega_S^1$ is $\mathbb Q$-effective;
\item $p=2$ and $S$ is a classical or supersingular surface.
\end{enumerate}
\end{corollary}

\begin{proof}
The equivalence of (2) and (3) is Proposition~\ref{prop:GL}, and (2) implies (1) by the projective-bundle formula. It remains to exclude pseudoeffectivity outside (3). In these cases the
canonical cover $\pi_{\mathrm{can}}:X_{\mathrm{can}}\to S$ is an \'{e}tale cover by a K3 surface; in the $\mu_2$-surface
case, $X_{\mathrm{can}}$ is ordinary, hence not Shioda-supersingular
\cite[Remark~1.3.12]{CDL}. Since
$\Omega_{X_{\mathrm{can}}}^1\simeq\pi_{\mathrm{can}}^*\Omega_S^1$, there is a finite \'{e}tale morphism
\[
\widetilde\pi_{\mathrm{can}}:\PP(\Omega_{X_{\mathrm{can}}}^1)\longrightarrow\PP(\Omega_S^1)
\]
satisfying $\widetilde\pi_{\mathrm{can}}^*\xic=\xi_{X_{\mathrm{can}}}$. Thus pseudoeffectivity of $\xic$
would imply pseudoeffectivity of $\xi_{X_{\mathrm{can}}}$. By
\cite[Corollary~11.2]{GL}, this can occur only in characteristic two when
$X_{\mathrm{can}}$ is Shioda-supersingular of Artin invariant $1$, a contradiction in either of
the cases under consideration. Hence $\xic$ is not pseudoeffective.
\end{proof}

\subsection{The conductrix filtration}\label{sec:enriques-filtration}
\begin{lemma}\label{lem:Zgeneral}
Let $S$ be a classical or a supersingular surface in characteristic two, and let $B$ and $Z$ be defined by \eqref{eq:conductrix}. Then $Z$ is a zero-dimensional local complete intersection and $\mathcal J_Z$ is of linear type. Moreover,
\begin{equation}\label{eq:Zlength-general}
\length(Z)=12+B^2,
\end{equation}
by \cite[Proposition~1.3.8]{CDL}.
Consequently,
\[
\length(Z)=
\begin{cases}
12,&A=0,\\
4,&A\ne0,
\end{cases}
\]
and for every $i\ge1$,
\begin{equation}\label{eq:HSgeneral}
\length(\OO_S/\mathcal J_Z^i)=\length(Z)\binom{i+1}{2}.
\end{equation}
\end{lemma}

\begin{proof}
At a closed point $z\in Z$, trivialising \eqref{eq:conductrix} gives $0\to R\to R^2\to\mathcal J_{Z,z}\to0$ over the two-dimensional regular local ring $R=\OO_{S,z}$. The ideal is primary to the maximal ideal and generated by two elements, hence is generated by a regular sequence. Such an ideal is of linear type (\cite[Corollary~5.5.6]{SwansonHuneke}); its associated graded algebra is the symmetric algebra of its conormal module (\cite[Tag~00LN]{Stacks}). In particular $\mathcal J_Z^j/\mathcal J_Z^{j+1}$ is locally free of rank $j+1$ over $\OO_Z$. Summation gives \eqref{eq:HSgeneral}, and the two values of $\length(Z)$ follow from \eqref{eq:Zlength-general} and \eqref{eq:Adata}.
\end{proof}

\subsection{The symmetric-power filtration}\label{sec:enriques-symfiltration}

\begin{theorem}\label{thm:exactfiltration-new}
Let $S$ be a classical or supersingular Enriques surface in characteristic two.
For every $m\ge0$, the bundle $\Sym^m\Omega_S^1$ has a filtration whose graded pieces are
\begin{equation}\label{eq:graded-new}
\gr_i\Sym^m\Omega_S^1
\simeq \mathcal J_Z^i\otimes\omega_S^i((m-2i)B),
\qquad0\le i\le m.
\end{equation}
If $B\ne0$ and $m>0$, the pieces with $2i\ge m$ have no global sections. If $B=0$, all pieces with $i>0$ have no global sections. In particular, for $B\ne0$ and $m>0$,
\begin{equation}\label{eq:upper-new}
h_m(S)\le\sum_{0\le i\le\lfloor(m-1)/2\rfloor}
h^0\bigl(S,\mathcal J_Z^i\otimes\omega_S^i((m-2i)B)\bigr).
\end{equation}
\end{theorem}

\begin{proof}
Write $L=\OO_S(B)$ and $Q=\mathcal J_Z\otimes\omega_S(-B)$. Let $F_i$ be the image of multiplication $L^{m-i}\otimes\Sym^i\Omega_S^1\to\Sym^m\Omega_S^1$, and set $F_{-1}=0$. Locally this is multiplication by a power of the nonzero linear form defining $L$ in the symmetric algebra of a free module. Cancelling that power and using right exactness of the symmetric algebra gives
\[
 F_i/F_{i-1}\simeq L^{m-i}\otimes\Sym^i Q
 \simeq\mathcal J_Z^i\otimes\omega_S^i((m-2i)B),
\]
where the last equality uses Lemma~\ref{lem:Zgeneral}. If $B\ne0$ and $2i>m$, the indicated line bundle has negative intersection with an ample divisor. For $i>0$ and $(m-2i)B=0$, the canonical twist is numerically trivial, and any nonzero section of it is nowhere vanishing, contrary to $Z\ne\varnothing$. This also treats $B=0$. Taking sections of the filtration proves the bound.
\end{proof}

On $\PP(\Omega_S^1)$ the inclusion $\OO_S(B)\hookrightarrow\Omega_S^1$ and the universal quotient $\pi^*\Omega_S^1\twoheadrightarrow\OO_{\PP(\Omega_S^1)}(1)$ define a section of
\[
\OO_{\PP(\Omega_S^1)}(1)\otimes\pi^*\OO_S(-B).
\]
Let $\Dcot$ be its zero divisor. Then
\begin{equation}\label{eq:Dclass}
\Dcot\sim\xic-\pi^*B.
\end{equation}

\begin{proposition}\label{prop:Dblowup}
The divisor $\Dcot$ is canonically isomorphic to the blow-up
\[
\mu:\Dcot\simeq\Bl_Z S\longrightarrow S.
\]
If $\EZ$ is the exceptional Cartier divisor, then for every $0\le a\le m$,
\begin{equation}\label{eq:Drestriction}
\OO_{\Dcot}(m\xic-a\Dcot)
\simeq
\OO_{\Dcot}(-(m-a)\EZ)\otimes
\mu^*\!\left(\omega_S^{m-a}((2a-m)B)\right).
\end{equation}
Under the substitution $i=m-a$, the global sections of \eqref{eq:Drestriction} identify with the global sections of the graded pieces in \eqref{eq:graded-new}.
\end{proposition}

\begin{proof}
Put $Q=\mathcal J_Z\otimes\omega_S(-B)$. The divisor parametrises quotients factoring through $Q$, so
\[
 \Dcot=\PP(Q)\simeq\PP(\mathcal J_Z)=\Bl_Z S
\]
by linear type (Lemma~\ref{lem:Zgeneral}). Its tautological bundle is $\OO_{\Dcot}(\xic)\simeq\OO_{\Dcot}(-\EZ)\otimes\mu^*\omega_S(-B)$, giving \eqref{eq:Drestriction} by \eqref{eq:Dclass}. For $i=m-a\ge0$, push forward the defining divisor sequence twisted by $i\xic$; the relative $H^1$ of $\OO_{\PP(\Omega_S^1)}(i-1)$ vanishes. Thus $\pi_*\OO_{\Dcot}(i\xic)=\Sym^i Q$ by the quotient presentation, and the asserted identification follows as in Theorem~\ref{thm:exactfiltration-new}.
\end{proof}

This description of $\Dcot$ gives a fixed component in every degree.

\begin{corollary}\label{cor:fixedD}
Assume $B\ne0$ and put
\[
\nu_m:=\left\lfloor\frac m2\right\rfloor+1\qquad(m\ge1).
\]
Let $s_{\Dcot}$ be the defining section of $\Dcot$. Then multiplication by $s_{\Dcot}^{\nu_m}$ induces an isomorphism
\begin{equation}\label{eq:fixedD}
H^0(\PP(\Omega_S^1),\OO(m\xic-\nu_m\Dcot))
\xrightarrow{\ \sim\ }
H^0(\PP(\Omega_S^1),\OO(m\xic)).
\end{equation}
Equivalently, every divisor in $|m\xic|$ contains $\Dcot$ with multiplicity at least $\nu_m$. In terms of bundles on $S$,
\begin{equation}\label{eq:recursion}
H^0(S,\Sym^m\Omega_S^1)
\simeq
H^0\left(S,
\Sym^{m-\nu_m}\Omega_S^1\otimes\OO_S(\nu_mB)
\right).
\end{equation}
\end{corollary}

\begin{proof}
Under the projective-bundle formula, the image of multiplication by $s_{\Dcot}^{m-i}$ on sections is $H^0(S,F_i)$ for the filtration in Theorem~\ref{thm:exactfiltration-new}; indeed multiplication identifies $L^{m-i}\otimes\Sym^i\Omega_S^1$ with $F_i$. Its vanishing assertion for $2i\ge m$ gives \eqref{eq:fixedD}. Now \eqref{eq:Dclass} and the projective-bundle formula give \eqref{eq:recursion}.
\end{proof}

The preceding restriction formula identifies the symbols of global tensors with the images of restriction to $\Dcot$.

\begin{proposition}\label{prop:fg-symbol}
Put $F_{-1}R_n=0$ and
\[
 F_jR_n=s_{\Dcot}^{n-j}H^0(\PP(\Omega_S^1),\OO(n\xic-(n-j)\Dcot)),\qquad 0\leq j\leq n.
\]
The filtration is multiplicative, and
\[
 \gr_F R(S)=\bigoplus_{n,j}K_{n,j},\qquad K_{n,j}=\ker\delta_{n,j},
\]
where
\[
 \delta_{n,j}:H^0(S,\mathcal J_Z^j\otimes\omega_S^j((n-2j)B))
 \longrightarrow H^1(\PP(\Omega_S^1),\OO(n\xic-(n-j+1)\Dcot)).
\]
The product on the right is induced by multiplication of sections on $\Dcot$. If $B\ne0$ and $n>0$, the only nonzero pieces have $j\leq\lfloor(n-1)/2\rfloor$.
\end{proposition}
\begin{proof}
Apply the restriction sequence for $\Dcot$ and Proposition~\ref{prop:Dblowup}, and multiply by $s_{\Dcot}^{n-j}$. Restriction commutes with multiplication. Corollary~\ref{cor:fixedD} gives the asserted vanishing.
\end{proof}

\paragraph{The ambient rational symmetric field.} Put $H_e=\Dcot+\pi^*B$. As in Lemma~\ref{lem:divisorial}, we regard the global one-form $e$ fixed before \eqref{eq:conductrix} as a variable of degree one and put $L=k(\PP(\Omega_S^1))(e)$. Then $R(S)$ is integrally closed in $L$ and its degree-$n$ component consists of the tensors $e^nf$ with $\operatorname{div}(f)+nH_e\geq0$.

\subsection{Positivity of the cotangent bundle}\label{sec:enriques-positivity}

We first compute the positive part of the exceptional bi-conductrices.
This subsection contains the numerical calculation needed for the main theorem. No information about the zero-dimensional scheme $Z$ is used here. For a divisor
\[
D=(a;b_1,\ldots,b_{p-1};c_1,\ldots,c_{q-1};d_1,\ldots,d_{r-1})
\]
supported on a $T_{p,q,r}$-configuration, every component is a $(-2)$-curve and adjacent vertices meet once. Hence for a vertex $C_v$ with coefficient $d_v$,
\begin{equation}\label{eq:graphintersect-new}
D\cdot C_v=-2d_v+\sum_{w\sim v}d_w.
\end{equation}
We apply this formula to the three bi-conductrices $B=2A$ listed in \eqref{eq:threeA}.

\begin{proposition}\label{prop:zariski}
For the three exceptional bi-conductrices $B=2A$, the Zariski decompositions $B=P+N$ are as follows.

For $T_{3,3,3}$,
\[
\begin{aligned}
B&=(4;2,2;2,2;2,2),\\
P&=(3;2,1;2,1;2,1),\\
N&=(1;0,1;0,1;0,1),
\end{aligned}
\qquad P^2=0.
\]

For $T_{2,4,5}$,
\[
\begin{aligned}
B&=(6;2;4,4,2;4,4,2,2),\\
P&=\frac19(40;18;30,20,10;32,24,16,8),\\
N&=\frac19(14;0;6,16,8;4,12,2,10),
\end{aligned}
\qquad P^2=\frac89.
\]

For $T_{2,3,7}$,
\[
\begin{aligned}
B&=(10;4;6,4;8,8,6,6,4,2),\\
P&=\frac15(42;20;28,14;36,30,24,18,12,6),\\
N&=\frac15(8;0;2,6;4,10,6,12,8,4),
\end{aligned}
\qquad P^2=\frac85.
\]
\end{proposition}

\begin{proof}
The vectors in the statement satisfy $B=P+N$, with $P,N\geq0$. Formula \eqref{eq:graphintersect-new} gives the following intersection vectors in the displayed graph order (with all unlisted entries zero):
\begin{center}
\begin{tabular}{lccc}
\toprule
Type&nonzero intersection of $P$&$\operatorname{Supp}(N)$&$P^2=P\cdot B$\\
\midrule
$T_{3,3,3}$&none&four disjoint $(-2)$-curves&$0$\\
$T_{2,4,5}$&$P\cdot p_1=4/9$&$A_8$&$8/9$\\
$T_{2,3,7}$&$P\cdot p_1=2/5$&$A_9$&$8/5$\\
\bottomrule
\end{tabular}
\end{center}
In the hyperbolic cases, $p_1$ is the short branch, whose coefficient is the first entry after the central entry. Thus $P$ is nef on the support, and also on all other curves because it is effective. The support of $N$ is negative definite and $P\cdot N=0$. This proves the Zariski decompositions.
\end{proof}
\begin{proposition}\label{prop:big-iff-B}
Let $S$ be a classical or a supersingular surface in characteristic two with $B\ne0$. Then
\[
\Omega_S^1\ \text{is big}
\quad\Longleftrightarrow\quad
B\ \text{is big}.
\]
If $B$ is not big, then
\[
h_m(S)=O(m^2).
\]
\end{proposition}

\begin{proof}
If $B$ is big, the inclusion $\OO_S(B)\hookrightarrow\Omega_S^1$ and Lemma~\ref{lem:bigsub} show that $\Omega_S^1$ is big.

Conversely, assume that $B$ is not big. Since $B$ is effective on a surface, $0\le\kappa(B)\le1$. The standard growth estimate for the Iitaka dimension gives
\[
h^0(S,\OO_S(kB))=O(k)
\]
\cite{LazarsfeldI}.
The canonical bundle is trivial in the supersingular case and $2$-torsion in the classical case. Thus the same estimate holds after twisting by any power of $\omega_S$: for the only nontrivial twist, if $0\ne s\in H^0(S,\omega_S(kB))$, multiplication by $s$ injects this space into $H^0(S,\OO_S(2kB))$. Using $\mathcal J_Z^i\subset\OO_S$ in \eqref{eq:upper-new}, each summand is therefore $O(m)$, and there are $O(m)$ summands. Hence
\[
h_m(S)=O(m^2).
\]
This excludes bigness of $\Omega_S^1$.
\end{proof}

\begin{corollary}\label{prop:exceptional-big}
The cotangent bundle is big in the two hyperbolic exceptional types.
\end{corollary}
\begin{proof}
Combine Propositions~\ref{prop:zariski} and~\ref{prop:big-iff-B}.
\end{proof}

For a smooth complex projective variety $X$, bigness of $\Omega_X^1$ implies bigness of $K_X$.
Indeed, Kodaira's lemma on $\PP(\Omega_X^1)$ gives a nonzero map from an ample line bundle into a symmetric power of $\Omega_X^1$.
In characteristic zero this symmetric power embeds in the corresponding tensor power, so the claim follows from Campana--P\u{a}un \cite[Theorem~7.11]{CP}.
In characteristics two and three the implication already fails in Kodaira dimension one.
Mukai's quasi-elliptic surfaces over Tango--Raynaud curves \cite[Propositions~2.3, 2.7 and equation~(20)]{Mukai} admit an inclusion $\OO_X(pD)\hookrightarrow\Omega_X^1$ with $D$ ample, so $\Omega_X^1$ is big by Lemma~\ref{lem:bigsub}.

Corollary~\ref{prop:exceptional-big} gives examples in Kodaira dimension zero.
Salomonsson's supersingular Enriques surfaces with configurations $\widetilde E_7+R$ and $\widetilde E_8+R$ \cite[Theorems~1 and~2(iii)]{Salomonsson} realise the two hyperbolic types by \cite[Corollary~4.3]{ESB}. On these surfaces
\[
 \kappa(S)=0,\qquad K_S\sim0,\qquad \Omega_S^1\text{ is big}.
\]
In both hyperbolic types the rank-one torsion-free quotient in \eqref{eq:conductrix} has negative degree with respect to every ample divisor.
This also illustrates the failure of Miyaoka's generic semipositivity theorem \cite{Miy87} in positive characteristic (see \cite{Langer15}).

\subsection{The Sakai dimension in the non-exceptional cases}\label{sec:nonex-exact}
The negative definiteness of the conductrix implies rigidity of its multiples.

\begin{lemma}\label{lem:negative-rigid}
Let $D$ be a nonzero effective divisor on a smooth projective surface $S$. If the intersection matrix of the irreducible components of $\Supp(D)$ is negative definite, then
\[
h^0(S,\OO_S(mD))=1\qquad(m\ge1).
\]
\end{lemma}

\begin{proof}
The Zariski decomposition of $mD$ has positive part zero and negative part $mD$. The fixed-part property of Zariski decomposition (\cite[Theorem~2.1.7]{CDL}) gives the assertion.
\end{proof}

For a non-exceptional surface with $A\ne0$, the conductrix has negative-definite support by \cite[Proposition~3.11(1)]{ESB}. Lemma~\ref{lem:negative-rigid} gives $h^0(S,\OO_S(lB))=1$ for every $l>0$.
The same upper bound holds for $\omega_S^i(lB)$: if a nonzero section exists, multiplying by that section embeds the space into $H^0(S,\OO_S(2lB))$.
Consequently each term of \eqref{eq:upper-new} is at most one. Thus $h_m(S)=O(m)$, and $R(S)$ is finitely generated by Lemma~\ref{lem:low-iitaka}. We now determine the algebra itself, proving $R(S)=k[e]$.

\begin{corollary}\label{cor:A0exact}
Assume $A=B=0$. Then for every $m\ge1$,
\[
h_m(S)=1.
\]
If $0\ne e\in H^0(S,\Omega_S^1)$, then $R_m(S)$ is spanned by $e^m$, and
\[
\bigoplus_{m\ge0}H^0(S,\Sym^m\Omega_S^1)=k[e].
\]
Equivalently, $\operatorname{div}_{\PP(\Omega_S^1)}(e)=\Dcot$ in this case, so the tautological class has Iitaka dimension zero and
\[
|m\xic|=\{m\Dcot\}
\qquad(m\ge1).
\]
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:exactfiltration-new} only the zero-index piece contributes to global sections, and that piece is $\OO_S$. The section $e^m$ spans it and has divisor $m\Dcot$ by \eqref{eq:Dclass}.
\end{proof}

\begin{corollary}\label{cor:nonex-off-support}
Assume that $A\ne0$ and that $S$ is non-exceptional. If $\Supp(Z)\not\subseteq\Supp(B)$, then $R(S)=k[e]$ and $\sigma(S)=-1$.
\end{corollary}
\begin{proof}
Let $l>0$. By Lemma~\ref{lem:negative-rigid}, the only divisor in $|lB|$ is $lB$. A nonzero section of $\omega_S^i(lB)$ has, after squaring and using $\omega_S^{2i}\simeq\OO_S$, divisor $2lB$. Thus its own divisor is $lB$. It cannot vanish at a point of $Z$ outside $\Supp(B)$. It follows that
\[
 H^0(S,\mathcal J_Z^i\otimes\omega_S^i((m-2i)B))=0
 \qquad(i>0,\ m>2i).
\]
The indices with $m\leq2i$ have no sections by Theorem~\ref{thm:exactfiltration-new}. Thus the only contribution to global sections comes from the filtration piece of index zero, spanned by $e^m$, in each degree $m$. This proves the assertion.
\end{proof}

To treat $\Supp(Z)\subseteq\Supp(A)$, we first determine the marked conductrix configurations and then study the extension class on the punctured rational double point obtained by contraction.

\begin{lemma}\label{lem:nonex-marked}
Suppose $A\ne0$ and $S$ is non-exceptional. If $\Supp(Z)\subseteq\Supp(A)$, then in the classical case only row~(6) of Table~\ref{tab:nonex-rows} needs to be considered. In the supersingular case it suffices to consider rows (1), (3), (4), (5), (8), (9), and (10).
\end{lemma}

\begin{proof}
By \cite[Remark~1.3.9(2)]{CDL}, the nonnormality of the canonical cover implies that $S$ admits a quasi-elliptic fibration. The possible weighted conductrix configurations, including the marking of the cusp curve $C_{\mathrm{cusp}}$, are given by \cite[Lemma~3.13 and Table~6]{KKM}. Restricting to the negative-definite configurations gives Table~\ref{tab:nonex-rows}. Here a prefix $2$ on a starred fibre indicates a double fibre; multiplicities of fibres of type III are suppressed. The notation for the star is that of Definition~\ref{def:Tpqr}.
\begin{table}[htbp]
\centering\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{clll}
\toprule
Row & Reducible fibres & $A$ (weighted support) & Cusp $C_{\mathrm{cusp}}$ \\
\midrule
(1)& $8\mathrm{III}$ & $A_1$ & single vertex\\
(2)& $\mathrm I_0^*+4\mathrm{III}$ & $A_2$ & end\\
(3)& $2\mathrm I_0^*+4\mathrm{III}$ & $A_3$ & end\\
(4)& $\mathrm I_0^*+\mathrm I_0^*$ & $A_3$ & middle\\
(5)& $2\mathrm I_0^*+\mathrm I_0^*$ & $A_4$ & second from end\\
(6)& $2\mathrm I_0^*+2\mathrm I_0^*$ & $A_5$ & middle\\
(7)& $\mathrm I_2^*+2\mathrm{III}$ & $D_4$ (all ones) & end\\
(8)& $2\mathrm I_2^*+2\mathrm{III}$ & $(2;1;1,1;1,1)$ & end of a long branch\\
(9)& $\mathrm I_4^*$ & $(2;1;1,1;1,1)$ & short branch\\
(10)& $2\mathrm I_4^*$ & $(3;1;2,1;2,2,1,1)$ & end of the branch of length two\\
\bottomrule
\end{tabular}
\caption{The non-exceptional configurations. The $A_l$ chains have all coefficients one.}\label{tab:nonex-rows}
\end{table}

By \cite[Proposition~3.1 and Corollary~3.7]{KKM}, the residual singularities of the normalised cover are four $A_1$ points in the classical case and one purely inseparable $D_4$ point in the supersingular case; row~(6) has four $A_1$ points. Their local equations are $w^2+xy=0$ and $w^2+xy(x+y)=0$, respectively. The Jacobian description of the residual ideal (\cite[Proposition~2.8(4)]{ESB}) therefore gives four distinct reduced points or one point with completed ideal $(x^2,y^2)$. These exhaust the residual scheme by its length.

For a component $C$ of $A$, let $r_C$ be the number of centres on its successive strict transforms in the dissolution of the cover, and let $s_C\in\{1,2\}$ be the degree of its reduced inverse image $\widetilde C\to C$. In the $A_1$ case one base blow-up suffices: the substitution $x=u$, $y=uv$, $w=uw_1$ gives the normalised equation $w_1^2=v$. For $D_4$ the same substitution gives $w_1^2=uv(v+1)$. The three points on the exceptional line (including the point at infinity) are $A_1$ points, each resolved by one further base blow-up. A smooth component through the original centre can meet at most one of the three subsequent centres. Thus $r_C\leq2$ in the supersingular case. In the classical case the four centres are distributed two on each double fibre, by \cite[Lemma~3.6]{KKM}. The cusp is the only horizontal component and maps purely inseparably with degree two to the base, so here too $r_C\leq2$.

Put $\alpha_C=A\cdot C$. With the bound $r_C\leq2$ just established, the cases $\alpha_C=-1,0,1$ of \cite[Lemma~3.4(a),(c)]{KKM} give $r_C=0,2,0$, respectively, with $s_C=1$ when $\alpha_C=0$. In row~(1), $\alpha_{C_{\mathrm{cusp}}}=-2$. For that row we use only the general identities of \cite[Lemma~3.4(a)]{KKM}: $\widetilde C^2=(-2-r_C)s_C^2/2$ and $2p_a(\widetilde C)-2=\widetilde C^2-s_C\alpha_C$. If $s_C=1$, then $\widetilde C\simeq C$ and these identities would give $r_C=6$, impossible. Hence $s_C=2$ and $p_a(\widetilde C)=1-r_C\ge0$, giving $r_C\leq1$.

Computing $\alpha_C$ in Table~\ref{tab:nonex-rows}, the numbers of vertices with $\alpha_C=0$ in rows (2)--(10) are $0,1,1,2,3,0,1,1,2$. In rows (5) and (10) the two such vertices are adjacent. Their intersection is a common centre by \cite[Lemma~3.8(i)]{KKM}, since both have inverse-image degree one. Thus in the classical case at most three distinct centres lie on $A$, except possibly in row~(6). In the supersingular case all centres lie above the unique residual point; rows (2) and (7) have no centre on $A$, and row (6) is excluded by its singularity type. This proves the required reduction. In the singleton configuration the general adjunction identities allow $p_a(\widetilde C_{\mathrm{cusp}})=0$ or $1$.
\end{proof}

On the complement of the conductrix the cotangent extension gives a translation cocycle.

\begin{lemma}\label{lem:nonex-minimal}
Assume $A\ne0$ has negative-definite support and $\Supp(Z)\subseteq\Supp(A)$. Write $U=S\setminus\Supp(A)$. In the supersingular case, the extension
\[
 0\longrightarrow\OO_U\xrightarrow{e}\Omega^1_U
 \xrightarrow{e\wedge(-)/\omega}\OO_U\longrightarrow0
\]
with a nowhere-zero canonical form $\omega$ defines a translation cocycle $c_{ij}$ for the affine-line coordinates on $\pi^{-1}(U)\setminus\Dcot$. In the classical case, use the squared coordinates normalised by a nowhere-zero bicanonical section; these too differ by translations. If $R(S)\ne k[e]$, the corresponding class $\alpha=[c_{ij}]\in H^1(U,\OO_U)$ satisfies a nonzero relation
\[
 \sum_{i=0}^r a_i F^i(\alpha)=0,\qquad a_i\in k,
\]
where $F$ is the absolute Frobenius action. This relation persists after restriction to a punctured completed local germ and pullback to an \'etale cover of that germ.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:negative-rigid} gives $H^0(U,\OO_U)=k$, since the poles of any function regular on $U$ are bounded by a multiple of $B$. The form $e$ is nowhere zero on $U$. Locally choose a complementary form $w_i$, with $e\wedge w_i=\omega$ in the supersingular case, and put $z_i=w_i/e$. In the classical case put $z_i=u_i(w_i/e)^2$, where the unit $u_i$ is determined by $u_i(e\wedge w_i)^2=\tau$ for a fixed global bicanonical frame $\tau$. These choices give translation transitions (for the squared coordinates in the latter case). A tensor not in $k[e]$ gives a nonconstant polynomial function in the affine-line coordinates after division by a power of $e$; in the classical case its square is a nonconstant polynomial in the squared coordinates.

Take a global function polynomial in these translation coordinates of least positive degree. Its positive Hasse derivatives glue, and have lower degree, hence are constant. In each chart the positive-degree coefficients are thus constants, and agree between charts, by evaluating the appropriate Hasse derivative at zero. Moreover no exponent other than a power of two is possible: for any other exponent $m$, its least nonzero binary digit $a$ satisfies $0<a<m$ and $\binom{m}{a}=1$ in $k$, giving a nonconstant term in the $a$-th derivative. Distinct exponents cannot cancel in that derivative. The polynomial consequently has the form $Q(z_i)+b_i$, where $Q(T)=\sum a_iT^{2^i}$ is a nonzero additive polynomial. Comparing on overlaps gives $Q(c_{ij})=b_i-b_j$. This proves the relation and its functoriality.
\end{proof}

We first exclude the resulting Frobenius relation in a local situation.

\begin{lemma}\label{lem:local-obstruction}
Let $R$ be a complete two-dimensional normal Cohen--Macaulay local $k$-algebra with maximal ideal $\mathfrak m$. Use completed (continuous) differentials in these local rings. On its punctured spectrum suppose the reflexive cotangent module is free with frame $\theta_1,\theta_2$, and write $e=f\theta_1+g\theta_2$ with $f,g\in\mathfrak m$. Assume $e$ is nowhere zero on the punctured spectrum. The canonical determinant frame (or its square in the classical case) then gives a translation class which satisfies no nonzero additive-polynomial relation over $k$. The same criterion applies after pullback to a regular finite \'etale cover of the puncture if the pulled-back coefficients satisfy the stated hypotheses in a cotangent frame there.
\end{lemma}
\begin{proof}
Normality extends the coefficients and determinant trivialisation across the closed point, the latter as a unit. The ideal $(f,g)$ is $\mathfrak m$-primary, so $f,g$ are a regular sequence. On $D(f),D(g)$ choose complements $u\theta_2/f,u\theta_1/g$ for a determinant frame $u\theta_1\wedge\theta_2$. Their ratios differ by $u/(fg)$. In the squared-coordinate case the difference is $u/(fg)^2$ with $u$ the unit from the bicanonical frame. For any polynomial $Q$ of positive degree $r$ with nonzero constant leading coefficient, $Q(u/(fg)^a)$, $a=1$ or $2$, has the form $b/(fg)^{ar}$ with $b$ a unit. It is nonzero in
\[
 H^2_{\mathfrak m}(R)=R_{fg}/(R_f+R_g).
\]
Indeed, an expression in the two localisations would imply $b(fg)^{N-ar}\in(f^N,g^N)$ for some $N\ge ar$. The regular-sequence identity $((f^N,g^N):(fg)^{N-ar})=(f^{ar},g^{ar})$ then contradicts that $b$ is a unit. This applies to the cocycle of Lemma~\ref{lem:nonex-minimal} on restriction and, when appropriate, pullback.
\end{proof}

We apply this local criterion after contracting the conductrix.

\begin{lemma}\label{lem:nonex-tame}
The negative-definite conductrix contracts to a rational double point whose graph is its support. If the completed punctured germ admits a finite \'etale cover by the puncture of a regular surface germ, then $R(S)=k[e]$ under the support hypothesis of Lemma~\ref{lem:nonex-minimal}.
\end{lemma}
\begin{proof}
Every nonzero effective cycle on the conductrix has square at most $-2$ by negative definiteness and evenness of the intersection lattice. Its canonical intersection is zero, hence its arithmetic genus is at most zero. Artin's numerical contraction and rationality criterion \cite[Theorem~2.3]{Artin62} therefore gives a contraction to a rational singularity on a normal projective surface $Y$. Since the exceptional curves are $(-2)$-curves in a finite ADE configuration, this is a rational double point and the resolution is minimal. Denote the contracted point by $o$.

Pull back the forms to the puncture of the regular completed cover $k[[x,y]]$, and extend their coefficients and determinant trivialisation by normality. If the pullback $e=f\,dx+g\,dy$ had a nonzero constant coefficient, its pullback to the ordinary blow-up of the origin would be nonzero at the generic point of the exceptional curve: on $x=u,y=uv$ its $du$ coefficient reduces to $f(0)+vg(0)$. But this valuation has centre in the contracted conductrix on the original surface, by properness of the resolution. The map extends at the valuation ring; $e$ vanishes there, since it vanishes along the conductrix and its pullback is a regular differential. This is a contradiction. This argument can be performed on the completed resolution and with continuous differentials of the power series rings. Thus both coefficients lie in the maximal ideal. Apply Lemmas~\ref{lem:nonex-minimal} and~\ref{lem:local-obstruction} (also with the pulled-back bicanonical frame in the classical case).
\end{proof}

We consider first the contractions of types $A_l$ and $E_6$.

\begin{lemma}\label{lem:nonex-AE6}
Under the hypotheses of Lemma~\ref{lem:nonex-minimal}, a conductrix of type $A_l$ or $E_6$ satisfies $R(S)=k[e]$.
\end{lemma}
\begin{proof}
Contract the conductrix as in Lemma~\ref{lem:nonex-tame}. For $A_l$ put $d=l+1$. If $d$ is odd, use the cyclic regular cover of $xy=z^d$ with weights $1,-1$. If $d$ is even, on the punctured spectrum of $xy=z^d$ the forms $\theta_1=dx/x=dy/y$ and $\theta_2=dz$ form a free reflexive frame, and their wedge generates the dualising sheaf. In the birational chart $x=u,z=uv,y=u^{d-1}v^d$ they become $du/u$ and $v\,du+u\,dv$; their wedge is regular and invertible. The divisor $u=0$ is a crepant exceptional valuation, hence is one of the minimal exceptional curves. Write $e=f\theta_1+g\theta_2$ with $f,g$ regular at the contracted point by normality. Wedge with each frame element in this chart. Since $\ord(e)\ge2$, $\theta_1$ has at most a simple pole and $\theta_2$ is regular, both $f$ and $g$ have positive order on this valuation. Hence both are nonunits at the contracted point. Lemma~\ref{lem:local-obstruction} applies.

In characteristic two the $E_6^1$ germ has a regular finite cover \'etale on the punctured spectrum by Artin's classification \cite{Artin77}; see also \cite[Table~7]{Matsumoto22}. For $E_6^0$ the equation is $z^2+x^3+y^2z=0$. Its puncture has free frame $dy,dx/y^2=dz/x^2$ (use $D(y),D(x)$); their wedge generates the dualising sheaf. On the chart $x=y^2a,z=y^2b$ the equation becomes $b^2+b+y^2a^3=0$ and the frame becomes $dy,da$. This chart is smooth, and both components of $y=0$ are crepant valuations over the singularity. The vanishing of $e$ along either of them forces both of its coefficients in the reflexive frame to be nonunits. The preceding local criterion proves the assertion.
\end{proof}

It remains to treat the marked $E_8$ configuration.

\begin{lemma}\label{lem:nonex-E8}
In the supersingular setting, suppose the conductrix has the marked $E_8$ coefficients $(3;1;2,1;2,2,1,1)$. Then $R(S)=k[e]$.
\end{lemma}
\begin{proof}
We first record a consequence of supersingularity. Write $F_{S/k}:S\to S^{(2)}$ for relative Frobenius and $B^1=\operatorname{im}(F_{S/k*}d)$. In the exact sequence $0\to\OO_{S^{(2)}}\to F_{S/k*}\OO_S\to B^1\to0$, the map on $H^1$ is zero by supersingularity, and the map on $H^0(\OO)$ is an isomorphism. Thus $H^0(S^{(2)},B^1)$ is one-dimensional and its image in $H^0(S,\Omega_S^1)$ is spanned by $e$. In particular $e$ is locally exact. Over the inverse image of an affine neighbourhood of the rational double point $o$, $H^1(\OO)=0$ by rationality of the singularity and the Leray sequence. The same exact sequence there therefore gives $e=d\varphi$ for a regular function. This function descends by $\rho_*\OO_S=\OO_Y$ to the affine neighbourhood of $o$. For the completed rings considered below, we use the continuous differential of its image.

By Artin's classification \cite{Artin77}, there are five $E_8^r$ types in characteristic two. The $E_8^2$ and $E_8^4$ types have a regular finite cover \'etale on the punctured spectrum (\cite[Table~7]{Matsumoto22}), so Lemma~\ref{lem:nonex-tame} applies. We treat the three remaining types separately.

For $E_8^1$, the equation is $z^2+x^3+y^5+xy^3z=0$. The reflexive tangent module is free of rank two (\cite[Remark following Theorem~1.4 and Table~2]{Graf22}); its dual is the free reflexive cotangent module. For every derivation $\partial$ put $a=\partial x,b=\partial y,c=\partial z$. They satisfy
\[
 (x^2+y^3z)a+(y^4+xy^2z)b+xy^3c=0.
\]
In the maximal-ideal associated graded ring $k[x,y,z]/(z^2)$, degrees two and three give $a\in\mathfrak m^2$, and degree four forces the constant terms of $b,c$ to be zero: the terms $y^4$, $xy^2z$, and $xy^3$ cannot be multiples of $x^2$. Thus every derivation takes $\varphi$ into $\mathfrak m$. The two coefficients of $d\varphi$ in the dual free frame lie in $\mathfrak m$. Lemma~\ref{lem:local-obstruction} applies.

For $E_8^3$, use $R=k[[x,y,z]]/(z^2+x^3+y^5+y^3z)$ and put $U_o=\Spec R\setminus\{\mathfrak m\}$. The extension in Lemma~\ref{lem:nonex-minimal}, restricted to $U_o$, gives the exact cohomology sequence
\[
 H^0(U_o,\Omega^1_{U_o})
 \xrightarrow{\,e\wedge(-)/\omega\,} R
 \xrightarrow{\delta} H^1(U_o,\OO_{U_o})
 \simeq H^2_{\mathfrak m}(R),
 \qquad \delta(1)=\alpha.
\]
Here $H^0(U_o,\OO_{U_o})=R$ by normality. Contraction with the canonical frame $\omega$ identifies vector fields on $U_o$ with one-forms, and these vector fields extend to continuous derivations of $R$. Since $e=d\varphi$, the identity
$e\wedge\iota_{\partial}\omega=(\partial\varphi)\omega$ gives
\[
\begin{aligned}
 \operatorname{Ann}_R(\alpha)
 &=\ker\delta
  =\operatorname{im}\bigl(H^0(U_o,\Omega^1_{U_o})\longrightarrow R\bigr)\\
 &=\bigl(\partial\varphi:\partial\in\operatorname{Der}_k(R)\bigr).
\end{aligned}
\]
Derivations satisfy
\[
 x^2a+(y^4+y^2z)b+y^3c=0.
\]
In the same associated graded ring, degree two forces the constant term of $a$ to vanish; degree three forces its linear part and the constant terms of $b,c$ to vanish. In degree four the coefficients of $xy^2z$ and $xy^3$ show that the linear parts of $b,c$ have no $x$-term. Thus all values $\partial x,\partial y,\partial z$ lie in $\mathfrak m$ and their classes in $\mathfrak m/\mathfrak m^2$ have no $x$-component.
By the chain rule, the same is true of every $\partial\varphi$ and of the ideal they generate.
Since the class of $x$ in $\mathfrak m/\mathfrak m^2$ is not in the span of $y,z$, we have $x\notin\operatorname{Ann}_R(\alpha)$, so $x\alpha\ne0$.

Since $R$ is free with basis $1,z$ over $k[[x,y]]$, its local cohomology has $k$-basis $e_{ij}=x^{-i}y^{-j}$ and $f_{ij}=zx^{-i}y^{-j}$ for $i,j\ge1$, interpreting nonpositive subscripts as zero. Each element is a finite sum. The equation gives
\[
 F(e_{ij})=e_{2i,2j},\qquad
 F(f_{ij})=e_{2i-3,2j}+e_{2i,2j-5}+f_{2i,2j-3}.
\]
The three sources of $e$-terms have respective index parities even--even, odd--even and even--odd, and within each source the index map is injective. A nonzero $e$-term therefore persists without cancellation; after $r$ further Frobenius iterations its two indices are multiplied by $2^r$. A finite-dimensional subspace of this local cohomology module has a uniform bound on the indices of all basis elements occurring in its members. Every $f$-term other than $f_{11}$ produces an $e$-term in at most two iterations: if $i\ge2$ the first term survives, if $j\ge3$ the second survives, and $f_{12}$ maps to $f_{21}$. The $f$-index map is also injective on the surviving terms. Thus an element whose iterates span a finite-dimensional $k$-space must be a multiple of $f_{11}$ (which Frobenius kills). An additive polynomial relation implies just such finite-dimensionality by semilinearity. As $xf_{11}=0$, the relation for $\alpha$ is impossible.

Finally, the $E_8^0$ type cannot occur for the indicated conductrix with a locally exact $e$. Its equation is $z^2+x^3+y^5=0$. Near the strict transform of $x=0$, use the birational chart
\[
 x=u^4v,\qquad y=u^2A_0,\qquad z=u^5A_0^2,\qquad
 A_0^4(1+A_0)+u^2v^3=0,\qquad A_0\ne0.
\]
Near $(u,v,A_0)=(0,0,1)$ this is smooth with parameters $u,v$; the inverse rational coordinates are $u=z/y^2$, $v=x/u^4$, $A_0=y/u^2$. The residue form $dx\wedge dz/y^4=A_0^{-2}dv\wedge du$ is a unit, so the chart is crepant and the exceptional curve $u=0$ is a curve on the minimal resolution. To determine its incidence with the cusp, resolve the rational map from this smooth chart to the minimal resolution by point blow-ups. Each new exceptional divisor has positive discrepancy relative to the unit residue on the chart; hence it must be contracted by the map to the crepant minimal resolution. Descending through the point blow-ups gives a morphism. Its Jacobian is a unit by the residue identity, so the morphism is \'etale locally. A separated birational quasi-finite morphism to a normal surface is an open immersion by Zariski's Main Theorem. We may work with the algebraic normal form and then pass to the completed germ, since the minimal resolution of the completed rational double point is uniquely determined and obtained by base change from the minimal resolution of the normal form. The irreducible cusp $x=0$ has one branch at the singularity (its normalisation is $y=u^2,z=u^5$). Its strict transform therefore meets the exceptional locus exactly at this displayed point, transversely to $u=0$.

For the positive $E_8$ Cartan matrix in star order $(c;p;q_1,q_2;r_1,r_2,r_3,r_4)$ the diagonal of its inverse is $(30;8;14,4;20,12,6,2)$. Intersecting the principal divisor of $x$ with the exceptional curves shows that its valuation vector is the inverse-matrix column at the curve just met by the strict transform. Its valuation there is $4$; the unique diagonal entry $4$ identifies the curve as $q_2$. On the chart,
\[
 dx=u^4dv,\quad dy=u^4v^2A_0^{-4}dv,\quad dz=u^4A_0^2du.
\]
Every regular formal function therefore has differential of order at least four along $q_2$. This contradicts $\ord_{q_2}(e)=2$, prescribed by the conductrix coefficient one at $q_2$. This covers all the possible $E_8$ types.
\end{proof}

\begin{proposition}\label{prop:nonex-exact}
Let $S$ be a classical or supersingular non-exceptional Enriques surface in characteristic two. Then $R(S)=k[e]$, with $\deg(e)=1$. In particular $h_m(S)=1$ for every $m\geq0$ and $\sigma(S)=-1$.
\end{proposition}
\begin{proof}
The zero-conductrix and off-support cases are Corollaries~\ref{cor:A0exact} and~\ref{cor:nonex-off-support}. By Lemma~\ref{lem:nonex-marked}, the remaining classical case is $A_5$, and the supersingular cases are $A_l$, $E_6$, or the marked $E_8$ above. Apply Lemmas~\ref{lem:nonex-AE6} and~\ref{lem:nonex-E8}. The transcendence degree of $k[e]$ is one, giving $\sigma(S)=-1$.
\end{proof}

\subsection{Sakai dimension in the exceptional cases}\label{sec:exceptional-sakai}
The vertical generic-fibre algebra was treated in Lemma~\ref{lem:generic-fibre}. We contrast it with the quasi-elliptic case.

\begin{proposition}\label{prop:positive-generic-fibre}
Let $f:S\to\PP^1$ be a quasi-elliptic fibration on a classical or supersingular Enriques surface in characteristic two. Let $K_f=k(\PP^1)$, let $F$ be its generic fibre and let $L_F=\OO_F(B)$. Then $\deg L_F=4$ and
\[
 \Omega_S^1|_F\simeq L_F\oplus L_F^{-1}.
\]
With $q_F$ denoting the product of the two inverse summands, the generic-fibre algebra is (after a choice of splitting)
\[
 \bigoplus_{n\geq0} H^0(F,\Sym^n(\Omega_S^1|_F))
 \simeq R(F,L_F)[q_F],\quad \deg q_F=2,
 \qquad R(F,L_F)=\bigoplus_{j\geq0}H^0(F,L_F^j).
\]
In degrees $2r$ and $2r+1$ its dimensions over $K_f$ are $4r(r+1)+1$ and $4(r+1)^2$, respectively.
\end{proposition}
\begin{proof}
The cusp curve $C_{\mathrm{cusp}}$ is a horizontal double-section, occurs in the conductrix with coefficient one, and all other components are vertical (\cite[Lemma~3.3]{KKM}). Thus $B\cdot F=4$. The residual scheme $Z$ misses the generic fibre and $\omega_S|_F\simeq\omega_F\simeq\OO_F$ by adjunction. Restrict \eqref{eq:conductrix} to obtain an extension of $L_F^{-1}$ by $L_F$. Its class belongs to $H^1(F,L_F^2)=0$ by duality and positive degree on the regular Gorenstein genus-one curve. For a chosen splitting, the symmetric powers are the direct sums of $L_F^{n-2i}$. Negative-degree summands have no sections. A nonnegative summand is identified with $H^0(F,L_F^{n-2i})q_F^i$, compatibly with multiplication. Riemann--Roch gives dimension $4(n-2i)$ in positive degree and one in degree zero. Summation gives the two stated formulas.
\end{proof}

For the distinguished parabolic fibration $B$ is vertical, and the fibration is elliptic by \cite[Lemma~3.3]{KKM}. The distinguished hyperbolic fibrations are quasi-elliptic with horizontal cusp. In the latter cases the generic algebra has quadratic growth over $K_f$ and is finitely generated because $L_F$ is ample. To pass from this generic-fibre algebra to global sections, we impose regularity along the vertical boundary components in Section~\ref{sec:enriques-fg}.
In affine-coordinate descriptions of the generic fibre, regularity at the horizontal cusp must also be imposed.

More intrinsically, let $\mathcal E_n=\Sym^n\Omega_S^1$. For a genus-one fibration $f$ with generic fibre $F$, a section of $\mathcal E_n|_F$ determines a rational section of $\mathcal E_n$ which is already regular at all horizontal prime divisors of $S$. Indeed, their generic local rings are the local rings at the corresponding closed points of $F$. Lemma~\ref{lem:divisorial} consequently gives the exact formula
\begin{equation}\label{eq:relative-extension}
 R_n(S)=\{s\in H^0(F,\mathcal E_n|_F):
 \ord_C(s)\geq0\text{ for every vertical prime }C\subset S\}.
\end{equation}
Here the order of a rational tensor is the minimum order of its coefficients in a regular frame, and the zero tensor is included. The conditions on vertical prime divisors will be used below to describe the global algebra.

\begin{corollary}\label{cor:T333-growth}
If $S$ has exceptional conductrix type $T_{3,3,3}$, then $R(S)$ is finitely generated, $\sigma(S)=1$ and $h_m(S)=\Theta(m^2)$. In particular, $\Omega_S^1$ is not big.
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:zariski}, the positive part $P$ of $B$ is the primitive integral isotropic divisor of the affine $E_6$ configuration. It is a half-fibre (\cite[Theorem~3.15(1)]{ESB}), and $|2P|$ defines a genus-one pencil. Every component of $B$ is orthogonal to $P$ and is therefore vertical. The conductrix sequence gives a nowhere-zero one-form on the generic fibre, and its divisorial zeros include the support of $P$. Proposition~\ref{prop:vertical-form} applies, giving finite generation, $\sigma(S)=1$ and a quadratic lower bound in every sufficiently large degree. The upper bound follows from Proposition~\ref{prop:big-iff-B}, since $B$ is not big.
\end{proof}

\subsection{Boundary estimates and normalisation}\label{sec:enriques-fg}

Corollary~\ref{cor:T333-growth} proves finite generation and the growth rate in the parabolic case. Theorem~\ref{thm:333-exact} later determines generators, relations and the exact Hilbert series of this ring. For the hyperbolic cases we control extension along the boundary divisors using finite normalisation or finite modules containing the associated graded algebra.

Table~\ref{tab:exceptional-fg-methods} summarises the finite-generation arguments for the exceptional cases. The parabolic case is included for comparison.

\begin{table}[htbp]
\centering
\small
\begin{tabularx}{\linewidth}{@{}lXl@{}}
\toprule
Exceptional type & Method & Proof\\
\midrule
$T_{3,3,3}$ (both types) & Genus-one fibration and Keel's criterion & Cor.~\ref{cor:T333-growth}\\
$T_{2,3,7}$ (classical) & Finite normalisation & Prop.~\ref{prop:fg237}\\
$T_{2,3,7}$ (supersingular) & Finite normalisation & Prop.~\ref{prop:fg237}\\
$T_{2,4,5}$ (generic classical) & Finite normalisation & Prop.~\ref{prop:fg245gen}\\
$T_{2,4,5}$ (supersingular) & Tame contracted model and Zariski chambers & Prop.~\ref{prop:fg245ss}\\
$T_{2,4,5}$ (special classical) & Affine modification and filtered algebras & Prop.~\ref{prop:fg245sp}\\
\bottomrule
\end{tabularx}
\caption{Finite-generation arguments for the exceptional Enriques surfaces.}
\label{tab:exceptional-fg-methods}
\end{table}

\subsubsection{Scalar poles and the normalisation criterion}
The intersection matrix of the chain complementary to the short branch controls scalar poles along the conductrix.

\begin{lemma}\label{lem:boundary-comparison}
For either hyperbolic type write $B=P+N$ as in Proposition~\ref{prop:zariski}, put $C_0=p_1$, and write $C_1,\dots,C_r$ for the complementary negative chain. Set $M=-(C_i\cdot C_j)_{i,j\geq1}$, $b=(C_0\cdot C_i)_{i\geq1}$, and $U=S\setminus\Supp(B)$. For $f\in\Gamma(U,\OO_U)\setminus\{0\}$ put $w_C(f)=-\ord_C(f)$. Then
\begin{equation}\label{eq:boundary-domination}
 w_C(f)\leq \frac{P_C}{P_{C_0}}w_{C_0}(f)\quad(C\subset\Supp(B)).
\end{equation}
In particular, for $m\geq0$ the sections of $\OO_S(mB)$ are exactly the $fh_B^m$ (identified with $fe^m$ in the symmetric algebra) with $f\in\Gamma(U,\OO_U)$ and $w_{C_0}(f)\leq mB_{C_0}$. If $w_{C_0}(f)\leq d$, $d\geq0$, then the Gauss pole order of $df$ at any boundary component satisfies
\begin{equation}\label{eq:boundary-differential}
 w_C(df)\leq 2\left\lceil\frac{\lfloor dP_C/P_{C_0}\rfloor}{2}\right\rceil.
\end{equation}
More generally, let $D$ be a divisor numerically equivalent to $mB$, with coefficients $y_0,y_1,\ldots,y_r$ on the boundary, and suppose its off-boundary part is at least $-G$ for an effective divisor $G$ without boundary components. Then, writing $y=(y_i)_{i\geq1}$ and $N'=(N_{C_i})_{i\geq1}$,
\begin{equation}\label{eq:boundary-with-error}
 y\geq mN'+y_0 M^{-1}b-M^{-1}(G\cdot C_i)_{i\geq1}.
\end{equation}
\end{lemma}
\begin{proof}
The inverse of the positive Cartan matrix $M$ is entrywise nonnegative. Intersecting $D$ with the chain, and using $M(P_{C_i})_{i\geq1}=P_{C_0}b$ and $P_{C_0}=B_{C_0}$, gives \eqref{eq:boundary-with-error}. Apply this with $D=\operatorname{div}(f)$, $m=0$ and $G=0$ to obtain \eqref{eq:boundary-domination}. The scalar assertion follows since $P\leq B$. For the differential bound, a function with a pole of integral order $a>0$ at a smooth divisorial frame has differential of pole order at most $a+(a\bmod 2)$: the derivative of the power of a uniformiser vanishes when $a$ is even. A regular function has regular differential. This gives \eqref{eq:boundary-differential}.
\end{proof}

We use the following criterion to identify the ring with a finite normalisation.

\begin{lemma}\label{lem:normalisation-criterion}
Let $P_0\subset R(S)$ be the polynomial algebra on four homogeneous global tensors $e,A_1,A_2,A_3$. Put $K=\operatorname{Frac}P_0$ and $L=k(\PP(\Omega_S^1))(e)$. Suppose that $L/K$ is finite and $R(S)[e^{-1}]$ is integral over $P_0[e^{-1}]$. Assume that there is a normalised discrete valuation $v$ of $L$, nonnegative on $R(S)$, whose valuation ring extends the $(e)$-adic valuation ring of $K$, with ramification index $r_v$ and residue degree $f_v$ satisfying
\[
 r_v f_v\geq [L:K].
\]
Then $R(S)$ is the integral closure of $P_0$ in $L$. In particular it is a finite $P_0$-module of rank $[L:K]$, and $\operatorname{Frac}R(S)=L$.
\end{lemma}
\begin{proof}
The fundamental inequality gives equality $r_v f_v=[L:K]$ and uniqueness of the extension of the $(e)$-adic valuation. Apply Lemma~\ref{lem:finite-boundary} to
\[
 P_0=P_0[e^{-1}]\cap(P_0)_{(e)}.
\]
The hypotheses show that $R(S)$ is integral over $P_0$. Conversely, every element of $L$ integral over $P_0$ is in $R(S)$ by Lemma~\ref{lem:divisorial}. Finiteness of integral closure gives the module assertion; its fraction field is $L$, since clearing denominators in monic equations over $K$ gives integral multiples of every element of $L$.
\end{proof}

For the applications, a Gauss valuation at a prime $E$ of $S$ is taken on the full rational symmetric field $L$: if $\pi_E$ is a uniformiser and $f_1,f_2$ a regular cotangent basis at its generic point, the value of a polynomial in $f_1,f_2$ is the minimum of the values of its coefficients. It is normalised, nonnegative on all global tensors, and its residue field is $k(E)(\overline{f_1},\overline{f_2})$, with independent variables. On degree-zero ratios its negative is the pole weight used below. If $v(e)=d$ and $x_0$ has pole weight one, $\varepsilon=\operatorname{res}_v(e x_0^d)$ is an independent homogeneous residue variable over the degree-zero residue field. If the residues of $A_1,A_2,A_3$ are algebraically independent, they themselves prove the algebraic independence of $e,A_1,A_2,A_3$: in a polynomial in $e$ the lowest $e$-power cannot cancel. Moreover $v$ restricts to $d$ times the $(e)$-adic valuation, whose residue field is $k(A_1,A_2,A_3)$, identified with the field of their residues.

\paragraph{Notation for the models.} We use \eqref{eq:conductrix}, allowing $e$ to be rescaled in each model. Write $C_{\mathrm{cusp}}$ for the horizontal curve of cusps, $w_C$ for the negative Gauss valuation at a boundary curve $C$, and $w_p=w_{p_1}$. At the boundary, $\operatorname{in}$ denotes the initial form of greatest pole weight. Polynomial reductions use the stated auxiliary weights, while local adic or monomial filtrations use least order. At the nodes in Appendix~\ref{app:333}, the filtration is by total degree of Laurent coefficients in a regular differential frame.

We use the normal forms and the construction of the minimal models given in \cite[Theorems~1--2 and Sections~2--3]{Salomonsson} and \cite[Sections~8--10]{KS}. At a hypersurface point of multiplicity two, the Poincar\'e residue, which generates the dualising sheaf, pulls back under the point blow-up to the Poincar\'e residue of the strict transform: the ambient volume form and the equation both acquire the square of the exceptional parameter. Consequently the exceptional valuations so obtained over a rational double point are crepant. Eight distinct such primes over $E_8$ (respectively seven over $E_7$) exhaust the minimal resolution. After accounting for the surviving primes, Lemma~\ref{lem:divisorial} is the extension criterion.

\subsubsection{Regularity along the boundary}\label{sec:boundary-problem}
For the distinguished quasi-elliptic fibrations the horizontal cusp is part of the generic-fibre condition in \eqref{eq:relative-extension}. In the minimal models the vertical tests can be made on the finite half-fibre and, when necessary, on the reciprocal half-fibre. For either hyperbolic conductrix, the short branch is the unique component of the support on which the positive part of $B$ has positive intersection. This explains why the valuation along the short branch often controls the entire compactification. The negative chain is treated either by normalisation, or by a contraction and a finite algebra containing the associated graded algebra.

In three strata the ramification index and residue degree at one boundary valuation multiply to the field degree; Lemma~\ref{lem:normalisation-criterion} then recovers the whole algebra. In the other two, the associated graded algebra is controlled by embedding it in finite modules, obtained from Zariski chambers of a normalisation of the distinguished divisor on the contracted model or of a weighted projective blow-up of the normalised branches of the boundary divisor. The argument uses sections on the three rays of the two chambers. The local geometry and the construction of global tensors are described in Appendix~\ref{app:enriques-local}. The inclusion of the associated graded algebra in these finite modules suffices by Lemma~\ref{lem:uppermodule}.

The boundary components are listed below; $1+8$ and $1+7$ count the surviving terminal curve and the crepant resolution curves. ``Included'' means that the reciprocal end belongs to the affine model.
\[
\begin{array}{l|c|c|c}
\text{case}&\text{finite fibre}&\text{reciprocal charts}&\text{horizontal}\\\hline
T_{2,3,7}\ \text{classical}&1+8&E&C_{\mathrm{cusp}}\\
T_{2,3,7}\ \text{supersingular}&1+8&\text{included}&C_{\mathrm{cusp}}\\
T_{2,4,5}\ \text{supersingular}&1+7&\text{included}&C_{\mathrm{cusp}}\\
T_{2,4,5}\ \text{classical},\ a=0&1+7&E_0+C_{\mathrm{rec}}&C_{\mathrm{cusp}}\\
T_{2,4,5}\ \text{classical},\ a\ne0&1+7&E_0&C_{\mathrm{cusp}}
\end{array}
\]

\subsection{Finite normalisation in the hyperbolic cases}\label{sec:fg237}

In both $T_{2,3,7}$ families and the generic classical $T_{2,4,5}$ case, a single boundary valuation recovers the full finite extension. The coordinate calculations establishing the affine opens, global tensors and initial forms are given in Appendix~\ref{app:enriques-local}.

\subsubsection{Type \texorpdfstring{$T_{2,3,7}$}{T(2,3,7)}}\label{sec:models237}

\paragraph{Classical case.}
Use the equation
\[
 Y_c^2=T_cX_c^4+aT_c^5X_c+T_c^3(1+T_c)^4,\qquad a\ne0,
\]
and put
\begin{align*}
 e&=dT_c/T_c,&s&=T_c^{-1},&u_c&=X_c/T_c^2,&y_c&=Y_c/T_c^4,\\
 H&=(T_c+X_c^2)/T_c^3,&W&=X_cY_c/T_c^5+X_c^2/T_c^4+T_c^{-3},\\
 Q_c&=dy_c/e,&P_c&=dW/e.
\end{align*}
Use $u=u_c$, $y=y_c$. The six scalar relations, obtained by substituting the defining equation, are
\begin{align*}
u^2&=sH+s^3,&y^2&=sH^2+asu+s,&uy&=sW+s^2H,\\
uW&=(H+s^2)y+suH,&yW&=uH^2+sHy+u+asH+as^3,\\
W^2&=H^3+(au+1)(H+s^2).
\end{align*}
In particular $C_0=k[s,H,u,y,W]$ is spanned over $k[s,H]$ by $1,u,y,W$.
We identify the affine complement and compute the valuation along the short branch $p_1$.

\begin{lemma}\label{loc:237cl}
The open $S\setminus(\Supp F\cup C_{\mathrm{cusp}})$, for the affine-$E_8$ half-fibre $F$ and the cusp curve $C_{\mathrm{cusp}}$, is $\operatorname{Spec}C_0$.
\end{lemma}
See Subsection~\ref{sec:enr-local-237cl} for the proof; the common regularity proof is Lemma~\ref{lem:237-anchor-globality}.

\paragraph{Affine integrality and the degree bound.}
Differentiating the scalar definitions gives $ds=se$, $du=(H^2+au+1)e/a$, and $dH=(H+s^2)e$. Hence $e,dy,dW$ generate the cotangent module on the affine open in Lemma~\ref{loc:237cl}. Every global ratio lies in $C_0[Q_c,P_c]$; its fraction field is $k(S)(Q_c)$, since $Q_c$ is a transverse coordinate on the generic projective cotangent fibre over $k(S)$. Differentiating $uy=sW+s^2H$ gives
\[
 (H^2+1)y=auQ_c+as(P_c+s^3).
\]
Put $J_0=H^2+1$. Squaring this identity and using $u^2=sH+s^3$, $y^2=s(J_0+au)$, and cancelling $s$ gives
\[
 J_0^3+auJ_0^2=a^2\big((H+s^2)Q_c^2+s(P_c+s^3)^2\big).
\]
Squaring once more yields
\begin{equation}\label{eq:237cl-monic}
 J_0^6+a^2(sH+s^3)J_0^4
 +a^4\big((H+s^2)^2Q_c^4+s^2(P_c+s^3)^4\big)=0.
\end{equation}
This is monic of degree twelve in $H$. The scalar square relations for $u,y,W$ then prove that $C_0[Q_c,P_c]$ is integral over $k[s,Q_c,P_c]$. In the function field the first squared identity determines $u$ from $H,s,Q_c,P_c$, by division by $aJ_0^2$; the differential identity determines $y$ by division by $J_0$; and $W=(uy+s^2H)/s$. All denominators are nonzero in the function field. Thus
\[
 [k(S)(Q_c):k(s,Q_c,P_c)]\leq12.
\]
In particular the three ratios $s,Q_c,P_c$ are algebraically independent, since the field on the left has transcendence degree three.

\paragraph{The boundary residue calculation.}
The local computation in Subsection~\ref{sec:enr-local-237cl-res} gives a weight-one pole variable $x_0$ and independent scalar and cotangent residues $\chi,\omega$ with
\[
 v(e)=4,\qquad \operatorname{in}(s)\sim\operatorname{in}(x_0)^6,\quad
 \operatorname{in}(Q_c)\sim\operatorname{in}(x_0)^{14}\chi^2,\quad
 \operatorname{in}(P_c)\sim\operatorname{in}(x_0)^{14}\omega.
\]
Here $\sim$ denotes equality up to a nonzero constant. The two distinct directions come from a regular cotangent frame at the prime $p_1$.

\paragraph{Supersingular case.}
For the supersingular surface the affine model is
\[
 z_s^2+s^7+T_s+sT_s^4=0,\qquad e=ds,
\]
and the ratios are
\[
 H=s^3+T_s^2,\qquad J_c=HT_s+sz_s,\qquad Q_c=dz_s/e,\qquad P_c=sQ_c+J_c^2.
\]

The reciprocal affine chart and its complement (the finite half-fibre and the cusp) are identified in Subsection~\ref{sec:enr-local-237ss}, which also gives the same initial formulas at $p_1$. Regularity of the tensors in both families will follow from Lemma~\ref{lem:237-anchor-globality}. Only the affine degree bound remains to be checked.

\paragraph{Affine integrality and the degree bound.}
Write $u=s$, $T=T_s$, $z=z_s$, $J=J_c$ and
\[
 C=k[u,T,z]/(z^2+u^7+T+uT^4).
\]
The $T$-partial derivative of the equation is one, so $du,dz$ generate the cotangent module on this affine open. Every global ratio lies in $C[Q_c]$; its fraction field is $k(S)(Q_c)$. Directly from the equation,
\[
 J^2=(HT+uz)^2=H^3+u^2T,
 \qquad H=u^3+T^2.
\]
Since $P_c=uQ_c+J^2$, we obtain the monic equation
\begin{equation}\label{eq:237ss-monic}
 (u^3+T^2)^3+u^2T+P_c+uQ_c=0
\end{equation}
of degree six in $T$. The original monic equation for $z$ shows that $C[Q_c]$ is integral over $k[u,Q_c,P_c]$ and that
\[
 [k(S)(Q_c):k(u,Q_c,P_c)]\leq 6\cdot 2=12.
\]
Again the three ratios are algebraically independent by transcendence degree.

It remains to verify the regularity of the tensors used in the finite normalisation.

\begin{lemma}\label{lem:237-anchor-globality}
In both models the tensors $e,e^3s^2,e^7Q_c^2,e^7P_c^2$ are global.
\end{lemma}
\begin{proof}
The affine identifications in Subsections~\ref{sec:enr-local-237cl} and~\ref{sec:enr-local-237ss} show that the scalar functions used below are regular on $U=S\setminus\Supp(B)$ and compute $\operatorname{div}_S(e)=B$ by the terminal order table of Subsection~\ref{sec:full-e8-primes}. The calculations there give $w_{p_1}(s)=6$ and $w_{p_1}(y)=w_{p_1}(W)=10$ in the classical case, respectively $w_{p_1}(z)=w_{p_1}(J_c)=10$ in the supersingular case. Lemma~\ref{lem:boundary-comparison} gives the scalar tensor $e^3s^2$. For any such scalar function $f$ with $w_{p_1}(f)\leq10$, the same lemma and Proposition~\ref{prop:zariski} give
\[
 \bigl(2\lceil\lfloor10P_C/P_{p_1}\rfloor/2\rceil\bigr)_C
 =(22,10,14,8,18,16,12,10,6,4)\leq (5B_C/2)_C.
\]
Consequently $e^5(df)^2$ is global. In the classical case this proves the two transverse assertions, with $f=y,W$. In the supersingular case differentiate $J_c=HT_s+sz_s$, using $dH=s^2e$, $dT_s=H^2e$, and $J_c^2=H^3+s^2T_s$. It follows that $eP_c=dJ_c+z_se$. Thus
\[
 e^7Q_c^2=e^5(dz_s)^2,\qquad e^7P_c^2=e^5(dJ_c)^2+e^7z_s^2.
\]
The first terms are global by the differential bound and the last by the scalar bound.
\end{proof}

\begin{proposition}\label{prop:fg237}
Let $S$ be a classical or supersingular Enriques surface of conductrix type $T_{2,3,7}$. Then $R(S)$ is finitely generated.
\end{proposition}
\begin{proof}
Put $P_0=k[e,e^3s^2,e^7Q_c^2,e^7P_c^2]$ and $K=\operatorname{Frac}P_0$.
All four tensors are global by Lemma~\ref{lem:237-anchor-globality}. Put $\varepsilon=\operatorname{res}_v(e x_0^4)$ for the Gauss valuation $v$ at $p_1$. The three positive-degree tensors other than $e$ have value zero and residues, up to nonzero constants,
\[
 \varepsilon^3,\quad \varepsilon^7\chi^4,\quad \varepsilon^7\omega^2.
\]
The computations in Subsections~\ref{sec:enr-local-237cl-res} and~\ref{sec:enr-local-237ss} identify the full residue field as $k(\varepsilon,\chi,\omega)$ in both cases. These variables are independent. The three displayed monomials are independent as their exponent matrix has determinant $24$. The residue-field extension is
\[
 k(\varepsilon,\chi,\omega)/k(\varepsilon^3,\varepsilon^7\chi^4,\varepsilon^7\omega^2).
\]
Adjoining $\varepsilon$ has degree three, by irreducibility of $X^3-\varepsilon^3$ over the rational field on the three displayed generators (use the valuation of its first generator). The intermediate field is $k(\varepsilon,\chi^4,\omega^2)$, over which the remaining purely inseparable degree is eight. Thus $P_0$ is polynomial, and the observations following Lemma~\ref{lem:normalisation-criterion} give $r_v=4$ and $f_v=24$.

In either case the preceding affine integrality statement implies that $R(S)[e^{-1}]$ is integral over $P_0[e^{-1}]$: the three ratios $s,Q_c,P_c$ are integral over $k[s^2,Q_c^2,P_c^2]$, and $P_0[e^{-1}]=k[e,e^{-1},s^2,Q_c^2,P_c^2]$. The rational symmetric field is $L=k(S)(Q_c)(e)$, and adjoining the independent variable $e$ preserves the affine degree bound. Squaring the three independent ratios contributes a factor of eight, so
\[
 96=4\cdot24\leq r_vf_v\leq[L:K]
 \leq12\cdot 8=96.
\]
The criterion gives the asserted normalisation and rank.
\end{proof}

\subsubsection{Generic classical \texorpdfstring{$T_{2,4,5}$}{T(2,4,5)}}\label{sec:fg245gen}

In this case four tensors again suffice for normalisation. We use the following local notation. Let $a,b\ne0$, $c^2=a/b$, and use
\[
 z_s^2+bz_s=tx^4+ax+t^3+t^{-1},\qquad e=dt/t.
\]
Let $F_0$ be the finite half-fibre, and $C_{\mathrm{cusp}}$ the cuspidal curve, with the markings of Subsection~\ref{sec:enr-local-classic245}. The affine scalar algebra is $C_0=k[t,p,v,w,d_0]$, with $p=tx$, $v=tx^2$, $w=tz_s$, $d_0=txz_s$. Set
\begin{align*}
 C_c&=v+t^2,&D_c&=d_0+tC_c+cw,&F&=C_c+c^2t,\\
 p_0&=p+ct,&\mathcal K_c&=F^2/b+tp_0,&q&=dp/e,\\
 q_0&=q+ct+(D_c+c^2 F)/b+c^4 w/b^2,&Z_c&=Fq_0+t\mathcal K_c,\\
 P_{\rm new}&=dD_c/e,&S_2&=P_{\rm new}^2+bt^3q.
\end{align*}
Put $\mathcal B=C_0[q_0,P_{\rm new}]=C_0[q,P_{\rm new}]$.

The following properties describe the affine algebra and its boundary.

\begin{lemma}\label{lem:gen245-chart}
In the generic case the affine complement of $C_{\mathrm{cusp}}$ in $S^*=S\setminus\Supp(F_0)$ has scalar algebra $C_0$ above. Every global ratio lies in $\mathcal B$; a polynomial in $q,P_{\rm new}$ over $C_0$ of total degree at most $n$ gives a regular tensor on $S^*$ if its horizontal pole is at most $2n$. The expressions in Subsection~\ref{sec:enr-local-gen-chart} will be used to test the four tensors directly.
\end{lemma}
The classical boundary charts common to both $T_{2,4,5}$ parameter strata are established in Subsection~\ref{sec:enr-local-classic245}. In particular the reciprocal half-fibre is irreducible in the present case, and the relative ampleness of the cusp line bundle gives the affine open.

This is proved in Subsection~\ref{sec:enr-local-gen-chart}, using normality.

The quintic tensor is constructed using the initial forms at $p_1$.

\begin{lemma}\label{lem:gen245-first}
Define the quintic directly by
\begin{equation}\label{eq:gen245-quintic}
 \gamma_5=q_0^5+\frac{F\mathcal K_c}{b^2}\left(\frac{F\mathcal K_c}{b}+q_0p_0\right)^2.
\end{equation}
It belongs to $C_0[q_0]$ and is monic of degree five in $q_0$. At the prime $p_1$, $v(e)=2$, and there are independent degree-zero residues $s,\Lambda$ such that, with $H=t+x^2$ and $H_{\rm in}=\operatorname{in}_v(H)$,
\begin{align*}
 \operatorname{in}(t)&=b^{-2}H_{\rm in}^4,&
 \operatorname{in}(\gamma_5)&=b^{-25}H_{\rm in}^{38}G(s,\Lambda),\\
 \operatorname{in}(S_2)&=b^{-10}H_{\rm in}^{18}C(s,\Lambda),
\end{align*}
where
\begin{align*}
 G(s,\Lambda)&=s^{14}+bs^8\Lambda+b^2s^2\Lambda^2,\\
 C(s,\Lambda)&=\Lambda^2+b\Lambda+f(s),\\
 f(s)&=bs^3+(c^8/b^2)s^4+c^4s^2+c^{12}/b^2+c^6+bc^3+b^2.
\end{align*}
\end{lemma}
Subsection~\ref{sec:enr-local-gen-initials} proves the initial-form assertion; the monicity follows at once from the defining formula.

We next establish integrality over the three ratios.

\begin{lemma}\label{lem:gen245-integral}
The algebra $\mathcal B$ is integral over $A=k[t,\gamma_5,S_2]$, and
\[
 [k(S)(q_0):k(t,\gamma_5,S_2)]\leq112.
\]
\end{lemma}
The proof is given in Subsection~\ref{sec:enr-local-gen-integral}, including regularity over the reciprocal fibre.

The residue field calculation uses the two polynomials appearing in the initial forms.

\begin{lemma}\label{lem:gen245-residual}
For the polynomials $G,C$ of Lemma~\ref{lem:gen245-first}, $k[s,\Lambda]$ is free of rank $28$ over $k[G,C]$, and $[k(s,\Lambda):k(G,C)]=28$.
\end{lemma}
\begin{proof}
Assign the auxiliary weights $1,2$ to $s,\Lambda$. The highest-weight forms of $G,C$ are $s^{14}$ and $\Lambda^2+(c^8/b^2)s^4$. Over the polynomial ring generated by these two independent forms the monomials $s^i\Lambda^j$ ($0\leq i<14$, $0\leq j<2$) form a free basis: first reduce the monic relation for $s^{14}$, then that for $\Lambda^2$, or adjoin the two monic roots successively. By induction on the highest weight the same monomials span over $k[G,C]$: express the highest form, subtract the corresponding expression in $G,C$, and descend in the nonnegative weights. The basis is independent because the highest parts of a putative relation give a nonzero relation over the two independent highest forms, which is impossible. In particular $G,C$ are independent, and passing to fraction fields gives the degree $14\cdot2=28$. This field extension is separable: the Jacobian determinant of $(G,C)$ with respect to $(s,\Lambda)$ is $b^2s^{10}\ne0$.
\end{proof}

\begin{proposition}\label{prop:fg245gen}
Let $S$ be a generic classical Enriques surface of conductrix type $T_{2,4,5}$. Then $R(S)$ is finitely generated.
\end{proposition}
\begin{proof}
Put $P_0=k[e,e^2t,e^{19}\gamma_5,e^9 S_2]$ and $K=\operatorname{Frac}P_0$.
Subsection~\ref{sec:enr-local-gen-global} verifies regularity using the affine chart, the common boundary comparison and the exact values at $p_1$.

For the Gauss valuation $v$ at $p_1$, set $\varepsilon=\operatorname{res}_v(eH^2)$. The three tensors other than $e$ have value zero and residues, up to nonzero constants,
\[
 \varepsilon^2,\qquad \varepsilon^{19}G(s,\Lambda),\qquad \varepsilon^9 C(s,\Lambda).
\]
By Subsection~\ref{sec:enr-local-gen-initials}, the full residue field is $k(\varepsilon,s,\Lambda)$, because $\Lambda$ differs from the cotangent residue $\chi$ by a function of $s$. The three variables are independent. By Lemma~\ref{lem:gen245-residual}, the displayed three residues are also independent. Adjoining $\varepsilon$ to their field has purely inseparable degree two, as its square is the first of these three independent generators. The resulting field is $k(\varepsilon,G,C)$, over which the degree is $28$ by the lemma and the independence of $\varepsilon$. The residue degree is therefore
\[
 f_v=[k(\varepsilon,s,\Lambda):k(\varepsilon^2,\varepsilon^{19}G,\varepsilon^9 C)]
 =2\cdot28=56.
\] The independent residues prove that $P_0$ is polynomial. Since $v(e)=2$, the ramification index is two. The upper bound of Lemma~\ref{lem:gen245-integral}, unchanged by adjoining the independent variable $e$, gives
\[
 112=2\cdot56\leq r_vf_v\leq[L:K]\leq112.
\]
Every global ratio lies in $\mathcal B$ by Lemma~\ref{lem:gen245-chart}. The integrality of $\mathcal B$ over $k[t,\gamma_5,S_2]$ gives the localisation hypothesis over $P_0[e^{-1}]$. Lemma~\ref{lem:normalisation-criterion} therefore proves the result.
\end{proof}

\subsubsection{Comparison of the normalisations}
The affine field-degree bounds and the ramification and residue degrees are as follows. The bounds for $T_{2,3,7}$ include the squaring of the three ratios:
\[
\begin{array}{l|r|r|r|r}
\text{type}&\text{degree bound}&r_v&f_v&\text{field degree}\\\hline
T_{2,3,7}\ (\text{both})&96&4&24&96\\
T_{2,4,5}\ (\text{generic classical})&112&2&56&112
\end{array}
\]
In each case the field degree equals the ramification-residue product, so the normalisation has a unique prime over the degree-one boundary.

\subsection{Zariski decompositions and affine modifications}\label{sec:fg245ss}

The remaining $T_{2,4,5}$ cases use the same two-chamber section-algebra argument, on different geometric models of the symbols. For the supersingular case we use the normalised distinguished divisor over the contracted Enriques surface. For the special classical case we use the blow-up of a weighted projective plane associated with the two branch restrictions of an affine modification. In both cases the effective cone has a boundary ray of the nef cone and a ray spanned by a negative curve. The common $E_7$ resolution is in Subsection~\ref{sec:enr-local-e7}, and the individual scalar and cotangent charts are given in Subsection~\ref{sec:enr-local-atlas245}.

\begin{lemma}\label{lem:two-chamber}
Let $\mathcal B$ be a bigraded domain contained in a finitely generated field over $k$. Suppose that for a finite-index sublattice $\Lambda$ of its degree lattice there is an injective graded homomorphism from $\bigoplus_{\lambda\in\Lambda}\mathcal B_\lambda$ into the multisection algebra of additive Cartier divisors $D_\lambda$ on a normal projective surface $W$. Suppose the degrees with nonzero sections lie in two rational cones spanned respectively by rays $(r_0,r_1)$ and $(r_1,r_2)$. Let $A\subseteq\mathcal B$ be a finitely generated subalgebra containing base-point-free systems of positive multiples of $D_{r_0},D_{r_1}$, and a section of a positive multiple of $D_{r_2}$ with divisor $cC$, where $c>0$, $C$ is an integral $\mathbb Q$-Cartier curve, $C^2<0$, and $D_{r_1}\cdot C=0$. The systems and the section are taken in the indicated degrees on the sublattice; in particular the classes along the rays are understood up to positive rational multiples. Then $\mathcal B$ is finite over $A$.
\end{lemma}
\begin{proof}
Raise a nonzero homogeneous element to a sufficiently divisible power so that its degree lies in the sublattice and is a nonnegative integral combination of the chosen ray degrees. In the first cone, the products of the two systems generate the corresponding line bundle. Let $V\subseteq H^0(W,L)$ be this base-point-free system, with associated morphism $\phi:W\to\PP(V)$. Then $L=\phi^*\OO(1)$, and the projection formula gives
\[
 \bigoplus_{q\geq0}H^0(W,L^q)
 =\bigoplus_{q\geq0}H^0\bigl(\PP(V),
       \phi_*\OO_W\otimes\OO(q)\bigr).
\]
The sheaf $\phi_*\OO_W$ is coherent by properness. Serre's theorem makes this graded module finite over $\Sym V$, hence over its image, the algebra generated by $V$. Thus the power of the element is integral over $A$.

In the second cone its effective divisor contains the prescribed multiple of $cC$: intersect with $C$, using $C^2<0$, orthogonality of the other class, and nonnegative intersections with every other prime. Dividing by the appropriate power of the section with divisor $cC$ yields a regular section of a multiple of the ray-$r_1$ bundle. The preceding section-ring argument applies to that section (in the rational multisection algebra), and hence to the original element. Integral elements form a ring, so $\mathcal B$ is integral over $A$. Finiteness of integral closure in the ambient finitely generated field (Section~\ref{sec:preliminaries}) gives the claim.
\end{proof}

\subsubsection{Supersingular \texorpdfstring{$T_{2,4,5}$}{T(2,4,5)}}

Use the reciprocal affine equation $z_s^2+bz_s+y^7+aT_s+yT_s^4=0$, $b\ne0$, and $e=dy$. Put $c=a/b$ and choose $d^2=c^3$. Set
\begin{align*}
 C_s&=y^3+T_s^2,&D_s&=yz_s+T_sC_s,&W_s&=T_sz_s+y^2C_s,\\
 E_s&=C_s+cy,&K&=C_s^2+byT_s+cyC_s,&L&=C_sz_s+by^3+cT_sC_s,\\
 z'&=z_s+cT_s,&D'&=D_s+dT_s,&W'&=W_s+cC_s+dy^2.
\end{align*}
Write $\zeta$ for the transverse variable and $m=n-2j$ for the degree in the conductrix line. We represent a section of the saturated line by $e^m f$ and use the determinant trivialisation $dy\wedge dT_s=b\omega$ to write its degree-$j$ symbol as $e^m f\zeta^j$. Here $\omega$ is the nowhere vanishing two-form of Subsection~\ref{sec:enr-local-ss-model}.

\begin{lemma}\label{loc:ss245model}
The displayed affine ring is the coordinate ring of the complement of $\Supp(B)$ on the supersingular surface. The section ring $R_B$ is given by polynomial coefficients on the affine open with the bound $w_p\leq2m$ at $p_1$. The scalar initials at $p_1$ of $y,E_s,T_s,z',D',W',K,L$ are nonzero multiples of
\[
x^4,x^5,x^6,x^7,x^7\chi,x^9\chi,x^9\chi^2,x^{11}\chi^2.
\]
The weight-one initial $x$ and the residue coordinate $\chi$ are algebraically independent in the fraction field of the associated graded ring. The residual scheme is supported at the point $S_2=d$ in the chart at $q_3$, with completed ideal $(\tau_f^2,(S_2+d)^2)$. At the prime $p_1$ the reduced equation is $S_2^2+V+ab^{-3}V^2=0$, and the residue coordinate is $\chi=S_2/V$. The tame cyclic cover of the complement of the contraction of the $A_8$ chain, trivialising $K^2e^9$, extends at the contracted point to a regular local surface with parameters $U_c,Y_c$. If $h$ denotes the normalisation of $Ke^5$, then $h^2$ is the normalised $e$, $h^9=K^{-1}$, $U_c=Lh^{11}$, $Y_c=D_sh^7$. The normalised coefficient derivation $\delta$ satisfies
\[
\delta(U_c)=bvsL_6,\qquad E_s s^3=h\delta(Y_c)+bvs^2Y_c,
\quad s=h^2,\ v=yh^4,\ L_6=Lh^{12}.
\]
The functional obtained by wedging with the normalised conductrix line is $b\delta$ after trivialising the volume; it extends regularly across the contracted point. Its image ideal is generated by the images of the two regular parameters. The filtration-degree-$j$ source, after normalisation, belongs to the $j$-th power of this ideal.
\end{lemma}
We postpone the proof to Subsection~\ref{sec:enr-local-ss-model}.

\begin{lemma}\label{lem:ss245-lift}
For the supersingular surface there is a smooth tame stack $\mathcal Y$ with projective coarse space, obtained from the contraction of the $A_8$ chain, with a saturated inclusion $\mathcal L\to\mathcal E=\Omega^1_{\mathcal Y}$, $\det\mathcal E\simeq\OO_{\mathcal Y}$. The line $\mathcal L^9$ descends to an ample line bundle. Write $D_0=\Bl_{\mathfrak a}\mathcal Y\subset\PP(\mathcal E)$ for the distinguished divisor, and $E_{\mathfrak a}$ for its exceptional Cartier divisor. On the normalisation $W$ of $D_0$, put $L=\mu^*\mathcal L$, and let $C,E$ denote the strict transform of the short branch and the weighted exceptional curve. Then
\[
 L\sim 2C+10E,\qquad (C^2,C\cdot E,E^2)=\tfrac1{81}(-7,5,-1),\qquad E_{\mathfrak a}|_W=18E.
\]
Here the last notation means pullback to the normalisation. The symbol algebra of $R(S)$ embeds, compatibly with the two gradings, into
\[
 \mathcal B=\bigoplus_{m,j\ge0}H^0(W, mL-18jE),\qquad n=m+2j.
\]
The section $E_s^2e^5$ defines a section of $5\mathcal L-2E_{\mathfrak a}$ on $D_0$ whose pullback does not vanish generically on $C$; the section $e^9$ defines a section of $9\mathcal L-5E_{\mathfrak a}$ on $D_0$ whose pullback has divisor $18C$. Every section on $D_0$ of $r(5\mathcal L-2E_{\mathfrak a})$, for $r\ge1$, has a sufficiently high Frobenius power which is a highest symbol on $S$. The indicated section of $9\mathcal L-5E_{\mathfrak a}$ also has such a power. Every section of $\mathcal L^m$ on $\mathcal Y$ is a section of a power of the saturated invertible subsheaf on $S$.
\end{lemma}

The construction, the local ideal-membership tests and the extension across the contracted chain are proved in Subsections~\ref{sec:enr-local-ss-model}--\ref{sec:enr-local-ss-anchors}. As usual we use additive notation for the indicated invertible sheaves, and pull $\mathcal L$ back to $D_0$ when writing its divisor classes.

\begin{proposition}\label{prop:fg245ss}
The supersingular ring of type $T_{2,4,5}$ is finitely generated.
\end{proposition}
\begin{proof}
Use Lemma~\ref{lem:ss245-lift}. In the relevant two-dimensional plane the class of a symbol is
\[
 D(m,j)=mL-18jE\sim 2mC+(10m-18j)E.
\]
Set $H=D(5,2)=10C+14E$. The intersection numbers give
\[
 D(m,j)\cdot C=(4m-10j)/9,\qquad D(m,j)\cdot E=2j/9.
\]
Thus $H$ is nef and big, with only null curve $C$: any other curve orthogonal to $H$ must either be $E$ (which is not null), or be disjoint from both $C,E$, hence orthogonal to $L$. This is impossible because $L$ is pulled back from an ample rational class and $E$ is the only contracted curve. In particular $H\cdot E>0$, so an effective symbol class necessarily satisfies $10m-18j\ge0$. Conversely, when $m,j\ge0$ and $5m\ge9j$, the displayed class is an effective rational combination of $C,E$. These inequalities describe the effective cone in the $(m,j)$-plane.

The nef chamber is $2m\ge5j$; all intersections with curves other than $C,E$ are nonnegative because their coefficients are nonnegative. In the second chamber $9j/5\le m\le5j/2$, the decomposition is
\[
 D(m,j)\sim_{\mathbb Q}\frac{5m-9j}{7}H+\frac{9(10j-4m)}7 C.
\]
The first term is nef, and the second has negative-definite support and is orthogonal to the first. The chamber rays are therefore $(m,j)=(1,0),(5,2),(9,5)$, the last having divisor $18C$.

The line $H_0=5\mathcal L-2E_{\mathfrak a}$ on $D_0$ pulls back to $H$. After taking ninth powers it descends to the coarse surface of $D_0$; that line is big and nef because these properties can be tested after finite surjective pullback to the coarse normalisation. Its null locus with reduced structure is the image of $C$, an integral projective curve. The section $E_s^2e^5$ of $H_0$, raised to the ninth power, is nonzero on that curve and has degree zero there. A nonzero section of a degree-zero line bundle on an integral proper curve is nowhere vanishing, also for a singular curve. Keel's criterion \cite[Theorem~0.2]{Keel99} therefore makes $H_0$ semiample. Choose finitely many sections of a common multiple of $H_0$ which generate it. Lemma~\ref{lem:ss245-lift} lifts sufficiently high common Frobenius powers of this system. Their pullbacks are still a base-point-free system of some multiple of $H$ on $W$. Similarly, a sufficiently divisible power of $\mathcal L$ is generated by finitely many sections of powers of the saturated invertible subsheaf on $\mathcal Y$, giving a base-point-free linear system on $W$ of a multiple of $L$. Finally a positive power of the section of $18C$ comes from a symbol, by the same lemma.

Let $P_0$ be the subalgebra generated by these finitely many symbols. On a sufficiently divisible sublattice the line bundles on $W$ descend to its normal projective coarse surface; its rational intersection numbers are scaled by the same positive factor in the above chamber calculation. The containing algebra $\mathcal B$ embeds by rational trivialisations in $k(S)(u,v)$, with independent grading variables. Lemma~\ref{lem:two-chamber} applies to the three rays and their systems just constructed, so $\mathcal B$ is a finite $P_0$-module. The symbol ring is a $P_0$-submodule. Lemma~\ref{lem:uppermodule} proves finite generation of $R(S)$.
\end{proof}

\subsubsection{Special classical \texorpdfstring{$T_{2,4,5}$}{T(2,4,5)}}\label{sec:fg245sp}

We now use a modification filtration instead of the conductrix filtration. The same classical minimal-model charts as in Subsection~\ref{sec:enr-local-classic245} apply, but the reciprocal half-fibre now has two components.

In the special classical case the scalar equation, after inverting $t$, is
\[
 z_s^2+bz_s=tx^4+t^3+t^{-1},\qquad b\ne0,
 \qquad e=dt/t,\quad q=dx/e.
\]
Use the following scalar polynomials and cotangent ratios (all letters in the display are local to this section):
\begin{align*}
 H&=t+x^2,& K_0&=H^2+bx,& J_0&=z_s+xH,\\
 P_c&=tH,& Q_c&=P_c+1,&U&=tx,&Y_c&=tz_s,\\
 d_0&=txz_s,& D_c&=d_0+tP_c,& A_c&=t^2K_0,\\
 W&=P_cU+tY_c,&L&=P_cY_c+bt^3,\\
 V&=q+(xJ_0+H^2+1)/b,&G&=Q_cV+x+A_c/b,&T_c&=tV,\\
 M&=Q_cT_c=tG+U+tA_c/b,&N&=GM,&Z_c&=tG^2.
\end{align*}
Put $C_0=k[t,P_c,U,Y_c,d_0]$, $I=(t,U,Y_c)C_0$ and
\[
 C_G=\bigoplus_{a\geq0}t^a C_0G^{2a}\ \oplus\ \bigoplus_{a\geq0}t^a I G^{2a+1}.
\]
This is a ring, since $I^2\subset tC_0$, as follows from the scalar multiplication identities. The modification ideal is $J=(Q_c,M,z_s M,N)C_G$, and $L_h=Q_c^{-h}J^h$. The relevant filtration in degree $n$ is $V_{n,h}=\{f\in L_h:e^nf\in R_n(S)\}$. The affine modification \cite{KZ99} $\bigcup_{h\ge0}L_h=C_G[J/Q_c]$ is the $Q_c$-chart of the blow-up of $J$ in $\operatorname{Spec} C_G$. A bar denotes reduction of a numerator modulo $Q_c$, and its pullbacks to the two normalised branches are the \emph{branch restrictions}.

\begin{lemma}\label{lem:sp245-trace}
Suppose the parameters at $p_1$ are $H^{-1},J_0/H$, with $w_p(H)=w_p(J_0)=w_p(K_0)=1$ and initial relations
\[
 \operatorname{in}(t)=b^{-2}H_{\rm in}^4,\qquad
 \operatorname{in}(K_0)=J_{\rm in}^2/H_{\rm in},
\]
where $H_{\rm in}=\operatorname{in}_{p_1}(H)$ and $J_{\rm in}=\operatorname{in}_{p_1}(J_0)$ are algebraically independent. Suppose further that $w_p(G)=7$ and its initial is transcendental over the scalar initial field. Then the compactification of $C_G$ weighted by $w_p$ is finite over the weighted polynomial ring described below, and reduction induces an injection
\[
 C_G/Q_c C_G\longrightarrow k[s,r]\oplus k[s,r].
\]
In each branch $t=s^2$, $U=s^3+s$, $z_s=0$ or $b$, and $r=sG$. A numerator of pole weight at most $N_0$ has monomials in the branch restrictions $s^d r^g$ satisfying $9d+45g\leq 5N_0$. Moreover $(J^h:Q_c)=J^{h-1}$ for every $h\geq1$.
\end{lemma}
\begin{proof}
The scalar multiplication relations and the ideal calculations in Subsection~\ref{sec:enr-local-sp-colon} give the free basis $1,U,Y_c,d_0$ over $k[t,P_c]$, $I^2\subseteq tC_0$ and $I\cap Q_cC_0=Q_cI$. They also prove the colon equality required in the statement.

The finite scalar morphism is $\operatorname{Spec}C_0\to\operatorname{Spec}k[t,A_c]$. Indeed $A_c=P_c^2+btU$ and $U^2=t(P_c+t^2)$ give the monic equation
\[
 P_c^4+b^2t^3P_c+A_c^2+b^2t^5=0.
\]
Finiteness of $C_0$ over $k[t,P_c]$ proves integrality. In the fraction field $U$ is determined by $P_c,t,A_c$ and $Y_c$ satisfies a quadratic, with $d_0=UY_c/t$. The degree is at most eight. Put $Z_c=tG^2$. The relative algebra $C_G$ is generated over $C_0[Z_c]$ by $tG,UG,Y_cG$; their squares are $tZ_c,(P_c+t^2)Z_c,(Q_c^2+bY_c)Z_c$. Hence it is finite over $k[t,A_c,Z_c]$ and the function-field degree is at most sixteen. In particular the three base generators are independent.

Write $\vartheta_0=H_{\rm in}/\sqrt b$, $s_0=J_{\rm in}/(bH_{\rm in})$, and $\rho_0=\operatorname{in}(G)/\vartheta_0^7$. The initials of $t,A_c,Z_c$ are nonzero multiples of $\vartheta_0^4,\vartheta_0^9s_0^2,\vartheta_0^{18}\rho_0^2$. The degree-zero residues of $A_c^4/t^9,Z_c/A_c^2$ generate the smaller residue field $k(s_0^8,\rho_0^2/s_0^4)$: the corresponding exponent vectors form a basis of the kernel of the weight vector $(4,9,18)$ on the Laurent monomial lattice. The full residue field is $k(s_0,\rho_0)$ by the parameters at $p_1$ and the independent cotangent residue. The degree is $8\cdot2=16$, while the restriction has value group $\mathbb Z$. Thus the field degree is exactly sixteen and the valuation at $p_1$ has a unique extension.

Let $u_*$ be an independent variable of weight one and define the weighted section ring
\[
 \mathcal C=\bigoplus_{N\geq0}u_*^N\{f\in C_G:w_p(f)\leq N\}.
\]
The polynomial base $\mathcal A=k[u_*,u_*^4t,u_*^9 A_c,u_*^{18}Z_c]$ is the intersection of $k[u_*^{\pm1},t,A_c,Z_c]$ with the monomial valuation ring assigning $v(u_*)=1$ and values $(-4,-9,-18)$ to $(t,A_c,Z_c)$. The restriction has a unique extension by the Gauss rule and the just established residue degree. Lemma~\ref{lem:finite-boundary} implies that $\mathcal C$ is a finite graded $\mathcal A$-module.

On $Q_c=0$, the free scalar basis over $k[t,P_c]$ maps injectively to the two branches just specified: its images are $(1,1)$, $(s^3+s,s^3+s)$, $(0,bs^2)$, and $(0,b(s^3+s))$. These are independent over $k[t]$, by separating the two components and then the even and odd powers of $s$. The coefficient-ideal injection just proved, and $r=sG$, extend this injection to the displayed direct sum defining $C_G$ (compare the independent $r$-powers). Each coefficient from $I$ vanishes at $s=0$ in both branches, so dividing a term with an odd power of $G$ by $s$ in the branch restriction yields a polynomial.
The two branches are the normalisations of the divisor $Q_c=0$ on the quasi-elliptic model: their base coordinate is $t=s^2$ and their transverse coordinate is $r=sG$. On either branch $A_c=1+b(s^5+s^3)$ and $Z_c=r^2$. For any $f\in C_G$ of pole at most $N$, the element $u_*^N f$ is integral over $\mathcal A$. Its image in each branch polynomial ring $k[u_*,s,r]$ is likewise integral over the image of $\mathcal A$. Use the monomial valuation of this rational field assigning $(u_*,s,r)$ the values $(5,-9,-45)$. On the images of the four base generators the values are nonnegative: they are $5,2,0,0$, respectively. A valuation ring is integrally closed, so the image of $u_*^N f$ has nonnegative value. The Gauss minimum rule gives $9d+45g\leq5N$ for each of its monomials in the branch restrictions $s^d r^g$. This proves the restriction bound.

\end{proof}

We now identify the algebra determined by regularity along the reciprocal fibre.

\begin{lemma}\label{lem:sp245-relative}
In the special case, put $C=k[t,t^{-1},x,z_s]/(z_s^2+bz_s+tx^4+t^3+t^{-1})$ and $q_x=dx/e$. Let $\mathcal O_{v_{E_0}}$ and $\mathcal O_{v_{C_{\mathrm{rec}}}}$ be the degree-zero cotangent Gauss valuation rings of the two reciprocal components. Then, inside $k(S)(q_x)$,
\[
 C[q_x]\cap\mathcal O_{v_{E_0}}\cap\mathcal O_{v_{C_{\mathrm{rec}}}}
 = C_G[J/Q_c]=\bigcup_{h\geq0}Q_c^{-h}J^h.
\]
In particular every global tensor ratio belongs to this algebra. Conversely a ratio in this algebra, of transverse degree at most $n/2$, with horizontal pole weight and pole weight at $p_1$ at most $2n$, gives a global tensor after multiplication by $e^n$.
The parameters and weights at $p_1$ satisfy the assumptions of Lemma~\ref{lem:sp245-trace}.
\end{lemma}
The proof occupies Subsection~\ref{sec:enr-local-sp-relative}.

The following global sections supply the two transverse degrees needed for the finite generation argument.

\begin{lemma}\label{lem:sp245-anchors}
There are $W_5,N_5\in J^5$ with reductions $\bar M^5,\bar N^5$ such that the six tensors
\[
 e,\quad e^2t,\quad e^9A_c^2,\quad e^9Z_c,\quad
 e^{19}W_5/Q_c^5,\quad e^{37}N_5/Q_c^5
\]
are global. The first four lie in modification stage zero.
\end{lemma}
\begin{proof}
The form $e$ is global by $\operatorname{div}_S(e)=B$. The explicit formulas in Subsection~\ref{sec:enr-local-sp-periodic} give $W_5,N_5\in J^5$, with the required reductions and pole bounds $w_p(W_5)\leq63$, $w_p(N_5)\leq99$.

To pass to global tensors, the finite compactification of Lemma~\ref{lem:sp245-trace} gives a uniform test. If $f\in C_G$ and $w_p(f)\le N_0$, then $u_*^{N_0}f$ is integral over $k[u_*,u_*^4t,u_*^9A_c,u_*^{18}Z_c]$. Extend the horizontal valuation by giving $u_*$ value $2/3$; its values on the other three generators are nonnegative because the horizontal weights of $t,A_c,Z_c$ are bounded by $0,4,12$. Extend minus the transverse degree by giving $u_*$ value $1/9$; its values are again nonnegative because the degrees of $t,A_c,Z_c$ are $0,0,2$. Integral closedness of the valuation rings gives $w_{C_{\mathrm{cusp}}}(f)\le2N_0/3$ and $\deg_q f\le N_0/9$. For $f\in J^h$ satisfying $w_p(f)\le N_0=2n+5h$ and $h\le n/2$, division by $Q_c^h$ therefore gives horizontal pole weight at most $4(n+h)/3\le2n$, transverse degree at most $(2n+5h)/9\le n/2$, and pole weight at $p_1$ at most $2n$. Here $w_{C_{\mathrm{cusp}}}(Q_c)=2$ and $w_p(Q_c)=5$. Lemma~\ref{lem:sp245-relative} proves global regularity. Apply this test to $(n,h,f)=(19,5,W_5),(37,5,N_5)$ and the three remaining stage-zero tensors $(2,0,t),(9,0,A_c^2),(9,0,Z_c)$; their required bounds at $p_1$ follow from Lemma~\ref{lem:sp245-trace} and Subsection~\ref{sec:enr-local-sp-periodic}.
\end{proof}

\begin{proposition}\label{prop:fg245sp}
The special classical ring of type $T_{2,4,5}$ is finitely generated.
\end{proposition}
\begin{proof}
Use the modification filtration $V_{n,h}$. Let $P_0$ be the subalgebra of the associated graded algebra for the modification filtration generated by the symbols of the six tensors of Lemma~\ref{lem:sp245-anchors}. The degree-zero part for the modification filtration is a submodule of the even part of $\mathcal C$, regraded by $u_*^2=e$, over the subalgebra generated by the four stage-zero tensors. It is finite over that subalgebra by Lemma~\ref{lem:sp245-trace}, since the two remaining generators $u_*$ and $u_*^9A_c$ of $\mathcal A$ have their squares in it.

For $h>0$, the branch restriction of a numerator in $J^h$, on either normalised branch, is divisible by $f_0^h$, and after division belongs to $(s,r)^h$. In fact on the two branches the nonzero generators have branch restrictions $(sf_0,sf_0)$, $(rf_0,rf_0)$ and $(0,bsf_0)$ by Subsection~\ref{sec:enr-local-sp-colon}, where $f_0=r+(s+1)^6+s/b$. Thus their quotients belong to $(s,r)$. By Lemma~\ref{lem:sp245-trace} the numerator's branch restriction has $(9,45)$-weighted degree at most $5(2n+5h)$; the weight of $f_0$ is $54$ (its unique highest term is $s^6$). Multiplication adds weighted degrees on each nonzero branch. Thus the divided branch restriction is a sum of monomials satisfying
\begin{equation}\label{eq:spcone}
 d+g\geq h,\qquad 9d+45g+29h\leq10n.
\end{equation}
In particular, $38h\leq10n$ if a branch restriction is nonzero.
The kernel of the branch restrictions on stage $h$ is stage $h-1$, by the injection and colon equality in Lemma~\ref{lem:sp245-trace}.
Since the filtration is exhaustive, it stabilises in each degree $n$ at or before stage $\lfloor10n/38\rfloor$.

The inequalities \eqref{eq:spcone} are the section conditions of a single weighted projective blow-up. Indeed let $Y_{\rm tr}=\operatorname{Proj} k[v,x,y]$, with weights $(1,9,45)$, put $H=\frac1{45}[\OO_{Y_{\rm tr}}(45)]$, and blow up the smooth point $[1:0:0]$ to obtain $W_{\rm tr}$. Use $H$ also for its pullback, and denote the exceptional curve by $E_{\rm tr}$. In the chart $v\ne0$ the coordinates are $s=x/v^9,r=y/v^{45}$. For $10n-29h$ divisible by $45$, the monomials in \eqref{eq:spcone} are exactly the sections of
\[
 D_{\rm tr}(n,h)=(10n-29h)H-hE_{\rm tr}.
\]
The first inequality is vanishing to order at least $h$ at the origin, and the second is the weighted-degree bound. For arbitrary degrees use the algebra $\mathcal B_{\rm tr}$ spanned by the monomials $v^{10n}s^d r^g T^h$ satisfying \eqref{eq:spcone}, with independent variable $T$. The indicated divisible sublattice identifies it multiplicatively with the corresponding section spaces (homogenise by $v^{10n-29h}$). Thus the positive-stage part of the associated graded embeds in two copies of $\mathcal B_{\rm tr}$ by the divided branch restrictions. The maps on the successive quotients are injective by Lemma~\ref{lem:sp245-trace}, and products agree since division by the common factor is multiplicative.

Let $C_{\rm tr}$ be the strict transform of $x=0$ and put $F_{\rm tr}=45H-E_{\rm tr}$. The weighted plane has $H^2=1/405$ (equivalently use the ninth Veronese, of weights $(1,1,5)$, and $\OO_{Y_{\rm tr}}(45)^2=5$). Hence
\[
 C_{\rm tr}\sim_{\mathbb Q}9H-E_{\rm tr},\quad C_{\rm tr}^2=-4/5,
 \quad F_{\rm tr}^2=4,\quad F_{\rm tr}\cdot C_{\rm tr}=0.
\]
The class $F_{\rm tr}$ is base-point-free: the weighted degree-$45$ monomials vanishing at the origin include $v^{36}x,x^5,y$, and these have no common zero away from the origin and generate its ideal there. Intersecting $D_{\rm tr}(n,h)$ with $F_{\rm tr}$ proves the necessary effective bound $10n\ge38h$. Conversely this bound expresses the class as a nonnegative rational combination of $H$ and $C_{\rm tr}$. Nefness is equivalent to $10n\ge74h$ (intersect with $C_{\rm tr}$ for necessity; for sufficiency express the class as a nonnegative combination of $H,F_{\rm tr}$). In the intervening chamber the Zariski decomposition is
\[
 D_{\rm tr}(n,h)=\frac{10n-38h}{36}F_{\rm tr}
 +\frac{74h-10n}{36}C_{\rm tr}.
\]
The three rays are therefore $(n,h)=(1,0),(37,5),(19,5)$: the last two are the bidegrees of $e^{37}N_5/Q_c^5$ and $e^{19}W_5/Q_c^5$.

We verify that the tensors supply the sections on the boundary rays of Lemma~\ref{lem:two-chamber}. In stage zero the images of the four tensors are
\[
 v^{10},\quad v^2x^2,\quad B_0=v^{90}+b^2x^{10}+b^2v^{36}x^6,\quad y^2.
\]
Their products $v^{180},B_0^2,y^4$ generate $180H$ on $Y_{\rm tr}$: if $v$ and $y$ vanish, $x$ does not vanish and the middle section is nonzero. The divided branch restriction of the tensor $e^{19}W_5/Q_c^5$ is $x^5$ in the bundle $45H-5E_{\rm tr}=5C_{\rm tr}$. Its divisor is exactly $5C_{\rm tr}$. The tensor $e^{37}N_5/Q_c^5$ has divided branch restriction $y^5$ in $225H-5E_{\rm tr}=5F_{\rm tr}$. Multiplying $x^5$ by the three stage-zero sections of $180H$ and adjoining $y^5$ gives a base-point-free system on $5F_{\rm tr}$. Away from the exceptional curve this follows from the stage-zero system and the fact that $x,y$ vanish simultaneously only at the blown-up point; on the exceptional curve the sections coming from $v^{180}x^5$ and $y^5$ restrict to the two pure fifth powers of its homogeneous coordinates, which have no common zero. All these sections are products of images of the tensors. Lemma~\ref{lem:two-chamber} makes $\mathcal B_{\rm tr}$ a finite module over the image of the algebra generated by the six tensors (it is a subalgebra of the finitely generated field $k(v,s,r,T)$).

Let the polynomial algebra on six variables act on each of the two branch modules via the images of the six tensors. Their direct sum is finite over this polynomial algebra; hence its submodule given by the positive-stage part is finite. It is an ideal in the associated graded algebra for the modification filtration, whose quotient is the already finite degree-zero part for the modification filtration. The short exact sequence makes the full associated graded algebra for the modification filtration finite over $P_0$. Lemma~\ref{lem:uppermodule} lifts generation to $R(S)$.
\end{proof}

\subsection{Completion of the classification}

\begin{corollary}\label{cor:enriques-fg}
The algebra $R(S)$ is finitely generated for every Enriques surface.
\end{corollary}
\begin{proof}
Propositions~\ref{prop:GL} and~\ref{prop:nonex-exact} give finite generation in the non-exceptional cases. Corollary~\ref{cor:T333-growth} and Propositions~\ref{prop:fg237}, \ref{prop:fg245ss}, \ref{prop:fg245sp} and~\ref{prop:fg245gen} cover all exceptional conductrices.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:FGintro}, \ref{thm:positivity} and~\ref{thm:sakai}]
By Lemma~\ref{lem:birational} and the classification we may work with a ruled surface or a minimal surface of Kodaira dimension zero. Propositions~\ref{prop:ruled}, \ref{prop:abelian}, \ref{prop:k3}, \ref{prop:bielliptic-main}, \ref{qb:cor:sakai} and Corollary~\ref{cor:enriques-fg} give finite generation in all cases.

For Enriques surfaces the vanishing cases are covered by Proposition~\ref{prop:GL}; Proposition~\ref{prop:nonex-exact} gives $\sigma(S)=-1$ in the remaining non-exceptional cases. Corollary~\ref{cor:T333-growth} gives $\sigma(S)=1$ in the parabolic case and Corollary~\ref{prop:exceptional-big} gives $\sigma(S)=2$ in the hyperbolic cases. Together with the preceding sections, this proves Table~\ref{tab:sakai}.

Finally, $\sigma(X)=2$ is equivalent to bigness of the cotangent bundle. The only such entries of the table are the two hyperbolic Enriques types. The equivalence with bigness of the bi-conductrix follows from Proposition~\ref{prop:big-iff-B}, Proposition~\ref{prop:zariski} and the zero-conductrix case.
\end{proof}

\section{Non-finite generation in positive Kodaira dimension}\label{sec:counterexamples}

We prove Theorem~\ref{thm:counterexamples} first for isotrivial elliptic surfaces in Subsections~\ref{sec:kappa1} and~\ref{sec:kappa1-char2}.
To the best of our knowledge, failure of finite generation in Kodaira dimension one has not previously been noted explicitly in the literature, even over $\CC$.
In Kodaira dimension two we recall Shepherd-Barron's complex examples in Subsection~\ref{sec:kappa2} and study reductions of quaternionic Shimura surfaces in Subsection~\ref{sec:shimura}.
In the latter case the obstruction to finite generation comes from the two line bundles in the splitting of the cotangent bundle.

\subsection{Isotrivial elliptic surfaces in characteristic different from two}\label{sec:kappa1}

The construction below is inspired by the work of Sakai, H\"oring--Peternell and Campana on symmetric differentials of isotrivial elliptic surfaces. 
Over the complex numbers, the relevant local calculation appears in the proof of \cite[Example~6.9]{HP}, where an example of Sakai is revisited, and the extension criterion is essentially contained in \cite[Lemma~7.3(1)]{Campana24}. 
We give an algebraic proof in characteristic different from two and determine the full algebra of symmetric differentials. 
A suitable choice of the double cover (see Remark~\ref{rem:kappa1})
then yields examples for which this algebra is not finitely generated.

\begin{proposition}\label{prop:double-quotient-ring}
Assume $\operatorname{char} k\ne 2$. Let $C$ be a smooth projective curve,
$L$ a line bundle on $C$, and $D\in |L^2|$ a nonempty reduced divisor.
Let $\rho:C'\to C$ be the double cover defined by $L$ and $D$, with involution $\iota$.
Given an elliptic curve $E$, let $X$ be the minimal resolution of
\[
 Y=(C'\times E)/\langle\tau\rangle,\qquad \tau=(\iota,[-1]).
\]
Then there is an isomorphism of bigraded algebras
\begin{equation}\label{eq:isotrivial-ring}
 R(X)\,\simeq\,
 \bigoplus_{a,b\geq0}
 H^0(C,\omega_C^a\otimes L^{-b}),
\end{equation}
where the total degree is $a+b$.
\end{proposition}

Keep the notation and hypotheses of Proposition~\ref{prop:double-quotient-ring}. Let $B$ be the ramification divisor of $\rho$ and fix a nonzero translation-invariant
differential $\theta$ on $E$. The splitting of the cotangent bundle of the product
and the equality $H^0(E,\OO_E)=k$ give a unique expression for each global
symmetric differential of degree $m$ on $C'\times E$,
\[
 \alpha=\sum_{a+b=m}\alpha_{a,b}\theta^b,\qquad
 \alpha_{a,b}\in H^0(C',\omega_{C'}^a).
\]

\begin{lemma}\label{lem:double-quotient-extension}
A $\tau$-invariant $\alpha$ descends to a regular symmetric differential on $X$
if and only if every $\alpha_{a,b}$ vanishes along $B$ to order at least $m$.
\end{lemma}
\begin{proof}
Away from the fixed points the quotient map is \'etale, so it suffices to check
extension across the exceptional curves.
Near a branch point choose a formal parameter $s$ on $C'$
such that $\iota^*s=-s$ and put $t=s^2$.
At a fixed point of $[-1]$ on $E$, choose a formal
parameter $x$ satisfying $[-1]^*x=-x$.
Such a parameter exists: if $y$ is any uniformiser, then
\[
 x=\frac{y-[-1]^*y}{2}
\]
is again a uniformiser, since $[-1]$ acts by minus one
on the cotangent space at the fixed point.

Write
\[
 \theta=u(x)\,dx,
 \qquad u(x)\in k[[x]]^\times.
\]
Since $[-1]^*\theta=-\theta$, we have $u(-x)=u(x)$.
Thus $u(x)=v(x^2)$ for some $v\in k[[r]]^\times$.

In the completed local ring we have
\[
 \alpha=\sum_{b=0}^m
 f_b(s)(ds)^{m-b}u(x)^b(dx)^b,
 \qquad f_b(s)\in k[[s]].
\]
Invariance implies
\[
 f_b(-s)=(-1)^m f_b(s).
\]

The minimal resolution of the quotient singularity is
obtained by taking the quotient of the blow-up of the
fixed point by the lifted involution.
In the blow-up chart $x=sz$, the quotient has regular
coordinates $(t,z)$, and
\[
 ds=\frac{dt}{2s},
 \qquad
 dx=\frac{z\,dt}{2s}+s\,dz.
\]
The coefficient of $(dt)^m$ in $\alpha$ is therefore
\[
 \frac{1}{2^m s^m}
 \sum_{b=0}^m f_b(s)u(sz)^bz^b.
\]

For $\alpha\ne0$, put $n=\min_b\ord_s(f_b)$ and write $f_b=s^ng_b$.
After factoring $s^n$ out of the numerator, its reduction modulo $s$ is
\[
 \sum_{b=0}^m g_b(0)u(0)^bz^b.
\]
This polynomial is nonzero since $u(0)\ne0$ and some $g_b(0)$ is nonzero.
Thus the coefficient of $(dt)^m$ has order $(n-m)/2$ along the exceptional
curve on the resolution, since $t=s^2$ and $n\equiv m\pmod 2$ by invariance.
Regularity forces $n\geq m$.

Conversely, suppose $s^m$ divides every $f_b$.
By invariance, each $f_b(s)/s^m$ is an even power series
in $s$. After absorbing the constants $2^{-(m-b)}$,
the tensor can thus be written as
\[
 \alpha=\sum_{b=0}^m
 h_b(t)(dt)^{m-b}(s\theta)^b,
 \qquad h_b(t)\in k[[t]].
\]

Both $dt$ and $s\theta$ extend across the
resolution. In the first quotient chart we have
\[
 s\theta
 =v(tz^2)\left(\frac{z}{2}\,dt+t\,dz\right).
\]
In the complementary chart $s=xw$, whose quotient
coordinates are $(r,w)$ with $r=x^2$, we have
\[
 t=rw^2,\qquad
 s\theta=\frac12v(r)w\,dr.
\]
These two charts cover the exceptional curve, so the
divisibility condition is also sufficient.
Since regularity can be checked after completion,
this proves the algebraic extension criterion.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:double-quotient-ring}]
Any global symmetric tensor on $X$, pulled back from the
smooth locus of $Y$, extends across the finitely many
fixed points of $C'\times E$, since the symmetric powers
of the cotangent bundle of the product are locally free.

The resulting tensor is $\tau$-invariant. By Lemma~\ref{lem:double-quotient-extension},
extension can be tested separately in each bidegree, and for $m=a+b$ we obtain
\[
 R_{a,b}=\left(H^0(C',\omega_{C'}^a(-mB))\otimes k\theta^b\right)^{\langle\tau\rangle}.
\]
Riemann--Hurwitz cancels the horizontal contribution $aB$ to the required vanishing.
Indeed,
\[
 \omega_{C'}^a(-mB)
 \simeq \rho^*\omega_C^a\otimes\OO_{C'}(-bB)
 \simeq \rho^*(\omega_C^a\otimes L^{-b}).
\]
The first isomorphism is equivariant. In the second, the action differs from
the pullback action by $(-1)^b$, since a local frame of $\rho^*L^{-1}$
maps to the anti-invariant covering coordinate $s$ generating $\OO_{C'}(-B)$.
The action on $\theta^b$ cancels this sign. Taking invariants gives
$R_{a,b}\simeq H^0(C,\omega_C^a\otimes L^{-b})$, compatibly with multiplication.
\end{proof}

\begin{corollary}\label{prop:kappa1}
In Proposition~\ref{prop:double-quotient-ring}, suppose $C$ has genus $g\geq2$
and $L=\omega_C\otimes P$ for some $P\in\Pic^0(C)$ of infinite order.
Then 
\begin{enumerate}
\item $X$ is a minimal projective surface of Kodaira dimension one.
\item The elliptic fibration $f:X\to C$ is isotrivial with $4g-4$ singular fibres,
all of type $I_0^*$. 
\item The algebra $R(X)$ is not finitely generated.
\end{enumerate}
\end{corollary}
\begin{proof}
The product involution has isolated fixed points, four over each branch point, with local action
$(s,x)\mapsto(-s,-x)$. 
Thus $Y$ has only $A_1$-singularities and its minimal resolution is crepant. 
The projection to $C$ descends to a fibration on $Y$ and induces an elliptic
fibration $f:X\to C$ on the resolution, with a section induced by the origin
of $E$.

Over a branch point the central rational component $E/[-1]$ has multiplicity two and meets the four exceptional
$(-2)$-curves of multiplicity one. 
The central component also has self-intersection $-2$, by intersection with the fibre.

The smooth fibres are all isomorphic to $E$. Since $\deg D=4g-4$,
there are $4g-4$ singular fibres, each of type $I_0^*$.

The double cover formula gives
\[
 \omega_{C'}\simeq\rho^*(\omega_C\otimes L).
\]
Under this isomorphism the covering involution acts by
minus one on the pullback of a local frame of
$\omega_C\otimes L$. Since $[-1]$ also acts by minus one
on the invariant differentials of $E$, the corresponding
local generators of $\omega_{C'\times E}$ are invariant
under the product involution.

More explicitly, locally $s^2=t$, and if $\theta$ is a
nonzero invariant differential on $E$, the invariant
rational two-form
\[
 \frac{dt\wedge\theta}{s}=2\,ds\wedge\theta
\]
is a local generator of the canonical sheaf of the product.
It descends to a generator of the dualising sheaf of the
quotient and extends to a generator on the resolution by
crepancy. The transition functions are those of
$\omega_C\otimes L$. Hence
\[
 \omega_X\simeq f^*(\omega_C\otimes L).
\]
In particular, $K_X$ is nef, so $X$ is minimal.
Since $f$ has connected fibres and
$\deg(\omega_C\otimes L)=4g-4>0$, we have $\kappa(X)=1$.

Now
\[
 \omega_C^a\otimes L^{-b}
 =\omega_C^{a-b}\otimes P^{-b}.
\]
For $a<b$ the degree is negative.
For $a=b>0$ the bundle is a nontrivial degree-zero
line bundle, since $P$ has infinite order.
In both cases there are no sections.
In contrast, for every $b\geq0$,
\[
 H^0(C,\omega_C^{b+1}\otimes L^{-b})
 =H^0(C,\omega_C\otimes P^{-b})\ne0
\]
by Riemann--Roch.

Every nonconstant bidegree of $R(X)$ has $a-b\geq1$.
Thus a product of two positive-degree tensors has
$a-b\geq2$ in each of its nonzero bidegree components.
The nonzero spaces of bidegree $(b+1,b)$ therefore give
infinitely many independent classes in
$R_+(X)/R_+(X)^2$.
A finitely generated connected graded algebra has
finite-dimensional $R_+(X)/R_+(X)^2$.
This proves non-finite generation.
\end{proof}

\begin{remark}\label{rem:kappa1}
The choice of $P$ depends on the ground field.
\begin{enumerate}
\item Over an uncountable algebraically closed field of characteristic different from two,
for every smooth projective curve $C$ of genus $g\geq2$, one can make the choices required in
Corollary~\ref{prop:kappa1}. Indeed, $\Pic^0(C)(k)$ is uncountable, whereas
its torsion subgroup is countable since the kernel of multiplication by each
positive integer is finite. Choose $P$ of infinite order and put $L=\omega_C\otimes P$.
For $g\geq3$, $L^2$ is very ample since $4g-4\geq2g+1$.
For $g=2$, $L^2$ is globally generated of degree four. The degree of the associated morphism onto its image divides four, since the pullback of a hyperplane section has degree four.
As the characteristic is different from two, this morphism is separable.
In either case a general member of $|L^2|$ is reduced.
In particular, genus two gives an example with four singular fibres over any uncountable algebraically closed field of characteristic different from two. 
\item On the other hand, over $\overline{\mathbb F}_p$, every point of the Jacobian
is torsion, so the construction cannot supply such a $P$.
\end{enumerate}
\end{remark}

\begin{remark}\label{rem:kappa1-growth}
For $g=2$ the Hilbert function can be computed exactly. For $a>b$ Riemann--Roch gives
\[
 h^0(C,\omega_C^{a-b}\otimes P^{-b})=
 \begin{cases}
 2,&(a,b)=(1,0),\\
 1,&a-b=1,\ b>0,\\
 2(a-b)-1,&a-b\geq2.
 \end{cases}
\]
Summation over $a+b=m$ yields
\[
 h_0(X)=1,\qquad h_1(X)=2,\qquad h_m(X)=\frac{m(m+1)}2\quad(m\geq2).
\]
For $m=2n$ the sum is $\sum_{j=1}^n(4j-1)$, and for $m=2n+1\geq3$
it is $1+\sum_{j=1}^n(4j+1)$. The quadratic growth gives $\sigma(X)=1$.
\end{remark}

\subsection{Isotrivial elliptic surfaces in characteristic two}\label{sec:kappa1-char2}

In characteristic two we replace the involution by an automorphism of order three.
The extra vanishing required at the exceptional curves is compensated by taking a square root on the base.

\begin{proposition}\label{prop:kappa1-char2}
Over every uncountable algebraically closed field of characteristic two there is a smooth minimal isotrivial elliptic surface $X$ with
$\kappa(X)=\sigma(X)=1$ for which $R(X)$ is not finitely generated.
\end{proposition}
\begin{proof}
Let $C$ be a smooth projective curve of genus four and choose $P\in\Pic^0(C)$ of infinite order as in Remark~\ref{rem:kappa1}.
By divisibility of the Jacobian there is a line bundle $L$ of degree three with
\[
 L^2\simeq\omega_C\otimes P.
\]
Since $\deg L^3=9$, the system $|L^3|$ is very ample.
Take the cyclic triple cover $\rho:C'\to C$ branched along a reduced member of this system.
Write $B$ for the reduced ramification divisor and $\iota$ for the automorphism multiplying the covering coordinate by a primitive cube root of unity $\zeta$.

On the elliptic curve $E:y^2+y=x^3$ take $\tau(x,y)=(\zeta x,y)$.
It fixes the two points above $x=0$ and the point at infinity, and acts on the regular differential $\theta=dx$ by $\zeta$.
Thus at each fixed point there is a local parameter $u$ with $\tau^*u=\zeta u$, obtained by projecting any parameter to its $\zeta$-eigenspace.
Let $Y$ be the resolution of $(C'\times E)/\langle(\iota,\tau)\rangle$ obtained by blowing up the fixed pairs before taking the quotient.
Projection to $C$ gives an isotrivial elliptic fibration $f:Y\to C$ with a section induced by the origin of $E$.

At a fixed pair the action in parameters $s,u$ is scalar, with $s$ the covering coordinate.
The chart $u=sz$ has smooth quotient with coordinates $t=s^3,z$, and similarly for the other chart.
As in Lemma~\ref{lem:double-quotient-extension}, write an invariant tensor of degree $m$ locally as
\[
 \sum_{b=0}^m f_b(s)(ds)^{m-b}\theta^b,\qquad \theta=v(u)\,du
\]
with $v$ a unit. Since $ds=dt/(3s^2)$ and $du=z\,ds+s\,dz$, the coefficient of $(dt)^m$ is
\[
 \frac{1}{(3s^2)^m}\sum_b f_b(s)v(sz)^b z^b.
\]
The lowest-order terms of the numerator cannot cancel, since they involve distinct powers of $z$.
Thus regularity requires $s^{2m}\mid f_b$ for every $b$.
This also clears all denominators, and invariance makes the resulting coefficients regular in $t,z$.
It suffices to check this chart since it contains the generic point of the exceptional curve.

For $a+b=m$, Riemann--Hurwitz gives
\[
 \omega_{C'}^a(-2mB)\simeq\rho^*\omega_C^a\otimes\OO_{C'}(-2bB).
\]
The character on the local generator $s^{2b}$ of the last factor cancels that on $\theta^b$.
Since $\OO_{C'}(B)\simeq\rho^*L$, taking invariants as in Proposition~\ref{prop:double-quotient-ring} gives
\[
 R(Y)\simeq\bigoplus_{a,b\geq0}H^0(C,\omega_C^a\otimes L^{-2b})
 \simeq\bigoplus_{a,b\geq0}H^0(C,\omega_C^{a-b}\otimes P^{-b}).
\]
As in Corollary~\ref{prop:kappa1}, the pieces of bidegree $(b+1,b)$ give infinitely many independent classes modulo products of positive-degree elements.
For $m\geq2$, Riemann--Roch gives
\[
 h_m(Y)=3\sum_{0\leq b<m/2}\bigl(2(m-2b)-1\bigr)=\frac{3m(m+1)}2,
\]
so $\sigma(Y)=1$.

Finally, pullback to $C'\times E$ gives $\kappa(Y)\leq1$.
The invariant forms $dt\wedge\theta/s$ define an inclusion
$f^*(\omega_C\otimes L)\hookrightarrow\omega_Y$.
Indeed, $s$ transforms inversely to a local frame of $L$, and $dt/s=3s\,ds$ is regular on the cover.
In the resolution chart the form is $v(sz)\,dt\wedge dz$.
As $\deg(\omega_C\otimes L)>0$, we obtain $\kappa(Y)=1$.
Every rational curve on $Y$ is vertical since $g(C)=4$, so the fibration descends to the minimal model $X$, and $R(X)=R(Y)$ by Lemma~\ref{lem:birational}.
\end{proof}

\subsection{A compact irreducible bidisc quotient}\label{sec:kappa2}

The following example is due to Shepherd-Barron \cite{SB95}.

\begin{proposition}\label{prop:kappa2}
Let $X=(\mathbb D\times\mathbb D)/\Gamma$ be a compact bidisc quotient over $\CC$, where $\mathbb D\subset\CC$ is the
unit disc and $\Gamma\subset\operatorname{Aut}(\mathbb D)\times\operatorname{Aut}(\mathbb D)$ 
is a torsion-free irreducible cocompact lattice. 
Then 
\begin{enumerate}
\item  $X$ is a smooth projective surface of general type.
\item The algebra $R(X)$ is not finitely generated.
\end{enumerate}
\end{proposition}
\begin{proof}
The quotient is smooth because $\Gamma$ is torsion-free. The product of the hyperbolic metrics on the two discs induces a Hermitian metric on $\omega_X$ whose curvature is the sum of the two positive hyperbolic area forms, hence is positive definite.
By the Kodaira embedding theorem, $X$ is projective and $\omega_X$ is ample. In particular, $X$ is a minimal surface of general type.
Non-finite generation of $R(X)$ is the main theorem of \cite{SB95}.
\end{proof}

\subsection{Quaternionic Shimura surfaces over \texorpdfstring{$\overline{\mathbb F}_p$}{an algebraic closure of a finite field}}\label{sec:shimura}

We now consider reductions of compact bidisc quotients at split primes.
The cotangent bundle still splits into two line bundles $L_1,L_2$.
In positive characteristic each of them has a power with a nonzero section, given by a partial Hasse invariant.
The key point is that its zero divisor meets every curve on the surface.
We use this to show that neither summand is semiample.

\paragraph{The two Hodge lines.}
Let $F$ be a real quadratic field and let $B/F$ be a quaternion division algebra split at both real places.
For instance, take $F=\mathbb Q(\sqrt5)$ and let $B$ ramify precisely at the unique prime above $2$ and the unique prime above $3$.
Fix a maximal order $\OO_B$.
Consider a connected component of the compact Shimura surface parametrising polarised abelian fourfolds with $\OO_B$-action.
Here the first rational homology is free of rank one over $B$, and the Rosati involution restricts to a prescribed positive involution on $B$ fixing $F$.
For the moduli description and the uniformisation by $\mathfrak H\times\mathfrak H$, see \cite[Section~2]{Rotger}.
Choose a full level structure of sufficiently high order so that the surface is smooth and carries the universal abelian scheme $A$. Work over a number field over which the component, the polarisation and the $\OO_B$-action are defined.

After enlarging the number field to split $F$ and $B$, the two matrix algebras act on the two summands of $H^1_{\mathrm{dR}}(A)$ over the surface. Taking one diagonal matrix idempotent in each gives rank-two bundles $H_i$ with Hodge lines $\omega_i$, for $i=1,2$. We use the opposite action on cohomology. The polarisation gives $H_i/\omega_i\simeq\omega_i^{-1}$, since on each matrix factor the positive involution is adjoint to a symmetric form and the pairing on the multiplicity space is alternating. Kodaira--Spencer gives an isomorphism
\begin{equation}\label{eq:shimura-KS}
 L_1\oplus L_2\xrightarrow{\ \sim\ }\Omega^1,\qquad L_i=\omega_i^{\otimes 2}.
\end{equation}
Indeed, on the universal cover $\mathfrak H\times\mathfrak H$ the two Hodge lines in flat frames are generated by $(z_i,1)$. Their derivatives modulo the respective lines give the two cotangent directions. The hyperbolic metrics on these directions have curvature pulled back from the respective factors. Consequently
\begin{equation}\label{eq:shimura-int}
 L_1^2=L_2^2=0,\qquad L_1\cdot L_2>0,\qquad \omega=L_1\otimes L_2\ \text{is ample}.
\end{equation}

Over a nonempty open subset of the spectrum of the ring of integers of our number field, we extend the smooth projective surface, the polarised abelian scheme with its $\OO_B$-action and the preceding identifications, including the splitting of the order into matrix algebras. The isomorphism \eqref{eq:shimura-KS}, ampleness and the intersection numbers in \eqref{eq:shimura-int} persist. Take an odd prime $p$ splitting completely in the resulting number field, away from the discriminant, level and polarisation degree. There are infinitely many such primes by Chebotarev. Write $X$ for the geometric special fibre. The splitting
\[
 \OO_B\otimes\Z_p=M_2(\Z_p)\times M_2(\Z_p)
 \qquad\text{gives}\qquad
 A[p^\infty]\simeq G_1^2\times G_2^2 .
\]
Here $G_i$ is the $p$-divisible group cut out by the corresponding diagonal idempotent. It has height two and dimension one, with Hodge line $\omega_i$. The two embeddings of $F$ in $\mathbb Q_p$ are denoted by $\iota_i$.

\paragraph{The partial Hasse divisors.}
Verschiebung on the Hodge line gives
\[
 h_i:\omega_i\longrightarrow\omega_i^{\otimes p},\qquad
 Z_i=\{h_i=0\}.
\]
Thus $G_i$ is ordinary exactly off $Z_i$. We claim that $Z_i$ is a nonempty smooth divisor and
\begin{equation}\label{eq:shimura-conormal}
 [Z_i]=\tfrac{p-1}{2}[L_i],\qquad
 \omega_i^{\otimes(p+1)}|_{Z_i}\simeq\OO_{Z_i}.
\end{equation}
The pullback $V^*:H_i\to H_i^{(p)}$ by Verschiebung is horizontal for the Gauss--Manin connection and has image $\omega_i^{(p)}$.
Indeed, on the first de Rham cohomology of an abelian scheme, the image of $V^*$ is the kernel of pullback by relative Frobenius, which is the Frobenius pullback of the Hodge bundle (see \cite[Section~2.1.4]{dSG}).
This identity respects the matrix idempotents.

At a zero of $h_i$, the kernel of $V^*$ is precisely $\omega_i$. For a local frame $v$ of $\omega_i$, write $V^*v=fv^{(p)}$. At the zero we have
\[
 v^{(p)}\otimes df=(V^*\otimes 1)\nabla v .
\]
As $V^*$ identifies $H_i/\omega_i$ with $\omega_i^{(p)}$ there, \eqref{eq:shimura-KS} says that $df$ spans $L_i\subset\Omega_X^1$. Thus $h_i$ cannot vanish identically, and its zeros are simple. It has zeros since $L_i\cdot K_X>0$. The conormal map identifies $\omega_i^{\otimes(1-p)}|_{Z_i}$ with $L_i|_{Z_i}$, proving \eqref{eq:shimura-conormal}. In particular $L_i$ has degree zero on every component of $Z_i$ and is nef, by intersecting $Z_i$ with the other curves.

To show that every curve meets $Z_1$, we relate the two partial Hasse invariants on a complete curve using Frobenius at its closed points.

\begin{lemma}\label{lem:shimura-ordinary}
Let $C$ be a smooth projective connected curve over $\overline{\mathbb F}_p$ mapping to $X$. If $G_1$ is ordinary everywhere on $C$, then $G_2$ cannot be ordinary at one point of $C$ and nonordinary at another.
\end{lemma}
\begin{proof}
Suppose that $G_2$ is ordinary at $x$ and nonordinary at $y$.
Descend the curve, the map to $X$, both points and the abelian scheme with its polarisation and $\OO_B$-action to a common finite field.
Since $G_1$ is ordinary everywhere on the curve, its \'etale quotient has height one.
The Tate module of this quotient gives a character of the arithmetic fundamental group of the descended curve with values in $\Z_p^\times$.

By unramified class field theory for smooth projective curves, the ratio of the two Frobenius values of the character is a root of unity.
Indeed, the Artin map sends the class of $x-y$ to the difference of the Frobenius classes in the abelianised fundamental group, and $x-y$ represents a rational point of the Jacobian over a finite field.
Extending the finite field once more, say to $\mathbb F_q$, we can therefore assume that arithmetic $q$-Frobenius acts on both stalks by the same unit $u\in\Z_p^\times$.

We show that this unit determines whether $G_2$ is ordinary. For either fibre let $\pi$ denote its $q$-power Frobenius endomorphism. It commutes with $B$ since the action is defined over $\mathbb F_q$. Put $E=F[\pi]\subset\operatorname{End}^0(A)$, with $\operatorname{End}^0$ denoting rational endomorphisms of the geometric fibre. For each $i$ there is an injection
\begin{equation}\label{eq:shimura-inj}
 E\otimes_{F,\iota_i}\mathbb Q_p\ \lhook\joinrel\longrightarrow\ \operatorname{End}^0(G_i).
\end{equation}
Indeed $\operatorname{End}(A)\otimes\Z_p$ acts faithfully on $A[p^\infty]$. An endomorphism killing $A[p^n]$ factors through $[p^n]$, so the assertion follows by taking inverse limits, using finite generation of $\operatorname{End}(A)$. After inverting $p$ and projecting to either central factor, the action of $E$ commutes with the matrix units, hence is determined by its action on one copy of $G_i$.

Over the algebraic closure, an ordinary height-two group of dimension one is the product of its multiplicative and \'etale parts, with rational endomorphism algebra $\mathbb Q_p\times\mathbb Q_p$. On $G_1$ the two entries of $\pi$ are $u$ and $q/u$. Indeed the polarisation preserves each central factor, exchanges the multiplicative and \'etale parts under duality, and the Rosati adjoint of $\pi$ is $q/\pi$. These entries have distinct valuations, so $\pi$ generates the full product. By \eqref{eq:shimura-inj}, we obtain $E\otimes_{F,\iota_1}\mathbb Q_p\simeq\mathbb Q_p\times\mathbb Q_p$.
Thus $[E:F]=2$ and the minimal polynomial of $\pi$ over $F$ is
\[
 T^2-aT+q,\qquad \iota_1(a)=u+q/u.
\]
In particular it is \emph{the same polynomial over $F$} at $x$ and $y$, since $\iota_1$ is injective.

At $x$, ordinarity of $G_2$ likewise forces this polynomial to split with distinct roots at $\iota_2$. Thus at $y$ the left hand side of \eqref{eq:shimura-inj} for $i=2$ is also $\mathbb Q_p\times\mathbb Q_p$. This is impossible. A nonordinary height-two group of dimension one has simple isocrystal of slope $1/2$ by Dieudonn\'e--Manin, hence its rational endomorphism algebra has no nontrivial idempotent.
\end{proof}

\begin{proposition}\label{prop:shimura}
For infinitely many primes $p$ there exists a smooth projective surface $X$ over $\overline{\mathbb F}_p$ with $K_X$ ample and $R(X)$ not finitely generated.
\end{proposition}
\begin{proof}
Take the surface constructed above at any of the chosen split primes.
Suppose an integral curve on $X$ misses $Z_1$ and let $C$ be its normalisation. Then $\deg_C L_1=0$ and $\deg_C L_2>0$ by ampleness of $K_X$. The image cannot lie in $Z_2$ by \eqref{eq:shimura-conormal}, but $h_2$ must have a zero on $C$ by its positive degree. This contradicts Lemma~\ref{lem:shimura-ordinary}. Thus every curve meets $Z_1$, and the same holds for $Z_2$ by symmetry.

If a positive power of $L_1$ were globally generated, we could choose a section nonzero at one point of every component of $Z_1$. It would vanish nowhere on $Z_1$ by degree zero. Its divisor would be nonempty since $L_1\cdot K_X>0$, contradicting the preceding paragraph. Hence $L_1$ is not semiample. There is a point $z$ at which every section of every positive power of $L_1$ vanishes. Otherwise finitely many nonvanishing loci would cover $X$ and a common power would be globally generated.

By \eqref{eq:shimura-KS} the algebra in question is
\[
 R(X)=\bigoplus_{a,b\ge0}H^0(X,L_1^a\otimes L_2^b).
\]
If $R(X)$ were finitely generated, we could choose finitely many bihomogeneous generators by taking the bihomogeneous components of a finite generating set.
All positive-degree generators nonzero at $z$ would have $b>0$. Their ratios $a/b$ would be bounded above, giving the same bound for every positive-degree bihomogeneous section nonzero at $z$. But for each $n\ge1$ the bundle
\[
 L_1^n\otimes L_2=\omega_X\otimes L_1^{n-1}
\]
is ample by nefness of $L_1$. A sufficiently high power has a section nonzero at $z$, of ratio $n$. This contradicts the bound.
\end{proof}

\appendix
\section{Graded algebras of quasi-bielliptic surfaces}\label{app:quasi}

We determine the graded algebras $R(X)$ of quasi-bielliptic surfaces by group type, complementing the geometric finite-generation proof of Section~\ref{sec:quasi}.
We first treat the additive and multiplicative connected group schemes by constructing meromorphic cotangent frames and computing their divisorial orders.
We then take invariants under the residual finite \'{e}tale groups and treat the supersingular full two-torsion group separately.
The presentations, module bases and Hilbert series are collected in Subsection~\ref{sec:qb-table}.
We keep the notation and conventions of Section~\ref{sec:quasi}.
Throughout this appendix, divisorial tests for tensors use Lemma~\ref{lem:divisorial}: in particular, a rational frame, after rescaling by its indicated divisors, defines an isomorphism of vector bundles if it is an isomorphism at every codimension-one point. Both the map and its inverse then extend on the smooth surface.

\subsection{Additive actions}\label{sec:qb-additive}

\begin{lemma}\label{qb:lem:d}
For a smooth proper connected curve $A$ over $k$, the map
\[
 d:H^1(A,\OO_A)\longrightarrow H^1(A,\Omega_A^1)
\]
is zero. Thus, for an additive \v Cech cocycle $r_{ij}$ on an affine cover of $A$, there are regular one-forms $\gamma_i$ on the members of a refinement such that
\[
 dr_{ij}=\gamma_i-\gamma_j.
\]
\end{lemma}
\begin{proof}
In the principal-parts description of cohomology, the trace
$H^1(A,\Omega_A^1)\to k$ is the sum of residues. Exact meromorphic differentials have zero residue in every characteristic. Hence the image of $d$ has zero trace. By Serre duality, the trace identifies $H^1(A,\Omega_A^1)$ with $k$, so the image is zero. The \v Cech assertion follows because the cover is affine and computes coherent cohomology. For the duality and residue description, see \cite[Chapter III, \S7]{Hartshorne}.
\end{proof}

For $G=\alpha_p$ we prove that $\Omega_X^1\simeq g^*\OO(d)\oplus g^*\OO(-d)$, where $d=1$ if $p=3$ and $d=2$ if $p=2$.

The actions are those of \cite[p.~214]{BM}; for the characteristic-three Weierstrass construction see \cite[\S1 and \S3B]{Lang}.

For $G=\alpha_p$, the action is $t\mapsto t+at^3$ if $p=3$ and $t\mapsto t+a(\lambda t^2+t^4)$ if $p=2$, with $a^p=0$ and $\lambda\in\{0,1\}$. We first consider the characteristic-three action and $\lambda=0$ in characteristic two. The quotient $A=E/\alpha_p$ is supersingular and the torsor $E\to A$ has local equations
\[
 z_i^p=a_i,\qquad z_i=z_j+r_{ij},
 \qquad a_i-a_j=r_{ij}^p.
\]
We may normalise the torsor so that $da_i=\eta$, where $\eta$ is a nonzero invariant differential on $A$. Indeed, for a supersingular elliptic curve the Cartier operator kills $\eta$, so it has local regular primitives; the resulting nontrivial $\alpha_p$-torsor is, up to rescaling, the connected degree-$p$ isogeny of elliptic curves. The $r_{ij}$ form an additive cocycle.

On the cuspidal chart put $x_0=t^{-2}$ and $y_0=t^{-3}$, so $y_0^2=x_0^3$. In characteristic three the action translates $x_0$ by $a$ and fixes $y_0$. Taking invariants gives
\begin{equation}\label{qb:eq:model3}
 y^2=x_i^3+a_i,\qquad x_i=x_j-r_{ij}.
\end{equation}
In characteristic two the action fixes $x_0$ and translates $y_0$ by $a$, giving
\begin{equation}\label{qb:eq:model2}
 y_i^2=x^3+a_i,\qquad y_i=y_j+r_{ij},\qquad x_i=x_j.
\end{equation}
These equations are smooth total spaces because $da_i=\eta$ is nowhere zero. Their projective Weierstrass completions have a section $\Sigma$ of $f$ at infinity. Equivalently, the point $t=0$ is fixed by the additive action and its product with $E$ descends to this section.

\subsubsection{Characteristic three}
Differentiating \eqref{qb:eq:model3} gives
\begin{equation}\label{qb:eq:dy}
 \eta=-y\,dy.
\end{equation}
The global function $y$ on the affine Weierstrass charts has pole divisor $3\Sigma$. Its invariant function field on the cuspidal factor is $k(t^3)$, so it gives the second fibration, after a change of coordinate on $\PP^1$. In particular, $g_*\OO_X=\OO_{\PP^1}$.

By Lemma~\ref{qb:lem:d}, we can correct the local $dx_i$ by regular forms from $A$ to obtain a global meromorphic one-form $\beta$. On an affine Weierstrass chart, $dy$ and $\beta$ form a basis of the cotangent bundle: the correcting form is a multiple of $\eta=-y\,dy$.

Near $\Sigma$ set $s=x_i/y$ and $h=1/y$. Then
\[
 h=s^3+a_i h^3,\qquad dh=h^3\eta,
\]
and
\[
 dy=-h\eta,\qquad dx_i=h^{-1}ds-sh\eta.
\]
Here $h$ vanishes to order $3$ along $\Sigma$. Thus $dy$ has zero divisor $3\Sigma$ as a section of the cotangent bundle, whereas $\beta$ has a pole of order $3$ there. The leading terms of $h^{-1}dy$ and $h\beta$ are $-\eta$ and $ds$, respectively. They form a regular basis near $\Sigma$. Together with the affine charts this proves
\[
 \Omega_X^1\simeq\OO_X(3\Sigma)\oplus\OO_X(-3\Sigma).
\]
Since $y$ gives the fibration $g$ and has pole divisor $3\Sigma$, we have $\OO_X(3\Sigma)=g^*\OO_{\PP^1}(1)$.

\subsubsection{Characteristic two: zero additive parameter}
Differentiation of \eqref{qb:eq:model2} gives
\[
 \eta=x^2\,dx.
\]
Correct $dy_i$ by regular forms from $A$, using Lemma~\ref{qb:lem:d}, to obtain a global meromorphic form $\beta$. The correction is a multiple of $\eta$, hence of $dx$, so $dx,\beta$ form a cotangent basis on the affine charts.

Near $\Sigma$, put $s=x/y_i$ and $h=1/y_i$. As before $h=s^3+a_i h^3$. In characteristic two, differentiation gives
\[
 (1+a_i h^2)dh=s^2ds+h^3\eta,
\]
and direct substitution yields
\[
 dx=\frac{sh}{1+a_i h^2}\eta,\qquad
 dy_i=\frac{s^2}{h^2(1+a_i h^2)}ds
       +\frac{h}{1+a_i h^2}\eta.
\]
The denominator is a unit near $\Sigma$ and $h$ has order $3$. Thus $dx$ has zero order $4$ and $\beta$ has pole order $4$ along $\Sigma$. After dividing and multiplying, respectively, by a local equation of $4\Sigma$, the two leading terms give a regular cotangent basis. Therefore $\Omega_X^1\simeq\OO_X(4\Sigma)\oplus\OO_X(-4\Sigma)$.

The invariant coordinate $x=t^{-2}$ gives the second fibration and has pole divisor $2\Sigma$. Hence $\OO_X(4\Sigma)=g^*\OO(2)$.
\subsubsection{Characteristic two: nonzero additive parameter}
Now take $\lambda=1$.
On the cuspidal chart $x_0=t^{-2},y_0=t^{-3}$, the action fixes $x_0$ and translates $y_0$ by $a(1+x_0)$. The descended models are
\[
y_i^2=x^3+a_i(1+x)^2,\qquad
 y_i-y_j=r_{ij}(1+x).
\]
Thus $v_i=y_i/(1+x)$ has additive transition $v_i-v_j=r_{ij}$.
Correcting $dv_i$ by Lemma~\ref{qb:lem:d} gives a global meromorphic form $\beta$, and
\[
\eta=\frac{x^2}{(1+x)^2}\,dx.
\]
Let $D$ be the reduced fibre over $x=1$, and $\Sigma$ the section of $f$ over $x=\infty$. The corresponding scheme-theoretic fibres of $g$ are $2D$ and $2\Sigma$. At $D$, the equation shows that $x+1$ has order $2$ and $y_i-1$ is a uniformiser at the generic point of $D$. The forms $dx$ and $\beta$ have respective orders $4,-2$. At $\Sigma$, put $s=x/y_i$ and $h=1/y_i$. Then $x$ has order $-2$, $y_i/(1+x)$ has order $-1$, and its differential has order $-2$, whereas $dx$ is a unit times $\eta$, giving orders $0,-2$. In both places the normalised forms are independent; the corrections from the elliptic base do not alter their leading transverse terms.

Away from these fibres the forms give a diagonal frame. Hence
\[
\Omega_X^1\simeq\OO_X(4D)\oplus\OO_X(-2D-2\Sigma).
\]
Since $2D\sim2\Sigma=g^*\OO(1)$, this is $g^*\OO(2)\oplus g^*\OO(-2)$.
\medskip
In all three cases put $L=g^*\OO(d)$. The symmetric-power decomposition and the projection formula give
\[
R_m(X)=\bigoplus_{0\leq j\leq m/2}H^0(\PP^1,\OO(d(m-2j))).
\]
The section ring of $\OO(d)$ gives the summands with $j=0$. The tensor product of the two line-bundle summands is trivial, giving a global degree-two tensor whose multiplication identifies the summand $(m,j)$ with the summand $(m+2,j+1)$. The decomposition by the two line factors gives algebraic independence over the section ring of $\OO(d)$. Thus $R(X)=A_d$, where $B_d=R(\PP^1,\OO(d))$ and $A_d=B_d[w]$ with $\deg w=2$. Here $B_1=k[u,v]$ and $B_2=k[a,b,c]/(ac-b^2)$, with degree-one generators.

\subsection{Multiplicative actions}\label{sec:qb-multiplicative}

We shall also use logarithmic corrections. If a degree-zero line bundle on an elliptic curve has transition functions $c_{ij}$, then the cocycle $d\log c_{ij}$ has zero class in $H^1(\Omega^1)$: its trace is the degree of the line bundle. Thus it is a coboundary. Consequently logarithmic differentials of fibre coordinates can be corrected by regular forms from the elliptic base to glue globally. This is the multiplicative counterpart of Lemma~\ref{qb:lem:d}.

The orders of a diagonal meromorphic frame determine the global symmetric tensors as follows.

\begin{lemma}\label{qb:lem:lattice}
Let $g:Y\to\PP^1$ be a fibration on a smooth projective surface with smooth geometrically connected generic fibre. Suppose that meromorphic one-forms $\delta,\theta$ give a cotangent frame on the generic fibre and that, away from finitely many fibres, they form a regular frame. Suppose further that the remaining fibres are multiples $m_iD_i$ of reduced irreducible fibres and that, at the generic point of $D_i$, the forms have orders $a_i,b_i'$ and form a regular frame after rescaling each by the corresponding power of a uniformiser. Put
\[
 D_\delta=\sum_i\frac{a_i}{m_i}[t_i],\qquad D_\theta=\sum_i\frac{b_i'}{m_i}[t_i],
\]
where $t_i=g(D_i)$. Then the graded algebra has the exact decomposition
\[
 R(Y)=\bigoplus_{a,b\ge0}H^0(\PP^1,\OO(\lfloor aD_\delta+bD_\theta\rfloor))\,\delta^a\theta^b,
\]
with multiplication induced by multiplication in the rational symmetric algebra.
\end{lemma}
\begin{proof}
The generic fibre is proper and geometrically integral, and the two forms give a frame there, so coefficients lie in $k(\PP^1)$. The rescaled frame at a multiple fibre makes the coefficient condition for a monomial exactly $m_i\ord_{t_i}(f)+aa_i+bb'_i\ge0$. Independence of the normalised frame excludes cancellation. Lemma~\ref{lem:divisorial} gives the assertion.
\end{proof}

We compute the two divisor classes in Lemma~\ref{qb:lem:lattice} for the multiplicative group schemes.

\subsubsection{The group $\mu_3$}
On the cuspidal chart the action is diagonal in $x_0-1$ and fixes $y_0$. If $z_i^3=a_i$ describes the multiplicative elliptic torsor, the quotient has equations
\[
y^2=a_i x_i^3+1,\qquad x_i=c_{ij}^{-1}x_j.
\]
Normalise the nonzero invariant base differential as $\eta=da_i/a_i$.
Set $\delta=dy$ and let $\theta$ be $d\log x_i$ corrected by regular forms from the base. Differentiation gives
\[
\eta=-\frac{y}{y^2-1}\,dy.
\]
The relevant reduced fibres are $D_+,D_-,\Sigma$ over $y=1,-1,\infty$, all of multiplicity $3$. The diagonal orders are
\[
\begin{array}{c|rrr}
 &D_+&D_-&\Sigma\\\hline
\delta&3&3&-3\\
\theta&-1&-1&-1
\end{array}
\]
For example, at $D_\pm$, $x_i$ is transverse, $y\mp1$ has order $3$, $dy$ is $x_i^3$ times a unit times $\eta$, and $d\log x_i$ has a simple transverse pole. At $\Sigma$, $x_i$ and $y$ have poles $2,3$; the normalised logarithmic form has a nonzero transverse term, independent of $\eta$. At the cusp image $y=0$, $dy,dx_i$ are a basis and $x_i$ is a unit. These checks also prove the required diagonal splitting.

\subsubsection{The group $\mu_2$}
Put $x_0=t^{-2}$ and $Y_0=t^{-3}+\lambda t^{-2}+1$. Then $x_0$ is invariant, $Y_0$ has character one, and
$Y_0^2=x_0^3+\lambda^2x_0^2+1$.
Thus the quotient models are
\[
a_i y_i^2=F(x),\qquad F(x)=x^3+\lambda^2x^2+1.
\]
The cubic $F$ has three distinct nonzero roots: $F'=x^2$ and $F(0)=1$.
Let $D_1,D_2,D_3$ be the corresponding reduced fibres and let $\Sigma$ be the fibre at infinity. Each has multiplicity $2$. Set $\delta=dx$, and correct $d\log y_i$ to a global meromorphic form $\theta$. Differentiation gives
$\eta=x^2dx/F(x)$.
At $D_i$, the orders of $\delta,\theta$ are $2,-1$; at $\Sigma$ they are $-2,-1$. The normalised forms are respectively a unit times the base form and a transverse form. At $x=0$ the model is smooth with $dx,dy_i$ independent, so no further divisors intervene.

\subsubsection{The group $\mu_4$}
On the cuspidal cubic, $X_0=t^{-2}+1$ has character $2$, and $Y_0=t^{-3}+t^{-2}$ has character $1$ for the listed $\mu_4$-action. They satisfy $Y_0^2=X_0^3+X_0$. Trivialising the elliptic $\mu_4$-torsor and rescaling gives Weierstrass equations
\[
y_i^2=x_i^3+a_i x_i
\]
with $x_i,y_i$ transforming by characters $2,3$ of a degree-zero order-four line bundle. The $a_i$ are units locally and $da_i/a_i=\eta$ is a nonzero invariant form on the elliptic base. Define
\[
r=x_i^2/a_i,\qquad\delta=dr,
\]
and correct $d\log y_i$ to a global meromorphic form $\theta$. Since $dr=r\eta$, the reduced fibres $P,D,\Sigma$ at $r=0,1,\infty$ have multiplicities $4,2,4$, respectively. Their diagonal orders are
\[
\begin{array}{c|rrr}
 &P&D&\Sigma\\\hline
\delta&4&2&-4\\
\theta&-1&-1&-1
\end{array}
\]
Indeed $x_i$ has divisor $2P-2\Sigma$, and $y_i$ has divisor $P+D-3\Sigma$. The differential equation
$(x_i^2+a_i)dx_i=x_i\,da_i$
shows that at $D$, $\eta$ vanishes to order $2$ while $dy_i$ is transverse. At $P,\Sigma$, the corresponding transverse logarithmic term has order $-1$. These facts verify that the normalised forms give a diagonal frame everywhere.

\subsubsection{Divisibility algebras}

For a graded domain $B$, nonzero homogeneous elements $f_i$, and positive integers $m_i$, define the graded algebra with the following divisibility conditions
\[
 \mathcal D(B;(f_i,m_i)_i)=\bigoplus_{j\ge0}\left(\prod_i f_i^{\lceil j/m_i\rceil}\right)Bz^j\subset B[z],\quad \deg z=1.
\]
Here $z$ is an indeterminate, and the total grading is induced by that on $B$ and by $\deg z=1$.
This is a subalgebra, since $\lceil j/m\rceil+\lceil j'/m\rceil\geq\lceil(j+j')/m\rceil$.
In Lemma~\ref{qb:lem:lattice}, a simple pole of the logarithmic complement along a reduced fibre of multiplicity $m_i$ requires a zero of order $\lceil j/m_i\rceil$ in the corresponding coefficient on the base. The diagonal-frame formula gives
\begin{align*}
 M_3&=\mathcal D(B_1;(F,3)),\quad F=uv(v-u),\\
 M_{2,\lambda}&=\mathcal D(B_2;(H_\lambda,2)),\quad H_\lambda=bc+\lambda^2ac+a^2,\\
 M_4&=\mathcal D(B_1;(uv,4),(u+v,2)).
\end{align*}
In the first row take $u=dy/(y-1),v=dy/(y+1)$ and $z=\theta$ from the $\mu_3$ calculation. In the second take $\alpha=dx/(x^3+\lambda^2x^2+1)$, $(a,b,c)=(\alpha,x\alpha,x^2\alpha)$ and $z=\theta$. In the third take $u=dr/(r(r+1)),v=ru$, $z=\theta$. For instance, $F$ is a nonzero scalar multiple of $(dy)^3/(y^2-1)^2$, and $H_\lambda=(x^3+\lambda^2x^2+1)\alpha^2$. The zero divisors of the linear factors, or of $H_\lambda$, are the reduced multiple-fibre points on the positive-line section ring. Thus the ceiling conditions are exactly those of the diagonal-frame formula, including the point at infinity.

Writing $j$ modulo $3,2,4$, respectively, gives the presentations
\begin{align*}
 M_3&=k[u,v,Fz,Fz^2,Fz^3],\\
 M_{2,\lambda}&=k[a,b,c,A,W]/(ac-b^2,A^2-H_\lambda W),\\
 M_4&=k[u,v,uvsz,uvsz^2,uvs^2z^3,uvs^2z^4],\quad s=u+v.
\end{align*}
Here $A=H_\lambda z$, $W=H_\lambda z^2$, and in the first and third rows the subalgebra notation is inside $k[u,v,z]$. The first ring also has presentation with $A=Fz,B=Fz^2,C=Fz^3$ and relations $A^2=FB$, $AB=FC$, $B^2=AC$, as is seen by reducing to the three residual exponents of $z$. The degrees and free bases of all the cases are collected below.

\subsection{Finite \'etale quotients}\label{sec:qb-quotients}

For a nontrivial component group, Lemma~\ref{qb:lem:etale-descent} identifies $R(X)$ with the invariant algebra of the connected cover.
For the multiplicative connected group, the logarithmic corrections can be chosen equivariantly also for a wild component group. Indeed $G=G^0\times H$, where $H$ is its constant part. The $G^0$-torsor $E\to E/G^0$ is the pullback of $E/H\to E/G$ along $E/G^0\to E/G$. Thus each associated character line bundle descends to the elliptic curve $E/G$ and has degree zero there. Choose a logarithmic correction on this descended line bundle and pull it back. The residual translation then changes the corrected form only by the logarithmic derivative of the explicitly given fibre-coordinate multiplier.

\paragraph{Tame quotients.} In characteristic three, the residual involution for $\alpha_3$ fixes $u=\eta$ and negates $v=dy$. An equivariant splitting is obtained by averaging a projection onto the positive line subbundle, which is preserved by the involution. The determinant, hence the mixed tensor $w$, has sign minus. Therefore the invariant algebra is
\[
 P_3=k[u,P,Q,T]/(Q^2-PT),\quad (P,Q,T)=(v^2,vw,w^2),\quad \deg(u,P,Q,T)=(1,2,3,4).
\]
For $\mu_3\times\Z/2\Z$ the action exchanges $u,v$ and fixes the corrected logarithmic form $z$ (choose the correction equivariantly). Write $s=u+v,d=u-v$, $C=Fz^3$ and $(E_0,E_1,E_2)=(1,Fz,Fz^2)$. Its invariant basis consists of $s^a d^b C^q E_r$ with $b+q+\mathbf1_{\{r\ne0\}}$ even. The total degree is $a+b+6q+e_r$, where $e_r=(0,4,5)_r$.
In characteristic two, the residual triple actions occur for $\alpha_2$ with parameter zero and $\mu_2$ with $\lambda=0$. If $t\mapsto\omega t$, $\omega^3=1$, $\omega\ne1$, then $x=t^{-2}$ has weight one, and the corrected differential in the complementary direction has weight zero; the corrections can be chosen equivariantly by averaging. The weights on $(a,b,c,w)$ of $A_2$ are $(1,2,0,1)$, and on $(a,b,c,A,W)$ of $M_{2,0}$ are $(1,2,0,2,2)$, modulo three. Thus the monomials $a^i b^\epsilon c^j w^q$ with $i+2\epsilon+q\equiv0\pmod3$, and $a^i b^\epsilon c^j A^l W^q$ with $i+2\epsilon+2l+2q\equiv0\pmod3$, respectively, are the invariant bases ($\epsilon,l\in\{0,1\}$). Their multiplication is inherited from the covering rings.

\paragraph{Wild double quotient of $M_{2,\lambda}$.} The residual translation $t\mapsto t+\zeta$ has $\zeta^3+\lambda\zeta+1=0$. The action on the generators is
\[
 (a,b,c,A,W)\longmapsto(a+\zeta^4c,b+\zeta^2c,c,A,W).
\]
Indeed the eigenfunction $t^{-3}+\lambda t^{-2}+1$ changes by the square factor $q^2/(q+\zeta^2)^2$, $q=t^2$, and its logarithmic differential is unchanged. The factors for $dx$ and $x^3+\lambda^2x^2+1$ are $(1+\zeta^2x)^{-2}$ and $(1+\zeta^2x)^{-4}$. Put $h=a+\zeta^2b$. Then $B_2$ is free over $k[h,c]$ on $1,b$, with $b^2+\zeta^2cb+hc=0$. Invariance forces the coefficient of $b$ to vanish since its difference is $\zeta^2c$ times that coefficient. The identity $H_\lambda=h^2+\zeta^{-2}hc$ follows from the root equation and $ac=b^2$. Since $A,W$ are fixed, the covering ring's free decomposition gives
\[
 W_2=k[u,v,A,W]/(A^2-uvW),\quad u=h,\ v=h+\zeta^{-2}c,\quad\deg(u,v,A,W)=(1,1,3,4).
\]

\paragraph{Wild triple quotient of $M_3$.} Choose the residual generator $t\mapsto t+1$. With the above $u,v,z$, it acts by $(u,v,z)\mapsto(-v,u-v,z-v)$. The last equality follows from the logarithmic change of the eigenfunction $t^{-2}-1$ by the factor $t^3/(t^3+1)$. Set $s=u+v,d=v$ and
\[
 D=d^3-s^2d=F,\quad Q=sz-d^2+sd,\quad N=z(z-d)(z+d-s).
\]
The ambient invariant algebra is $k[s,D,Q,N]/(s^3N-Q^3+s^2Q^2-D^2)$, with degrees $(1,3,2,3)$. The invariants satisfy the relation by expansion; after inverting $s$ they have the full invariant fraction field (eliminate $z$ and take translation invariants in $d$). The hypersurface is normal by Serre's criterion: the derivative with respect to $N$ is $s^3$, and on $s=0$ the equations for a singular point force $D=Q=0$. Thus the singular locus has codimension two, while the hypersurface is Cohen--Macaulay. Both $d,z$ are integral over it by their monic cubics, proving the ambient assertion.
The three divisibility conditions form one orbit. At the branch $d=0$ use the monomial valuation with $v(d)=3$, $v(z)=-1$, $v(s)=0$. The values of $D,Q,N$ are $3,-1,-3$. Write the invariant polynomial uniquely as $\sum_{r=0}^2 f_r(s,D,N)Q^r$. For a monomial $s^aD^bN^qQ^r$ the value is $3b-3q-r$. Distinct $r$ give distinct classes modulo three. Within a class, at fixed value, the difference $b-q$ is fixed. Factoring out the corresponding common monomial leaves distinct powers of the independent residues of $DN$ and of $s$, so the leading terms cannot cancel. Thus nonnegativity is exactly $b\ge q$ for $r=0$ and $b\ge q+1$ otherwise. The invariant subalgebra is
\[
 W_3=k[s,D,C,A,B],\quad C=DN,\ A=DQ,\ B=DQ^2,
\]
inside the ambient invariant hypersurface. Equivalently it is free over $k[s,D,C]$ on $1,A,B$ with products
\[
 A^2=DB,\quad AB=s^3DC+s^2DB-D^4,\quad B^2=s^3AC+s^2AB-D^3A.
\]

\paragraph{Wild double quotient of $M_4$.} The translation $t\mapsto t+1$ sends $r$ to $r^{-1}$, exchanges $u,v$, and sends $z$ to $z+u+v$. The logarithmic change is $dr/r$ (the eigenfunction changes by $1/r$). Put $s=u+v,N=uv,Z=z+u$. The ambient invariant ring is $k[s,N,Z]$, by the free basis $1,u$ and $u^2+su+N=0$. At $u=0$ the branch valuation has values $(0,4,-1)$ on $(s,N,Z)$, and at $s=0$ the values are $(2,0,-1)$; the third branch is conjugate to the first. The leading monomials are independent in each valuation. Hence $s^c N^a Z^b$ is allowed exactly when $4a\ge b$ and $2c\ge b$. Splitting $b$ modulo four gives the algebra
\[
 W_4=k[s,N,NsZ,NsZ^2,Ns^2Z^3,Ns^2Z^4],\qquad\deg(s,N,Z)=(1,2,1).
\]

\subsection{The supersingular full two-torsion case}\label{qb:sec:m2}
In case (h) of \cite[\S5.2.2]{Martin}, the group scheme is $M_2=E[2]$ for a supersingular elliptic curve in characteristic two. Its action on the cuspidal curve is
\begin{equation}\label{qb:eq:m2-action}
t\longmapsto t+\epsilon+(\lambda t^2+t^4)\epsilon^2,
\qquad \epsilon^4=0,\quad\lambda\in k^*.
\end{equation}

\subsubsection{Compatible coordinates and quotient charts}
Choose coordinates
\[
E:\quad y^2+\lambda y=x^3,
\qquad\omega_E=dx/\lambda.
\]
The parameter $\epsilon=x/y$ at the origin gives
\[
\Delta(\epsilon)=\epsilon\otimes1+1\otimes \epsilon+\lambda \epsilon^2\otimes \epsilon^2
\]
on $E[2]$, as in \cite[Remark~5.14]{Martin}. This identifies the acting group in \eqref{qb:eq:m2-action} with $E[2]$.
An automorphism of this group with fixed $\lambda$ has the form $\epsilon\mapsto c \epsilon+d \epsilon^2$, where $c^3=1$; comparing the coproduct excludes an $\epsilon^3$ term. The scalar part extends to an automorphism of $E$, and the $d \epsilon^2$ part can be absorbed by translating $t$: conjugation changes the constant coefficient of $\epsilon^2$ by $b^4+\lambda b^2$, and this polynomial is surjective on the algebraically closed field $k$.

Let $A_0=E/E[2]$; as a curve it is the second Frobenius twist of $E$. Use the two rational primitives
\[
z_0=x/\lambda,\qquad z_1=y/x^2,
\qquad dz_0=dz_1=\omega_E.
\]
The first is regular away from the origin, the second away from the point $P=(0,\lambda)$; they therefore define a two-open cover $U_0,U_1$ of $A_0$, after taking the corresponding opens under the radicial map $E\to A_0$. Translation by $E[2]$ gives, for either primitive,
\begin{equation}\label{qb:eq:m2-zaction}
z_i\longmapsto z_i+\epsilon+\lambda z_i^2\epsilon^2.
\end{equation}
For example $x\mapsto x+\lambda \epsilon+x^2\epsilon^2$; substituting the addition formulas also verifies \eqref{qb:eq:m2-zaction} for $y/x^2$.

Put $a_i=z_i^4\in\OO(U_i)$. Then
\[
\eta=da_i
\]
is a global nowhere-zero invariant differential on $A_0$. Indeed $a_0=x^4/\lambda^4$ is the affine $x$-coordinate divided by $\lambda^4$ on the Frobenius twist, and $a_0-a_1$ is a square.

Define invariant functions on the quotient by
\begin{equation}\label{qb:eq:m2-functions}
q=t^4,\qquad
w_i=t^2+z_i^2,\qquad
h_i=\lambda w_i+q,\qquad
b_i=t+z_i+h_i z_i^2.
\end{equation}
Using \eqref{qb:eq:m2-action} and \eqref{qb:eq:m2-zaction} verifies their invariance directly. Their relations are
\begin{equation}\label{qb:eq:m2-model}
w_i^2=q+a_i,\qquad b_i^2=w_i+a_i h_i^2.
\end{equation}
They give the quotient charts over $U_i$ with $q$ finite. Adjoining $z_i$ recovers $t=b_i+z_i+h_i z_i^2$; thus the displayed chart becomes the original product chart after the faithfully flat torsor base change. Differentiation gives
\begin{equation}\label{qb:eq:m2-differentials}
\delta:=dq=\eta,\qquad dw_i=h_i^2\delta.
\end{equation}
Consequently $\delta,db_i$ are a regular cotangent basis on these charts.

The map $g$ is given by $q$. The map $\mathbb A^1_t\to\mathbb A^1_q$, $q=t^4$, is an $E[2]$-torsor for this action: if $\Delta=t'-t$ and $t'^4=t^4$, then $\Delta^4=0$, and the unique group parameter carrying $t$ to $t'$ is
$\epsilon=\Delta+(\lambda t^2+t^4)\Delta^2$.
This verifies the torsor identity scheme-theoretically. Consequently $g$ over $\mathbb A^1_q$ is the associated $E$-torsor, obtained as the contracted product with $E$ under the translation action.

\subsubsection{Gluing a meromorphic complementary form}
Set
\begin{equation}\label{qb:eq:m2-local-beta}
\beta_i=db_i+
 \bigl(\lambda^3w_i^3+(\lambda q^2+1)w_i\bigr)\delta.
\end{equation}
On $U_0\cap U_1$ write
\[
c_{01}=(z_0+z_1)^2.
\]
This is a function on $A_0$. The elliptic equation implies
\begin{equation}\label{qb:eq:m2-transition-coefficient}
z_0+z_1+\lambda c_{01}z_0^2=\lambda a_0,
\qquad dc_{01}=\lambda^2c_{01}^2\eta.
\end{equation}
For the second identity, use the coordinates $X_4=x^4$ and $Y_4=y^4$ on the Frobenius twist: $c_{01}=Y_4/(\lambda^2X_4)$ and $Y_4^2+\lambda^4Y_4=X_4^3$.
It follows that
\[
w_1=w_0+c_{01},\qquad
b_1+b_0=\lambda a_0+h_0c_{01}+\lambda c_{01}^2.
\]
Substitution into \eqref{qb:eq:m2-local-beta} yields
\begin{equation}\label{qb:eq:m2-beta-transition}
\beta_1+\beta_0
 =\bigl(\lambda+\lambda^2qc_{01}^2+\lambda^3c_{01}^3\bigr)\eta
 =\lambda\eta+q\,dc_{01}+\lambda c_{01}\,dc_{01}.
\end{equation}

With $X_4,Y_4$ as above, put
\[
 Y_0=Y_4,\qquad
 Y_1=\frac{\lambda^8Y_4}{X_4^3}
     =\frac{\lambda^8}{Y_4+\lambda^4}.
\]
The function $Y_0$ is regular on $U_0$. The only possible finite pole of $Y_1$ is the point $(X_4,Y_4)=(0,\lambda^4)$ omitted from $U_1$, and at the point at infinity it has order three. Hence $Y_1$ is regular on $U_1$. The elliptic equation gives
\[
 a_0=\frac{X_4}{\lambda^4},\qquad
 a_1=\frac{Y_4}{X_4^2},\qquad
 c_{01}^2=a_0+a_1,\qquad
 \lambda^6c_{01}^3=Y_0+Y_1+\lambda^4.
\]
We may therefore take the regular forms
\[
 \rho_i=\lambda^2a_i\eta,\qquad
 \tau_i=\lambda^{-3}Y_i\eta
 \quad\text{on }U_i.
\]
Indeed, using \eqref{qb:eq:m2-transition-coefficient},
\begin{align*}
 \rho_1+\rho_0
 &=\lambda^2c_{01}^2\eta=dc_{01},\\
 \tau_1+\tau_0
 &=\bigl(\lambda+\lambda^3c_{01}^3\bigr)\eta
   =\lambda\eta+\lambda c_{01}\,dc_{01}.
\end{align*}
Thus
\begin{equation}\label{qb:eq:m2-global-beta}
\beta|_{g^{-1}(\mathbb A^1)\cap f^{-1}(U_i)}
=\beta_i+q\rho_i+\tau_i
\end{equation}
defines a global meromorphic form on $X$, regular over finite $q$. Here forms on $A_0$ are pulled back along $f$. Since $\eta$ trivialises the base cotangent bundle, these corrections are triangular changes of the basis $\delta,db_i$.

\subsubsection{The wild fibre and the quadratic cancellation}
Near $q=\infty$ put
\[
r=w_i^{-1},\qquad H=1+\lambda r+a_i r^2,
\qquad m=b_i/h_i.
\]
Equation~\eqref{qb:eq:m2-model} becomes
\begin{equation}\label{qb:eq:m2-cusp-chart}
m^2=a_i+\frac{r^3}{H^2},\qquad
q=r^{-2}+a_i,\qquad
\delta=\frac{r^2}{H^2}\,dr.
\end{equation}
The charts are smooth with cotangent basis $dr,dm$, and the reduced fibre $D=(r=0)$ satisfies $g^*(\infty)=2D$. They are the quotient charts at the cusp, since after adjoining $z_i$, the coordinates $r$ and $(m+z_i^2)H$ satisfy the ordinary cusp equation $M^2=r^3$ and equal $(t+z_i)^{-2}$ and $(t+z_i)^{-3}$, respectively.

In this regular frame, \eqref{qb:eq:m2-local-beta} has leading term
\begin{equation}\label{qb:eq:m2-beta-leading}
\beta=\lambda r^{-3}dr
       +\text{terms of order at least }-2.
\end{equation}
Its $dm$ coefficient is $r^{-2}H$. The corrections $q\rho_i+\tau_i$ are regular at $D$, because $\delta$ has order $2$ and $q$ has pole order $2$. In particular, $\delta\wedge\beta=H^{-1}dr\wedge dm$ is a unit at $D$ and is also a unit over finite $q$.

Define
\begin{equation}\label{qb:eq:m2-Theta}
\Theta=\beta^2+\lambda^2q^5\delta^2.
\end{equation}
Then
\begin{equation}\label{qb:eq:m2-Theta-leading}
\Theta=r^{-4}dm^2+\text{terms of order at least }-3.
\end{equation}
Write
$f_i=\lambda^3w_i^3+(\lambda q^2+1)w_i$. Then
\[
\beta_i=h_i\,dm+
 \bigl(m(\lambda h_i^2+1)+f_i\bigr)\delta.
\]
Using $m^2=a_i+w_i/h_i^2$ and $a_i=w_i^2+q$ gives
\begin{align*}
\beta_i^2+\lambda^2q^5\delta^2
={}&h_i^2dm^2+\left(
\lambda^6qw_i^4+\lambda^4w_i^3
 +\lambda^2q^2w_i+q+\frac{w_i}{h_i^2}
\right)\delta^2.
\end{align*}
The coefficient of the regular-frame monomial $dr^2$ has order at least $-2$ at $D$, while $h_i^2dm^2$ has order $-4$ and leading term $r^{-4}dm^2$. Squaring the regular corrections to $\beta_i$ does not change this leading term. This proves \eqref{qb:eq:m2-Theta-leading}.

\subsubsection{The graded presentation}
Over $g^{-1}(\mathbb A^1_q)$, the forms $\delta,\beta$ give a global cotangent frame. The $E$-torsor structure gives
\[
 H^0\bigl(g^{-1}(\mathbb A^1_q),\OO_X\bigr)=k[q],
\]
so a global symmetric tensor has polynomial coefficients in this frame.
Replacing each $\beta^2$ by \eqref{qb:eq:m2-Theta} gives a unique normal form
\begin{equation}\label{qb:eq:m2-normal}
\sum_i f_i(q)\delta^{n-2i}\Theta^i
+\sum_i g_i(q)\delta^{n-2i-1}\beta\Theta^i.
\end{equation}
Only nonnegative exponents of $\delta$ occur. Uniqueness follows from the monic quadratic relation defining $\Theta$ in the polynomial algebra on $\delta,\beta$ over $k(q)$.

If $d=\deg f_i$ or $\deg g_i$, the respective leading orders at $D$ are
\[
2n-8i-2d,\qquad 2n-8i-5-2d.
\]
The leading regular-frame monomial is $dr^{n-2i}dm^{2i}$, with nonzero coefficient (and an additional factor $\lambda$ in the odd case). Distinct $i$ give distinct frame monomials. The first orders are even and the second odd, so terms from the two sums cannot cancel a lowest pole. Thus \eqref{qb:eq:m2-normal} is regular exactly when
\begin{equation}\label{qb:eq:m2-degreebounds}
\deg f_i\leq n-4i,\qquad
\deg g_i\leq n-4i-3.
\end{equation}
A negative upper bound means that the coefficient is zero. Put
\[
 u=\delta,\quad v=q\delta,\quad A=\lambda^{-1}\delta^2\beta,\quad W=\lambda^{-2}\delta^2\Theta.
\]
By \eqref{qb:eq:m2-degreebounds} these tensors are global, and every term of the first sum in \eqref{qb:eq:m2-normal} is a $k[u,v,W]$-multiple of $1$, and every term of the second sum is a $k[u,v,W]$-multiple of $A$. Indeed, each coefficient monomial $q^j$ in the first sum occurs as $u^{n-4i-j}v^j W^i$ after multiplication by its scalar; the second sum is treated by factoring out $A$ and replacing $n$ by $n-3$. Hence $R(X)$ is a finite module over $k[u,v,W]$. The elements $u,v,W$ are algebraically independent: the ratio $v/u=q$ is transcendental over $k$, and $\Theta$ is monic quadratic in the independent cotangent variable $\beta$ over $k(q,\delta)$. Consequently the transcendence degree is three.

The identity defining $\Theta$ gives the homogeneous relation $A^2=u^2W+uv^5$. The preceding independent basis $1,A$ over $k[u,v,W]$ shows that this is the full relation ideal. Thus
\[
 S_2=k[u,v,A,W]/(A^2-u^2W-uv^5),\qquad\deg(u,v,A,W)=(1,1,3,4).
\]
The saturated line of $\delta$ is $g^*\OO(1)$ because its divisor is $2D=g^*(\infty)$, and the determinant $\delta\wedge\beta$ is nowhere zero. The cotangent sequence with quotient $g^*\OO(-1)$ is nonsplit: the split formula would give four sections in degree two, whereas this presentation gives three.
\subsection{Classification and Hilbert series}\label{sec:qb-table}

The following theorem uses the group types and parameters of \cite[Section~5.2]{Martin}. The group scheme $\alpha_9$ does not occur, by \cite[p.~489]{Lang} and \cite[Remark~5.12]{Martin}. The presentations follow from the preceding computations.
\begin{theorem}\label{thm:qb-exact}
The ring of a quasi-bielliptic surface is as follows:
\begin{center}\small
\begin{tabular}{@{}cll|cll@{}}\toprule
$p$&$G$&$R(X)$&$p$&$G$&$R(X)$\\\midrule
3&$\mu_3$&$M_3$&2&$\mu_2$&$M_{2,\lambda}$\\
3&$\mu_3\times\Z/2\Z$&$M_3^\iota$&2&$\mu_2\times\Z/3\Z$&$M_{2,0}^{C_3}$\\
3&$\mu_3\times\Z/3\Z$&$W_3$&2&$\mu_2\times\Z/2\Z$&$W_2$\\
3&$\alpha_3$&$A_1$&2&$\mu_4$&$M_4$\\
3&$\alpha_3\times\Z/2\Z$&$P_3$&2&$\mu_4\times\Z/2\Z$&$W_4$\\
 &&&2&$\alpha_2$&$A_2$\\
 &&&2&$\alpha_2\times\Z/3\Z$&$A_2^{C_3}$\\
 &&&2&$M_2$&$S_2$\\\bottomrule
\end{tabular}
\end{center}
Here $S_2$ is the hypersurface of Subsection~\ref{qb:sec:m2}, $M_2=E[2]$ for supersingular $E$, $\iota$ is the involution of Subsection~\ref{sec:qb-quotients}, and $C_3=\Z/3\Z$. Both additive parameters in characteristic two give $A_2$; $\lambda$ is unrestricted for $\mu_2$ alone. For each algebra in the table without an invariants superscript, the free module basis below determines every homogeneous space, and the multiplication is the one specified above.
\end{theorem}
\begin{center}\small
\begin{tabular}{@{}llll@{}}\toprule
Algebra&Polynomial generators&Degrees&Free basis (degree shifts)\\\midrule
$A_1$&$u,v,w$&$(1,1,2)$&$1$ $(0)$\\
$A_2$&$a,c,w$&$(1,1,2)$&$1,b$ $(0,1)$\\
$P_3$&$u,P,T$&$(1,2,4)$&$1,Q$ $(0,3)$\\
$M_3$&$u,v,C$&$(1,1,6)$&$1,A,B$ $(0,4,5)$\\
$M_{2,\lambda}$&$a,c,W$&$(1,1,4)$&$1,b,A,bA$ $(0,1,3,4)$\\
$M_4$&$u,v,C$&$(1,1,8)$&$1,A,B,T$ $(0,4,5,7)$\\
$W_2,S_2$&$u,v,W$&$(1,1,4)$&$1,A$ $(0,3)$\\
$W_3$&$s,D,C$&$(1,3,6)$&$1,A,B$ $(0,5,7)$\\
$W_4$&$s,N,C$&$(1,2,8)$&$1,A,B,T$ $(0,4,5,7)$\\\bottomrule
\end{tabular}
\end{center}
In the $M_4,W_4$ rows, $A,B,T,C$ are the four displayed generators involving the complementary variable in increasing degree. If a row has generator degrees $d_1,d_2,d_3$ and basis shifts $e_r$, its Hilbert series is $\sum_r t^{e_r}/\prod_i(1-t^{d_i})$; the degree-$n$ basis is obtained by multiplying each indicated module basis element by the monomials with weighted degree $n-e_r$. For the three invariant rows the explicit congruence bases above determine the graded spaces and their multiplication. The Hilbert series are
\begin{align*}
 H_{M_3^\iota}(t)&=\frac12\left(\frac{1+t^4+t^5}{(1-t)^2(1-t^6)}+
 \frac{1-t^4-t^5}{(1-t)(1+t)(1+t^6)}\right),\\
 H_{A_2^{C_3}}(t)&=\frac13\sum_{r=0}^2\frac{1+\xi^{2r}t}{(1-\xi^rt)(1-t)(1-\xi^rt^2)},\\
 H_{M_{2,0}^{C_3}}(t)&=\frac13\sum_{r=0}^2\frac{(1+\xi^{2r}t)(1+\xi^{2r}t^3)}{(1-\xi^rt)(1-t)(1-\xi^{2r}t^4)}.
\end{align*}
Here $\xi\in\mathbb C$ is a primitive cube root of unity, used in the character sums for the integer dimensions. In particular the dimensions for $A_1,A_2$ are $\lfloor(n+2)^2/4\rfloor$ and $\binom{n+2}{2}$, respectively. The two rings $W_2$ and $S_2$ have the same Hilbert series, but their multiplication laws differ. All the algebras have transcendence degree three, in agreement with Proposition~\ref{qb:cor:sakai}.

\section{Graded algebras of exceptional Enriques surfaces}\label{app:enriques-rings}

We describe the exceptional Enriques algebras by pole filtrations and graded presentations, using the notation of Section~\ref{sec:enriques}.
For the hyperbolic types we give the precise filtration on the affine ratio algebra; for the two $T_{2,3,7}$ families we also give free graded bases.
For the parabolic type $T_{3,3,3}$ we instead compute the algebra from its elliptic pencil.
Let $e$ be a nonzero global one-form, used as the rational homogeneous coordinate of degree one, so that the ambient rational symmetric field is $L=k(\PP(\Omega_S^1))(e)$. For a finitely generated subalgebra $C$ of the degree-zero fraction field and the negative $w$ of a divisorial valuation, write
\[
 \mathcal R_d(C,w)=\bigoplus_{n\ge0}e^n\{f\in C:w(f)\le dn\}\subset k(\PP(\Omega_S^1))[e].
\]
We put $w(0)=-\infty$; this is the Rees algebra of the increasing pole filtration sampled at the levels $dn$, with grading by symmetric degree.

\subsection{A single boundary valuation}\label{app:single-boundary}

For the cases treated by finite normalisation, the pole filtration follows directly from the height-one localisations.

\begin{lemma}\label{lem:exact-normalisation-filtration}
In the setting of Lemma~\ref{lem:normalisation-criterion}, suppose $A_i=e^{d_i}b_i$ and that a finitely generated degree-zero domain $C\subset k(\PP(\Omega_S^1))$ contains the $b_i$, is integral over $k[b_1,b_2,b_3]$, and contains every degree-zero ratio of a global homogeneous tensor. If $d=v(e)$ and $w=-v|_{k(\PP(\Omega_S^1))}$, then
\[
 R(S)=\mathcal R_d(C,w).
\]
\end{lemma}
\begin{proof}
Necessity follows from the assumptions on $C$ and $v$. Conversely, if $f\in C$ and $w(f)\le dn$, then $e^nf$ is integral over $P_0[e^{-1}]$ and nonnegative for $v$. The uniqueness of the valuation in Lemma~\ref{lem:normalisation-criterion} and Lemma~\ref{lem:finite-boundary} make $e^nf$ integral over $P_0$, hence an element of $R(S)$.
\end{proof}

We can now describe the graded algebras in all five hyperbolic cases.

\begin{theorem}\label{thm:hyperbolic-exact}
For the hyperbolic conductrices use the explicit degree-zero affine algebras defined in Section~\ref{sec:enriques} and $w=w_{p_1}$, the negative of the Gauss extension of the valuation at the short branch. Then
\[
\begin{array}{c|l|c}
\text{type}&C& R(S)\\\hline
T_{2,3,7}\text{ classical}& C_0[Q_c,P_c]&\mathcal R_4(C,w)\\
T_{2,3,7}\text{ supersingular}& k[u,T,z]/(z^2+u^7+T+uT^4)[Q_c]&\mathcal R_4(C,w)\\
T_{2,4,5}\text{ classical},\ a b\ne0& C_0[q_0,P_{\rm new}]&\mathcal R_2(C,w)\\
T_{2,4,5}\text{ supersingular}& k[y,T_s,z_s]/(z_s^2+bz_s+y^7+aT_s+yT_s^4)[dT_s/e]&\mathcal R_2(C,w)\\
T_{2,4,5}\text{ classical},\ a=0& C_G[J/Q_c]&\mathcal R_2(C,w).
\end{array}
\]
Here brackets after a quotient ring denote adjoining the displayed rational cotangent ratio inside $k(\PP(\Omega_S^1))$. The algebras in the first two rows are the normalisations of polynomial algebras with generator degrees $(1,3,7,7)$ in finite field extensions of degree $96$; the third is the normalisation of a polynomial algebra of degrees $(1,2,19,9)$ in a finite field extension of degree $112$. They are finite modules of ranks $96,96,112$ over these polynomial subalgebras. The first two admit the free bases of Theorem~\ref{thm:237-exact-basis}. The last two rows describe the rings via their pole filtrations.
\end{theorem}
\begin{proof}
For the first three rows, apply Lemma~\ref{lem:exact-normalisation-filtration} to the finite maps, global tensors and residue-degree equalities in Section~\ref{sec:fg237}. Taking squares of the three ratios in the first two cases does not change integrality.

For the supersingular $T_{2,4,5}$ surface, let $\mathcal Y,\mathcal L,\mathcal E$ be the stack, line bundle and cotangent bundle of Lemma~\ref{lem:ss245-lift}. We first prove the equality
\begin{equation}\label{eq:ss-exact-stack}
 R(S)=\bigoplus_{n\ge0}H^0(\mathcal Y,\Sym^n\mathcal E).
\end{equation}
Indeed the two surfaces agree off the contracted chain and the contracted point. A tensor on $S$ extends to the regular cyclic cover across its closed point by reflexivity, and hence to $\mathcal Y$ by descent. Conversely, the saturated sequence $0\to\mathcal L\to\mathcal E\to\mathfrak a\mathcal L^{-1}\to0$ and the symmetric filtration of Theorem~\ref{thm:exactfiltration-new} apply on the smooth stack. Since $\mathcal L$ has an ample descending power, every symbol in filtration degree $j>n/2$ vanishes. The middle filtration degree, when $2j=n>0$, also vanishes, because $\mathfrak a$ has a nonempty zero scheme. Thus a global tensor has $j\le n/2$. Locally on the cyclic cover it is the product of $n-j$ factors from the saturated line and a regular tensor of degree $j$: the filtration has this description by multiplication by a primitive line at codimension-one points and extension across the closed point. On returning to $S$, its order at the $i$-th curve of the chain is at least $((n-j)N_{9,i}-j d_i)/9\ge0$, by the differential and line-frame bounds in Subsection~\ref{sec:enr-local-ss-anchors}. Hence it extends to $S$. This proves \eqref{eq:ss-exact-stack} compatibly with products.

On the affine complement of the star, the displayed hypersurface has unit $z_s$-partial derivative $b$; $e=dy,dT_s$ are a basis. A homogeneous tensor is therefore regular there if its ratio is a polynomial in $dT_s/e$ over the coordinate ring of that complement and has transverse degree at most $n$. The only further divisor on $\mathcal Y$ is the short branch. At its generic point, in a regular frame with primitive conductrix vector, $dT_s/e$ has transverse coefficient of pole order four, since $e\wedge dT_s=b\omega$ and $\ord_{p_1}(e)=2$. If $f=\sum_{i=0}^j f_i(dT_s/e)^i$, $f_j\ne0$, the highest transverse coefficient gives $w(f)\ge4j+w(f_j)$. Every nonzero scalar $f_j$ in the affine coordinate ring has $w(f_j)\ge0$: otherwise boundary comparison (Lemma~\ref{lem:boundary-comparison}) would make it a global function vanishing on the short branch. Thus $w(f)\le2n$ implies $j\le n/2$. It makes $e^nf$ regular at the short branch and on the affine open. Hartogs on the cyclic cover and \eqref{eq:ss-exact-stack} make it global on $S$. The conditions are necessary because a global tensor is regular at every prime divisor.

For the special classical case, necessity follows from Lemma~\ref{lem:sp245-relative}. For sufficiency choose the least $h\ge0$ such that $f=Q_c^{-h}F$ with $F\in J^h$. If $h>0$, the colon identity in Lemma~\ref{lem:sp245-trace} shows that $F$ has nonzero reduction modulo $Q_c$. Its divided reduction satisfies the two inequalities \eqref{eq:spcone}, by the branch-restriction estimate of Lemma~\ref{lem:sp245-trace} and $w(F)\le2n+5h$. In particular $38h\le10n$. For $h=0$ this bound is automatic. Apply the weighted compactification estimate in the proof of Lemma~\ref{lem:sp245-anchors}, now to this arbitrary numerator:
\[
 w_{C_{\mathrm{cusp}}}(f)\le \tfrac43(n+h)\le2n,
 \qquad \deg_{q_x}f\le(2n+5h)/9\le n/2.
\]
Lemma~\ref{lem:sp245-relative} then gives $e^nf\in R_n(S)$.
\end{proof}

\subsection{A common free basis in type $T_{2,3,7}$}\label{app:237-basis}

The following calculation gives twelve-element free bases over a polynomial algebra of degree-zero ratios.
The initial forms show that these bases are compatible with the pole filtration, so Theorem~\ref{thm:hyperbolic-exact} then gives the homogeneous spaces of $R(S)$ without further cancellation tests.

\begin{theorem}\label{thm:237-exact-basis}
For the classical model of Subsection~\ref{sec:models237}, write $Q=Q_c,P'=P_c$, put $J'=uH+sy$ and $V'=sQ+W^2/a$. Use the list
\[
 (M_i)_{i=1}^{12}=(1,H,u,y,Hy,H^2,W,HW,yW,HyW,J',V').
\]
For the supersingular model write $u=s$, $T=T_s$, $z=z_s$, $Q=Q_c$, $P'=P_c$, $J'=HT+uz$, and put $W'=Tz+u^2H$, $V'=TQ+J'W'$. Use the list
\[
 (M_i)_{i=1}^{12}=(1,H,T,z,Hz,H^2,J',HJ',zJ',HzJ',W',V').
\]
In both cases the pole weights of the listed elements, in the indicated order, are
\[
 (r_i)=(0,7,9,10,17,14,10,17,20,27,13,18).
\]
With $s=u$ in the supersingular case, the monomials
\[
 e^n s^a Q^b (P')^c M_i,\qquad a,b,c\ge0,\quad 6a+14b+14c+r_i\le4n,
\]
form a basis of $R_n(S)$. The ring is free of rank $96$ over $k[e,e^3s^2,e^7Q^2,e^7(P')^2]$ with basis
\[
 e^{d_{i,\epsilon}}s^{\epsilon_1}Q^{\epsilon_2}(P')^{\epsilon_3}M_i,\quad
 d_{i,\epsilon}=\left\lceil\frac{r_i+6\epsilon_1+14\epsilon_2+14\epsilon_3}{4}\right\rceil,
 \quad\epsilon\in\{0,1\}^3.
\]
Its Hilbert series is
\[
 H_S(t)=\frac{\displaystyle\sum_{i,\epsilon}t^{d_{i,\epsilon}}}
 {(1-t)(1-t^3)(1-t^7)^2}.
\]
Multiplication in either basis is that of the respective explicit degree-zero algebra in Theorem~\ref{thm:hyperbolic-exact}.
\end{theorem}
\begin{proof}
First we establish the affine module bases. In the classical case differentiating the scalar relations of Subsection~\ref{sec:models237} gives
\begin{align*}
 (H^2+1)y&=auQ+as(P'+s^3),\\
 (H^2+1)(W+sH)&=auP'+a(H+s^2)Q+aus^3,\\
 H^4&=1+auH^2+au+a(W+sH)Q+ay(P'+s^3).
\end{align*}
Over $k[s,Q,P']$, these reduce $H^2y,H^2W,H^4$; multiplying the last identity by $u$ and using the scalar relations reduces $uH^4$ to
\[
 u+asH^3+as^3H^2+asH+as^3+a(H+s^2)yQ+a(sW+s^2H)(P'+s^3).
\]
The auxiliary weights $(1,1,1,2)$ on $(H,u,y,W)$, with weight zero on the base algebra, decrease in these substitutions. Together with the scalar span over $k[s,H]$ this leaves the twelve elements $1,H,H^2,H^3,u,uH,uH^2,uH^3,y,Hy,W,HW$. The scalar relations replace $uH,uH^2,uH^3$ by $J',yW,HyW$, successively; the equality
\[
 V'=sQ+H^3/a+uH+H/a+us^2+s^2/a
\]
replaces $H^3$. These are invertible elementary changes of spanning set.

In the supersingular case the identities
\[
 T^2=H+u^3,\quad z^2=T+uH^2,\quad HT=J'+uz,\quad
 H^2=uW'+J'T,\quad (J')^2=H^3+u^2T
\]
show that $1,H,T,z,Hz,W'$ span the scalar ring over $k[u,J']$. The span is stable under the generators $T,z$ of the scalar ring over $k[u]$: the remaining products reduce by
\begin{align*}
 T(Hz)&=J'z+uT+u^2H^2,& TW'&=Hz+u^2J',\\
 z(Hz)&=J'+uz+u((J')^2+u^2T),& zW'&=H+u^3+uJ'H.
\end{align*}
Adjoin $Q$ and use the monic equation $(J')^2=P'+uQ$ to obtain twelve spanning elements over $k[u,Q,P']$. Replace $TJ'$ by $H^2$ and $W'J'$ by $V'$. This gives the stated list.

We check independence and the filtration simultaneously. In the charts at $p_1$ of Subsections~\ref{sec:enr-local-237cl-res} and~\ref{sec:enr-local-237ss}, let $\xi=\operatorname{in}(x_0)$ and use the independent residues $\chi,\omega$ from those charts. Up to nonzero constants the initials of the three base ratios are $\xi^6,\xi^{14}\chi^2,\xi^{14}\omega$. In the classical model the scalar initial forms of $H,u,y,W,J'$ are $\xi^7,\xi^9,\xi^{10},\xi^{10}\chi,\xi^{13}\chi$; the last follows from $J'=X_c^3z_0/T_c^5$ in the chart at $p_1$. For $V'$, write $dy=g_1+\alpha e$ with $g_1=X_c^3 T_c^{-4}dz_0$, whose ratio by $e$ has pole at most eleven, and $\alpha=((H^2+au+1)/a)y/u+su$. Direct multiplication using the scalar relations gives
\[
 V'=s(g_1/e)+\frac{H^2J'+J'+as^2W+asH^2+us^2}{au}.
\]
The six summands have pole bounds $17,18,4,13,11,12$, respectively, with the second exact. Hence $\operatorname{in}(V')\sim\xi^{18}\chi$.
In the supersingular model the scalar initial forms of $H,T,z,J'$ are $\xi^7,\xi^9,\xi^{10},\xi^{10}\chi$. The identity $uW'=H^2+J'T$ gives $\operatorname{in}(W')\sim\xi^{13}\chi$. Writing $\tau_g=g/e$ as in Subsection~\ref{sec:enr-local-237ss}, we have $Q=\tau_g+((J')^2+z)/u$ and
\[
 V'=T\tau_g+(J'H^2+Tz)/u.
\]
The weights of these three terms are $17,18,13$; thus again the initial of $V'$ is a nonzero multiple of $\xi^{18}\chi$.

Consequently in both lists the initials are $\xi^{r_i}\chi^{\epsilon_i}$ up to constants, with $\epsilon_i=0$ for the first six and $1$ for the last six. The initial forms of all affine module monomials are
\[
 \xi^{6a+14b+14c+r_i}\chi^{2b+\epsilon_i}\omega^c
\]
up to constants. They are distinct: the $\omega$-exponent determines $c$, the $\chi$-exponent determines $b,\epsilon_i$, and in each group the six $r_i$ are distinct modulo six. The $\xi$-exponent then determines $i,a$. No highest weight cancels. This proves the affine free basis and its exact pole filtration. Theorem~\ref{thm:hyperbolic-exact} identifies $R_n(S)$ with the span of the monomials of pole weight at most $4n$, multiplied by $e^n$. Splitting the three exponents into their parities gives the free graded basis and the Hilbert series.
\end{proof}

The numerator of the Hilbert series is
\[
\begin{aligned}
 N(t)={}&1+2t^2+3t^3+8t^4+8t^5+11t^6+9t^7+12t^8\\
 &+9t^9+11t^{10}+8t^{11}+8t^{12}+3t^{13}+2t^{14}+t^{16}.
\end{aligned}
\]
Thus $N(1)=96$, and the first homogeneous dimensions are
\[
 (h_0(S),\ldots,h_8(S))=(1,1,3,7,15,25,40,59,81).
\]

\subsection{Parabolic conductrices: the elliptic pencil}\label{app:333}

For the parabolic conductrices the presentations depend on the elliptic pencil and, in the classical case, on the multiplicities of the roots of a quartic.

\begin{theorem}\label{thm:333-exact}
Let $S$ have conductrix of type $T_{3,3,3}$. If $S$ is supersingular, $R(S)$ is a polynomial algebra on generators of degrees $(1,2,4)$. If $S$ is classical, let $P_{333}$ be the quartic of the normal form defined below. For root multiplicities $1+1+1+1$ and $3+1$, the algebra is polynomial with generator degrees $(1,2,12)$ and $(1,2,8)$, respectively. For root multiplicities $2+1+1$, it is the graded hypersurface
\[
 k[e,U,V,W_{20}]/\big(V^2-(U-y_0e^2)^2W_{20}-B_{12}(e,U)V\big),
\]
with generator degrees $(1,2,12,20)$. Here $y_0$ is the reciprocal of the double root, and $B_{12}$ is the homogeneous polynomial of degree twelve given by the formula following \eqref{eq:333-double-ring}.
\end{theorem}

The proof uses the elliptic pencils in the normal forms of \cite[Theorems~1--2]{Salomonsson}. The contractions are those in \cite[Section~2, diagram~(1), and Section~3.2]{Salomonsson}, made explicit in Subsection~\ref{sec:common-contractions}: the exceptional curve of the last normalised blow-up and the terminal $E_6$ configuration survive on the minimal surface. We check regularity on the displayed charts and their resolutions. The following common calculation will be used for both pencils.

\begin{lemma}\label{lem:333-e6-orders}
Consider either of the terminal equations below, in coordinates $(U,T,R)$, with $F_R=T^2 u$ for a unit $u$. In the order $(E_o,E_a,E_{b1},E_{b2},E_{c1},E_{c2})$ of the $E_6$ graph (central vertex, short branch, two long branches), one has
\[
\begin{array}{c|rrrrrr}
 &E_o&E_a&E_{b1}&E_{b2}&E_{c1}&E_{c2}\\\hline
 \ord(T)&3&2&2&1&2&1\\
 \ord(U)&4&2&3&2&3&2\\
 \ord(dT)&2&2&2&0&2&0\\
 \ord(dU)&4&2&2&2&2&2
\end{array}
\]
The form $\vartheta=dU/(T^2u)$ satisfies $\ord_{E_i}(\vartheta)=-\ord_{E_i}(dT)$, and its wedge with $dT$ generates the canonical bundle near these curves.
\end{lemma}
\begin{proof}
For each of the two equations the part of weight twelve for weights $(4,3,6)$ on $(U,T,R)$ is $R^2+U^3+\lambda T^2R+\mu T^4$, with $\lambda\ne0$. The first blow-up, in the $U$-chart $T=Ut_1$, $R=Ur_1$, has equation $r_1^2+U+\cdots=0$ with $U$-partial derivative one along the reduced exceptional curve. This curve is $E_a$ with generic coordinates $(r_1,t_1)$; the strict transform of $T=0$ meets it transversely at $t_1=0$. In the $T$-chart $U=Tu_1$, $R=Tr_1$ the only singular point along the exceptional curve is the origin. Blowing up there, the chart $U=T^2u_2$, $R=T^2r_2$ gives two smooth exceptional components $r_2^2+\lambda r_2+\mu=0$, each with generic coordinates $(T,u_2)$. These are $E_{b2},E_{c2}$. In the complementary chart $u_1=\xi$, $T=\xi\tau$, $r_1=\xi\zeta$, the equation starts with
\[
 \zeta^2+\lambda\tau\zeta+\mu\tau^2+\xi^2\tau.
\]
The common origin is the only remaining singular point on these curves. Blow it up in the $\xi$-chart $\tau=\xi A$, $\zeta=\xi D$. The two new reduced curves have $D^2+\lambda AD+\mu A^2=0$ and $\xi=0$, with generic coordinates $(\xi,A)$. They meet at the origin, the only remaining singular point, whose quadratic cone is $D^2+\lambda AD+\mu A^2+\xi A=0$. The higher-weight terms of the original equations have order at least three in this chart at the origin. The cone is a smooth conic because $\lambda\ne0$. Its blow-up, $A=\xi a_0$, $D=\xi d_0$, gives the central curve $E_o$, with generic coordinates $(\xi,a_0)$. The two curves preceding it are $E_{b1},E_{c1}$; each joins the central conic to the corresponding end of the same root of $r_2^2+\lambda r_2+\mu$. The strict curve $E_a$ meets the central conic in the direction $[\xi:A:D]=[1:0:0]$, distinct from those two directions. This describes the entire $E_6$ graph. Each point blow-up has multiplicity two, and away from the listed points the exceptional loci are smooth by the partial derivatives that are units (or the smooth points of the tangent cone). In particular all six exceptional curves survive.

In the last two charts the expressions are $(T,U)=(\xi^2 A,\xi^3 A)$ and $(\xi^3a_0,\xi^4 a_0)$, respectively. At the two long ends $U=T^2u_2$, and at $E_a$ we have $\ord(U)=2$ and $T=Ut_1$. The coefficient of $dr_1$ in $dU$ has order two there, since the partial derivative with respect to $r_1$ of the divided equation is $Ut_1^2u$. Thus $dU$ and $dT$ both have order two at $E_a$. In the other charts direct differentiation gives the remaining entries of the table, in fact equality in the row for $dU$. At the strict transform of the fibre component $T=0$, $(T,R/U)$ are generic divisorial coordinates and $\ord(U)=0$, $\ord(dU)=2$ by $F_R=T^2u$ and the unit $U$-partial derivative. The hypersurface residue $dU\wedge dT/F_R$ generates the dualising sheaf and extends without a zero or pole by crepancy. This proves the assertions on $\vartheta$. The conductrix coefficients on $(E_o,E_a,E_{b1},E_{b2},E_{c1},E_{c2})$ are $(2,1,1,1,1,1)$, and the strict transform of the fibre component has coefficient one; the graph is obtained by attaching it to $E_a$. These identifications agree with \cite[Theorem~3.15(1)]{ESB}. The preliminary contractions are those of Subsection~\ref{sec:common-contractions}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:333-exact}]

\par\medskip\noindent\emph{Supersingular case.}  On the finite base chart with coordinate $\rho$, the model has equation
\[
 z^2+(\rho+\beta)z+\rho^7+(\rho^3+\alpha)t+t^3+\rho t^4=0.
\]
On the reciprocal fibre chart put $u=1/t$, $V=z/t^2$. Its equation is
\[
 V^2+(\rho+\beta)u^2V+\rho^7u^4+(\rho^3+\alpha)u^3+u+\rho=0.
\]
For $e=d\rho$ and $w=dt+(t^2+\rho^3)d\rho$, differentiation gives
\[
 w=(\rho^3+\alpha)du+(V+\rho^6u^2+\rho^2u+\rho^3)d\rho+(\rho+\beta)dV.
\]
Thus both forms are regular on the finite model and on its resolution. For $\rho\ne\beta$ the two forms give a frame: on the first chart the $z$-partial derivative is a unit, and on the reciprocal chart the determinant is $(\rho+\beta)$ times the hypersurface residue. The latter remains a unit on the smooth fibres. In particular the forms trivialise the restriction of the absolute cotangent bundle to the generic fibre, so a global degree-$n$ tensor has a unique expression $\sum_{j=0}^n f_j(\rho)e^{n-j}w^j$, with $f_j\in k(\rho)$. The frame excludes poles of the coefficients away from $\beta$ on the finite base.

At $\rho=\beta$ the strict fibre is reduced and integral: if $b_0^2=\beta$ and $t_0^2=\beta^3+\alpha$, its normalisation is
\[
 t=s^2,\qquad z=b_0s^4+s^3+t_0s+b_0\beta^3.
\]
Indeed $(z+b_0t^2+b_0\beta^3)^2=t(t+t_0)^2$. The $t$-partial derivative at its generic point is $(s^2+t_0)^2\ne0$. Here $(\rho-\beta,z)$ are generic divisorial coordinates (the $t$-partial derivative is a unit), $e$ is primitive and the residue of $w/e$ is
\[
 \frac{(\alpha+b_0)s^4+s^3+\beta^2s^2+t_0s+b_0\beta^3+\alpha\beta^3}{s^4+t_0^2}.
\]
It is nonconstant, by its cubic coefficient. The only possible singular point of the total finite model is at $\rho=\beta,t=t_0,z=z_*:=b_0\alpha$. To identify any extra primes, put $s_0=\rho+\beta$, $x_*=t+t_0$, choose $c_0^2=t_0$, and write $z=z_*+c_0x_*+b_0x_*^2+Z_*$. At the point the equation has the form
\[
 Z_*^2+x_*^3+s_0(\kappa_*+Z_*+A_*x_*+b_0x_*^2+x_*^4)
 +s_0^2(B_*+\beta x_*)+O(s_0^3),
\]
where $\kappa_*=z_*+\beta^6+\beta^2t_0+t_0^4$, $A_*=c_0+\beta^2$, and $B_*=\beta^5+\beta t_0$. If $\kappa_*\ne0$, the surface is smooth and this fibre is an integral cuspidal cubic. If $\kappa_*=0$ and $A_*\ne0$, the tangent cone $Z_*^2+s_0Z_*+A_*s_0x_*+B_*s_0^2$ is a smooth conic. A single blow-up gives the extra component of a type III fibre. Indeed the strict cuspidal curve meets this conic at the direction $[s_0:x_*:Z_*]=[0:1:0]$, with intersection multiplicity two. If $\kappa_*=A_*=0$, the cone splits into two distinct lines; the blow-up has two exceptional components. At their common point, in the chart $x_*=\ell,s_0=\ell P,Z_*=\ell Q$, the divided equation has linear term $\ell$ and quadratic cone on $\ell=0$ equal to $Q^2+PQ+B_*P^2$. Thus the blow-up is smooth there and the strict fibre $P=0$ joins the two distinct exceptional lines transversely at their intersection (type IV). In both singular cases the chart $s_0=\ell,x_*=\ell V,Z_*=\ell W$ is smooth on each generic exceptional point by the $W$-partial derivative one, giving coordinates $(\ell,V)$ and $\ord(s_0)=1$. All components of these fibres have multiplicity one and coefficient zero in $B$; $e=ds_0$ is primitive along each. The form $w$ is regular by pullback from the displayed finite chart. Clearing a putative pole of the $f_j$ at $\beta$ and reducing would give a nonzero polynomial over $k$ in this transcendental residue. Thus every $f_j$ belongs to $k[\rho]$.

At the wild fibre put $r=\rho^{-1}$ and use the reciprocal base coordinates $t_r=r^2t$, $z_r=r^5z$. The terminal substitution
\[
 r=AT^2,\qquad t_r=T,\qquad A=1+UT^2,\qquad z_r=T^5(U+RT)
\]
gives
\[
 R^2+U^3+A^4RT^2+\beta A^5(RT^4+UT^3)+\alpha A^8T^5=0.
\]
This is the last normalised blow-up at the wild half-fibre. Here $u_*=A^4+\beta A^5T^2$ is the unit in the $R$-partial derivative. Direct differentiation gives
\[
 e=A^{-2}dU,\qquad w=A^{-2}T^{-4}dT+UA^{-6}T^{-4}dU.
\]
By Lemma~\ref{lem:333-e6-orders} the two summands have orders respectively $(-10,-6,-6,-4,-6,-4)$ and at least $(-4,-4,-3,0,-3,0)$. Hence
\[
 \ord(e)=(4,2,2,2,2,2),\quad -\ord(\rho)=(6,4,4,2,4,2),\quad
 \ord(w)=(-10,-6,-6,-4,-6,-4).
\]
At the strict transform of $T=0$, use $e=A^{-2}T^2u_*\vartheta$: the form $e$ has order at least two and $w$ has order at least $-4$. These estimates prove that $e,\rho e^2,e^3w$ are global. At $E_{b1}$ the orders of $e,\rho,w$ are $(2,-4,-6)$; since $e\wedge w=A^{-4}T^{-2}u_*\vartheta\wedge dT$, its order is $-4$. The two leading cotangent vectors are therefore independent. The order of a polynomial tensor there is precisely $\min_j(2n-8j-4\deg f_j)$: distinct $j$ give independent symmetric monomials after normalisation. Thus $\rho^i e^{n-j}w^j$ is allowed precisely when $2i+4j\le n$. This proves
\begin{equation}\label{eq:333ss-poly}
 R(S)=k[e,\rho e^2,e^3w],\qquad H_S(t)=\frac1{(1-t)(1-t^2)(1-t^4)}.
\end{equation}
The three generators are algebraically independent by the generic frame and the transcendence of $\rho$.

\par\medskip\noindent\emph{Classical case.}  In the model with parameters $v\ne0,\alpha,\beta$, choose a base coordinate $x$ whose zero is the conductrix half-fibre and whose pole is the other half-fibre. Put $y=x^{-1}$ and $e=dx/x$. Set
\begin{align*}
 \xi&=v^2t+\beta x,& W&=z/x^2+v+\alpha v^{-2}x,\\
 A_q&=v^{-8}x^{-3},& C_q&=v^{-2}x^{-1},\\
 J_q&=x^{-1}+v^2+(\beta v+\beta^2v^{-2}+\beta^4v^{-8})x
       +(\alpha\beta v^{-2}+\alpha^2v^{-4})x^2+x^3 .
\end{align*}
Then $W^2+\xi W=A_q\xi^4+C_q\xi^2+J_q$. A prime on a base function denotes $x\,d/dx$. With $\omega=d\xi/\xi$, the absolute quadratic of leading relative coefficient one is
\[
 Q=\omega^2+\left(\frac{A_q'}{A_q}+\frac{J_q'}{J_q}\right)e\omega+
 \left(\frac{(A_q')^2}{A_q}\xi^2+\frac{A_q'J_q'W}{A_qJ_q\xi}
             +\frac{(J_q')^2}{J_q\xi^2}\right)e^2.
\]
We first establish the generic-fibre basis and then determine its extension across the fibres. The quartic and its reciprocal, with $\xi'=1/\xi$, $W'=W/\xi^2$, are smooth on the generic fibre: where $\xi\ne0$ the $W$-partial derivative is a unit, at $\xi=0$ the $\xi$-partial derivative is $W\ne0$, and the reciprocal chart exchanges $A_q,J_q$. In particular $d\xi/\xi$ generates the relative canonical bundle, since it agrees with $dW/W$ at the first end and the analogous form at the other end. Write $a_*=A_q'/A_q=1$, $j_*=J_q'/J_q$, $\kappa_*=a_*+j_*$. The absolute lift $\omega$ has the expression
\[
 \omega=dW/W+c_*e,\qquad c_*=\frac{A_q'\xi^4+C_q'\xi^2+J_q'}{\xi W}.
\]
If $b_*$ is the square coefficient in $Q$, its expression in this logarithmic frame is $b_*+c_*^2+\kappa_*c_*$. Multiplication by $\xi^2W^2$ makes its numerator regular and divisible by $\xi^2$: modulo $\xi^2$, use $W^2=J_q+\xi W$, $W^3=J_qW+\xi J_q$. The constant term cancels, and the coefficient of $\xi W$ is $(a_*+j_*)J_q'+a_*j_*J_q+(J_q')^2/J_q=0$. The reciprocal calculation interchanges $A_q,J_q$. Thus $Q$ is regular on the generic fibre and wherever $x,J_q$ are units.

The absolute cotangent extension on the generic fibre is nonsplit. Indeed a lift of the relative form would have the form $\omega+h e$ for a rational function $h$ on the fibre, with principal parts those of $c_*$ at $\xi=0$ and of the reciprocal expression at infinity. Over an algebraic closure of $k(x)$, put $s=W+\sqrt{J_q}$ near the first end. The equation gives $\xi W=s^2+O(s^4)$, and the residue of $c_*\,dW/W$ there is $J_q'/J_q$. At the other end the residue is $A_q'/A_q$. A rational differential $h\omega_{\mathrm{rel}}$ with these principal parts and no other poles would violate the residue theorem, since
\[
 \kappa_*=(v^2+(\alpha\beta v^{-2}+\alpha^2v^{-4})x^2)/J_q\ne0.
\]
Lemma~\ref{lem:generic-fibre} consequently gives the basis $e^{n-2r}Q^r$, $0\le2r\le n$, over $k(x)$.

\emph{The conductrix half-fibre.} For the classical model the original equation is
\[
 z^2+z(\beta x^3+v^2x^2t)+x^3+x^7+(v^3x^4+\alpha x^5)t+v^2x^3t^2+xt^4=0.
\]
Put $x=HT^2$, $t=T$, $z=Z_2T^3$. The preliminary transform is
\[
 Z_2^2+H^3+H+v^2H^2Z_2T^2+v^2H^3T^2+\beta H^3Z_2T^3+v^3H^4T^3+\alpha H^5T^5+H^7T^8=0.
\]
The preliminary tails are contracted as in Subsection~\ref{sec:common-contractions}; it remains to resolve the point $(T,H,Z_2)=(0,1,0)$.

Put $H=1+U$, $Z_2=R+U+vT$. The terminal equation is
\[
\begin{split}
 R^2+v^2T^2+U^3+v^2H^2(R+vT+1)T^2
 &+\beta H^3(R+vT+U)T^3\\
 &+v^3H^4T^3+\alpha H^5T^5+H^7T^8=0.
\end{split}
\]
Its weight-twelve part is $R^2+U^3+v^2RT^2+\beta vT^4$. With $h=v^2+\beta HT$, $u_*=H^2h$, the cotangent expressions are
\[
 e=\frac{T^2u_*}{H}\vartheta,\qquad
 \omega=\frac{v^2}{Th}dT+\frac{\beta T^3u_*}{h}\vartheta,
 \qquad \vartheta=\frac{dU}{T^2u_*}.
\]
In this frame $Q=S_0\vartheta^2+M_0\vartheta dT+T^{-2}(v^4/h^2)(dT)^2$, where $M_0=\kappa_*v^2Tu_* /(Hh)\in(T^3)$ and $S_0\in(U^2,T^2)$. For the last assertion, the $\omega^2$, mixed, and $j_*W/\xi$ contributions to $S_0$ are divisible by $T^2$; the two remaining terms reduce modulo $T^2$ to $H^{-1}$ and $H$, whose sum is $U^2/H$. Lemma~\ref{lem:333-e6-orders} now gives
\[
 \ord(x)=(6,4,4,2,4,2),\quad \ord(e)=(4,2,2,2,2,2),\quad
 \ord(Q)\ge(-2,0,0,-2,0,-2).
\]
At $E_a$, $e$ and $dT$ both have order two, and their wedge has order four; their leading directions are independent. The residue of $xQ/e^2$ contains a nonzero square in the transverse ratio, by the last term of the displayed expression for $Q$, whereas the mixed term vanishes to positive order. Hence this residue is transcendental over $k(E_a)$. For any sum $\sum b_r(x)e^{n-2r}Q^r$, noncancellation of these distinct powers at $E_a$ gives the necessary condition $p_r+r\le n/2$ for each nonzero coefficient, where $p_r=-\ord_0(b_r)$. For a single monomial with $p_r\ge r$ these bounds also suffice: substituting $n\ge2p_r+2r$ in the order estimates gives nonnegative orders on each component. This is the bound used for the lifts below.

\emph{The other half-fibre.} Put $y=1/x$, $y=V_0T_1^2$ in the reciprocal base model (fibre coordinates $t/x^2,z/x^5$). The terminal equation is
\[
\begin{split}
 0={}&Z_1^2+v^2V_0Z_1+V_0^3+V_0+T_1(\beta V_0^2Z_1+\alpha V_0^3)\\
 &+v^2V_0^3T_1^2+v^3V_0^4T_1^3+V_0^7T_1^8.
\end{split}
\]
It is smooth along $T_1=0$ by considering the partial derivatives with respect to $Z_1,V_0$. In the two normalised charts of Subsection~\ref{sec:common-contractions}, the extra term on the reduced fibre is now $v^2 V_0 Z_1$ (respectively $v^2 J Z'$ in the reciprocal chart). At the two attachments the same unit partial derivatives give two disjoint rational tails of multiplicity two and self-intersection $-1$. Their contractions leave the smooth genus-one curve $T_1=0$, the sole component of the second half-fibre. At its generic point $(T_1,V_0)$ are regular coordinates. With $h=v^2+\beta V_0T_1$, one has $\xi=T_1^{-3}V_0^{-2}h$, $e=dV_0/V_0$ and $\omega=v^2dT_1/(T_1h)+\beta T_1dV_0/h$. Write $G=y^3J_q$, $G_1=y^3J_q'$, units at $y=0$. Then $\kappa_*=(G+G_1)/G$ is divisible by $y$. In the reciprocal quartic coordinates the square coefficient of $Q$ is
\[
 v^{-8}h^2/V_0+j_*\left(Z_1/(hV_0)+\alpha v^{-2}V_0T_1/h+vV_0^2T_1^3/h\right)+V_0G_1^2/(Gh^2).
\]
This is regular at the generic point of $T_1=0$, and $yQ$ is regular there. The leading term of $Q$ is $T_1^{-2}(v^4/h^2)(dT_1)^2$; the normalised $e,dT_1$ are independent. Since $\ord(y)=2$, noncancellation implies $\ord_{y=0}b_r\ge r$ for each coefficient of a global tensor. In particular $y^rQ^r$ is regular along this half-fibre.

\emph{The remaining fibres.} Let $y_i$ be the reciprocal coordinates of the roots of $P_{333}(x)=v^8xJ_q$. They are finite and nonzero. At such a root take $\tau=y-y_i$ and denote its multiplicity by $m$. Then split the node formally by solving $\Lambda^2+\Lambda=C_q+A_q\xi^2$. With $\nu=W+\Lambda\xi$, $w_*=W+(\Lambda+1)\xi$, we have $\nu w_*=J_q$ and $\nu+w_*=\xi$. Set $Y=d\nu/\nu$, $Z_*=dw_*/w_*$, $\delta=dJ_q/J_q$, $\alpha_*=dA_q/A_q$. Substitution in the quadratic gives the identity
\[
 Q=YZ_*+\alpha_*Y+\alpha_*(\Lambda+1)\delta+A_q\xi^2\alpha_*^2.
\]
Write $J_q=\tau^m\epsilon_*$ with a unit $\epsilon_*$. Dividing $\nu$ by $\epsilon_*$ gives the equation $\nu w_*=\tau^m$; use the resolution charts $\nu=s^{i+1}t^i$, $w_*=s^{m-i-1}t^{m-i}$, $\tau=st$, $0\le i<m$. For the exceptional prime with index $i$, $1\le i<m$, the orders of $(\tau,\nu,w_*)$ are $(1,i,m-i)$; one may use $(s,t)$ at the generic point of $s=0$ in chart $i-1$. The two boundary directions $i=0,m$ are branches of the same strict fibre component: at $J_q=0$, setting $z=W/\xi+\sqrt{A_q}\xi$ gives $z^2+z=\sqrt{A_q}\xi+C_q$, which is irreducible by the simple pole at infinity. Thus the complete fibre is of type $I_m$. At the generic point of the strict component $(\tau,\xi)$ are regular coordinates. All have coefficient zero in $B$ and $e$ is primitive, since $e$ is a base unit times $d\tau$. The case $m=1$ has no exceptional prime. Write $p=ds/s$, $q=dt/t$. A logarithmic monomial $\tau^d p^u q^v$ is regular exactly when $d\ge\max(u,v)$. For odd $m$, the leading logarithmic term of $Q$ is $pq$, with remaining terms regular or a regular base differential times one logarithmic differential. Thus $\tau^rQ^r$ is regular.

For necessity, divide the tensor by its common factor $e^{n-2r}$; this preserves regularity at the generic points of the reduced fibre components since $e$ is primitive there. The quotient is regular also at their intersections, by Hartogs' extension principle. On the first resolution chart, write the quotient as $\sum_{l=0}^r b_l e^{2(r-l)}Q^l$. Put $d=\min_{b_l\ne0}(\ord_\tau b_l+2(r-l))$. Here $e$ is a unit times $\tau(p+q)$. We filter $k[[s,t]][s^{-1},t^{-1}]$ by total degree of its Laurent monomials and use this coefficient filtration in the regular frame $ds,dt$. Terms of larger total degree cannot cancel a nonzero term of least degree. The part of least total degree is $\tau^d$ times a nonzero linear combination of $(p+q)^{2(r-l)}(pq)^l$ over the residue field, since these polynomials are independent. Each logarithmic monomial has total degree $2r$ in $p,q$; regularity forces $d\ge\max(u,v)\ge r$ for each nonzero term $p^u q^v$. In particular $\ord_\tau b_r\ge d\ge r$.

For $m=2$ put $X=d\tau$ and $d\epsilon_*/\epsilon_*+\alpha_*=h_0 X$. On the first chart,
\[
 Q=(1+h_0\tau)p^2+h_0\tau pq+R_0,
\]
where $R_0$ is regular; the other chart exchanges $p,q$. This follows from the preceding identity since $Y,Z_*$ differ only by a regular base differential. Put $c_0=h_0(0)$ and $C=(1+c_0\tau)(X/\tau)^2$. Then $Q+C$ exchanges the two leading squares, up to regular terms. The product $\tau^{2\lceil r/2\rceil}Q^{\lfloor r/2\rfloor}(Q+C)^{\lceil r/2\rceil}$ is regular: replacing a leading square by $\tau pq$ increases the available multiplier by one and either logarithmic exponent by at most one. For the converse, again take $r$ to be the highest exponent of $Q$ and put $d=\min_{b_l\ne0}(\ord_\tau b_l+2(r-l))$. The least-total-degree part is now $\tau^d$ times a nonzero linear combination of the independent polynomials $(p^2+q^2)^{r-l}p^{2l}$. Its monomials have the form $p^{2i}q^{2(r-i)}$; one of the two exponents is at least $2\lceil r/2\rceil$. Hence $\ord_\tau b_r\ge d\ge 2\lceil r/2\rceil$. Away from the node the formula for $Q$ has at most a simple pole in the base coordinate when $m$ is odd (use $J_q'/J_q$ and $(J_q')^2/J_q$ in the two quartic charts); in the double-root case $Q$ is regular and the correcting square has at most a double pole. The stated multipliers therefore give regularity at the generic points of the strict fibres as well. At all other finite nonzero base values the smooth quartic frame gives regular coefficients.

We conclude that the highest coefficient $b_r$ of a global tensor is of the form $y^r g(y)$, with $g\in k[y]$ divisible by $g_r=\prod_i(y-y_i)^{m_i(r)}$ and $\deg g\le\lfloor(n-4r)/2\rfloor$, where $m_i(r)=r$ for odd multiplicity and $2\lceil r/2\rceil$ for a double root. Conversely every such coefficient lifts. Use $Q^r$ if there is no double root, and the balanced product $Q^{\lfloor r/2\rfloor}(Q+C)^{\lceil r/2\rceil}$ otherwise, multiplied by $e^{n-2r}y^rg$. The square correction is $C/e^2=y^2(1+c_0\tau)/\tau^2$ for $\tau=y-y_0$. It is regular at $y=0$ and has a pole of order at most one in $x$ at zero. Thus in expanding this product the coefficient of a lower power $Q^{r-l}$ has $x$-pole at most $\deg g+r+l$, and its bound $p_{r-l}+(r-l)\le n/2$ holds. Substitution in the conductrix order rows proves regularity of every term there (each bound is monotone in the pole order, so one may use the indicated upper bound). The other half-fibre and the finite nonzero fibres have already been checked. Since the surface is smooth, Lemma~\ref{lem:divisorial} finishes the lifting. In degree zero in $Q$, the same two half-fibre tests give $k[e,e^2y]$.

The only possible root-multiplicity partitions of $P_{333}(x)=v^8xJ_q$ are $1+1+1+1$, $2+1+1$, and $3+1$; the criterion in terms of its coefficients is given at the end of the proof.

If there is no double root, let $g_1=\prod_i(y-y_i)$ and $D=4+2\deg g_1$, equal to $12$ or $8$. Then
\[
 R(S)=k[e,U,V],\quad U=e^2y,\quad V=e^{D-2}yg_1Q,
 \qquad H_S(t)=\frac1{(1-t)(1-t^2)(1-t^D)}.
\]
For a double root with reciprocal coordinate $y_0$, let $g_1=g_r|_{r=1}$ and $g_2=g_r|_{r=2}$ as defined above, and choose $\tau=y-y_0$ and let $c_0$ be the value of $h_0$ at the double root computed above, so that $C=(1+c_0\tau)(d\tau/\tau)^2$. Define
\[
 V=e^{10}yg_1(Q+C),\qquad W_{20}=e^{16}y^2g_2 Q(Q+C).
\]
The local extension calculation proves regularity of both tensors. We obtain the presentation
\begin{equation}\label{eq:333-double-ring}
 R(S)\simeq k[e,U,V,W_{20}]/
 \big(V^2-(U-y_0e^2)^2W_{20}-B_{12}(e,U)V\big),
\end{equation}
where $\deg(e,U,V,W_{20})=(1,2,12,20)$ and $B_{12}$ is the homogeneous polynomial obtained by homogenising
\[
 y^3\frac{g_1(y)}{(y-y_0)^2}\big(1+c_0(y-y_0)\big)
\]
to degree six in $(y,1)$, evaluated in $(U,e^2)$. In particular $H_S(t)=(1+t^{12})/((1-t)(1-t^2)(1-t^{20}))$.

To prove the assertions, use the highest-coefficient criterion. In the absence of a double root, $g_r=g_1^r$. With a double root, $g_{2l+\epsilon}=g_2^l g_1^\epsilon$ for $\epsilon=0,1$. Multiplication by $V^r$, or by $W_{20}^l V^\epsilon$, gives the least-degree generator of each top-coefficient module; powers of $U,e$ give all the allowed coefficients. Subtracting a matching highest filtration degree and descending proves spanning. Distinct top powers, and independence of powers of $y$, prove linear independence of these normal monomials. In the double-root case $g_1^2/g_2=(y-y_0)^2$ and $d\tau/e=y$. Direct expansion in characteristic two gives
\[
 V^2=(U-y_0e^2)^2W_{20}+e^{12}y^3\frac{g_1}{\tau^2}(1+c_0\tau)V.
\]
The second coefficient is precisely $B_{12}(e,U)$. The monic relation reduces to the independent normal monomials, proving \eqref{eq:333-double-ring}.

Writing $P_{333}=\sum a_i x^i$, its end coefficients are $a_0=a_4=v^8$ and $a_1=v^{10}\ne0$. Its derivative is $a_1+a_3x^2$. If $a_3=0$ all roots are simple; otherwise the only possible repeated root satisfies $x_0^2=a_1/a_3$. Put $D_{333}=a_0a_3^2+a_1a_2a_3+a_4a_1^2$ and $T_{333}=a_2^2+a_1a_3$. Substitution gives $a_3^2 P_{333}(x_0)=D_{333}$, and the coefficient of $(x-x_0)^2$ has square $T_{333}$ while the cubic coefficient is $a_3$. This gives the three partitions for $D_{333}\ne0$, $D_{333}=0\ne T_{333}$, and $D_{333}=T_{333}=0$, respectively.
\end{proof}

\section{Local calculations for the exceptional Enriques models}\label{app:enriques-local}

We collect the local computations used in Section~\ref{sec:enriques} and Appendix~\ref{app:enriques-rings}.
The first two subsections identify the surviving components of the minimal models and compute the orders of scalar functions and cotangent vectors on the $E_8$ and $E_7$ boundaries.
They also construct the tame contracted model in the supersingular $T_{2,4,5}$ case.
The last subsection gives the classical relative algebras, the lifts $W_5,N_5$ in the special classical case, and the finite-map and regularity estimates in the generic classical case.
Unless stated otherwise, an order in a cotangent frame is the minimum order of its coefficients, as in Subsection~\ref{sec:enriques-fg}.

\subsection{Minimal models and the \texorpdfstring{$E_8$}{E8} boundary}\label{sec:enr-local-atlas237}

\subsubsection{Preliminary contractions in the exceptional models}\label{sec:common-contractions}
For the models of \cite[Theorems~1--2]{Salomonsson}, we use the normalised double-cover blow-ups of \cite[Sections~2--3]{Salomonsson}.
At the distinguished multiple fibre (the fibre in the conductrix), let $u$ be the base coordinate, $v$ the affine fibre coordinate and $w$ the square coordinate, after moving that fibre to $u=0$. The first two blow-ups of the base and normalisation of the cover give the charts
\[
 (u,v,w)=(H\tau^2,\tau,\tau^3 Z),\qquad
 (u,v,w)=(S^2J,SJ,S^3J Z').
\]
The strict equations on $\tau=0$ and $S=0$ are respectively $Z^2+H^3+H=0$ and $(Z')^2+J^3+J=0$. For the six original equations this follows by direct substitution; the other terms are divisible by the new normal coordinate. The two charts are related on the overlap by $J=H^{-1}$, $S=H\tau$ and $Z'=Z/H^2$. At $H=0,Z=0$ and $J=0,Z'=0$ the partial derivatives in $H,J$ are units and the corresponding functions are squares times units. These loci are the strict original fibre and the first reduced exceptional curve. They are smooth rational curves, each of multiplicity two, meeting the new component transversely at distinct points different from its cusp. The latter has multiplicity two. The first blow-up away from the second centre is smooth: in the chart $u=Xv$, $w=vW_1$ the $v$-partial derivative along $v=W_1=0$ is $X^3$, while in the complementary chart $v=uV$, $w=uW_1$ the $u$-partial derivative along $u=W_1=0$ is one. The complement of the original centre is smooth along the fibre, by the original $u$-partial derivative away from $v=0$ and by the reciprocal fibre-coordinate chart at infinity. Thus these charts and the smooth complement account for the preliminary fibre. Intersection with the full fibre gives self-intersection $-1$ for both old curves, which are contracted at smooth points. In the ordinary blow-up construction of \cite[Section~9.4]{KS}, the corresponding contraction is presented with multiplicities $(2,4,2,2)$ and three contracted curves; the intermediate models are different.

For the supersingular equations a second pair of normalised blow-ups is needed at the cusp. After centring the cusp, write its equation as $z^2+x^3+\cdots=0$ with old normal coordinate $t$ and base $u=t^2$ times a unit. The substitutions $x=tX,z=tZ_1$, followed by $X=tl,Z_1=t^2 z_0$, are the normalised double-cover charts used below and in Subsection~\ref{app:333}. In the complementary chart of the first blow-up, $t=xA,z=xB$, the equation along $A=0$ is $B^2+x=0$. This makes the strict old cuspidal curve smooth and rational. The first exceptional curve has multiplicity four in the full fibre: on its generic chart the equation begins $Z_1^2+tX^3$, and $t$ has order two. In the complementary chart of the second blow-up, $t=XP,Z_1=X^2 B'$, the equation reduces to $(B')^2+P=0$ at $X=0$. In each supersingular equation the remaining terms vanish there, and the $P$-partial derivative at the attachment $P=B'=0$ is one. The last strict component has multiplicity two. The old strict component, first exceptional curve and last component form a chain with full multiplicities $(2,4,2)$. The first two self-intersections are $-2,-1$ by intersection with the fibre. Contracting the middle curve and then the old strict curve gives a smooth point on the last component, away from its cusp. The omitted complementary charts have no further singularities on these curves by the indicated partial derivatives that are units. The resulting terminal equation is resolved at its rational double point.

The original section of the ruled surface at fibre-coordinate infinity pulls back to the special double-section of \cite[Proposition~4]{Salomonsson}. It meets the original fibre away from the non-rational singularity, and after these contractions meets the last component away from the terminal resolution. Since its intersection with the full fibre is two and that component has multiplicity two, the attachment on the minimal surface has multiplicity one. In the quasi-elliptic cases this is $C_{\mathrm{cusp}}$. The terminal resolutions below give the affine Dynkin diagrams; the strict transform of the surviving fibre component meets an exceptional end of full multiplicity four and hence has self-intersection $-2$. All exceptional resolution curves are $(-2)$-curves by crepancy. The other half-fibres and the remaining simple fibres are checked below, including the reducible reciprocal half-fibre in the special classical $T_{2,4,5}$ case. In particular the resulting smooth genus-one model is relatively minimal. Its identification with $S$ follows from the uniqueness of the relatively minimal genus-one model (or minimality and the classification in \cite[Section~2]{Salomonsson}).

For comparison with \cite[Equation~(11.1)]{KS}, the hyperbolic equations have $a_0=0$, and on the distinguished multiple-fibre chart $g_2=u$, $c_1=1+u$, $a_1=bu$, $a_2=au^2$ in the classical case and $g_2=u^2$, $c_1=1$, $a_1=bu$, $a_2=au^2$ in the supersingular case; $b=0$ in type $T_{2,3,7}$. The nonzero parameter conditions are those of the respective models. At the reciprocal classical half-fibre $g_2=u'$, $c_1=1+u'$, $a_1=b$, $a_2=a$, where $u'=1/u$. Thus the classical terminal singularities there are smooth if $a\ne0$ and of type $A_1$ if $a=0,b\ne0$, as is also verified in the charts below. At a classical distinguished half-fibre the cusp centring of \cite[Equation~(9.4)]{KS} differs from ours by replacing $H+1$ by $H+(1+u)^2$ and replacing the square coordinate accordingly. These changes are invertible at the cusp. The supersingular substitutions agree with the rescaling in \cite[Equation~(9.6)]{KS}.

\subsubsection{The terminal $E_8$ resolution}\label{sec:full-e8-primes}
Both terminal equations in type $T_{2,3,7}$ become $z^2+l^3+t^5=0$ after an invertible change in the completed local ring, with the original base coordinate of order $2\ord(t)$ and $e$ a unit times $dl$. These completed coordinates describe the exceptional primes and their valuations. The next two subsections give the formal coordinate changes and the rational substitutions used in the original models.

Blow up in the chart $(l,z)=(tX,tZ)$, giving $Z^2+tX^3+t^3=0$. This is smooth on the reduced exceptional curve off the origin; the complementary $l$-chart has equation $b_1^2+l+l^3a_1^5=0$ with $t=la_1$, $z=lb_1$. The reduced curve is $r_4$, and the strict transform $r_5$ of the fibre component $t=0$ meets it in the complementary chart at $a_1=0$.

Blow up the remaining origin. In the $t$-chart, $(X,Z)=(tV,tS_1)$ gives $S_1^2+t^2V^3+t=0$, smooth along the new curve $q_2$. In the other chart $(t,Z)=(XP,XQ)$ the equation is $Q^2+X^2P+XP^3=0$, singular along the exceptional locus only at the origin.

Blow up this point. The chart $(P,Q)=(Xr,Xq)$ gives $q^2+Xr+X^2r^3=0$, with reduced new curve $r_2$. Its ordinary double point at $r=0$ is resolved by $r=\ell$, $(X,q)=(\ell V,\ell S_1)$, giving $S_1^2+V+\ell^3V^2=0$ and the curve $r_3$.

In the complementary chart $(X,Q)=(Ps,Pw)$ one obtains $w^2+Ps^2+P^2s=0$. Its only exceptional singular point is the origin, of type $D_4^{(0)}$. Blow up there, setting $(s,w)=(Pa,Pb_2)$, with equation $b_2^2+Pa(a+1)=0$. The reduced new curve is $c_*$. Its three ordinary double points are at $a=0,1,\infty$. At $a=0,1$ put $a=a_*+\ell$, $P=\ell V$, $b_2=\ell S_1$; the equation is $S_1^2+V(1+\ell)=0$. At infinity use $P=sa'$, $w=sb_2'$ before the last blow-up and put $a'=\ell$, $s=\ell V$, $b_2'=\ell S_1$; the equation is again $S_1^2+V(1+\ell)=0$. These three curves are $q_1,p_1,r_1$, respectively. The roots $0,1,\infty$ correspond to the strict curves $q_2$, no preceding curve, and $r_2$, respectively. The remaining ordinary double point above $r=0$ joins $r_2$ to $r_4$.

All the blow-ups at singular points are crepant, and the complementary charts are smooth on the exceptional loci away from the points just listed (the displayed transverse partial derivatives or the smooth quadratic cones give this). The eight reduced exceptional curves thus give the complete $E_8$ resolution. The curve $r_5$ meets $r_4$, and the horizontal double-section meets $r_5$, by Subsection~\ref{sec:common-contractions}.

In the following table each pair consists of a uniformiser and a separating coordinate at the generic point of the reduced prime. Orders are those of the terminal coordinates; $B_C$ is the coefficient of $B$.
\[
\begin{array}{c|c|rrrr|r}
 C&\text{coordinates}&\ord(t)&\ord(l)&\ord(z)&\ord(dl)&B_C\\\hline
 c_*&(b_2,a)&6&10&15&10&10\\
 p_1&(\ell,S_1)&3&5&8&4&4\\
 q_1&(\ell,S_1)&4&7&10&6&6\\
 q_2&(S_1,V)&2&4&5&4&4\\
 r_1&(\ell,S_1)&5&8&12&8&8\\
 r_2&(q,r)&4&6&9&8&8\\
 r_3&(\ell,S_1)&3&4&6&6&6\\
 r_4&(b_1,a_1)&2&2&3&6&6\\
 r_5&(t,z/l)&1&0&0&4&4
\end{array}
\]
Here $r_5$ is the strict transform of the fibre component $t=0$, whose residue is parametrised by $z/l$. To verify the differential column: on $c_*$, $l=P^5a^2$ and $dP=P\,da/(a(a+1))$; at $p_1,q_1$ the order of $l$ is odd. At $q_2$, $l=t^2 V$; at $r_1$, $l=\ell^8 V^5$ and $V=S_1^2/(1+\ell)$. On $r_2$, $l=X^3r$ and differentiation gives $dl=X^4r^2dr$. At $r_3$, $l=\ell^4 V^3$ and $dV=\ell^2 V^2d\ell$; at $r_4$, $dl=l^3a_1^4da_1/(1+l^2a_1^5)$. On $r_5$, $l$ is a unit and $dl=t^4dt/l^2$ by the terminal equation. These formulas give the exact orders, including the cancellations for even scalar orders. The half-fibre multiplicities are the $t$-orders. The graph with the additional horizontal curve and its weights agrees with \cite[Theorems~1.1 and 3.15]{ESB}. The coefficients in the last column follow also directly from the differential column, as $e$ is a unit times $dl$.

\subsubsection{Classical \texorpdfstring{$T_{2,3,7}$}{T(2,3,7)}: the affine open and the chart at the short branch}\label{sec:enr-local-237cl}

We use the model, functions and ratios of Subsection~\ref{sec:models237} (classical case); in particular $u=u_c$, $y=y_c$, $Q=Q_c$, $P=P_c$.

At the prime $p_1$ there are regular coordinates $t_p,d_p$ with
\[
\tau=\frac{t_p^3d_p^6}{(1+t_p)^2},\quad b_0=\frac{t_p^5d_p^{10}}{(1+t_p)^3},\quad z_0=\frac{t_p^8d_p^{15}}{(1+t_p)^5},
\]
where $r=1+b_0$, $T_c=X_c^2r$, $z_0=Y_c/X_c^3+b_0$, and $\tau=\lambda X_crU_1$, $\lambda^5=a$, $U_1=1+O((X_cr)^3)$. In this chart $e=t_p^4d_p^{10}dt_p/(r(1+t_p)^4)$. The fifth root $U_1$ is taken in the completed local ring. For the rational function field one uses $t_p=z_0^2/\tau^5$ and $d'_p=\lambda X_crb_0/z_0=d_p/U_1$: the first function is rational since $\tau^5$ is rational, and $U_1\equiv1$ to order nine along $p_1$. Thus $d'_p$ has the same residue as $d_p$ and $dd'_p$ has the same reduction as $dd_p$. The completed resolution chart shows that $k(p_1)=k(\overline{d'_p})$, and $dt_p,dd'_p$ give a regular cotangent frame at its generic point.

\begin{proof}[Proof of Lemma~\ref{loc:237cl}]
In this proof we omit the subscript $c$ on $X_c,T_c,Y_c$. We use the quasi-elliptic model and the construction of its minimal model from \cite[Theorem~1 and Section~2]{Salomonsson}.

Over $T\ne0,\infty$ the affine chart is smooth by the $X$-partial derivative $aT^5$. At the cusp use $x=X^{-1},w=YX^{-2}$. Its equation and differential are
\[
w^2=T+aT^5x^3+T^3(1+T)^4x^4,\qquad e=\frac{aT^4x^2}{1+aT^4x^3+T^2(1+T)^4x^4}\,dx.
\]
In particular $e$ has order two at $C_{\mathrm{cusp}}$.

At base infinity set $s=T^{-1},U=s^2X,V=s^5Y$. The equation is $V^2+sU^4+as^3U+s^3+s^7=0$. The first blow-up is smooth on the $s$-chart; the remaining origin on the $U$-chart is blown up and normalised. The two charts of the result are
\begin{align*}
 &s=U^2v,\quad V=U^3w_0,\quad w_0^2+v^3+v+aUv^3+U^8v^7=0,\\
 &U=S_1z_2,\quad s=S_1^2z_2,\quad V=S_1^3z_2w_0,\quad w_0^2+z_2+z_2^3+aS_1z_2^2+S_1^8z_2^5=0.
\end{align*}
Their partial derivatives show smoothness along the fibre; the simultaneous cusp chart is $w_\infty^2=s+as^3U^{-3}+(s^3+s^7)U^{-4}$, smooth at $U^{-1}=0$. At $v=0$ or $z_2=0$ the corresponding variable is a unit times $w_0^2$. Thus the two old components are disjoint smooth rational curves meeting the new integral cuspidal component transversely at distinct smooth points. All three have multiplicity two in the fibre, so intersection with that fibre gives self-intersections $-1,-1,-2$. The old curves are contracted to obtain the minimal model; the cuspidal curve cannot be exceptional for a morphism of smooth surfaces and becomes the reduced half-fibre $E$. In particular there are no further primes over this fibre on $S$.

Write $S^*=S\setminus\Supp F$, proper over $\operatorname{Spec}k[s]$, and $U_{\rm op}=S^*\setminus C_{\mathrm{cusp}}$. The divisor $C_{\mathrm{cusp}}$ meets every fibre component: over $s\ne0$ the fibres are integral cuspidal curves, and at $s=0$ the reduced fibre is the integral $E$ just described. Hence $2C_{\mathrm{cusp}}$ is relatively ample and its complement $U_{\rm op}$ is affine over $k[s]$. At the generic point of $E$, the reciprocal chart coordinate $U$ is a uniformiser and $b_E=w_0/(v+1)$ satisfies $\overline{b_E}^{\,2}=\bar v$ in its residue field. The orders of $T,X,Y$ are $-2,-3,-7$, and $H$ has nonconstant residue $v^{-1}$, by the displayed reciprocal substitution. Thus the five functions $s,H,u,y,W$ of Subsection~\ref{sec:models237} are regular on $U_{\rm op}$.

The coordinate ring is determined by normality. The six multiplication relations of Subsection~\ref{sec:models237} make $C_0$ free over $k[s,H]$ on $1,u,y,W$: independence follows after inverting $s$. Indeed $sH+s^3$ is not a square in $k(s,H)$ (it has a simple zero at $H+s^2=0$), and, substituting $H=u^2/s+s^2$ into $y^2=sH^2+asu+s$, the right-hand side is not a square in $k(s,u)$ since its $u$-derivative is $as\ne0$.
Thus the two successive quadratic extensions have total degree four, and replacing $uy$ by $W=(uy+s^2H)/s$ preserves the basis over the fraction field. In particular $C_0$ is Cohen--Macaulay. Away from $s=0$ it is the smooth original affine chart. Its reduced fibre at $s=0$ is the integral curve $W^2=H^3+H$, with $u=y=0$. At the generic point of this fibre the ideal $(s,u,y)$ is generated by $u$, using $u^2=s(H+s^2)$ and $uW=(H+s^2)y+suH$. Hence $C_0$ is regular in codimension one, and is normal. The morphism $U_{\rm op}\to\Spec C_0$ is birational and an isomorphism over $s\ne0$; the curve $E$ dominates the reduced fibre since $H$ has nonconstant residue. Therefore every height-one local ring of $C_0$ is the local ring of a prime of $U_{\rm op}$ (the corresponding DVRs agree by birationality). Since a normal domain is the intersection of its localisations at height-one primes, $\Gamma(U_{\rm op},\OO)=C_0$. Since $U_{\rm op}$ is affine, the morphism is an isomorphism.

It remains to test the finite boundary. At $T=0$ the first blow-up has a smooth $T$-chart and an $X$-chart $T=Xq,Y=Xz_1$. Blow up its remaining origin and normalise. The charts are
\begin{align*}
 &T=X^2r,\quad Y=X^3z_3,\quad z_3^2+r^3+r+aX^5r^5+X^8r^7=0,\\
 &X=qx_2,\quad z_1=q^2\theta_q,\quad \theta_q^2+x_2+x_2^3+aq^5x_2^4+q^8x_2^5=0.
\end{align*}
They are normal, with sole remaining singularity $X=0,r=1,z_3=0$. The preliminary tails at $r=0$ and $x_2=0$ are the two curves contracted in Subsection~\ref{sec:common-contractions}. The second exceptional curve and the eight $E_8$ resolution curves give the nine components of $F$. In completed local coordinates put $b_0=r+1,z_0=z_3+b_0,\tau'=\lambda Xr$ with $\lambda^5=a$. Then the equation is $z_0^2+b_0^3+\tau'^5+\lambda^{-8}\tau'^8/r=0$. The unit $1+\lambda^{-8}\tau'^3/r$ has a fifth root $U_1$ congruent to one, and $\tau=\tau' U_1$ gives the terminal equation $z_0^2+b_0^3+\tau^5=0$.

The displayed formulas for $(\tau,b_0,z_0)$ at the beginning of this subsection satisfy $z_0^2+b_0^3+\tau^5=0$. They are birational on the normal form, since $t_p=z_0^2/\tau^5$ and $d_p=\tau b_0/z_0$. Direct differentiation of these expressions in characteristic two gives $db_0\wedge dz_0/\tau^4=(1+t_p)^{-1}dt_p\wedge dd_p$. This is a unit at the generic point of $t_p=0$. Hence this is a crepant exceptional valuation and belongs to the minimal $E_8$ resolution. Its base order is $\ord(T_c)=6$ and its differential order is $\ord(e)=4$, by $e=db_0/(1+b_0)$ and the displayed expression for $b_0$. In the resolution of Subsection~\ref{sec:full-e8-primes}, the formulas for $t_p,d_p$ are exactly the last blow-up over the $D_4$ point at $a=1$: there $t_p=\ell$, $d_p=S_1$ and $V=S_1^2/(1+\ell)$. Thus the prime is $p_1$. The base form is primitive over $T\ne0,\infty$ and at the reciprocal generic point: there $e=dv/v$, and the reciprocal equation gives $dv$ a nonzero coefficient of $dU$ at the generic point. On the horizontal cusp it has order two. The table in Subsection~\ref{sec:full-e8-primes} and $e=db_0/(1+b_0)$ therefore compute $\operatorname{div}_S(e)=B$ directly.
\end{proof}
\subsubsection{Classical residues at the short branch}\label{sec:enr-local-237cl-res}

Put $x_0=t_p^{-1}(d'_p)^{-2}$, $\chi=\overline{d'_p}^{\,-1}$ and $\rho=\overline{dd'_p/dt_p}$. The last residue is taken in the rational symmetric field with the Gauss valuation at $p_1$. We compute in the formal parameters $t_p,d_p$, which give the same initial forms and reduced cotangent frame as the rational parameters. Set $r=1+b_0$. Substitution gives
\begin{align*}
 s&=\lambda^2rU_1^2\tau^{-2},\\
 y&=\lambda^5rU_1^5\big[t_p^{-10}d_p^{-20}(1+t_p)^7+t_p^{-7}d_p^{-15}(1+t_p)^5\big],\\
 W&=\lambda^6rU_1^6\big[t_p^{-10}d_p^{-21}(1+t_p)^7+t_p^{-8}d_p^{-16}(1+t_p)^6\big].
\end{align*}
For the last formula use $W=X_c^{-6}r^{-5}(z_0+b_0^2)$. The derivatives of $r$ and $U_1$ have orders at least four and eight, respectively. The first term of $dy$ therefore has initial $\lambda^5\operatorname{in}(t_p)^{-10}\overline{d_p}^{\,-20}\overline{dt_p}$, since the two negative exponents are even. In $dW$ the first term has initial
\[
 \lambda^6\operatorname{in}(t_p)^{-10}\big(\overline{d_p}^{\,-21}\overline{dt_p}+\overline{d_p}^{\,-22}\overline{dd_p}\big).
\]
All other terms have higher valuation. With $\omega=\chi^3+\chi^4\rho$, division by $e$ yields
\[
 v(e)=4,\qquad \operatorname{in}(s)=\lambda^2\operatorname{in}(x_0)^6,\quad
 \operatorname{in}(Q_c)=\lambda^5\operatorname{in}(x_0)^{14}\chi^2,\quad
 \operatorname{in}(P_c)=\lambda^6\operatorname{in}(x_0)^{14}\omega.
\]
The full residue field is $k(\overline{d'_p},\overline{dt_p},\overline{dd'_p})$. Since $\varepsilon=\overline{e x_0^4}=\overline{d'_p}^{\,2}\overline{dt_p}$ and $\omega=\chi^3+\chi^4\rho$, this field is $k(\varepsilon,\chi,\omega)$, a rational function field in three independent variables.

\subsubsection{Supersingular \texorpdfstring{$T_{2,3,7}$}{T(2,3,7)}: the boundary and residues}\label{sec:enr-local-237ss}

For the supersingular model the normalised equation and the contraction to the minimal surface are those in \cite[Theorems~1--2 and Section~2]{Salomonsson}, with the configuration identified in \cite[Theorem~1.1]{ESB}. Write $u=s$, $T=T_s$, $z=z_s$ in the preceding formulas. The reciprocal coordinates $v=u^{-1},t=v^2T,z_y=v^5z$ give
\[
z_y^2+v^3+v^8t+vt^4=0.
\]
The successive substitutions in the singular chart are
\[\begin{gathered}
(v,z_y)=(yt,tz_1),\quad(y,z_1)=(wt,t^2z_2),\\
(w,z_2)=(1+w_1,z'_2+w_1),\quad(w_1,z'_2)=(ht,tz_3),\\
(h,z_3)=(lt,t^2z_0).
\end{gathered}\]
Here $l$ is a local coordinate. The square coordinates $z_2,z_0$ include the additional divisions by $t$ required by normalisation. Substitution gives the terminal equation and the rational functions
\begin{gather*}
z_0^2+l^3+t^5U^8=0,\qquad U=1+lt^2,\qquad v=t^2U,\qquad z_y=t^6z_0+lt^5,\\
u=t^{-2}U^{-1},\quad T=t^{-3}U^{-2},\quad z=t^{-4}U^{-5}z_0+lt^{-5}U^{-5},\\
H=lt^{-4}U^{-4},\qquad J_c=t^{-6}U^{-6}z_0.
\end{gather*}
In the minimal-model construction of \cite[Section~2]{Salomonsson}, the last strict curve $t=0$ and the eight resolution primes of the terminal $E_8$ point survive; the earlier strict fibre is contracted. These give the affine-$E_8$ half-fibre. The complement of this fibre and the cusp $C_{\mathrm{cusp}}$ is the original reciprocal affine chart. The cusp is covered by $r=T^{-1},z_t=r^2z$ with equation $z_t^2+u^7r^4+r^3+u=0$. The affine model is smooth since its $T$-partial derivative is one.

Let $g=dz+((J_c^2+z)/u)e$. Direct differentiation, using $l^2dl=t^4U^8dt$, gives
\[
e=U^{-2}dl,\qquad g=t^{-4}U^{-5}dz_0,\qquad e\wedge g=U\frac{dl\wedge dz_0}{t^4U^8}.
\]
The last expression generates the dualising sheaf of the terminal hypersurface. Its type is exactly $E_8$: in the completed local ring the coordinate change $t'=t(U^8)^{1/5}$ is invertible, since the fifth root of the unit congruent to one exists uniquely, and gives $z_0^2+l^3+t'^5=0$. Its minimal resolution is crepant. Thus the orders of $e$ and $g$ are opposite once their normalised leading directions are independent.

The chart at $p_1$ alone suffices. Put $(t,l,z_0)=(a^3w,a^5w^2,a^7b_0)$, then $(w,a,b_0)=(1+h,hC_1,hD_1)$. The equation of the resulting chart is
\[
 D_1^2+C_1(1+h)^5+h^{87}C_1^{89}(1+h)^{37}=0.
\]
It is smooth at the generic point of $h=0$, with $C_1\equiv D_1^2\pmod h$ and regular divisorial coordinates $h,D_1$. The substitutions are birational: $w=l^3/t^5$, $a=t^2/l$, and $b_0=z_0/a^7$. Differentiating the equation shows that $dC_1$ is a regular multiple of $dh$, since its $C_1$-partial derivative is a unit at $h=0$. Now $l=h^5C_1^5(1+h)^2$ and $z_0=h^8C_1^7D_1$. Thus $h^{-4}dl$ restricts to $\overline{C_1}^{\,5}dh$, whereas the $dD_1$-coefficient of $h^{-8}dz_0$ restricts to $\overline{C_1}^{\,7}$. These are nonzero, proving the claimed orders four and eight and independence of the normalised leading directions. The generator of the dualising sheaf above has order $4+8-4\cdot3=0$; this is consequently a crepant exceptional prime of the terminal $E_8$ point. On the affine complement $e=du$ is primitive and it has order two at the horizontal cusp by the cusp equation. The change $t'=t(U^8)^{1/5}$ leaves $l,z_0$ unchanged, and $e=U^{-2}dl$; hence the full order table of Subsection~\ref{sec:full-e8-primes} applies and gives $\operatorname{div}_S(e)=B$. The computed prime has terminal orders $(3,5,8)$ and is the unique such prime in that table, namely $p_1$; equivalently the ratio $l^3/t'^5$ reduces to $1$ at the point of the last $D_4$ blow-up.

\paragraph{The residues at the short branch.}
Write $D=D_1$ and $\rho=\overline{dD/dh}$. The chart is birational and has reduced exceptional curve with rational coordinate $\bar D$, so $k(p_1)=k(\bar D)$. Set $x_0=h^{-1}D^{-2}$ and $\chi=\bar D^{-1}$. The terminal formulas give the initials of $u,H,T,z,J$ as
\[
 \operatorname{in}(x_0)^6,\quad \operatorname{in}(x_0)^7,\quad
 \operatorname{in}(x_0)^9,\quad \operatorname{in}(x_0)^{10},\quad
 \operatorname{in}(x_0)^{10}\chi.
\]
In particular the two terms of $z=t^{-4}U^{-5}z_0+lt^{-5}U^{-5}$ have weights four and ten. Differentiating the chart equation gives $\overline{dC_1}=\bar D^2\overline{dh}$. Hence $h^{-4}e$ and $h^4g$ have respective reductions $\bar D^{10}\overline{dh}$ and $\bar D^{-10}(\overline{dD}+\bar D\overline{dh})$. For $\tau_g=g/e$ we obtain $\operatorname{in}(\tau_g)=\operatorname{in}(x_0)^8\omega$, where $\omega=\chi^3+\chi^4\rho$. The formulas
\[
 Q_c=\tau_g+(J^2+z)/u,\qquad P_c=u\tau_g+z
\]
have summands of weights $(8,14,4)$ and $(14,10)$, respectively. Thus the initials of $u,Q_c,P_c$ are $\operatorname{in}(x_0)^6$, $\operatorname{in}(x_0)^{14}\chi^2$ and $\operatorname{in}(x_0)^{14}\omega$. Moreover, $\varepsilon=\overline{e x_0^4}=\bar D^2\overline{dh}$. The Gauss residue field $k(\bar D,\overline{dh},\overline{dD})$ is therefore $k(\varepsilon,\chi,\omega)$, with three independent variables.

\subsection{The \texorpdfstring{$E_7$}{E7} boundary and contracted models}\label{sec:enr-local-atlas245}
The terminal resolution in this subsection is shared by the three $T_{2,4,5}$ parameter strata. The finite-generation proof uses only the indicated scalar maps, pole orders and geometric lifting data.

\subsubsection{The common terminal resolution}\label{sec:enr-local-e7}

We use a common resolution of the terminal $E_7$ singularity in the three parameter strata.

\begin{lemma}\label{lem:e7-atlas}
Consider either of the terminal hypersurface equations in the supersingular and classical $T_{2,4,5}$ models. In coordinates $(t,l,z)$ they have the common form
\[
 z^2+l^3+bH^m(t^s z+t^3l)+aH^n t^5+\varepsilon H^r t^8=0,
\]
with $(s,m,n,\varepsilon,H)=(4,5,8,0,1+t^2l)$ or $(3,3,5,1,1+l)$, respectively, and $r=7$ in the second case. Their terminal resolution has precisely the seven exceptional primes described below; the strict transform of the fibre component $t=0$ is the eighth component of the finite half-fibre after passing to the minimal model.
\end{lemma}
\begin{proof}
Blow up $(t,l,z)=(0,0,0)$ and use $(l,z)=(tX,tZ)$. The exceptional equation is $Z^2=0$, and the $t$-partial derivative on it is $X^3$, so the only singular point in that chart is the origin. In the complementary $l$-chart the divided equation begins $Z^2+l$, with a unit $l$-partial derivative, and the square-variable chart is empty on the exceptional divisor. Blow up the remaining origin. In the $X$-chart set $(t,Z)=(XP,XQ)$; the equation is
\[
 Q^2+X^2P+bH^m(X^{s-2}P^{s-1}Q+XP^2)+aH^n XP^3+\varepsilon H^r X^4P^6=0.
\]
On $X=Q=0$ its $X$-partial derivative is $P^2(b+aP)$. In the complementary $t$-chart $(X,Z)=(tV,tS_1)$ the equation is
\[
 S_1^2+t^2V^3+bH^m(t^{s-2}S_1+tV)+aH^n t+\varepsilon H^r t^4=0.
\]
Its $t$-partial derivative along $t=S_1=0$ is $bV+a$. Thus the point $V=a/b$ is the only singular point there; it is the same as $P=b/a$ when $a\ne0$, and is the point at infinity of the $P$-chart when $a=0$. Writing $v=V-a/b$, its quadratic cone is $S_1^2+btv+(a/b)^3t^2$ in the supersingular case, and the same cone with the additional term $btS_1$ in the classical case. Both are smooth projective conics: at $t\ne0$ the $v$-partial derivative is $bt$, and at $t=0$ the conic equation gives $S_1=0$, so $v\ne0$ and the $t$-partial derivative is $bv$. One point blow-up resolves this point.

The other point $X=P=Q=0$ is blown up with $(P,Q)=(Xr_0,Xq_{\rm ch})$. Along its exceptional divisor the equation is $q_{\rm ch}^2=0$, and the $X$-partial derivative is $r_0+br_0^2$. Thus the finite singular points are precisely $r_0=0,b^{-1}$. In the complementary chart $(X,Q)=(Ps_0,Pw_0)$ the corresponding $P$-partial derivative is $s_0^2+bs_0$, giving the additional point at infinity ($s_0=0$). The finite quadratic cones are $q_{\rm ch}^2+X(r_0-r_*)+a r_*^3X^2$ for $r_*=0,b^{-1}$, and the infinite cone is $w_0^2+bPs_0$. All are smooth projective conics, and their blow-ups resolve the three points. These calculations cover the exceptional projective directions, including the complementary charts; outside the exceptional loci the blow-ups are isomorphisms. We have three double-plane blow-ups and four ordinary double point blow-ups, all of multiplicity two and hence crepant. Their seven distinct reduced exceptional primes exhaust the terminal $E_7$ resolution. The attachment order is the central curve, the short leaf at $r_0=b^{-1}$, and the two chains through $r_0=0$ and $r_0=\infty$ to the first and second blow-up curves. In the construction of the minimal model \cite[Section~2]{Salomonsson}, the preliminary nonterminal fibre curves are contracted. The strict transform of the fibre component and these seven resolution primes form the affine-$E_7$ half-fibre; the multiplicities and the attachment to the horizontal double-section distinguish the two long ends.
\end{proof}

The following table records the common prime identification in the two terminal equations, with coordinates $(t,l,z)$ as in Lemma~\ref{lem:e7-atlas}. The chart labels refer to the blow-ups in its proof. At $q_3$ the order of $l$ depends on whether $a=0$; the first value displayed is for $a=0$.
\[
\begin{array}{c|c|c|rrrr|r}
 C&\text{chart}&\text{coordinates}&\ord(t)&\ord(l)&\ord(z)&\ord(dl)&B_C\\\hline
 c_*&(P,Q)=(Xr,Xq)&(q,r)&4&6&9&6&6\\
 p_1&r=b^{-1}+\ell&(\ell,S_2)&2&3&5&2&2\\
 q_1&\text{infinite central root}&(\ell,S_2)&3&5&7&4&4\\
 q_2&(t,Z)=(XP,XQ)&(Q,P)&2&4&5&4&4\\
 q_3&V=a/b+\ell V_1&(\ell,S_2)&1&3\text{ or }2&3&2&2\\
 r_1&r=\ell&(\ell,S_2)&3&4&6&4&4\\
 r_2&(l,z)=(tX,tZ)&(Z,X)&2&2&3&4&4\\
 r_3&t=0&(t,z/l)&1&0&0&2&2
\end{array}
\]
For the finite central roots take $r=r_*+\ell$, $X=\ell V_1$, $q=\ell S_2$; for the infinite root take $s_0=\ell$, $P=\ell V_1$, $w_0=\ell S_2$. Their equations on the exceptional conics have a unit $V_1$-partial derivative. For $q_3$ take $t=\ell$, $V=a/b+\ell V_1$, $S_1=\ell S_2$. Its reduction is $S_2^2+bV_1+(a/b)^3=0$ in the supersingular case, with the added term $bS_2$ in the classical case. In particular $V_1$ is nonconstant, and the listed coordinates are regular at the generic points. At $p_1$ the conic has equation $S_2^2+V_1+ab^{-3}V_1^2=0$, and its residue field is $k(S_2/V_1)$. The graph is $c_*$ with short leaf $p_1$, chain $q_1,q_2,q_3$ through the infinite central root, and chain $r_1,r_2,r_3$ through the zero central root. The last curve $r_3$ is the strict transform of the fibre component $t=0$. The horizontal cusp attaches to $r_3$ by Subsection~\ref{sec:common-contractions}. The order of the original base on each vertical prime is twice its $t$-order, so the half-fibre multiplicity vector is $(4;2;3,2,1;3,2,1)$.

For the differential column denote the divided equations in the first and central charts by $F_1,F_c$, respectively. On $q_2$ we have $l=X^2P$, and on $p_1,q_1$ the order of $l$ is odd. On $q_3$, $l=\ell^2(a/b+\ell V_1)$ and $dl=\ell^2(V_1d\ell+\ell dV_1)$. At $r_1$, $l=\ell^4V_1^3$ and the equation in that chart begins $S_2^2+V_1+b\ell V_1$; differentiation gives the exact order four. On $r_2$, in the first blow-up equation $F_1$, $l=tX$; the coefficient of $dX$ in $dl$ is $(XF_{1,X}+tF_{1,t})/F_{1,t}$. Its leading numerator is $bt^2X$ and the denominator is a unit. The coefficient of $dZ$ has order at least four. On $c_*$, $l=X^3r$; in the central equation $F_c$ the coefficient of $dr$ in $dl$ is $X^2(rF_{c,r}+XF_{c,X})/F_{c,X}$, with leading numerator after the factor $X^2$ equal to $bXr^2$. The denominator is a unit and the other coefficient has order at least six. On $r_3$ the $l$-partial derivative is a unit, while the leading $t$-partial derivative has order two (coefficient $bl$ or $b(z+l)$, respectively). This establishes the differential orders in both classical parameter strata and in the supersingular case. The units relating $e$ to $dl$ in the two terminal models give the indicated bi-conductrix coefficients; these agree with \cite[Theorems~1.1 and 3.15]{ESB}.

\subsubsection{The supersingular open and tame cover}\label{sec:enr-local-ss-model}

We use the notation of the supersingular case in Subsection~\ref{sec:fg245ss}.

\begin{proof}[Proof of Lemma~\ref{loc:ss245model}]
We first describe the surface and the scalar valuation. Use the model of \cite[Theorems~1--2, Proposition~4 and Section~2]{Salomonsson}, with its distinguished fibration as in \cite[Theorem~3.15]{ESB}. The equation on the other base chart is
\[
w^2+bu^5w+u^3+au^8v+uv^4=0,\qquad y=u^{-1},\ T_s=v/u^2,\ z_s=w/u^5.
\]
On the reciprocal base chart the affine equation is smooth by its $z_s$-partial derivative $b$. At the cusp put $r_\infty=T_s^{-1}$, $w_\infty=z_sr_\infty^2$. The equation becomes $w_\infty^2+bw_\infty r_\infty^2+y^7r_\infty^4+ar_\infty^3+y=0$, smooth along $r_\infty=0$. Here
\[
e=r_\infty^2\frac{b\,dw_\infty+a\,dr_\infty}{1+y^6r_\infty^4},\qquad dT_s=r_\infty^{-2}dr_\infty .
\]
The reciprocal affine charts include the entire end $y=0$. The only reducible fibre away from the distinguished half-fibre occurs at $y_*=a^4/b^6$. Indeed, over $y=y_*$ the equation factors as the product of the two factors $z_s+(a^2/b^3)T_s^2+(a/b)T_s+\eta_*$ and that factor plus $b$, where $\eta_*^2+b\eta_*=y_*^7$. Conversely a factorisation of the monic quadratic in $z_s$ over $k[T_s]$ forces these coefficients and this value of $y$ by comparison of powers of $T_s$. At the generic point of either component, $(y-y_*,T_s)$ are regular coordinates, and $e$ is primitive. In the cusp chart the two curves have difference $br_\infty^2$ and meet with multiplicity two at $r_\infty=0$, where the surface is smooth. This is a simple fibre of type III; both components lie in the smooth affine chart away from the cusp. All other fibres on this base chart are integral. On the affine complement $e=dy$ is primitive, since the $z_s$-partial derivative is $b$; the cusp formula gives order two and the table following Lemma~\ref{lem:e7-atlas} gives the remaining orders. Thus $\operatorname{div}_S(e)=B$.

At $u=0$ perform the two substitutions $(u,v,w)=(Xt,t,Zt)$, $(X,Z)=(Yt,w_2t^2)$, the second followed by normalisation. The resulting equation is $w_2^2+Y^3+Y+bY^5w_2t^7+aY^8t^{11}=0$. Put $x=Y+1,z=w_2+x$ to get $z^2+x^3+b(1+x)^5(z+x)t^7+a(1+x)^8t^{11}=0$. The next substitutions $(x,z)=(tX,tZ)$, $(X,Z)=(tU,t^2W)$ (normalising the second chart) yield the terminal equation
\[
 F_{\rm ter}=W^2+U^3+bH^5(t^4W+t^3U)+aH^8t^5=0,\quad H=1+t^2U,
 \qquad (u,v,w)=(Ht^2,t,t^5(U+tW)).
\]
All the preliminary vertical curves other than the last strict curve are contracted in the genus-one minimal-model construction of this surface. Lemma~\ref{lem:e7-atlas} checks the entire terminal exceptional locus, including the complementary charts. For the cotangent orders, substitute $(U,W)=(tX,tZ_1)$, then $(t,Z_1)=(XP,XQ_2)$. In the complementary chart of the second substitution put $(X,Z_1)=(tV,tS_1)$. In the first of the second charts blow up once more, with $(P,Q_2)=(Xr,Xq)$ or $(X,Q_2)=(Ps,Pw_1)$. The strict equations are
\begin{align*}
 F_1&=Z_1^2+tX^3+bH^5(t^3Z_1+t^2X)+aH^8t^3, &H&=1+t^3X,\\
 F_2&=Q_2^2+X^2P+bH^5(XP^2+X^2P^3Q_2)+aH^8XP^3,&H&=1+X^4P^3,\\
 F_{\rm fix}&=S_1^2+t^2V^3+bH^5(t^2S_1+tV)+aH^8t,&H&=1+t^4V,\\
 F_c&=q^2+Xr+bH^5Xr^2+aH^8X^2r^3+bH^5X^4r^3q,&H&=1+X^7r^3,\\
 F_\infty&=w_1^2+Ps^2+bH^5Ps+aH^8P^2s+bH^5P^4s^2w_1,&H&=1+P^7s^4.
\end{align*}
There are ordinary double points at $t=S_1=0,V=c=a/b$ in the chart of $F_{\rm fix}$, and at the three central roots $r=0,b^{-1},\infty$. The quadratic parts are respectively $S_1^2+bt(V+c)+c^3t^2$, $q^2+X(r-r_0)$ plus a multiple of $X^2$, and $w_1^2+bPs$. The final blow-up charts are $(t,V,S_1)=(\ell,c+\ell V_1,\ell S_2)$, $(X,r,q)=(\ell V_1,r_0+\ell,\ell S_2)$ and $(P,s,w_1)=(\ell V_1,\ell,\ell S_2)$, respectively. Each strict equation is obtained by division by $\ell^2$ and has a unit partial along its generic exceptional point. These ordinary double points require just one blow-up. The chart equations exhibit the seven resolution curves and the strict transform of the fibre component $t=0$, in the configuration with centre $F_c$, short leaf over $b^{-1}$, and two chains ending at $r_3$ and $q_3$, in the notation of the table following Lemma~\ref{lem:e7-atlas}. For the attachment of the cusp, $z_s=w/u^5$ has exact poles five at $r_3$ and eight on its sole neighbour. If the cusp were disjoint from $r_3$, intersection of $\operatorname{div}(z_s)$ with that $(-2)$-curve would be at least $10-8>0$, since the other polar prime outside the fibre is the cusp. This is impossible. The cusp has intersection two with the multiple fibre, and $r_3$ has multiplicity two in that fibre; thus the intersection is transverse once, with no others. The labels of the two branches are consequently as in the statement. The original reciprocal charts identify the complement of this boundary with the stated affine open.

For the cotangent orders put $\omega=b^{-1}dy\wedge dT_s$. In the terminal chart $e=H^{-2}dU$, $dT_s=H^{-2}t^{-4}dt$, and $\omega=H(dt\wedge dU)/(F_{\rm ter})_W$. This generates the dualising sheaf of the terminal hypersurface; each blow-up of the terminal resolution is at a point of multiplicity two, so its pullback generates the dualising sheaf of the strict transform. On the reciprocal and cusp charts $\omega$ is a unit by the preceding equations. Hence it extends as a nowhere vanishing form on the minimal surface. At $p_1$, in the notation above, $G=\ell^{-2}F_c(\ell V_1,b^{-1}+\ell,\ell S_2)$ reduces to $S_2^2+V_1+ab^{-3}V_1^2=0$, with unit $V_1$-partial derivative. Thus $\ell,S_2$ are regular divisorial coordinates, and the reduced conic is rational with coordinate $\chi=S_2/V_1$. The attachment is at $V_1=S_2=0$.

The residual scheme can be computed in the chart at $q_3$. Put $c=a/b$, choose $d^2=c^3$, and use $(t,V,S_1)=(\tau_f,c+\tau_f V_1,\tau_f S_2)$. Let $G_{\rm fix}$ be the strict equation obtained by dividing $F_{\rm fix}$ by $\tau_f^2$, and put $\zeta_0=S_2+d$. Then
\[
 H=1+\tau_f^4(c+\tau_f V_1),\qquad
 G_{\rm fix}|_{\tau_f=0}=\zeta_0^2+bV_1,
 \qquad (G_{\rm fix})_{S_2}=bH^5\tau_f.
\]
The partial $(G_{\rm fix})_{V_1}$ is a unit along $\tau_f=0$. In particular the point $P_*$ with $\tau_f=\zeta_0=V_1=0$ has completed local ring $k[[\tau_f,\zeta_0]]$. This chart of the exceptional conic omits its attachment to the preceding exceptional curve, so $q_3$ is the only component of $B$ through $P_*$. Since $U=\tau_f^2(c+\tau_f V_1)$, the saturated one-form at $P_*$ is
\[
 \tau_f^{-2}e=H^{-2}\bigl((V_1+\tau_f\partial_{\tau_f}V_1)d\tau_f
                  +\tau_f\partial_{\zeta_0}V_1\,d\zeta_0\bigr).
\]
Implicit differentiation gives $\partial_{\zeta_0}V_1=bH^5\tau_f/(G_{\rm fix})_{V_1}$, so the second coefficient is $\tau_f^2$ times a unit. As $V_1=\zeta_0^2/b+O(\tau_f)$, characteristic two gives
\[
 V_1+\tau_f\partial_{\tau_f}V_1\equiv \zeta_0^2/b\pmod{\tau_f^2}.
\]
Consequently $\widehat{\mathcal J}_{Z,P_*}=(\tau_f^2,\zeta_0^2)$. This local scheme has length four, which equals $c_2(S)+B^2=\length(Z)$. Thus $Z$ is supported precisely at $P_*\in q_3$.

For the scalar bounds the terminal identities are
\[
y=H^{-1}t^{-2},\quad T_s=H^{-2}t^{-3},\quad C_s=H^{-4}t^{-4}U,\quad z_s=H^{-5}t^{-5}(U+tW),\quad D_s=H^{-6}t^{-6}W .
\]
They follow by substitution of $u,v,w$. At $p_1$ use $t=X^2r,U=X^3r,W=X^4rq$; substitution gives $K=H^{-8}X^{-10}r^{-6}B_K$, $L=H^{-9}X^{-12}r^{-7}B_L$, where $B_K=1+bH^5r+cH^3Xr$ and $B_L=1+X^3rq+bH^6r+cH^3Xr$. Let $\chi=S_2/V_1$ on the short leaf; then $V_1^{-1}=\chi^2+ab^{-3}$, so $\chi$ is an independent residue coordinate. For $x=\operatorname{in}(b^{1/2}/X)$ the initials of $y,C_s,T_s,z_s,D_s$ are $x^4,b^{1/2}x^5,x^6,b^{1/2}x^7,b^{3/2}x^7\chi$. Use $yW_s=T_sD_s+C_s^2$ for the initial of $W_s$. In $K$ the parenthesis $B_K$ has leading term $b\ell+cXr$; in $L$ the parenthesis $B_L$ has the same leading term. Since $V_1^{-1}=\chi^2+ab^{-3}$, their initial coefficients, after adding the terms involving $c$, are $b^{5/2}\chi^2$ relative to $x^9,x^{11}$ respectively. The lower-weight changes defining $E_s,z',D',W'$ do not change the initials. This proves all the assertions on initials.

All scalar extension assertions now follow from Lemma~\ref{lem:boundary-comparison}, applied to the weights at $p_1$ just obtained. In particular $E_s^2e^5,K^2e^9,KLe^{10},KD_se^8$ are regular scalar sections.

\smallskip\noindent\emph{The cyclic cover.} Write $r_4=C_{\mathrm{cusp}}$ for the horizontal end of the $T_{2,4,5}$ star, attached to $r_3$, the strict transform of the fibre component. Put $\mathcal E_0=q_3+q_2+q_1+c_*+r_1+r_2+r_3+r_4$ and
\[
 P_9=(40;18;30,20,10;32,24,16,8),\qquad N_9=9B-P_9.
\]
By Proposition~\ref{prop:zariski}, these are integral multiples of the positive and negative parts, and
\[
 (P_9\cdot C)_C=(0;4;0,0,0;0,0,0,0),\qquad P_9^2=72.
\]
The divisor $P_9$ is big and nef, with null curves precisely the eight components of $\mathcal E_0$. For if another curve has zero intersection, it is disjoint from the support of $P_9$, hence from $B$ and the residual scheme. By the Hodge index theorem and adjunction it is a smooth rational $(-2)$-curve. The saturated exact sequence restricts to an extension of $\OO_{\PP^1}$ by itself and therefore splits, contradicting the surjection $\Omega_S^1|_{\PP^1}\to\Omega^1_{\PP^1}$. On the null chain $P_9$ has degree zero and is trivial (the dual graph is a tree). Keel's criterion implies that it is semiample. The associated contraction $g:S\to Y_0$ with connected fibres is birational and is an isomorphism away from the chain; the target is normal by Stein factorisation. The same application of Artin's rationality criterion as for the negative-definite conductrix identifies the contracted point as a rational double point, of type $A_8$ by its exceptional chain (\cite[Theorem~2.3]{Artin62}). The local tame equation is $uv=w^9$ (nine is prime to the characteristic).

The section $t_K=K^2e^9$ has divisor $N_9+M_9$ with $M_9\geq0$: indeed $w_{p_1}(K)=9$, so \eqref{eq:boundary-domination} gives $w_C(K^2)\leq (9P)_C$ at every boundary prime. Moreover $M_9\sim P_9$ is orthogonal to the chain. To prove disjointness it suffices to see that $q_3$ is not a component of $M_9$. In the chart at $q_3$ $t=\tau_f$, $U=\tau_f^2(c+\tau_f V_1)$, $H=1+\tau_f^4(c+\tau_f V_1)$, so $y,T_s,C_s$ have poles at most $2,3,2$, with $y,T_s$ of exact orders $-2,-3$. The difference $E_s=C_s+cy$ has pole at most one. Since $K=byT_s+C_s E_s$, its pole at $q_3$ is exactly five. The coefficient of $t_K$ at $q_3$ is therefore $9\cdot2-2\cdot5=8=(N_9)_{q_3}$. If an effective divisor orthogonal to a connected chain omits one member of the chain, its intersection with that member forces it to omit its neighbours and to be disjoint from it; induction proves that $M_9$ is disjoint from the entire chain.

Consequently on a punctured neighbourhood of the $A_8$ point, $\OO(B)$ is a line bundle whose ninth power is trivialised by $t_K$. Its cyclic frame cover is étale there. We use the standard tame description of a rational double point of type $A_{r-1}$ when $r$ is prime to the characteristic: the completed local ring is $k[[A_1,A_2]]^{\mu_r}$, with weights $1,-1$, or equivalently $k[[u_1,u_2,u_3]]/(u_1u_2-u_3^r)$. The local divisor class group is $\mathbb Z/r$, with the class of a line bundle on the resolution determined by its multidegree on the exceptional chain modulo the intersection lattice. In chain order the quotient map from degree vectors is $(d_i)\mapsto\sum_{i=1}^{r-1}i d_i\pmod r$: the relations are the rows of the chain Cartan matrix, and the quotient has order $r$. In the resolution of $uv=w^9$, the divisorial valuations have $(\ord(u),\ord(v),\ord(w))=(i,9-i,1)$ for $1\leq i\leq8$, up to reversal. For example the smooth adjacent charts are given by $u=A_i^{i+1}B_i^i$, $v=A_i^{8-i}B_i^{9-i}$ and $w=A_iB_i$ for $0\leq i\leq8$. The strict transform of one of the two end Weil divisors $u=w=0$ or $v=w=0$ meets an end once and no other exceptional component. It gives a generator of the cyclic class group (the corresponding character of the tame quotient has order nine). The degree vector modulo the intersection lattice is well defined on Weil divisor classes: after a principal adjustment, two representatives of the same class differ on the resolution by a divisor supported on the chain. Thus the multidegree map sends this generator to $1$ or $-1$ modulo nine, and identifies the two cyclic groups of order nine. In our case the vector is $(0,-2,2,-2,2,-2,2,-2)$ and its weighted sum is $-10$, prime to nine. Hence the character of $\OO(B)$ generates the local class group. The normal cyclic cover of the completed local point is therefore the regular ring $k[[A_1,A_2]]$: on the punctured spectrum the frame bundle is the character torsor of this quotient, and changing the chosen trivialisation of its ninth power only multiplies it by a unit having a ninth root in the complete local ring. Normal extension across the closed point identifies the covers. More precisely, one takes the normalisation of a neighbourhood of $o$ in the cyclic function-field extension defined by the frame torsor. It is finite, and normalisation commutes here with passage to the completed local ring (the rings in question are excellent). The completed cover has a single closed point and regular completed local ring $k[[A_1,A_2]]$; hence the algebraic cover is regular there as well. Since $k$ is perfect, its local ring at this closed point is smooth over $k$. 

Write $\ell_B^9=t_K$ for the tautological frame of the pulled-back line bundle. Put $h=Ke^5/\ell_B^5$. The identities $h^2=e/\ell_B$, $h^9=K^{-1}$ follow immediately. The global line sections $KLe^{10}$ and $KD_se^8$, divided by $\ell_B^{10}$ and $\ell_B^8$ respectively, give the functions $U_c=Lh^{11}$ and $Y_c=D_sh^7$ on the punctured cyclic cover. They extend to regular functions across its closed point by normality. They are parameters: the end valuation over $q_3$ of the tame $A_8$ resolution is, after extending to this regular cover and normalising, the monomial valuation of weights $(1,8)$ in one of the two orders on $A_1,A_2$. Indeed in the end charts just described the orders of $u_1,u_2,u_3$ are $(1,8,1)$ or $(8,1,1)$. In the regular tame cover $u_1=A_1^9,u_2=A_2^9,u_3=A_1A_2$, taking ninth roots extends this valuation with ramification index nine and gives the integral monomial weights $(1,8)$ or $(8,1)$. The residue variable is the ratio of the weight-eight parameter to the eighth power of the weight-one parameter. The same ramification follows directly from $h^9=K^{-1}$ since $\ord_{q_3}(K)=-5$ is prime to nine. In the chart at $q_3$ $t=\tau_f$, $S_2=d+\zeta_0$, the orders of $y,T_s$ are $-2,-3$, while $w_{q_3}(C_s)\leq2$ and $w_{q_3}(E_s)\leq1$. The identity $z'^2+bz'=yE_s^2+c^2E_s+c^3y$ gives $w_{q_3}(z')\leq2$. Hence in $K=byT_s+C_sE_s$ and $L=by^3+C_sz'$ the first summands have strictly greater pole weights than the second. The initial forms of $K,L,D_s$ along $q_3$ are thus those of $b\tau_f^{-5},b\tau_f^{-6},\tau_f^{-3}S_2$, respectively. With the end valuation normalised on the cover this gives $\ord(U_c)=1$, $\ord(Y_c)=8$ and $Y_c/U_c^8$ has nonconstant residue (a nonzero constant times $S_2$). In a regular power series ring with weights $(1,8)$, an element of weight one has nonzero linear term in the weight-one parameter. A weight-eight element whose ratio to the eighth power of a weight-one element has nonconstant residue has nonzero linear term in the weight-eight parameter. Thus the images of $U_c,Y_c$ in the cotangent space are independent, proving the parameter assertion.

Finally the pullback of the saturated line vector $\alpha$ corresponding to $\ell_B$ is regular away from the closed point and extends by regularity of the cover. The pulled-back volume $\omega$ similarly extends and is a unit. The functional $\alpha\wedge(-)/(b\omega)$ is a regular derivation on functions after composition with $d$. On the reciprocal function field it is $\partial/h^2$, where $\partial(T_s)=1,\partial(y)=0,\partial(z_s)=c$. Differentiate $h^9=K^{-1}$, using $\partial K=by$, $\partial L=0$, $\partial D_s=E_s$. Since $9=1$ in $k$, we get $\partial(h)=byh^{10}$ and $\delta(h)=byh^8$. Consequently
\[
 \delta(Lh^{11})=byLh^{18},\qquad
 \delta(D_sh^7)=E_sh^5+byD_sh^{14}.
\]
With $s=h^2,v=yh^4,L_6=Lh^{12}$ these are exactly the two normalised identities in the statement. The extension of the volume and its inverse across the closed point shows it remains a unit. The form $\alpha$ is primitive at every height-one point of the cover, since away from the closed point the cover is étale and the original inclusion is saturated. If a global tensor has transverse degree $j$, its rational pullback is divisible by $\alpha^{n-j}$. After division, it is regular on the punctured cover, since $\alpha$ is primitive at each prime there, and the resulting symmetric tensor of degree $j$ extends across the closed point. Applying the $j$-th symmetric power of the functional shows that its normalised highest source belongs to the $j$-th power of the ideal of the images of the two regular parameters. This is the necessary inclusion asserted in the lemma.
\end{proof}

\subsubsection{The valuation centred on $q_3$}\label{sec:enr-local-ss-end}

In this subsection write $T=T_s$, with the other supersingular scalar notation of Section~\ref{sec:fg245ss}. The weighted blow-up of the contracted point is detected by a valuation in the chart at $q_3$. In that chart write $\tau_f$ for its first coordinate, $S_2=d+\zeta_0$ and $V_1$ for the eliminated variable. Its equation is the polynomial obtained by dividing
\[
S_1^2+t^2V^3+b(1+t^4V)^5(t^2S_1+tV)+a(1+t^4V)^8t
\]
by $\tau_f^2$ after substituting $(t,V,S_1)=(\tau_f,c+\tau_f V_1,\tau_f S_2)$. Modulo $\tau_f$ the equation is $S_2^2+bV_1+c^3=0$. The partial in $V_1$ is $b\ne0$. In the completed smooth chart with parameters $\tau_f,\zeta_0$ we have $V_1=\zeta_0^2/b+O(\tau_f)$. Put $H=1+\tau_f^4(c+\tau_f V_1)$. The reciprocal scalar coordinates are
\[
y=\tau_f^{-2}H^{-1},\quad T=\tau_f^{-3}H^{-2},\quad C_s=\tau_f^{-2}H^{-4}(c+\tau_f V_1),\quad D_s=\tau_f^{-3}H^{-6}(d+\zeta_0).
\]
Assign weights $9,1$ to $\tau_f,\zeta_0$. Then $E=C_s+cy$ has initial $b^{-1}\tau_f^{-1}\zeta_0^2$, of valuation $-7$. Since $K=byT+C_sE$, its initial is $b\tau_f^{-5}$ (valuation $-45$), and $L=C_sz'+by^3$ has initial $b\tau_f^{-6}$ (valuation $-54$). Indeed the surface equation gives $z'^2+bz'=yE^2+c^2 E+c^3y$, and its weight-$32$ pole implies $\nu(z')=-16$.

To compare with the regular cover use the tame ninth root in the completed chart at $q_3$. The leading expression $K=b\tau_f^{-5}(1+\text{higher terms})$ gives $h^9=b^{-1}\tau_f^5$ times a unit. That unit has a unique ninth root congruent to one; because $\gcd(5,9)=1$, the ramified extension is obtained by adjoining $\tau_0$ with $\tau_f=\tau_0^9$. Assign $\nu(\tau_0)=\nu(\zeta_0)=1$. This construction is compatible with the end valuation and with the completed tame cover identified above. A choice $\lambda_0^9=b^{-1}$ gives $h=\lambda_0\tau_0^5$ times a unit of initial one; its corrections have weight at least twenty, since the next term $C_sE$ of $K$ has pole at most $25$. The same estimate for the next term of $L$ gives $U_c=Lh^{11}$ initial $b\lambda_0^{11}\tau_0$. In $Y_c=D_sh^7$ the initial term of weight eight is $d\lambda_0^7\tau_0^8$, and its next term is $\lambda_0^7\tau_0^8\zeta_0$. Therefore $z_0=Y_c+bdU_c^8$ has valuation nine, with $z_0/U_c^9$ a nonzero multiple of the independent residue $\zeta_0/\tau_0$. The initial forms of $U_c$ and $z_0$ in the $(\tau_0,\zeta_0)$-adic graded ring are nonzero multiples of $\operatorname{in}(\tau_0)$ and $\operatorname{in}(\tau_0)^8\operatorname{in}(\zeta_0)$, respectively. They are algebraically independent. Thus a nonzero power series in the regular parameters $U_c,z_0$ has valuation equal to the least weight of its nonzero monomials for weights $(1,9)$. The valuation restricts to the monomial valuation with weights $(9,1)$ in the parameters $(\tau_f,\zeta_0)$ on the chart at $q_3$ of $S$. The valuation of the normalised $e=h^2$ is ten.

\subsubsection{Geometric lifting on the tame contracted model}\label{sec:enr-local-ss-anchors}
We now prove Lemma~\ref{lem:ss245-lift}, using the scalar calculations and the chart at $q_3$ established above. We construct the surface carrying the symbols and verify the two boundary sections needed for the chamber argument.

\paragraph{The stack and its cotangent extension.}
Let $g:S\to Y_0$ be the contraction of the $A_8$ chain $\mathcal E_0$ constructed in Subsection~\ref{sec:enr-local-ss-model}, with image $o$. On an open neighbourhood of $o$ the cyclic frame cover constructed there is finite, with regular total space after shrinking, and is a $\mu_9$-torsor away from $o$. Glue its quotient stack by $\mu_9$ to $Y_0\setminus\{o\}$ along their common open. This gives a smooth tame stack $\mathcal Y$ with coarse space $Y_0$, stabilisers dividing nine, and trivial stabilisers off $o$. Its cotangent bundle $\mathcal E=\Omega^1_{\mathcal Y/k}$ extends the cotangent bundle on that open.

The line $\OO_S(B)$ on the complement of the chain extends as a line bundle $\mathcal L$ on $\mathcal Y$: on the cover its frame is $\ell_B$, with the character determined by the frame torsor. The line inclusion and its canonical determinant frame extend across the omitted point by Hartogs' extension principle on the regular cover and by equivariance. In particular, $\det\mathcal E\simeq\OO_{\mathcal Y}$. The inclusion has no divisorial zero on the cover, and is a subbundle away from $o$ since the residual scheme on $S$ is on $q_3$. Thus
\[
 0\longrightarrow\mathcal L\longrightarrow\mathcal E\longrightarrow
 \mathfrak a\mathcal L^{-1}\longrightarrow0,
\]
where, in the local frame of Subsection~\ref{sec:enr-local-ss-model}, the coefficient ideal is $\mathfrak a=(a_1,a_2)$ with $a_1=\delta(U_c)$ and $a_2=\delta(z_0)$, since $b\ne0$. The calculation below shows that $\mathfrak a$ is primary at this point.

The line $\mathcal L^9$ descends to an ample line bundle on $Y_0$, whose pullback to $S$ is $\OO_S(P_9)$. Indeed $t_K$ trivialises this ninth power in a neighbourhood of $o$: the effective residual divisor $M_9$ in $\operatorname{div}(t_K)=N_9+M_9$ is disjoint from the chain. The descent agrees with $P_9$ off the chain, and $P_9$ is semiample with precisely these null curves. Thus its descent is ample (or use the surface intersection criterion on $Y_0$). In the rational intersection notation for $\mathcal Y$, $\mathcal L^2=72/81=8/9$.

Put $\mathcal X=\PP_{\mathcal Y}(\mathcal E)$ with projection $\pi_0$, and let $D_0$ be its distinguished divisor, of class $\xi_0-\pi_0^*\mathcal L$. The coarse space of $\mathcal X$ is projective over $Y_0$. Indeed $\OO_{\mathcal X}(9\xi_0)$ has trivial stabiliser actions and descends; on the coarse fibres it is ample, as seen from the finite quotients of the projective-line fibres on the tame charts. Descent of a line with trivial stabiliser action on these finite group charts follows by choosing a nonzero invariant fibre value, lifting on the finite orbit, and averaging; the invariant section is a frame on an invariant neighbourhood. Thus the descended line is relatively ample and the coarse space is projective. The same descent applies to the ninth power of any line used here. In particular $D_0$ is relatively ample in the sense of Lemma~\ref{lem:frob-lifting}.

The linear-type argument of Section~\ref{sec:enriques-symfiltration}, applied on the smooth cover, gives $D_0=\Bl_{\mathfrak a}\mathcal Y$. Denote its exceptional Cartier divisor by $E_{\mathfrak a}$. With $M_{n,j}=jD_0+n\pi_0^*\mathcal L$, the restriction is
\[
 M_{n,j}|_{D_0}=\mu^*\mathcal L^{n-2j}(-jE_{\mathfrak a}),
\]
where $\mu:D_0\to\mathcal Y$. A section of $\mathfrak a^j\mathcal L^{n-2j}$ gives a section of this restriction, by the tautological invertible ideal on the blow-up. The symbols on $S$ extend to $H^0(D_0, m\mathcal L-jE_{\mathfrak a})$: away from the contracted point this is the conductrix filtration, and on the regular cyclic cover one divides the tensor by $\alpha^{n-j}$ and extends the resulting symmetric tensor by Hartogs' extension principle, as at the end of Subsection~\ref{sec:enr-local-ss-model}. The quotient functional then gives an element of $\mathfrak a^j\mathcal L^m$. This procedure commutes with multiplication and is injective on the highest symbols, since it is the usual generic quotient map. Pullback to the normalisation gives the asserted injection into $\mathcal B$.

\paragraph{Two boundary sections.}
On the completed regular cover, use the parameters $U_c,z_0$ of Subsection~\ref{sec:enr-local-ss-end}, with weights $1,9$. The exact normalised identities give
\[
 a_1=byLh^{18},\qquad a_2=E_sh^5+byD_sh^{14}.
\]
The initials at the valuation centred on $q_3$ there give $\operatorname{in}_\nu(a_1)\sim U_c^{18}$ and $\operatorname{in}_\nu(a_2)\sim z_0^2$: the second follows from $\operatorname{in}(E_s)=b^{-1}\tau_f^{-1}\zeta_0^2$ and $\tau_f=\tau_0^9$, $h\sim\lambda_0\tau_0^5$, $z_0\sim\lambda_0^7\tau_0^8\zeta_0$. The added eighth power in $z_0$ has zero derivative. In particular the ideal is primary to the origin. A monomial $U_c^i z_0^l$ outside $(U_c^{18},z_0^2)^j$ satisfies $\lfloor i/18\rfloor+\lfloor l/2\rfloor\le j-1$, so its weight is at most $18j+8$. Every monomial of higher weight is an initial of a multiple of a product of $j$ of the $a_i$. Successively cancelling the lowest weight terms in the complete local ring (whose positive-weight topology is equivalent to its maximal-ideal topology) gives
\[
 \nu(f)\ge18j+9\quad\Longrightarrow\quad f\in\mathfrak a^j.
\]
Ideals in the completed Noetherian ring are closed, and faithful flatness of completion gives the assertion for local regular elements.

The sections $E_s^2e^5$ and $e^9$ extend to $\mathcal L^5$ and $\mathcal L^9$ on the stack, since they are regular on the complement of the chain by the scalar bound, and extend on the regular cover by Hartogs. In the frame $\ell_B$ their coefficients are $E_s^2h^{10}$ and $h^{18}$. Squaring the identity for $a_2$ gives $E_s^2h^{10}=a_2^2+(byD_sh^{14})^2$, whose error has weight at least $50$ (using $\nu(D_s)\ge-27$). This exceeds the threshold $45$ for $j=2$. For $j=5$, the expansions at $q_3$ give
\[
 h=\lambda_0\tau_0^5(1+O_\nu(20)),\quad
 y=\tau_0^{-18}(1+O_\nu(20)),\quad
 L=b\tau_0^{-54}(1+O_\nu(20)),\quad \lambda_0^9=b^{-1},
\]
where $O_\nu(20)$ means weight at least twenty. Hence $a_1=\tau_0^{18}(1+O_\nu(20))$, so $\nu(h^{18}-b^{-2}a_1^5)\ge110$, exceeding the threshold $99$. This proves the required ordinary ideal memberships $E_s^2h^{10}\in\mathfrak a^2$ and $h^{18}\in\mathfrak a^5$, and consequently the two sections on $D_0$.

\paragraph{Boundary ampleness.}
On the regular cover let $V_w$ be the normalised blow-up of $(U_c^9,z_0)$. In the regular parameters $U_c,z_0$ this is the weighted blow-up of weights $(1,9)$, with a single exceptional curve $E'$ isomorphic to $\PP(1,9)$. The pullback of the ideal $(U_c^9,z_0)$ is invertible, with divisor $9E'$. Since $\nu(a_1)=\nu(a_2)=18$, the quotients $a_i/U_c^{18}$ on the $U_c^9$-chart and $a_i/z_0^2$ on the $z_0$-chart are regular on the normalised blow-up: along $E'$ their orders are nonnegative and the denominators have no other zero divisor on their respective charts. On $E'$ the first quotient $a_1/U_c^{18}$ on the first chart and the second quotient $a_2/z_0^2$ on the second chart are nonzero constants, by the initial forms $U_c^{18}$ and $z_0^2$ computed above. Thus $\mathfrak a\OO_{V_w}=\OO_{V_w}(-18E')$ near $E'$, and away from $E'$ the ideal is the unit ideal. The induced proper birational morphism $V_w\to\Bl_{\mathfrak a}$ restricts on $E'$ to the nonconstant map $[U_c^{18}:z_0^2]$ to the projective line of the two ideal generators. All its fibres are therefore finite, so it is finite and identifies $V_w$ with the normalisation. This construction takes place in the regular local ring of the algebraic cyclic cover; the weight computations in its completion give the same orders. The ideal $(U_c^9,z_0)$ is equivariant: $U_c,Y_c$ have characters $2,7$ relative to the character of $h$, and $U_c^8$ has character $7$. Hence $z_0=Y_c+bdU_c^8$ is also a character vector. Taking the quotient stack gives the normalisation $W$ of $D_0$.

Let $E_w$ denote the weighted exceptional curve and $C_p$ the strict transform of the short branch on $W$. The pullback of $E_{\mathfrak a}$ is $18E_w$. On the regular cover the weighted exceptional has square $-1/9$: the total transform of $z_0=0$ is its strict transform plus nine times the exceptional, and the strict transform meets the exceptional once in the smooth chart $z_0=U_c^9Z_0$. Dividing by the tame quotient degree gives $E_w^2=-1/81$ on $W$. We use rational intersections, equivalently intersections on the coarse space of the indicated rational Cartier classes; the local finite quotient scales intersection products by its degree. Since the section $e$ of $\mathcal L$ has divisor twice the short branch off the point, and $\nu(e/\ell_B)=10$, its divisor after pullback is $2C_p+10E_w$. Thus
\[
 \mu^*\mathcal L\sim2C_p+10E_w,\qquad
 C_p E_w=5/81,\qquad C_p^2=-7/81,
\]
using the projection formula and $\mathcal L^2=8/9$.

The pullback of $(M_{n,j}-D_0)|_{D_0}$ is $(n-2j+2)\mu^*\mathcal L-18(j-1)E_w$. For $(n,j)=(9,2),(19,5)$ it is respectively
\[
 14C_p+52E_w,\qquad 22C_p+38E_w.
\]
Their intersections with $(C_p,E_w)$ are $(2,2/9)$ and $(4/9,8/9)$; their squares are $356/9$ and $392/9$. For $(n,j)=(9r,2r)$ with $r\ge1$, the first of these ample classes is increased by $(r-1)(5\mu^*\mathcal L-36E_w)$, which is nef: it equals $10C_p+14E_w$, is orthogonal to $C_p$, and is positive on $E_w$ and all other curves by the same intersection argument. Thus the restriction remains ample for every such multiple. Every irreducible curve other than $C_p$ and $E_w$ has nonnegative intersection with these effective combinations, and in fact has positive intersection: a curve disjoint from both would have zero intersection with $\mu^*\mathcal L$, impossible by ampleness downstairs unless contracted, and $E_w$ is the only exceptional curve. The surface criterion of Nakai--Moishezon gives ampleness on the coarse normalised surface after taking descending powers. It descends along the finite normalisation to the coarse space of $D_0$ (a finite surjective map detects ampleness). Lemma~\ref{lem:frob-lifting} applies to $M_{n,j}$, giving for $q$ a sufficiently high power of two a section of $qM_{n,j}$ restricting to the $q$-th power of any given section on $D_0$ of $r(5\mathcal L-2E_{\mathfrak a})$, or of the section of $9\mathcal L-5E_{\mathfrak a}$ with divisor $18C_p$. For a finite system one may take the same sufficiently high $q$ for all sections.

\paragraph{Return to the smooth Enriques surface.}
Multiply the lifted section by the defining section of $D_0$ to the power $q(n-j)$, obtaining a section of $qn\xi_0$. Its rational tensor on $S$ is regular away from the chain and has the required highest symbol at the generic point by the restriction formula.

Use the completed cyclic chart $k[[A_1,A_2]]$ at the contracted point. Along the chain in order $(q_3,q_2,q_1,c_*,r_1,r_2,r_3,r_4)$, extend the valuation of the $i$-th prime, normalised to its original value group, by assigning $A_1,A_2$ values $i/9,(9-i)/9$ (or reversed). These follow from the $A_8$ resolution charts in Subsection~\ref{sec:enr-local-ss-model}. The invariant ninth powers have orders $i,9-i$. Differentiating them gives an order bound of $i-1$ if $i$ is odd and $i$ if it is even, and analogously for $9-i$. Dividing by $A_1^8,A_2^8$ yields the pole bounds for $dA_1,dA_2$ in the pulled-back regular cotangent frame on $S$. With denominator nine these are bounded by
\[
 d_i=(8,2,6,4,4,6,2,8)_i.
\]
Here the differentials of invariant functions are measured in the original completed regular cotangent frame on $S$: for an element of integral order $a$, write it as the $a$-th power of the uniformiser times a unit. The unit and its differential have nonnegative order in that frame. The formulas for the ninth roots then hold in the separable extension of the completed fraction field. The map from the completed contracted local ring to the completed generic DVR is continuous, so the estimates also hold for its formal parameters. The image $\alpha$ of the line frame $\ell_B$ in the cotangent bundle has order $N_{9,i}/9$, since $\ell_B^9=t_K$ and the original saturated line is primitive at each generic prime. Here
\[
 (N_{9,i})=(8,16,6,14,4,12,2,10).
\]
In the cover frame the lifted tensor, after multiplying by the distinguished-divisor section, has $q(n-j)$ factors of $\alpha$, and a polynomial of degree $qj$ in $dA_1,dA_2$ with regular coefficients. It therefore has order at least $q((n-j)N_{9,i}-jd_i)/9\ge0$, because $N_{9,i}\ge d_i$ and $n\ge2j$. Nonnegative orders descend to the original DVR, since the coefficient bounds were computed in its cotangent frame after a valued field extension. By the codimension-one criterion the tensor is globally regular on $S$. Its highest symbol is the required power, up to the fixed determinant normalisation. The same argument for $j=0$ and no lifting gives the assertion for the saturated invertible subsheaf: a section of $\mathcal L^m$ is regular on the cyclic cover and contributes $m$ factors of $\alpha$, so its order on each contracted prime is at least $mN_{9,i}/9\ge0$. On $W$ the section $e^9$ of $9\mathcal L-5E_{\mathfrak a}$ has divisor $9(2C_p+10E_w)-5(18E_w)=18C_p$. The section $E_s^2e^5$ is nonzero at the generic point of $C_p$, since its order there is $-2\cdot5+5\cdot2=0$. This completes the proof of Lemma~\ref{lem:ss245-lift}.

\subsubsection{The classical boundary charts}\label{sec:enr-local-classic245}

These charts serve both classical parameter strata. In their derivation the parameter $a$ is arbitrary and $b\ne0$; the case $a=0$ has an additional reciprocal component. The model is
\[
 w_0^2+bu^3w_0+(1+u^4)u^3+au^5v+uv^4=0
\]
with its two half-fibres over $u=0,\infty$, where $b\ne0$; see \cite[Theorem~1 and Section~2]{Salomonsson}. Set $t=u^{-1},x=v/u,z_s=w_0/u^3$. The star in the order $(c;p_1;q_1,q_2,q_3;r_1,r_2,r_3,C_{\mathrm{cusp}})$ has
\[
 B=(6;2;4,4,2;4,4,2,2),\qquad F_0=(4;2;3,2,1;3,2,1,0).
\]
Here $C_{\mathrm{cusp}}$ is the cusp curve and $F_0$ the half-fibre $u=0$. These markings follow from the affine-$E_7$ configuration of the distinguished quasi-elliptic fibration in \cite[Theorem~3.15]{ESB} and comparison with its multiplicity vector. The other half-fibre $E_0^{\rm tot}$ is disjoint from the finite star and meets $C_{\mathrm{cusp}}$ once. Since $\operatorname{div}(t)=2E_0^{\rm tot}-2F_0$, the form $e=dt/t$ is regular at every divisor (the square of a local equation contributes zero to the differential). It is nonzero, so its zero divisor is $B$ by the conductrix sequence.

On the affine chart $t\ne0,\infty$ the $z_s$-derivative is $b$. At its horizontal boundary set $r=x^{-1},h=z_s r^2$. The equation is
\[
 h^2+bhr^2+t+ar^3+(t^3+t^{-1})r^4=0.
\]
Consequently $e=r^2\alpha$, $dx=r^{-2}\beta$ in a regular frame, with $\alpha=(b\,dh+a\,dr)/(t(1+(t^2+t^{-2})r^4))$ and $\beta=dr$. The functions $1,h|_{C_{\mathrm{cusp}}}$ are independent over $k(t)$ since $h^2=t$ on $C_{\mathrm{cusp}}$. Thus a global ratio is polynomial in $q_x=dx/e$ over the affine scalar ring and has transverse degree at most $n/2$ in symmetric degree $n$. Its regularity at $C_{\mathrm{cusp}}$ is exactly the horizontal Gauss bound $w_{C_{\mathrm{cusp}}}\leq2n$.

At the finite endpoint put $u=(1+X_0)\tau^2$, $v=\tau$, $w_0=(Z_0+X_0)\tau^3$. The terminal equation is
\[
 Z_0^2+X_0^3+b(1+X_0)^3(Z_0+X_0)\tau^3+a(1+X_0)^5\tau^5+(1+X_0)^7\tau^8=0.
\]
Lemma~\ref{lem:e7-atlas} gives the complete terminal exceptional locus for this equation. The following list records the precise substitutions for the seven resolution primes and the strict transform of the fibre component, in order to compute their orders. The previous strict components are contracted when passing to the minimal model. First put $X_0=\tau X,Z_0=\tau Z$ (prime $r_2$; $Z$ is a uniformiser and $\tau$ has order two). Blow up its origin by $\tau=XP,Z=XQ$ (prime $q_2$, $Q$ a uniformiser and $X$ of order two). The complementary chart $X=\tau U_1,Z=\tau V_1$ has one ordinary double point at $\tau=0,U_1=a/b,V_1=0$. Its blow-up $\tau=y,U_1=a/b+yU_2,V_1=yV_2$ gives $q_3$. In the $X,P,Q$ chart the remaining point is resolved first by $P=Xr_0,Q=Xq_{\rm ch}$; the equation becomes
\[
 q_{\rm ch}^2+Xr_0+bXr_0^2(1+X^3r_0)^3(1+Xq_{\rm ch})+aX^2r_0^3(1+X^3r_0)^5+X^8r_0^6(1+X^3r_0)^7=0.
\]
This gives $c$ ($q_{\rm ch}$ a uniformiser, $X$ of order two). Its remaining three points at $r_0=0,b^{-1},\infty$ have quadratic cones $q_{\rm ch}^2+Xr_0$, $q_{\rm ch}^2+X(r_0-b^{-1})+ab^{-3}X^2$, and $w_1^2+bPs_1$ in the complementary chart $X=Ps_1,Q=Pw_1$. They are smooth projective conics and one blow-up each gives $r_1,p_1,q_1$. The strict transform of the fibre component is $r_3$. The substituted equations show that the listed origins and three conics exhaust the exceptional singular points: away from the indicated zeros the derivative in the other chart variable is a unit. At the ordinary double points the quadratic cones are smooth, so the blow-up is smooth along the exceptional curve. The orders are those of the table following Lemma~\ref{lem:e7-atlas}, with $(t,l,z)=(\tau,X_0,Z_0)$. In particular, at $q_3$ the substitutions give $X_0=\ell^3 V_1,Z_0=\ell^3 S_2$ if $a=0$, whereas $\ord(X_0)=2$ if $a\ne0$.

The reciprocal transformations $T=v/u^2,W_0=u^3/v^2,Z_r=uw_0/v^3$ give
\[
 Z_r^2+W_0^3+W_0+T(bW_0^2Z_r+aW_0^3)+W_0^7T^8=0,
 \quad t=W_0T^2,\quad x=(W_0T)^{-1},\quad z_s=Z_r/(W_0^2T).
\]
The reduced strict fibre is $T=0$, parametrised by $W_0=\zeta^2,Z_r=\zeta(\zeta^2+1)$. For $a\ne0$ the cusp at $W_0=1$ is a smooth surface point since its $T$-derivative is $a$. For $a=0$ it is an ordinary double point, with cone $R_1^2+bT(R_1+w_1)$, $w_1=W_0+1,R_1=Z_r+w_1$. Its blow-up gives a second component $C_{\mathrm{rec}}$. In the $w_1$-chart the equation is $S^2+\lambda+bY(S+1)+b\lambda^2Y(S+1)+(1+\lambda)^7\lambda^6Y^8=0$ after $w_1=\lambda,T=\lambda Y,R_1=\lambda S$. The ideals of the two components at their attachment are $(\lambda)$ and $(\lambda+S^2)$, since the $Y$-derivative is $b$. The reduced fibre is thus $E_0+C_{\mathrm{rec}}$ in this case and $E_0$ otherwise. At the contracted endpoint $W_0=Z_r=0$, the contraction coordinates are $X=Z_r,Y=Z_rT$, $W_0=X^2\gamma$, where
\[
 \gamma+1+X^4\gamma^3+bX^2Y\gamma^2+aX^3Y\gamma^3+X^4Y^8\gamma^7=0.
\]
The partial derivative with respect to $\gamma$ is one at the origin. The two point blow-up charts $Y=XT$ and $X=Y/T$ recover the reciprocal and ruled-infinity equations, so this is the smooth contraction point of the original component, not an additional prime on the minimal surface. These coordinate changes identify the surviving primes with the components specified by the construction of the minimal model. More explicitly, at $T=0$ and $W_0\ne1$ the partial in $W_0$ is $W_0^2+1$, a unit; the chart at $W_0=1$ has either a unit $T$-partial derivative or the single ordinary double point just resolved. The original endpoint is the point blow-up of the displayed smooth contraction chart (the strict exceptional divisor has self-intersection $-1$). The reciprocal charts therefore give exactly one surviving component if $a\ne0$, and two if $a=0$. The horizontal chart at $x^{-1}=0$ is smooth over $t\ne0,\infty$ by its $t$-partial derivative. The remaining reducible fibre, if $a\ne0$, occurs at $t_*=a^4/b^6$. The affine equation at that point factors into the two graphs $z_s=(a^2/b^3)x^2+(a/b)x+\eta_*$ and $z_s=(a^2/b^3)x^2+(a/b)x+\eta_*+b$, where $\eta_*^2+b\eta_*=t_*^3+t_*^{-1}$. Comparing polynomial coefficients in a factorisation of the monic quadratic shows that no other nonzero finite value of $t$ gives a reducible fibre. At their generic points $(t-t_*,x)$ are regular coordinates; in the cusp chart the graphs differ by $br^2$, giving a type III fibre, with both components meeting the cusp. For $a=0$ there is no such value with $t\ne0,\infty$, and the type III fibre is the reciprocal double fibre already described. This accounts for every boundary prime on the two classical minimal models: the eight finite components, the one or two reciprocal components, and the horizontal cusp. The additional simple type III components when $a\ne0$ lie in the smooth affine chart and have no poles for its regular functions and differentials. Away from the two multiple fibres and the cusp the $z_s$-partial derivative is the unit $b$.

At $E_0$ the coordinates $(T,\zeta)$, with $\zeta=Z_r/(W_0+1)$, are regular at the generic point and $W_0|_{E_0}=\zeta^2$. In the reciprocal equation the derivative in $W_0$ after substitution is a unit there, and $dW_0$ has a nonzero $dT$-coefficient because $bW_0^2Z_r+aW_0^3$ has nonzero residue (the coefficient of the odd power of $\zeta$ cannot cancel). Hence $e=dW_0/W_0$ is primitive. At $C_{\mathrm{rec}}$ use $T=y,W_0=1+yv_c,Z_r=y(\theta+v_c)$; $y,\theta$ are regular coordinates as shown below, and $dW_0|_{y=0}=v_c\,dy$ with nonconstant residue $v_c=\theta+\theta^2/b$. Thus $e$ is primitive there as well. Together with the horizontal frame and the finite order table this also gives $\operatorname{div}_S(e)=B$ directly.

The components of this atlas are those in Subsection~\ref{sec:boundary-problem}; the reciprocal charts enter the coefficient algebras in Subsections~\ref{sec:enr-local-sp-relative} and~\ref{sec:enr-local-gen-chart}.

The rational canonical section $\omega=e\wedge dx$ has no zeros or poles on the affine chart $t\ne0,\infty$ or on the horizontal prime. Its order at each reciprocal component is $-1$: differentiating the reciprocal equation in the parameters $(T,\zeta)$ at $E_0$ gives $e\wedge dx$ a unit times $T^{-1}dT\wedge d\zeta$; the coefficient follows from the $bT W_0^2 Z_r$ term. For $C_{\mathrm{rec}}$, use $T=y,W_0=1+y v_c,Z_r=y(\theta+v_c)$; modulo $y$, $v_c=\theta+\theta^2/b$, so $\omega$ is a unit times $y^{-1}dy\wedge d\theta$. At the finite terminal chart we have $e=dX_0/H_0$, $x=(H_0\tau)^{-1}$, hence $\omega=H_0^{-2}\tau^{-2}dX_0\wedge d\tau$. The partial of the terminal equation in $Z_0$ is $bH_0^3\tau^3$. Thus $\omega$ is $bH_0\tau$ times a generator of the dualising sheaf of that hypersurface. The resolution is crepant, so the order of $\omega$ on each finite prime is precisely the order of $\tau$, namely its coefficient in $F_0$. Thus
\[
 \operatorname{div}(\omega)=F_0-E_0^{\rm tot},\qquad
 \operatorname{div}(t\omega)=E_0^{\rm tot}-F_0.
\]

\subsection{Classical relative algebras and global lifts}\label{sec:enr-local-classical-calcs}
These calculations justify the finite-map and modification arguments above. We use the common classical boundary charts of Subsection~\ref{sec:enr-local-classic245} throughout. In the first three subsections the symbols are those of Subsection~\ref{sec:fg245sp}; in the remaining subsections they are those of Subsection~\ref{sec:fg245gen}.

\subsubsection{Scalar presentation and the colon ideal}\label{sec:enr-local-sp-colon}

In the scalar field the six identities
\begin{align*}
 U^2&=t(P_c+t^2),&Y_c^2+btY_c&=tQ_c^2,& UY_c&=td_0,\\
 Ud_0&=(P_c+t^2)Y_c,&Y_cd_0&=btd_0+Q_c^2U,&d_0^2&=(P_c+t^2)(Q_c^2+bY_c)
\end{align*}
follow from the equation. They show that $C_0$ is free over $k[t,P_c]$ on $1,U,Y_c,d_0$; independence follows on the chart $t\ne0,\infty$: $P_c=tx^2+t^2$ gives a purely inseparable quadratic extension of $k(t,P_c)$ by $x$, and the original integral affine surface equation is monic of degree two in $z_s$ over $k(t,x)$. The total field degree is four, with $1,U,Y_c,d_0$ corresponding, up to invertible powers of $t$, to $1,x,z_s,xz_s$. Modulo $I=(t,U,Y_c)$ the six relations give $C_0/I=k[P_c,D_c]/(D_c^2+P_c^3+P_c)$ (the presentation follows also from the free rank-four presentation over $k[t,P_c]$). In particular $Q_c$ is a nonzerodivisor modulo $I$, so $I\cap Q_cC_0=Q_cI$. The six relations also imply $I^2\subset tC_0$.

We compute the overlaps of the ordinary ideal powers. The branch restrictions of $M,N,z_sM$ are respectively \[(sf_0,sf_0),\quad(rf_0,rf_0),\quad(0,bsf_0),\qquad f_0=r+(s+1)^6+s/b.\] Where $t$ is a unit the ideal $J$ is the regular-sequence ideal $(Q_c,M)$: modulo $Q_c$, $M=tG+U+tA_c/b$ is monic in $G$ up to a unit. Near $Q_c=t=0$ put $u_*=1+Q_c+t^2$, a unit. The scalar relations become
\[
 U^2=tu_*,\quad Y_c=Ud_0/u_*,\quad d_0^2+bUd_0+u_*Q_c^2=0.
\]
These are also a presentation of the local scalar ring: over $k[t,Q_c,u_*^{-1}]$ the two monic equations in $U,d_0$ give a free module of rank four, and the map to $C_0[u_*^{-1}]$ is surjective since $Y_c=Ud_0/u_*$. Both have rank four, and the source is torsion-free over the base, so the map is an isomorphism. Here $I=(U)$ and $C_G=C_0[U G]$ locally, since $tG^2=(UG)^2/u_*$. Write $V_n=UG$ and $f_*=1+V_n/u_*+A_cU/(bu_*)$. The ideal is $(Q_c,Uf_*,d_0f_*,V_nf_*)$. On $Q_c=t=0$ its support has $V_n=0$ or $1$. At $V_n=1$ it equals $(Q_c,f_*)$, a regular sequence since $f_*$ is linear in $V_n$ with unit leading coefficient. At $V_n=0$ the factor $f_*$ is a unit and the ideal is the maximal ideal $(Q_c,U,d_0,V_n)$. Eliminating $t$ by $t(1+Q_c+t^2)=U^2$ in the completion, its tangent cone is
\[
 k[Q_c,U,d_0,V_n]/(d_0^2+bUd_0+Q_c^2).
\]
The quadratic is irreducible: a factorisation as two linear forms, compared in the $Q_c$-coefficient, would make their non-$Q_c$ parts equal and hence would give no $Ud_0$ term. Thus the initial of $Q_c$ is a nonzerodivisor in this tangent cone. At the other points the associated graded of a regular-sequence ideal is a polynomial ring over its quotient, so the initial of $Q_c$ is again a nonzerodivisor. Outside the centre the colon assertion is automatic. A nonzero class of $J$-order $i<h-1$ cannot have its $Q_c$-multiple in $J^h$ by these initial calculations; this proves the colon equality locally and hence globally.

\subsubsection{The relative symmetric algebra in the special classical case}\label{sec:enr-local-sp-relative}

\begin{proof}[Proof of Lemma~\ref{lem:sp245-relative}]
First consider reciprocal regularity. In this paragraph $q_x=dx/e$ and $U_*=q_x+xz_s/b$. Set $L_*=1+tx^2$ and $G_*=L_*U_*+x$. At $E_0$ write $\zeta=Z_r/(W_0+1)$ and
\[
 \mathcal D=(W_0+1)^2+bTW_0^2\zeta+W_0^6T^8,
 \qquad e=\frac{bW_0(W_0+1)}{\mathcal D}(T\,d\zeta+\zeta\,dT).
\]
Writing $\chi_E=d\zeta/dT$, substitution gives the exact expression
\[
 U_* =\frac1{(W_0+1)T}+\frac{\mathcal D\chi_E}{bW_0^2(W_0+1)T\zeta(\zeta+T\chi_E)}.
\]
The reciprocal equation in $T,\zeta,W_0$ has $W_0$-partial derivative $(\zeta^2+1)^2$ at the generic point of $E_0$. Hence $T,\zeta$ form a regular coordinate system there. The exact expression above gives
\[
 (TU_*)|_{E_0}=\frac1{\zeta^2+1}+\frac{\zeta^2+1}{b\zeta^6}\chi_E.
\]
Thus $w_{E_0}(U_*)=1$ and its leading residue is transcendental over the scalar residue field, by the independence of $dT,d\zeta$. The scalar monomials $t^mx^d z_s^\epsilon$ have order $N=2m-d-\epsilon$ and residue $\zeta^{N-d-2\epsilon}(\zeta^2+1)^\epsilon$. At fixed $N$ the parity of the exponent is $\epsilon$; the two parities are disjoint, and within each parity the Laurent powers are independent. The scalar initial ring is consequently
\[
 \gr_{E_0}C=k[t,t^{-1},x,z_s]/(z_s^2+tx^4+t^{-1}),
\]
where $C$ is the affine ring of the statement and the variables on the right denote initials. Adjoining the initial of $U_*$ gives a polynomial ring over this ring.

At $C_{\mathrm{cusp}}$ the horizontal frame gives weights $(0,1,2,4)$ for $(t,x,z_s,U_*)$. In fact $r=x^{-1},h=z_s r^2$ give $h^2=t$ on $C_{\mathrm{cusp}}$. At tied pole weight the residues of scalar monomials are multiples of $1,h$ over $k(t)$; these are independent, since $t$ is not a square in $k(t)$. Distinct Laurent powers of $t$ are independent as well. Moreover $e=r^2\alpha$, $dx=r^{-2}dr$, with $\alpha,dr$ independent in the regular cotangent frame displayed above. The residue of $r^4 q_x$ is a free cotangent variable, and the shear term $xz_s/b$ has smaller weight three. Consequently
\[
 \gr_{C_{\mathrm{cusp}}} C=k[t,t^{-1},x,z_s]/(z_s^2+tx^4),
\]
and adjoining the initial of $U_*$ again gives a polynomial ring.

Over $k[t,t^{-1}]$ the equations $x^2=t^{-1}(L_*+1)$, $z_s^2+bz_s=t^{-1}L_*^2+t^3$, and $L_*U_*=G_*+x$ give the two normal families $t^mx^\delta z_s^\epsilon L_*^rG_*^g$ and $t^mx^\delta z_s^\epsilon U_*^hG_*^g$, with $\delta,\epsilon\in\{0,1\}$, $r,g\geq0,h\geq1$. Indeed the leading monomials $x^2,z_s^2,L_*U_*$ are relatively prime and monic, for the auxiliary weights $(2,4,3,2,4)$ on $(x,z_s,L_*,U_*,G_*)$ with a refinement of ties. Each replacement lowers the weight, so the two families are a basis by monic division. At $C_{\mathrm{cusp}}$ the initial equations are $x^2=t^{-1}L_*$, $z_s^2=t^{-1}L_*^2$, $L_*U_*=G_*$; at $E_0$ they are $x^2=t^{-1}(L_*+1)$, $z_s^2=t^{-1}L_*^2$, $L_*U_*=G_*+x$. The preceding scalar independence and the independent initial of $U_*$ identify both initial rings, and the same three monic leading monomials give the normal basis in each. Thus, at both primes, the pole weight of a linear combination of normal-form monomials is the maximum of the weights of its terms.

At $C_{\mathrm{rec}}$ substitute $T=y,W_0=1+yv_c,Z_r=y(\theta+v_c)$ in the reciprocal equation with $a=0$ and divide by $y^2$. The equation of this blow-up chart is
\[
 \theta^2+yv_c^3+b(1+y^2v_c^2)(\theta+v_c)+y^6(1+yv_c)^7=0.
\]
Modulo $y$ its $v_c$-partial derivative is $b$, so $y,\theta$ are regular divisorial coordinates. Put $A_c'=v_c+y(v_c)_y+y(v_c)_\theta\,d\theta/dy$. Then $L_*=yv_c/W_0$, $e/dy=A_c'/W_0$, $U_*=x(1+z_s/b)+1/(y^2 A_c')$, and
\[
 G_* =\frac{v_c(1+z_s/b)}{W_0^2}+\frac{(v_c)_y+(v_c)_\theta\,d\theta/dy}{W_0 A_c'}.
\]
Here $v_c|_{C_{\mathrm{rec}}}=\theta+\theta^2/b$, $z_s|_{C_{\mathrm{rec}}}=\theta^2/b$, and $(v_c)_\theta=1$ on the curve. In particular $G_*$ has order zero, and its residue is an affine linear polynomial in the independent cotangent ratio $\overline{d\theta/dy}$ with nonzero linear coefficient $1/\overline{v_c}$. Denote this transcendental residue by $\Gamma$. Also $\overline{y^2U_*}=1/\overline{v_c}$ and $\overline{L_*/y}=\overline{v_c}$. Write $v_0=\overline{v_c}$ and $z_1=\overline{z_s}$. For the first family the normal order is $N=2m-\delta+r$ and the residue after division by $y^N$ is $v_0^r z_1^\epsilon\Gamma^g$. For the second family these expressions are $N=2m-\delta-2h$ and $v_0^{-h}z_1^\epsilon\Gamma^g$. Now $z_1^2+bz_1+v_0^2=0$, and $k(\theta)/k(v_0)$ has degree two since $v_0=\theta+\theta^2/b$; $1,z_1$ form a basis, as $\theta=v_0+z_1$. For fixed $N$ and a fixed exponent of $v_0$, the order formula determines first $\delta\in\{0,1\}$ and then $m$ uniquely. The nonnegative exponents $r$ and negative exponents $-h$ are disjoint. Separating first the powers of $\Gamma$, then the two basis elements over $k(v_0)$, and then the Laurent powers of $v_0$ proves linear independence of the residues at each order. This proves the same statement at $C_{\mathrm{rec}}$.

We may replace $(L_*,U_*,G_*)$ by $(Q_c,V,G)$: $Q_c-L_*=t^2$, $V-U_*=Q_c/b$, $G-G_*=t^2U_*+(Q_c^2+A_c)/b$. The differences have lower weight at $C_{\mathrm{cusp}},E_0$, and at $C_{\mathrm{rec}}$ the only change of a leading residue is $\Gamma\mapsto\Gamma+1/b$. Equivalently, the new exact equations are $x^2=t^{-1}(Q_c+t^2+1)$, $z_s^2+bz_s=t^{-1}Q_c^2$, $Q_cV=G+(1+t^2)x+(Q_c^2+1)/b$; the same monic division applies using weights $(2,4,3,4,6)$ on $(x,z_s,Q_c,V,G)$. In the new families the three respective pole weights at $(C_{\mathrm{cusp}},E_0,C_{\mathrm{rec}})$ are
\[
\begin{array}{c|ccc}
 Q_c^rG^g&\delta+2\epsilon+2r+6g&\delta+\epsilon+g-2m&\delta-r-2m\\
 V^hG^g&\delta+2\epsilon+4h+6g&\delta+\epsilon+h+g-2m&\delta+2h-2m.
\end{array}
\]
Since $e$ is primitive at both reciprocal generic points, a polynomial ratio in $C[q_x]$ lies in their two valuation rings if and only if each nonzero normal-form monomial satisfies $2m\geq\delta+\epsilon+g$ in the first family and $2m\geq\delta+\max(\epsilon+h+g,2h)$ in the second. For a monomial of the first family, write $g=2a$ or $2a+1$. In the even case $2(m-a)\geq\delta+\epsilon$ gives $t^{m-a}x^\delta z_s^\epsilon\in C_0$. In the odd case $2(m-a)\geq\delta+\epsilon+1$ gives $t^{m-a}x^\delta z_s^\epsilon\in I$ (for $\delta=\epsilon=1$ use $td_0\in I$). Since $Q_c\in C_0$, the monomial lies in $C_G$. For a monomial of the second family with $h\geq g+\epsilon$, write it as
\[
 t^{m-h}x^\delta (N/Q_c)^g(z_sM/Q_c)^\epsilon(M/Q_c)^{h-g-\epsilon}.
\]
The coefficient belongs to $C_0$ by $2(m-h)\geq\delta$. Otherwise $h\leq g$, and the monomial is
\[
 (N/Q_c)^h\,t^{m-h}x^\delta z_s^\epsilon G^{g-h}.
\]
The coefficient belongs to $C_G$ by the first-family inequality, since $2(m-h)\geq\delta+\epsilon+g-h$. This proves inclusion in the modification algebra. Conversely $C_G$ is generated over $C_0$ by $tG^2,tG,UG,Y_cG$; all these elements and the generators $t,P_c,U,Y_c,d_0$ of $C_0$ have nonnegative order at both primes by the table. The three extra generators $M/Q_c=tV$, $z_sM/Q_c=z_stV$, and $N/Q_c=GtV$ also have nonnegative order at both primes. All are polynomials in $q_x$ over $C$. This proves the asserted equality. Multiplication by $e^n$ gives a regular tensor away from the finite fibre under the horizontal and transverse-degree bounds, by the codimension-one regularity criterion.

We compute the weights at $p_1$. In the notation of the terminal chart at $r_0=b^{-1}$, put $r_0=b^{-1}+y,X=yU_0,q_{\rm ch}=yV_0,H_0=1+X^3r_0$. Then $U_0|_{p_1}=h_0^2,V_0|_{p_1}=h_0$ for $a=0$, and
\[
 t=H_0^{-1}X^{-4}r_0^{-2},\quad x=H_0^{-1}X^{-2}r_0^{-1},\quad H=H_0^{-2}X^{-1}r_0^{-1},\quad J_0=\frac{q_{\rm ch}}{H_0^3X^2r_0^2}.
\]
Also $K_0=H_0^{-4}X^{-2}r_0^{-2}(1+bH_0^3r_0)$. These formulas give initial terms $H_{\rm in}=b\operatorname{in}_{p_1}(y)^{-1}\overline{h_0}^{-2}$, $J_{\rm in}=b^2y^{-1}h_0^{-3}$, $\operatorname{in}(K_0)=J_{\rm in}^2/H_{\rm in}$, $\operatorname{in}(t)=b^{-2}H_{\rm in}^4$. The first two are independent in the scalar initial field, and $H^{-1},J_0/H$ are regular parameters at the generic point. Set $\chi=d(J_0/H)/d(H^{-1})$. Differentiating $H^4+K_0^2+b^2H+b^2t=0$ and $J_0^2+HK_0+bJ_0+t^{-1}=0$ gives
\[
 q_x=\frac{tK_0}{bH}+\frac{tJ_0}{H^2}+\frac1{btH}+\frac{t\chi}{H^2}.
\]
Expansion of $G=Q_c V+x+A_c/b$ using these relations gives the weight-seven layer
\[
 \operatorname{in}(G)=b^{-4}H_{\rm in}^7\chi+b^{-4}H_{\rm in}^4J_{\rm in}^3+b^{-3}H_{\rm in}^7.
\]
The three terms $t^2\chi/H+tHK_0J_0/b^2+tH^3/b$ give that layer. The remaining terms are
\[
 \frac{tK_0}{bH}+\frac{tJ_0}{H^2}+\frac1{btH}+\frac{t\chi}{H^2}+\frac{tK_0^2J_0}{b^2 H}+tJ_0+\frac{(K_0+H^2)J_0}{b^2}+\frac{tH}{b}+\frac{K_0}{b}.
\]
Each has weight at most six; hence the independent $\chi$-term proves the required independence.

It remains to extend a relative tensor past the finite fibre. Use the rational shear
\[
 g_* =t\,dx+(txz_s/b+tx^3/H)e=(tH/z_s)d(xz_s/H).
\]
The equality follows by differentiating the equation at $a=0$, and its determinant with $e$ is $t\omega$. In terminal coordinates it is
\[
 g_* =\frac{X_0}{(1+X_0)^2\tau^3(Z_0+X_0)}d(Z_0/X_0).
\]
In the order $(c,p_1,q_1,q_2,q_3,r_1,r_2,r_3)$, the common terminal table following Lemma~\ref{lem:e7-atlas}, with $(t,l,z)=(\tau,X_0,Z_0)$ and $a=0$, gives
\[
 \ord_C(\tau)=(4,2,3,2,1,3,2,1),\qquad
 \ord_C(Z_0/X_0)=(3,2,2,1,0,2,1,0).
\]
For a unit $u$, a uniformiser $\pi$ and an integer $\nu\geq0$, characteristic two gives
\[
 d(\pi^\nu u)=\nu\pi^{\nu-1}u\,d\pi+\pi^\nu\,du.
\]
Thus the differential order is at least $\nu-1$ when $\nu$ is odd and at least $\nu$ when $\nu$ is even. Consequently
\[
 \ord_C d(Z_0/X_0)\geq(2,2,2,0,0,2,0,0).
\]
The terminal charts give $\ord_C(1+X_0)=0$ and $\ord_C(Z_0+X_0)=\ord_C(X_0)$ on all eight components: at $q_3,r_3$ the residue of $Z_0/X_0$ is nonconstant, and on the other six components it vanishes. Hence the prefactor has orders
\[
 \ord_C\!\left(\frac{X_0}{(1+X_0)^2\tau^3(Z_0+X_0)}\right)
 =-3\ord_C(\tau)=(-12,-6,-9,-6,-3,-9,-6,-3).
\]
Adding the bounds gives
\[
 \ord_C(g_*)\geq(-10,-4,-7,-6,-3,-7,-6,-3)
 =-(B_C+(F_0)_C).
\]
For a uniformiser $\pi$ along $C$, the forms $\pi^{-B_C}e$ and $\pi^{B_C+(F_0)_C}g_*$ are therefore regular. Their wedge is a unit, since $e\wedge g_*=t\omega$ has order $-(F_0)_C$, so they form a regular cotangent basis. The divisor of $H$ is
\[
 D_H+q_3-2c-p_1-q_1-2r_1-2r_2-2r_3-2C_{\mathrm{cusp}}-2(E_0+C_{\mathrm{rec}}),
\]
where $D_H$ is its remaining effective zero divisor, by substitution in the atlas. Its intersections with the chain $(q_3,q_2,q_1,c,r_1,r_2,r_3,C_{\mathrm{cusp}})$ are $(2,0,0,0,0,0,0,0)$, and $C_{\mathrm{rec}}$ is disjoint from this chain.

Write a relative tensor as $\sum_i a_i e^{n-i}g_*^i$ of transverse degree $j\leq n/2$. Put $m=n-2i,d=j-i$, and consider the rational line section $a_i h_B^m(t\omega)^i$ of $mB+iK_S$. Its divisor is nonnegative on $C_{\mathrm{cusp}}$ and $E_0$, and its possible poles off the finite fibre and $C_{\mathrm{cusp}}$ are bounded by $d(D_H+C_{\mathrm{rec}})$. Indeed in the horizontal frame the shear coefficient has pole at most three; the original $t\,dx$-coefficient has pole at most $2(n-2h)$ at index $h$, so the transformed coefficient has pole at most $2m$. At $E_0$ the expression $g_*=te(U_*+x^3/H)$ has order at least one and determinant of order one, giving coefficient pole at most $i$. At $C_{\mathrm{rec}}$ the form is regular with determinant order one, so substitution in a primitive frame bounds the coefficient pole by $j$. Multiplying by the canonical factor of order $i$ leaves allowance $d$. Elsewhere only the denominator $H$ contributes poles in the shear. The triangular binomial substitution gives these estimates termwise.

If the tensor is regular at $p_1$, its coefficient line section has nonnegative coefficient $y_p$ there. Let $y$ be the eight chain coefficients. The positive $A_8$ Cartan matrix $C$ has inverse $H_{ij}=\min(i,j)(9-\max(i,j))/9$. Applying \eqref{eq:boundary-with-error} of Lemma~\ref{lem:boundary-comparison}, with the allowed pole divisor $d(D_H+C_{\mathrm{rec}})$ off the boundary, gives
\[
 y\geq m\frac{(8,16,6,14,4,12,2,10)}9+y_p H_{\bullet4}-2dH_{\bullet1}.
\]
Indeed $-H(B\cdot C_i)_i=(8,16,6,14,4,12,2,10)/9$, since the degree vector in this chain order is $(0,-2,2,-2,2,-2,2,-2)$. Subtracting $H_{\bullet1}=(8,7,6,5,4,3,2,1)/9$ leaves $(0,1,0,1,0,1,0,1)$. Thus the first vector dominates $H_{\bullet1}$ entrywise, and $m=n-2i\geq2(j-i)=2d$. Hence every coefficient is nonnegative. The normalised cotangent bases therefore give regularity at all finite primes, and local freeness extends through the remaining points. Finally $\ord_{p_1}(e)=2$, so the assumed bound at $p_1$ is precisely regularity there. This proves the criterion.
\end{proof}
\subsubsection{Construction of the lifts \texorpdfstring{$W_5$ and $N_5$}{W5 and N5}}\label{sec:enr-local-sp-periodic}

 For the first numerator use
\[
 C_{18}=b^2MU+A_cQ_c^2=A_c^2+A_c+b^2tP_c+b^2t^3+b^2tUG,
\]
so its pole is eighteen with unique initial form $\operatorname{in}(A_c)^2$; the other terms have weights at most seventeen. Define
\[
 H_{45}=A_c^3C_{18}+b^3A_c^2UN,
 \qquad W_5=M^5+b^{-7}Q_c^4 H_{45}.
\]
Since $C_{18}\in J$ and $UN\in J$, we have $H_{45}\in J$, hence $W_5\in J^5$. Its reduction modulo $Q_c$ is $\bar M^5$. The scalar quartic in Lemma~\ref{lem:sp245-trace} gives $b^2t^5=A_c^2+P_c^4+b^2P_ct^3$. Since $M=tA_c/b+(tG+U)$, with the two summands of weights at most $13,11$, respectively, the characteristic-two fifth-power expansion gives $M^5\equiv b^{-5}t^5A_c^5\equiv b^{-7}P_c^4A_c^5$ modulo terms of pole weight at most $63$. On the other hand substitution of $C_{18}$ and $N=GM$ gives
\[
 H_{45}=A_c^5+A_c^4+b^2A_c^3tP_c+b^2A_c^3t^3+b^3A_c^2tUG^2+b^3A_c^2U^2G.
\]
All terms after $A_c^5$ have weight at most $42$. Since $P_c^4+Q_c^4=1$, this proves $w_p(W_5)\le63$.

Put
\begin{align*}
 H_3={}&M^2N+b^{-4}Q_c^2C_{18}LG
 +b^{-1}Q_cMND_c+b^{-1}Q_c^2MtZ_c,\\
 N_5={}&N^5+b^{-2}Q_c^2A_c(Z_c)^2H_3.
\end{align*}
Indeed $LG\in C_G$ because $L=P_cY_c+bt^3\in I$. Each of the four terms of $H_3$ is visibly in $J^3$, using $C_{18}\in J$ and the three generators $Q_c,M,N$. Its reduction modulo $Q_c$ is $\bar M^2\bar N$. Consequently $N_5\in J^5$ and its reduction modulo $Q_c$ is $\bar N^5$.

Write $\lambda=J_0/H$, $\rho=G/H^7$, both of pole weight zero, and retain the highest terms of each indicated function. The exact relations
\[
 K_0=\lambda^2H+b\lambda+(tH)^{-1},\quad
 b^2t=H^4+K_0^2+b^2H,\quad bx=H^2+K_0
\]
give $t=b^{-2}H^4+\text{terms of weight at most }2$, and $D_c$ has initial $b^{-3}\lambda H^7$. Since
$L=t^2(HJ_0+b^{-1}H^2K_0+b^{-1}K_0^2+bH)$,
the needed two layers are
\begin{align*}
 A_c&=b^{-4}\lambda^2H^9+b^{-3}\lambda H^8+O(w_p\le7),\\
 L&=b^{-5}\lambda^2H^{11}+b^{-5}\lambda^4H^{10}+O(w_p\le9),\\
 M&=b^{-7}\lambda^2H^{13}+b^{-6}\lambda H^{12}+O(w_p\le11),\\
 C_{18}&=b^{-8}\lambda^4H^{18}+b^{-3}\rho H^{17}+O(w_p\le16).
\end{align*}
Here $O(w_p\le a)$ denotes an element of pole weight at most $a$. Also $Q_c$ has initial $b^{-2}H^5$ with no weight-four term, and $Z_c$ has initial $b^{-2}\rho^2H^{18}$. In order, the four terms of $H_3$ have the following weight-$46$ and weight-$45$ coefficients:
\[
\begin{array}{c|cc}
 &46&45\\ \hline
 M^2N & b^{-21}\lambda^6\rho & b^{-20}\lambda^5\rho\\
 b^{-4}Q_c^2C_{18}LG & b^{-21}\lambda^6\rho &
 b^{-21}\lambda^8\rho+b^{-16}\lambda^2\rho^2\\
 b^{-1}Q_cMND_c &0&b^{-20}\lambda^5\rho\\
 b^{-1}Q_c^2MtZ_c&0&b^{-16}\lambda^2\rho^2
\end{array}
\]
Characteristic two gives $\operatorname{in}(H_3)=b^{-21}\lambda^8\rho H^{45}$. Both terms in $N_5$ therefore have the same weight-$100$ initial $b^{-35}\lambda^{10}\rho^5H^{100}$. They cancel, giving $w_p(N_5)\le99$.

\subsubsection{The generic classical affine chart}\label{sec:enr-local-gen-chart}

\begin{proof}[Proof of Lemma~\ref{lem:gen245-chart}]
Put $U_{\rm op}=S^*\setminus C_{\mathrm{cusp}}$, where $S^*$ is proper over $k[t]$. The divisor $2C_{\mathrm{cusp}}$ is relatively ample: every fibre component over $t\ne0$ meets $C_{\mathrm{cusp}}$ by the integral-fibre and two-graph descriptions of Subsection~\ref{sec:enr-local-classic245}, and at $t=0$ the reciprocal reduced fibre $E_0$ is integral and meets $C_{\mathrm{cusp}}$. Thus $U_{\rm op}$ is affine. In the reciprocal chart of Subsection~\ref{sec:enr-local-classic245}, the orders of $t,x,z_s$ at $E_0$ are $2,-1,-1$ and $v=tx^2=W_0^{-1}$ has nonconstant residue. Consequently $t,p,v,w,d_0$ are regular on $U_{\rm op}$. Their scalar multiplication relations are
\[
\begin{gathered}
 p^2=tv,\qquad pw=td_0,\qquad pd_0=vw,\\
 w^2=btw+tv^2+atp+t^5+t,\qquad wd_0=btd_0+pv^2+atv+(t^4+1)p,\\
 d_0^2=bvw+v^3+apv+(t^4+1)v.
\end{gathered}
\]
The algebra $C_0=k[t,p,v,w,d_0]$ is free over $k[t,v]$ on $1,p,w,d_0$, by these relations and independence over the fraction field. In fact $v=tx^2$ gives a purely inseparable quadratic extension of $k(t,v)$ by $x$, and the monic degree-two equation in $z_s$ defines the original integral affine surface over $k(t,x)$; the resulting field degree is four. It is Cohen--Macaulay and smooth over $t\ne0$. Its reduced fibre at $t=0$ is the integral curve $d_0^2=v^3+v$, with $p=w=0$. At its generic point $(t,p,w)$ is generated by $p$, since $p^2=tv$ and $pd_0=vw$. Thus $C_0$ is normal. The morphism $U_{\rm op}\to\Spec C_0$ is an isomorphism over $t\ne0$, and $E_0$ dominates the reduced fibre by the residue of $v$. All height-one local rings of $C_0$ occur on $U_{\rm op}$. As in the classical $T_{2,3,7}$ case, normality gives $\Gamma(U_{\rm op},\OO)=C_0$, so affineness identifies $U_{\rm op}=\Spec C_0$.
Differentiating, $dt=te$, $dv=ve$, $b\,dw=a\,dp+\Phi e$ with $\Phi=bw+v^2+t^4+1+ap$. Since all coordinate differentials are thereby expressed using $e,dp,dd_0$, the three regular forms generate the cotangent module on this smooth affine chart. Thus its symmetric algebra is generated by them. Also $dD_c/e=dd_0/e+t^3+c(dw/e)$, since $d(tC_c)/e=t^3$. This proves that the degree-zero localisation is $\mathcal B$, and the regularity assertion at $C_{\mathrm{cusp}}$ follows from its horizontal frame. The ratio $P_{\rm new}$ differs from $dd_0/e$ by an element affine linear in $q$, so the total polynomial degree bound is preserved.

For the finite-boundary scalar estimates write $H=t+x^2$, $H_0=1+X_0$. Substitution of the terminal coordinates gives
\begin{align*}
 F&=H_0^{-3}\tau^{-4}(X_0+c^2 H_0^2\tau^2),\\
 D_c&=H_0^{-5}\tau^{-6}(Z_0+X_0^2)+cH_0^{-4}\tau^{-5}(Z_0+X_0),\\
 w&=H_0^{-4}\tau^{-5}(Z_0+X_0).
\end{align*}
These follow from $t=H_0^{-1}\tau^{-2}$, $x=H_0^{-1}\tau^{-1}$ and the reciprocal expression for $z_s$ in the terminal chart. At the generic point of the short branch, put $J=z_s+(x+c)H$. Then $D_c=pJ+tH^2+ctJ+c^2tH$, giving the improved pole bound seven since $w_p(H)=w_p(J)=1$, $w_p(t)=4$, and $w_p(p)=6$. The remaining scalar bounds follow from Lemma~\ref{lem:boundary-comparison}.
\end{proof}

\subsubsection{Initial forms in the generic classical case}\label{sec:enr-local-gen-initials}

To compute the initial form, put $M=Z_c+t\mathcal K_c=Fq_0$, $A_{18}=\mathcal K_c^2+Z_cp_0$, and
\[
 W_4=M^4+(F^2p_0/b)A_{18}^2,\quad
 W_5=MW_4+(F^2/b)A_{18}^3,\quad \gamma_5=W_5/F^5.
\]

First $A_{18}=F(F\mathcal K_c/b+q_0p_0)$ and $p_0M+A_{18}=F^2\mathcal K_c/b$ by the definition of $\mathcal K_c$. Hence
\[
 W_5=M^5+(F^4/b^2)\mathcal K_c A_{18}^2,
\]
and so the expression for $W_5/F^5$ is the quintic \eqref{eq:gen245-quintic}.

For the chart at $p_1$ let $H=t+x^2$, $K_0=H^2+bx$, $J=z_s+(x+c)H$. Substitution gives the exact scalar identities
\[
 b^2t=H^4+K_0^2+b^2H,\qquad (H+c^2)K_0=J^2+bJ+bcH+t^{-1}.
\]
In the terminal chart of Subsection~\ref{sec:enr-local-classic245}, put $r_0=b^{-1}+y$, $X=yU_0$, $q_{\rm ch}=yV_0$. On the reduced exceptional conic, the equation is $\bar V_0^2+\bar U_0+(c^2/b^2)\bar U_0^2=0$. Taking $h_0=\bar V_0+(c/b)\bar U_0$ gives $\bar U_0=h_0^2$, $\bar V_0=h_0+(c/b)h_0^2$ and $k(p_1)=k(h_0)$. The same formulas for $H$ and $t$ as in the special case give $H_{\rm in}=b\operatorname{in}_{p_1}(y)^{-1}\overline{h_0}^{-2}$, $\operatorname{in}(t)=b^{-2}H_{\rm in}^4$. The formula for $z_s+xH$ in that chart gives $\operatorname{res}((z_s+xH)/H)=b V_0/U_0=b/h_0+c$, so $s=J/H$ has residue $b/h_0$. Thus $H^{-1},s$ are regular divisorial coordinates at the generic point, with $k(p_1)=k(\bar s)$, and $H$ has pole weight one. Put $h=H^{-1}$. The two regular frame elements $dh,ds$ have independent Gauss residues; $\chi=ds/dh$ has residue transcendental over $k(\bar s)$. Since $e=dH/t$ and $t\sim b^{-2}H^4$ at the prime, $\varepsilon=\overline{eH^2}=b^2\overline{dh}$. In particular the full Gauss residue field is $k(\varepsilon,\bar s,\overline\chi)$. In the formulas for initials we use $s,\chi$ also for their residues. The scalar identities give $\operatorname{in}(K_0)=H_{\rm in}s^2$ and $e=dH/t$ has order two. Here and below the weights are those of this chart.

Differentiating the scalar identities provides the required truncated Laurent expansions of the differentials. The scalar relations give $dH/e=t$, $ds/e=t\chi/H^2$ and
\[
 \frac{dx}{e}=\frac{tJ^2}{b(H+c^2)^2}+\frac{c^2tJ}{H(H+c^2)^2}+\frac{c^3t}{(H+c^2)^2}+\frac1{b(H+c^2)^2}+\frac1{bt(H+c^2)}+\frac{t\chi}{H(H+c^2)}.
\]
Write $O_w(i)$ for terms of weight at most $i$. From the scalar relations, $K_0=Hs^2+O_w(0)$, $t=b^{-2}(H^4+H^2s^4)+O_w(1)$. Expanding the inverse square in the differential identity and using $x=(K_0+H^2)/b$ gives
\begin{align*}
 x+dx/e&=b^{-3}H^4s^2+H^2 B_2+O_w(1),\\
 B_2&=b^{-3}(s^6+c^4s^2)+b^{-2}(c^2s+c^3+\chi)+b^{-1}.
\end{align*}
The scalar identity for $D_c$ gives $D_c=b^{-3}H^7s+H^6(b^{-3}s^3+b^{-2})+O_w(5)$. Differentiating and dividing by $e$ raises a bound by at most three; the normal derivative of the $H^6$-term vanishes. Hence $P_{\rm new}=b^{-5}H^{10}s+b^{-5}H^9\chi+O_w(8)$. Since $q=t(x+dx/e)$ and $S_2=P_{\rm new}^2+bt^3q$, the weight-twenty terms cancel and
\[
 \operatorname{in}(S_2)=b^{-10}H_{\rm in}^{18}(\chi^2+s^6+b\chi+bc^2s+c^4s^2+bc^3+b^2).
\]
In particular its weight is eighteen.
To compute $Z_c=Fq_0+t\mathcal K_c$, we need the following. The truncated scalar Laurent expansion of $t\mathcal K_c/F$ at weights $8,7,6$ is
\[
 b^{-5}\big[H^8s^2+H^7(bs+c^4)+H^6(c^6+bc^3+c^4s^2)\big].
\]
It follows from $t\mathcal K_c/F=t^2(K_0+c^4+bc)/(b(H+c^2))$ and the second scalar relation. The Laurent expansions of $w$ and $q$ at these weights are $w=b^{-3}(H^7+H^6s^2)+O_w(5)$ and
\[
 q=b^{-5}H^8s^2+H^6[b^{-5}c^4s^2+b^{-4}(c^2s+c^3+\chi)+b^{-3}]+O_w(5),
\]
where the $s^6$ terms in $t(x+dx/e)$ have cancelled. Substitution in $q_0+t\mathcal K_c/F$ therefore leaves top weight six with coefficient $b^{-4}(\chi+s^3+c^2s+(c^6+c^4s^2)/b)$. Multiplication by $F$ gives
\begin{equation}\label{eq:gen-z-in}
 z:=\operatorname{in}(Z_c)=b^{-6}H_{\rm in}^{11}\Lambda,
 \qquad \Lambda=\chi+s^3+c^2s+(c^6+c^4s^2)/b.
\end{equation}

The formula for $\operatorname{in}(S_2)$ above becomes $b^{-10}H_{\rm in}^{18}C(s,\Lambda)$ after substituting $\chi=\Lambda+s^3+c^2s+(c^6+c^4s^2)/b$ and collecting terms in characteristic two. The independence of $s,\Lambda$ follows from the nonzero linear cotangent coefficient of $\Lambda$.

It remains to extract the initial of $\gamma_5$. The two exact scalar relations
\[
 p_0^2=t^3+tF,\qquad \mathcal K_c^2=t^5+Ft^3+F^4/b^2
\]
and the reduced formula for $W_5$ above give
\[
 W_5=\mathcal K_c^7+Ft^3\mathcal K_c^5+t^4\mathcal K_c^4Z_c
 +(F^4p_0^2\mathcal K_c/b^2)Z_c^2+t\mathcal K_c Z_c^4+Z_c^5.
\]
The initials of $F,p_0,\mathcal K_c$ are $b^{-2}H_{\rm in}^5$, $b^{-3}H_{\rm in}^6$, $b^{-5}H_{\rm in}^9s^2$, respectively (for the last use $\mathcal K_c=t^2(K_0+c^4+bc)/b$). The weights of the six summands are $63,62,63,63,57,55$. Thus the weight-$63$ coefficient of $W_5$ is $b^{-35}(s^{14}+bs^8\Lambda+b^2s^2\Lambda^2)$, which is nonzero. Dividing by $F^5$ proves the formula for $\gamma_5$.
\subsubsection{The finite map, including the reciprocal fibre}\label{sec:enr-local-gen-integral}

\begin{proof}[Proof of Lemma~\ref{lem:gen245-integral}]
Write $q_x=dx/e$ and $\gamma=\gamma_5$. Differentiating $D_c=t(x+c)z_s+t^2(t+x^2)$ and the surface equation gives the exact expression
\begin{equation}\label{eq:gen245-Pnew}
\begin{aligned}
 P_{\rm new}={}&t(z_s+c^2(x+c))q_x+t(x+c)z_s\\
 &+\frac{t(x+c)}b(tx^4+t^3+t^{-1})+t^3.
\end{aligned}
\end{equation}
In particular $q_0$ and $q_x$ differ by an affine linear change over $k(S)$ with nonzero linear coefficient $t$, and the rational symmetric degree-zero field is $k(S)(q_0)$.

\emph{Degree bound.} Over $K=k(t,\gamma,S_2)$ use the three polynomial equations in $x,z_s,q_0$ given by the surface equation, \eqref{eq:gen245-quintic} and the definition of $S_2$ with \eqref{eq:gen245-Pnew}. Here $q_x=q_0/t+x+c+(D_c+c^2F)/(bt)+c^4w/(b^2t)$, so these are indeed polynomials with coefficients in $K$. Assign the variables the positive auxiliary weights $(5,10,18)$. The highest-weight forms of the three equations are
\[
 z_s^2+tx^4,\qquad q_0^5+(t^9/b^7)x^{18},\qquad z_s^2 q_0^2,
\]
with degrees $20,90,56$. In the quintic use $\operatorname{in}(F)=tx^2$, $\operatorname{in}(\mathcal K_c)=t^2x^4/b$ in these auxiliary weights; $q_0p_0$ has weight at most $23<30$. In \eqref{eq:gen245-Pnew}, $z_sq_0$ has weight $28$, strictly larger than the remaining terms (at most $25$). The three highest forms have only the origin as common zero over an algebraic closure of $K$: the last forces $z_s=0$ or $q_0=0$, and the first two then force all variables to vanish. They therefore form a homogeneous regular sequence in the weighted polynomial ring. The length of their quotient is
\[
 \lim_{T\to1}\frac{(1-T^{20})(1-T^{90})(1-T^{56})}{(1-T^5)(1-T^{10})(1-T^{18})}
 =\frac{20\cdot90\cdot56}{5\cdot10\cdot18}=112.
\]
The associated graded quotient by the three original equations is a quotient of this finite-dimensional algebra, so the original quotient has dimension at most $112$ over $K$. Its image in $k(S)(q_0)$ is a finite-dimensional domain, hence a field, and contains $x,z_s,q_0$. This proves the degree bound and also the algebraic independence of $t,\gamma,S_2$ by transcendence degree.

\emph{Integrality, including the reciprocal fibre.} It suffices to show nonnegativity of the generators of $\mathcal B$ at every height-one valuation of the integral closure of $A$ in $k(S)(q_0)$. This closure is finite and normal by the degree bound, and is the intersection of those DVRs. In fact the following argument applies to any discrete valuation $v$ of this field nonnegative on $A$ (and trivial on $k$). Write $w_v=-v$, $m=v(t)\geq0$, $r=w_v(x)$, and $\beta=w_v(q_x)$.

If $2r\leq m$, the surface equation gives $w_v(z_s)\leq m/2$: all terms on its right have weight at most $m$, and any positive pole of $z_s$ has its square as the unique highest term on the left. Therefore the five scalar generators $t,tx,tx^2,tz_s,txz_s$ all have nonpositive weight. Suppose instead that $\ell=2r-m>0$. Then $r>0$ and the term $tx^4$ is uniquely highest on the right of the surface equation. Hence $w_v(z_s)=2r-m/2>0$. In \eqref{eq:gen245-Pnew} the scalar part has a unique top term of weight $A_*=5r-2m>0$, and the coefficient of $q_x$ has weight $B_*=2r-3m/2$. The two top weights can tie only at $\beta_*=3r-m/2$. If $\beta<\beta_*$, then $w_v(P_{\rm new})=A_*$, while
\[
 w_v(bt^3q)\leq -4m+\max(r,\beta)<-4m+\beta_*<2A_*.
\]
If $\beta>\beta_*$, then $w_v(P_{\rm new})=B_*+\beta>A_*$, while $w_v(bt^3q)\leq-4m+\beta<2(B_*+\beta)$, since $4r+m+\beta>0$. In both cases $S_2$ would have positive pole weight, a contradiction. Consequently $\beta=\beta_*$.

The definitions now give
\[
 w_v(q_0)\leq\tfrac32\ell,\quad w_v(F)=\ell,\quad
 w_v(\mathcal K_c)=2\ell,\quad w_v(p_0)=r-m=(\ell-m)/2.
\]
For the first bound, $q=t(x+q_x)$ has weight $\frac32\ell$, and $D_c=t(x+c)z_s+t^2(t+x^2)$ has weight at most $\frac32\ell$; $F,w,ct$ satisfy the same bound. In $\mathcal K_c=F^2/b+tp_0$ the first term is strictly highest. Hence $w_v(q_0p_0)\leq2\ell-m/2<3\ell=w_v(F\mathcal K_c/b)$. The two terms in \eqref{eq:gen245-quintic} have weights at most $15\ell/2$ and exactly $9\ell$, respectively. The latter strictly dominates, contradicting $v(\gamma)\geq0$.

We conclude $2r\leq m$, and thus $C_0$ lies in the valuation ring of $v$. The monic quintic \eqref{eq:gen245-quintic} now implies $v(q_0)\geq0$, since its coefficients belong to the valuation ring. The affine linear definition of $q_0$ gives $v(q)\geq0$, and $P_{\rm new}^2=S_2+bt^3q$ gives $v(P_{\rm new})\geq0$. Every generator of $\mathcal B$ belongs to each of the relevant DVRs. Their intersection is the integral closure of $A$ in the ambient field.
\end{proof}

\subsubsection{Regularity of the global tensors}\label{sec:enr-local-gen-global}
All scalar functions $t,p,p_0,F,D_c,w,\mathcal K_c$ are regular on the affine complement by Lemma~\ref{lem:gen245-chart}. The displayed polynomial expressions for the tensors, multiplied by the corresponding powers of $e$, therefore give regular tensors there. The calculations at $p_1$ in Subsection~\ref{sec:enr-local-gen-initials} give
\[
 w_p(t)=4,\quad w_p(p),w_p(p_0)\leq6,\quad w_p(F)=5,\quad
 w_p(D_c),w_p(w)\leq7,\quad w_p(\mathcal K_c)=9.
\]
For every boundary component, bound each of these scalar pole weights by Lemma~\ref{lem:boundary-comparison}, using $P_C/P_{p_1}$ from Proposition~\ref{prop:zariski}. Write the resulting bounds as $t_C,p_C,f_C,d_C,w_C^{(0)},k_C$ in the order $t,(p,p_0),F,D_c,w,\mathcal K_c$. At $r_3$ alone improve $p_C$ to three, directly from $p=H_0^{-2}\tau^{-3}$, $p_0=p+ct$ and $\ord(\tau)=1$. Set
\[
 q_C=2\lceil p_C/2\rceil+B_C,\qquad Q_C=\max(q_C,t_C,d_C,f_C,w_C^{(0)}).
\]
The differential comparison applied to $q=dp/e$ and $P_{\rm new}=dD_c/e$ gives, from \eqref{eq:gen245-quintic} and $S_2=P_{\rm new}^2+bt^3q$,
\begin{align*}
 w_C(\gamma_5)&\leq\max(5Q_C,f_C+k_C+2\max(f_C+k_C,Q_C+p_C)),\\
 w_C(S_2)&\leq\max(4\lceil d_C/2\rceil+2B_C,3t_C+q_C).
\end{align*}
At $p_1$ use the sharper exact weights in Lemma~\ref{lem:gen245-first}, namely $38$ for $\gamma_5$ and $18$ for $S_2$; at the other vertical primes use the comparison bounds just obtained. At $C_{\mathrm{cusp}}$ the regular frame of Subsection~\ref{sec:enr-local-classic245} gives $w(t)=0$, $w(F)\le2$, $w(p_0)\le1$, $w(D_c)\le3$, $w(\mathcal K_c)\le4$, $w(q_0)\le4$ and $w(P_{\rm new})\le6$. Together these give
\[
\begin{array}{c|rrrrrrrrr}
 &c&p_1&q_1&q_2&q_3&r_1&r_2&r_3&C_{\mathrm{cusp}}\\\hline
 w_C(\gamma_5)\leq&100&38&71&50&30&72&60&36&20\\
 19B_C&114&38&76&76&38&76&76&38&38\\
 w_C(S_2)\leq&44&18&32&24&12&35&28&16&12\\
 9B_C&54&18&36&36&18&36&36&18&18
\end{array}
\]
The scalar comparison also gives $e^2t$. Thus the tensors are global by Lemma~\ref{lem:divisorial}.

\end{document}